\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Limits of Economic Reform: Political Implementability, Private Information, and Credible Compensation},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\newcommand{\prog}[1]{\nolinkurl{#1}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cV}{\mathcal{V}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Bin}{Bin}

\title{{\normalsize The Limits of Economic Policy --- Research Series, Paper I\thanks{This paper is Paper I of the research series \emph{The Limits of Economic Policy}. All eight papers of the series are work in progress; for the most recent version of each, readers should check its GitHub repository: Paper~I, \emph{The Limits of Economic Reform}, \url{https://github.com/tatashbar/limits-of-economic-reform}; Paper~II, \emph{The Limits of Rational Expectations}, \url{https://github.com/tatashbar/limits-of-rational-expectations}; Paper~III, \emph{The Limits of Policy Counterfactuals}, \url{https://github.com/tatashbar/limits-of-policy-counterfactuals}; Paper~IV, \emph{The Limits of Economic Aggregation}, \url{https://github.com/tatashbar/limits-of-economic-aggregation}; Paper~V, \emph{The Predictive Limits of Nash Equilibrium}, \url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}; Paper~VI, \emph{The Limits of Market Stability}, \url{https://github.com/tatashbar/limits-of-market-stability}; Paper~VII, \emph{The Limits of Mechanism Design}, \url{https://github.com/tatashbar/limits-of-mechanism-design}; Paper~VIII, \emph{The Limits of AI and the Value of Human Judgment in Economic Policy}, \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}.}}\\[1.2ex] The Limits of Economic Reform\\[0.6ex] \large Political Implementability, Private Information, and Credible Compensation}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 2.1, 19 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/limits-of-economic-reform}.}}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother

\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent A government able to compensate every reform loser may still fail to win consent when voters know their own losses: an offer winning a high-loss voter invites a low-loss voter to exaggerate. Compensation is paid on adoption, capped on every accepted draw by what successors will credibly pay, and can be refused. When truth must be optimal at every profile and every voter can veto, we give a linear implementability test and sharp worst-case shares for binary losses with a common gap and test, and for interval losses with exponentially precise checks. With Bayesian reporting and uniform costs conditioned on a total-loss ceiling, payments can finance the optimal cutoff on every accepted draw, so a hard spending limit gives the welfare of an average one; this extends to power laws with a common exponent but fails in a two-voter example with analytic positive densities. For these laws, one mechanism with a countable extra message per voter attains the optimum in every mixed Bayesian reporting equilibrium with sincere ballots. We also treat quota votes with imperfect checks, coalitions, and repeated votes with debt and persistent losses. Implementation is decidable for finite semialgebraic game trees but not by one algorithm for all games with countably many public states. Results assume the stated equilibrium selection and risk neutrality. This is Paper~I of the series ``The Limits of Economic Policy'', which has eight papers; the footnote on page~1 lists them with their repositories. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction}\label{sec:intro}\label{a:sec1}

A government can afford to make everyone whole in a particular state and still be unable to promise passage in that state. A voter with a small loss can claim a large one. The offer needed to win consent from a high-loss voter also sets a price for getting a low-loss voter to report honestly. The resulting constraints link the adoption probabilities of neighboring states.

For a finite electorate, a single reform and a monotone voting rule, a linear test accounts for both a false report and the ballot that follows it (Theorem~\ref{a:thm2.2}). The test is ex post in the other voters' types: a truthful claim must be optimal against every profile of the others' losses; Sections~\ref{a:sec5} to~\ref{a:sec7}, \ref{a:sec9} and~\ref{a:sec10}, two paragraphs of Section~\ref{a:sec4} and Section~\ref{a:sec13} relax this, mostly to Bayesian incentives, and say so where they do. The compensation that can be promised is bounded by a credible capacity, made of escrow and of the bills a successor government would rather honor than default on or reverse (Lemma~\ref{a:lem2.1}). The worst-case welfare loss over a class of priors is the value of a finite program (Theorem~\ref{a:thm2.3}); Theorems~\ref{a:thm2.4} and~\ref{a:thm2.5} extend the test and the program to finite type sets of any dimension and to any compact convex family of priors. With binary private losses and individual vetoes, feasibility reduces to inequalities on the edges of the lattice of high-loss sets (Theorem~\ref{a:thm3.1}). With binary private losses that differ by a common amount, a common test for inflated claims and individual vetoes, a recursion gives the sharp worst-case share of gains lost over all priors that bound the conditional odds of a high loss (Theorem~\ref{a:thm3.2}). Within this class, the matching economy has independent and identically distributed losses even though the class permits correlation and asymmetry; with unequal gaps between high and low losses the independent prior need not be worst (Remark~\ref{rem:gaps}). In one growing economy the retained share has a sharp threshold in the pass rate of inflated claims, with an explicit limit at the threshold and a local limiting law near it (Theorem~\ref{a:thm3.3}). Quota votes, in which an uncompensated dissenter can be outvoted, reduce to a program that grows linearly in the electorate (Theorem~\ref{a:thm8.1} and the lemma before it); there, at the smallest feasible budget, compulsory checks of more voters than the quota close the whole feasible set except for the status quo (Proposition~\ref{a:prop11.1}). We also give the minimum credible budget for a reliability target (Section~\ref{a:sec11}), a test for stationary political equilibria in which today's reform changes tomorrow's agenda setter (Theorem~\ref{a:thm12.1}), and a finite search for the best combination of escrow and evidence (Proposition~\ref{a:prop11.2}).

The other sections relax these assumptions one at a time. With losses in an interval and checks whose pass rate falls exponentially in the size of an exaggeration, Section~\ref{a:sec4} gives the minimum rent for any claimed loss (Theorem~\ref{a:thm4.1}), the exact worst-case loss (Theorem~\ref{a:thm4.3}) and its form when the budget leaves no slack (Theorem~\ref{a:thm4.4}); without checks it gives a sharp approximation procedure for arbitrary joint laws (Theorem~\ref{a:thm4.5}) and conditions under which fixed offers are optimal (Theorems~\ref{a:thm4.6} and~\ref{a:thm4.7}). Section~\ref{a:sec5} turns to Bayesian incentives and gives exact exponential rates of welfare loss in large electorates (Theorems~\ref{a:thm5.2} and~\ref{a:thm5.3}); Section~\ref{a:sec6} treats arbitrary joint laws of the costs and one rule for many priors (Theorems~\ref{a:thm6.1} and~\ref{a:thm6.2}). Section~\ref{a:sec7} asks whether a hard spending limit on every accepted draw costs welfare relative to a limit that binds only on average. Under uniform costs conditioned on a ceiling for total losses it does not (Theorem~\ref{a:thm7.2}), with a closed payment formula for two voters (Theorem~\ref{a:thm7.4}); the equality extends to power distributions with a common exponent (Theorem~\ref{a:thm7.6}) and fails in a two-voter example with analytic positive densities (Proposition~\ref{a:prop7.9}). Section~\ref{a:sec8} adds costly and imperfect checks to quota votes (Theorems~\ref{a:thm8.2} to~\ref{a:thm8.7}). Section~\ref{a:sec9} evaluates the worst reporting equilibrium instead of the selected truthful one; under a common power law, with a budget above the ceiling on total losses, one mechanism with a countable extra message per voter attains the selected optimum in every mixed Bayesian reporting equilibrium with sincere ballots (Theorem~\ref{a:thm9.7}). Section~\ref{a:sec10} lets voters act together: under the conditioned uniform law of Section~\ref{a:sec7}, a coalition of all voters with binding agreements rules out any adoption when the budget is below twice the expected total loss (Theorem~\ref{a:thm10.3}). Section~\ref{a:sec12} follows successive votes, debt and persistent losses; in a class of two-household economies with persistent losses, a rule that remembers one past claim does strictly better than the best symmetric stationary rule (Theorem~\ref{a:thm12.9}). Section~\ref{a:sec13} gives a decision procedure for finite political games with semialgebraic primitives and shows that no single algorithm covers all games with countably many public states (Theorems~\ref{a:thm13.1} and~\ref{a:thm13.2}).

\paragraph{An example with three veto holders.} Each loses 1 or 2 with equal independent probabilities. The public benefit is 9. All gains are in a common unit. Each row of Table~\ref{tab:cover} is optimal under its stated constraints. Entries under $k$ are the adoption probabilities of the optimal symmetric mechanism when $k$ losses are high; every optimal mechanism has these averages over such profiles.

\begin{table}[ht]
\centering
\caption{The example with three veto holders.}\label{tab:cover}\label{a:tab1}
\begin{tabular}{lccccc}
\toprule
Credible budget and evidence & $k=0$ & $k=1$ & $k=2$ & $k=3$ & Loss share \\
\midrule
6, private losses, any evidence & 1 & 1 & 1 & 1 & 0 \\
5, publicly observed losses & 1 & 1 & 1 & 0 & 1/12 \\
5, half of inflated claims caught & 1 & 1 & 1 & 0 & 1/12 \\
5, no checks on reports & 1 & 2/3 & 1/3 & 0 & 4/9 \\
Below 3, any evidence & 0 & 0 & 0 & 0 & 1 \\
\bottomrule
\end{tabular}
\end{table}

The fourth row shows how the constraint spreads. After three low reports the government needs three units to cover the losses, and each low voter could obtain at least $x_1$ in expected profit from an inflated claim, so $3x_1\le 2x_0$; with one high report the two remaining low voters require $2x_2\le x_1$. Equalities give the displayed probabilities, and Theorem~\ref{a:thm3.2} shows that no rule, symmetric or not, does better. With five units and no checks, welfare falls from the full-information value 9/2 to 5/2. Of the two units lost, 3/8 come from the unaffordable all-high state. The remaining 13/8 come from truthful reporting in affordable states.

\paragraph{One economy, four welfare guarantees.} Two voters face independent uniform losses on $[0,1]$, conditioned on a total loss $S\le 1.3$. Each knows only its own loss. The reform yields a benefit of three, and the government can credibly spend $1.6$ on each accepted offer. Each voter can veto after seeing its offer, including after an inaccurate claim, and no claim is checked. The expected gain under full information is about $2.17307$. Table~\ref{a:tab2} gives the share of it that can be retained under four requirements.

\begin{table}[ht]
\centering
\caption{The two-voter economy: the largest share of the full-information gain that can be retained.}\label{a:tab2}
\begin{tabular}{p{0.62\linewidth}rl}
\toprule
Requirement & Share & Shown in \\
\midrule
Bayesian truth and sincere ballots, in every reporting equilibrium of one mechanism with a countable extra message per voter & $95.43757\%$ & Theorems~\ref{a:thm7.4}, \ref{a:thm9.7} \\
\addlinespace
Truth at every profile and sincere ballots & $81.43031\%$ & Theorem~\ref{a:thm10.7} \\
\addlinespace
Bayesian truth and resistance to a binding agreement of both voters to divide the payments & $0\%$ & Theorem~\ref{a:thm10.3} \\
\addlinespace
Worst equilibrium with unrestricted simultaneous strategic ballots & $0\%$ & Theorem~\ref{a:thm9.5} \\
\bottomrule
\end{tabular}
\end{table}

In the first row a voter compares a truthful claim with a lie in expectation, given its own loss. An optimal rule approves exactly when $S\le 1.2407015\ldots$, and every approved bill equals $1.6$ (Theorem~\ref{a:thm7.4}). The individual offers vary with the claims: each claim keeps its expected payment, and a voter who lies and then accepts selectively gains nothing. Adding a challenge message keeps the optimal decision in every reporting equilibrium (Theorem~\ref{a:thm9.7}). In the second row each voter must prefer honesty for every possible loss of the other voter. A fixed offer of $0.8$ to each is then optimal (Theorem~\ref{a:thm10.7}); it turns down some reforms with a small total loss, since a voter who loses $0.9$ refuses even if the other loses only $0.1$. If the voters can pool their information and divide the receipts under an enforceable agreement, no positive adoption is possible below a budget of $2\E S\approx 1.65386$ (Theorem~\ref{a:thm10.3}). When ballots are unrestricted, both voters always voting no is an equilibrium, since neither can change the outcome alone.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\linewidth]{consent_regions.pdf}
\caption{The two-voter economy of Table~\ref{a:tab2}. Each point is a pair of losses; the prior is uniform on the part of the unit square below the dashed line $c_1+c_2=1.3$ (hatched: outside the support). Left: fixed offers of $0.8$ to each voter, optimal under truth at every profile. Right: the optimal rule under Bayesian truth (Theorem~\ref{a:thm7.4}), which passes exactly when $c_1+c_2\le 1.2407015\ldots$. The points $A=(0.10,0.90)$ and $B=(0.63,0.64)$ are discussed in the text.}\label{a:fig1}
\end{figure}

Figure~\ref{a:fig1} shows where the two optimal rules spend the same money. At $A$ the second voter refuses the fixed offer, while the Bayesian rule can cover its higher loss because the other voter needs so little. At $B$ both voters accept the fixed offer, but their total loss exceeds the Bayesian cutoff. Passage and welfare weigh these states differently. The support has area $0.755$. The fixed rule passes on a square of side $0.8$ less a triangle with legs $0.3$, so its passage probability is $0.595/0.755$, about $78.81\%$. Weighting each point by its gain $3-c_1-c_2$, the support contributes $2461/1500$, the square $0.8^2(3-0.8)$ and the excluded triangle $0.045(3-1.4)$, so the fixed rule retains
\[
\frac{0.8^2(3-0.8)-0.045(3-1.4)}{2461/1500}=\frac{2004}{2461}\approx 81.43\%
\]
of the full-information gain. Under the Bayesian rule $94.27\%$ of the reforms pass and $95.44\%$ of the gain is retained.

\paragraph{Scope.} These are conditional results. Sections~\ref{a:sec2} to~\ref{a:sec4}, \ref{a:sec8} and~\ref{a:sec11} use a selected truthful equilibrium with incentive constraints that hold for every profile of the other voters' types; Section~\ref{a:sec12} uses the same requirement at every live public history. Sections~\ref{a:sec5} to~\ref{a:sec7} use Bayesian incentives under a known prior (Theorem~\ref{a:thm6.2} under a family of priors, and Section~\ref{a:sec6} also against blocks of voters with binding agreements); Section~\ref{a:sec9} evaluates the worst mixed Bayesian reporting equilibrium with sincere ballots, Section~\ref{a:sec10} joint deviations, and Section~\ref{a:sec13} sequential equilibria of general game trees. All results assume risk neutrality and adoption-contingent transfers, and each states its test for inflated claims. The closed form of Theorem~\ref{a:thm3.2} needs a common gap between high and low losses and a common test. Many of the Bayesian results concern uniform or power-law costs conditioned on a ceiling for total losses, and several examples have two voters.

\paragraph{Relation to earlier work.} That private information can block efficient agreement goes back to Myerson and Satterthwaite (1983) for two parties and, for many, to Mailath and Postlewaite (1990), who show that agreement under unanimity can vanish as the group grows. Compensation of reform losers with privately known losses was studied by Mitchell and Moro (2006) and Brusco and Hopenhayn (2007), approval of reform by a privately informed group under unanimity or majority by Dewatripont and Roland (1992), the failure of promised compensation when a reform changes who governs next by Jain and Mukand (2003), the failure of compensation when the state cannot identify and tax the large winners by Jain and Majumdar (2016), and the interaction of special interests with a limited capacity to tax by Jain and Majumdar (2026). In our model the money can suffice to reimburse every loss; the obstacle is the rent that truthful reports of private losses require. Our probabilistic test of claims is the reduced form of probabilistic verification of Ball and Kattwinkel (2025). For the Bayesian parts, the bound on an average budget is the virtual-cost inequality of Myerson (1981) and Myerson and Satterthwaite (1983), and Compte and Jehiel (2009) show that vetoes with privately known and possibly correlated outside options make inefficiency unavoidable. What this paper adds is the separation of decisive from outvoted deviators under any monotone voting rule with a credible budget, the exact finite recursion for the worst-case loss, for a common gap and a common test, with the independent prior as worst case over a class of correlated priors, the verification threshold in one growing economy with its local limiting law, the reduction of quota votes, the effect of compulsory checks under a quota, and, in the new parts, exact worst-case shares with continuous costs, the equality of hard and average budgets for uniform and common-exponent power costs and its failure in an example, the attainment of the optimum in every mixed reporting equilibrium under a hard cap and vetoes, the coalition threshold at twice the expected total loss, exact welfare with repeated votes, debt and persistent losses, and decidability and undecidability results for implementation in political games. Appendix~A compares these and other works in detail.

\paragraph{Order of the text.} Section~\ref{a:sec2} sets out the model, the credible capacity, the implementation test and the welfare program. Sections~\ref{a:sec3} and~\ref{a:sec4} give the sharp bounds for binary and for continuous losses, Sections~\ref{a:sec5} to~\ref{a:sec7} the Bayesian results and the financing of a reform in every state, and Section~\ref{a:sec8} quota votes. Sections~\ref{a:sec9} and~\ref{a:sec10} treat other equilibria and coalitions, Section~\ref{a:sec11} the choice of an institution, Section~\ref{a:sec12} successive votes and Section~\ref{a:sec13} general political games and computation. Section~\ref{sec:open} lists what is proved and what remains open. Appendix~A relates the results to earlier work and Appendix~B lists the programs that check the text.

\section{Credible compensation and political consent}\label{a:sec2}

\subsection*{Who can make a binding promise?}

\paragraph{Primitives.} In $E=(N,\Theta,R,U,P,B,V,C,\delta)$, $R=\{r_0,r\}$ is the set of outcomes (the status quo $r_0$ and the reform $r$), with zero gains at $r_0$, and $U$ collects the voters' utilities described below. A state-contingent lottery is the allocation being tested. There are $n$ privately informed voters, a finite public electorate with known losses, and a residual treasury owned by beneficiaries. $N$ includes all of them. A private loss $c_i$ lies in a finite set, the profile $\theta$ has prior $P$, and $V$ specifies an upward-closed family $\cV$ of winning sets. The grand coalition wins. Empty support loses. A private veto, a weighted quota and a second chamber all fit this definition.

Voters have risk-neutral quasilinear utility $t_i-c_i$ upon passage. Known losses may be negative. Here $t_i$ is expected discounted compensation conditional on the offer passing. The treasury is a constitutionally authorized payer and spends dollar for dollar from bounded resources. Its owners have no additional veto unless specified as voters. Equal welfare weights, a common numeraire and a common discount factor make transfers cancel. Define $G$ as the public benefit net of all real costs except private losses. This deducts known losses even for public dissenters. Thus $g_\theta=G-\sum_i c_i$, where the sum runs over the privately informed voters (known losses are already deducted in $G$). Political objectives need not enter citizen welfare. Benefits and losses in the baseline accrue on adoption, even if a successor later undoes the policy. Section~\ref{a:sec12} changes this timing.

\paragraph{Funding and the successor's decision.}

$B$ specifies escrow capacity $U_0$ and future fiscal limits $B_s$. $C$ specifies public successor states $s$ of probabilities $\pi_s$ conditional on reform, enforcement costs $D_s\ge 0$ for default, and reversal costs $F_s\ge 0$. State $s$ becomes known after ratification. The reform can change these probabilities and parameters. A successor can honor a bill $T_s\le B_s$, retain the policy and default, or reverse the policy and cancel deferred payments. Its payoffs are respectively
\[
R_s-T_s,\qquad R_s-D_s,\qquad -F_s.
\]
Honor wins ties, followed by retention. At a zero bill the successor simply chooses whether to retain. Only credible bills may be scheduled. Escrow is locked before the vote and released on passage. For $0<\delta<1$, define
\begin{equation}\label{a:eq1}
H_s=\max\{0,\min(B_s,D_s,R_s+F_s)\},\qquad K=U_0+\delta\sum_s\pi_sH_s.
\end{equation}

\begin{lemma}[Deliverable transfers]\label{lem:deliver}\label{a:lem2.1}
A nonnegative vector $t$ is deliverable exactly when $\sum_i t_i\le K$.
\end{lemma}

\begin{proof}
Every honored positive bill satisfies the three upper bounds by the successor's best response and its budget. If $R_s+F_s<0$, schedule zero and expect reversal. For $K>0$, give voter $i$ the fraction $t_i/K$ of every capacity, including escrow. Aggregate fractions are at most one. The scheduled amounts are affordable in every state, the successor optimally honors positive bills, and the discounted value is $t_i$. For $K=0$ use zero transfers. This also specifies continuation behavior for every offer.
\end{proof}

\paragraph{Sunk payments.} An unconditional gift made before voting appears on both sides of the voter's comparison. It buys no marginal support in this model. An enforceable right contingent on passage changes the comparison. This distinction matters for the timing experiment in Section~\ref{a:sec3}.

\subsection*{A test for arbitrary voting rules}

\paragraph{Admissible mechanisms.} Before costs are drawn, the authority commits to a rule. Each informed voter files a simultaneous claim $r_i$ and may send auxiliary cheap messages. A mandatory test passes a true claim surely. A false claim passes with probability $a_i(c_i,r_i)$ and otherwise cancels the vote with zero payoff. Passing generates no further signal. Given messages and passage, lottery and successor laws are independent of hidden types and test draws. Conditional on passage of the tests, any public lottery over cancellation or offers is allowed. Offers are public before the ballot, nonnegative, independent of individual ballots, paid only upon adoption and subject to~\eqref{a:eq1}. Rejection pays zero. No fines, bribery outside the rule, joint reports or pre-vote exit rights are available. A finite menu of test regimes can be chosen publicly before reports, including no tests.

\paragraph{Solution concept.} Require an equilibrium with truthful claims for every profile, even outside the prior support. For every profile of the other voters' types, a truthful claim must maximize a voter's expected payoff, given that the others report truthfully and that every voter then votes optimally; the expectation is over public lotteries, tests and successor draws only. A voter says yes iff $t_i\ge c_i$, a weakly dominant ballot under monotonicity, with ties resolved in favor. Auxiliary strategies can depend on own type. Ex post here refers to other types, before lotteries and successor draws. Sections~\ref{a:sec9} and~\ref{a:sec10} examine other equilibria and joint deviations. With incentive constraints that hold only on average over the other voters' types the feasible set is larger and depends on the prior; the numbers of Sections~\ref{a:sec2} to~\ref{a:sec4}, \ref{a:sec8} and~\ref{a:sec11} do not apply to that case, and the sections that relax the requirement say so. For example, in the row ``5, no checks on reports'' of Table~\ref{tab:cover} such constraints would allow the value $25/8$ instead of $5/2$ (\prog{veto_bounds/worst_prior_and_contrasts.py}).

\begin{theorem}[A linear test for implementability]\label{thm:test}\label{a:thm2.2}
Fix a test regime. A vector of passage probabilities $x$ is implementable iff the following linear constraints are feasible. For every profile $\theta$ and winning set $A$, choose mass $m_{\theta A}\ge 0$ and transfer first moments $y_{\theta Ai}\ge 0$ to all voters. Write $c_i(\theta)$ for known or reported losses. Require
\begin{equation}\label{a:eq2}
\sum_A m_{\theta A}=x_\theta\le 1,\qquad \sum_i y_{\theta Ai}\le Km_{\theta A},\qquad y_{\theta Ai}\ge c_i(\theta)m_{\theta A}\quad(i\in A).
\end{equation}
Set $u_i(\theta,A;c)=y_{\theta Ai}-cm_{\theta A}$. Put $D(A)=\{i\in A: A\setminus\{i\}\notin\cV\}$. For each informed $i$, true profile $\theta$ and alternative $\theta'=(r_i,\theta_{-i})$, impose
\begin{equation}\label{a:eq3}
\sum_A u_i(\theta,A;c_i)\ \ge\ a_i(c_i,r_i)\sum_A
\begin{cases}
[u_i(\theta',A;c_i)]_+, & i\in D(A),\\
u_i(\theta',A;c_i), & i\notin D(A).
\end{cases}
\end{equation}
\end{theorem}

For a linear program, replace each positive part by a variable bounded below by zero and its argument. Thus $\mathcal{C}(x,E)$ can be the minimum common nonnegative violation of \eqref{a:eq2}--\eqref{a:eq3}, keeping masses, caps and nonnegativity hard and relaxing target equalities both ways. Infeasibility gives positive violation. A public draw over regimes gives the convex hull by scaling each system by its regime probability.

\paragraph{Why the distinction matters.} When a decisive supporter lies and receives an offer below the true loss, a no vote prevents adoption. An outvoted dissenter may have to bear the loss. Replacing every deviation by its positive part would give a false test for majority rule.

\paragraph{Several reforms.} If the same type report specifies a loss for each of finitely many possible reforms, index masses, labels and transfers by reform too. Use its own cap and losses, sum deviation utilities across these mutually exclusive branches and bound total probability by one. The proof of Theorem~\ref{thm:test} below applies separately on each branch, with the same misreport across them. No independent report for each reform is required.

\subsection*{From ballots to a sharp bound}

\begin{proof}[Proof of Theorem~\ref{thm:test}]
For each report profile simulate the equilibrium auxiliary messages of those types. A deviator can mimic that strategy and then vote optimally. At a rejected offer the deviator can reproduce the reported ballot and secure rejection, so removing all such offers weakly lowers deviation payoffs. Truthful payoffs are unchanged. Label every adopted offer by its actual yes set $A$. The masses and first moments satisfy~\eqref{a:eq2}. A decisive mimicker's payoff is the positive part of the net offer. All other mimickers face passage regardless of their own vote. Averaging within each label and using convexity of the positive part yields~\eqref{a:eq3}. This proves necessity for all allowed message and lottery rules.

Conversely, on passing claims draw $A$ with the prescribed mass, cancel on remaining probability and offer $y_{\theta A}/m_{\theta A}$ for positive masses. Lemma~\ref{lem:deliver} delivers it. The actual yes set contains $A$. Extra yes votes can only remove a mimicker's ability to block passage, lowering the payoff from the positive part to the signed amount. Truthful payoffs equal the left side of~\eqref{a:eq3}, so every report and ballot deviation is covered. Mixtures of deviations cannot do better.
\end{proof}

\paragraph{Welfare.} Set $W_0=0$, $W^G=\sum_\theta P_\theta[g_\theta]_+$, $W^P=\max_{x\in X}\sum_\theta P_\theta g_\theta x_\theta$ and $L=W^G-W^P$. The benchmark permits every physical lottery with the same costs and uses zero transfers. $X$ is the polytope from Theorem~\ref{thm:test}, contained in $[0,1]^{|\Theta|}$ and containing zero. The auxiliary positive parts can be bounded by $K+\max|c_i|$. Both optima are finite and attained. Given all primitives the program identifies their values. Observed votes alone need not identify losses, the prior or credible capacity. For $W^G>0$ the loss share at the prior $P$ is $L/W^G$; for a class of priors, $\Lambda$ denotes the supremum of the loss share over the class, the worst-case loss share. In Section~\ref{a:sec3} and in the quota model of Section~\ref{a:sec8} the class is $\mathcal{P}_p$ of~\eqref{a:eq4}.

\begin{theorem}[The sharp worst-case loss as a finite program]\label{thm:program}\label{a:thm2.3}
Take binary losses $\ell_i<h_i$, $0<\ell_i$, and $G>\sum_i h_i$. Write $S$ for the set of high types and $Si=S\cup\{i\}$. Fix all scales and capacities. Allow every prior in
\begin{equation}\label{a:eq4}
\mathcal{P}_p=\{P:\ P_{Si}\le[p/(1-p)]P_S\ \ (i\notin S)\},\qquad 0<p<1.
\end{equation}
These are bounds on the conditional odds of a high loss. If $v$ ranges over the vertices of $X$, then the exact worst loss is $1-z^*$, where
\begin{equation}\label{a:eq5}
z^*=\min_{w,z}\Bigl\{z:\ w\ge 0,\ \sum_S w_Sg_S=1,\ (1-p)w_{Si}\le pw_S,\ z\ge\sum_S w_Sg_Sv_S\text{ for every }v\Bigr\}.
\end{equation}
\end{theorem}

\begin{proof}
Change variables to $w=P/(P\cdot g)$. The feasible weights form a compact polytope and $P=w/\sum w$ inverts the map. At fixed $w$ a maximizing allocation is a vertex. Thus~\eqref{a:eq5} is a finite algorithm giving both an upper bound and a matching prior. No exchange of the order of play is needed.
\end{proof}

The objective $\sum_S w_Sg_Sx_S$ is bilinear and both the set of normalized weights and $X$ are compact and convex. By the minimax theorem the order of the minimum and the maximum in~\eqref{a:eq5} can therefore be exchanged, so a single mechanism guarantees the retained share $z^*$ at every prior in~\eqref{a:eq4}; dualizing the inner program turns~\eqref{a:eq5} into one linear program. The change of variables $w=P/(P\cdot g)$ is the transformation of Charnes and Cooper (1962) for linear-fractional programs.

\paragraph{Computing a certificate.} With rational primitives one may enumerate nonsingular active systems in the bounded formulation, retain feasible points and project them. Redundant projected points do not affect~\eqref{a:eq5}. The dual of the finite linear program gives an independent certificate of the value. Enumeration can be exponential.

\subsection*{Monotone voting and a finite type space}

The ballot argument in the proof of Theorem~\ref{a:thm2.2} extends to voters whose types have several dimensions and whose utilities need not be monetary. It permits any upward closed family $\cV$ of winning sets of voters. Keep simultaneous claims, independent tests, public randomization after the claims and sincere ballots with ties resolved in favor. Quotas, vetoes and committees with several chambers are included. As before, a truthful claim must be optimal at every profile of the other voters' types.

\paragraph{Success outcomes.} Each type set $\Theta_i$ is finite. A success outcome $o$ in a compact set $O$ specifies an adopted reform and a feasible continuation, including every contingent bill. The legally allowed outcomes are specified independently of the true private information; for example, $O$ can be computed by checking the budget on every bill and comparing every successor's options to pay, default or reverse after each public history, as in~\eqref{a:eq1}. The selection of continuation play is fixed and credible independently of hidden reports. Voter $i$'s utility difference $u_i(t,o)$ between the outcome $o$ and rejection is continuous in $o$, depends on its own type $t$, and includes the expected utility of unresolved future risk. Rejection pays zero. Denote by $v(\theta,o)$ a continuous vector of target statistics, including adoption and the welfare change. The designer can include several reforms in this vector.

\begin{theorem}[Monotone voting and a finite type space]\label{a:thm2.4}
For each report profile $\theta$ construct a compact convex set $\Xi_\theta$ as follows. Start with the zero vector, which stands for cancellation. For every $A\in\cV$ and $o\in O$ with $u_j(\theta_j,o)\ge 0$ for all $j\in A$, include the vector with entries
\[
 \Bigl(v(\theta,o),\quad u_i(\theta_i,o),\quad \tilde u_{it}(o,A)\Bigr)_{i,\ t\in\Theta_i},\qquad
 \tilde u_{it}(o,A)=\begin{cases}
 [u_i(t,o)]_+, & A\setminus\{i\}\notin\cV,\\
 u_i(t,o), & A\setminus\{i\}\in\cV,
 \end{cases}
\]
and take the convex hull. A vector of targets $(v_\theta)_\theta$ is implementable if and only if one can select a point $(v_\theta,U_{\theta i},\tilde U_{\theta it})$ of each $\Xi_\theta$ such that
\begin{equation}\label{a:eq6}
 U_{\theta i}\ \ge\ a_i(\theta_i,s)\,\tilde U_{(s,\theta_{-i}),i,\theta_i}\qquad(\theta\in\Theta,\ i\in N,\ s\in\Theta_i),
\end{equation}
that is, for every voter, every profile and every admissible report $s$ of that voter. For finite $O$ this is a linear program. With semialgebraic input graphs, compact semialgebraic menus admit the decision procedure of Theorem~\ref{a:thm13.1}.
\end{theorem}

\begin{proof}
On each adopted draw record the entire set of approving voters. Imitating the claimed type and then choosing the best ballot gives the deviation payoff in the definition of $\tilde u_{it}$: the positive part when the deviator belongs to the recorded set and that set loses without it, and the signed utility otherwise. On a rejected draw, copying the claimed ballot keeps rejection possible, so the deviation payoff there is at least zero. Since $\Xi_\theta$ is compact and convex, the expectation of the recorded vector under any lottery, finite or not, lies in $\Xi_\theta$. This proves necessity, also when auxiliary messages are allowed. Conversely, sample a lottery representing the chosen point, using at most one plus the dimension of the vector many draws, by Carath\'eodory's theorem. All labeled supporters vote yes. Additional yes votes can only remove a deviator's option to block. Thus~\eqref{a:eq6} suffices. Compactness of $\Xi_\theta$ follows from the same finite mixture representation and the closed approval conditions.
\end{proof}

\subsection*{A welfare test for any finite voting problem}

Keep the setting of Theorem~\ref{a:thm2.4}. Fix interpersonal weights and count each real resource once. Let $g^*_\theta\ge 0$ be the full-information attainable gain in state $\theta$, including the option to reject. It bounds the political gain $v_\theta$ from above; here $v$ denotes only the welfare coordinates of the target vector in~\eqref{a:eq6}. Let $\mathcal W$ be the compact convex set of their feasible values; it contains zero. Take a nonempty compact convex family $\mathcal P$ of priors with $P\cdot g^*\ge\eta>0$ for all $P\in\mathcal P$. These primitives allow inefficient reforms in individual states and negative political payoffs for individual voters. The sharp retained share is $\inf_{P\in\mathcal P}\max_{v\in\mathcal W}(P\cdot v)/(P\cdot g^*)$, and the sharp loss is one minus it.

\begin{theorem}[A welfare test for any finite voting problem]\label{a:thm2.5}
Put $\mathcal D=\{P/(P\cdot g^*):P\in\mathcal P\}$. The sharp retained share equals
\begin{equation}\label{a:eq7}
 \rho=\min_{d\in\mathcal D}\max_{v\in\mathcal W}d\cdot v=\max_{v\in\mathcal W}\min_{d\in\mathcal D}d\cdot v .
\end{equation}
There is a single institution that is optimal for the whole class, and a matching prior, even for a designer who knows the prior. For finite $O$ and polyhedral restrictions on the priors, both can be computed by linear programming. The sharp loss is $1-\rho$.
\end{theorem}

\begin{proof}
The change of variables $d=P/(P\cdot g^*)$ is the transformation of Charnes and Cooper (1962) for linear-fractional programs. It preserves compactness, since the denominator is at least $\eta$, and its inverse is $d/\sum_\theta d_\theta$. The set $\mathcal D$ is convex: to obtain a mixture of $P_1/(P_1\cdot g^*)$ and $P_2/(P_2\cdot g^*)$ with given coefficients, mix $P_1$ and $P_2$ with weights proportional to those coefficients divided by the respective denominators. The finite-dimensional minimax theorem therefore applies to the bilinear function $d\cdot v$ on $\mathcal D\times\mathcal W$. For a direct argument take any $z$ strictly below the left side of~\eqref{a:eq7}. If no $v\in\mathcal W$ attains $z$ against all $d$, compactness supplies finitely many $d_j$ whose half-spaces $d_j\cdot v\ge z$ already have empty intersection with $\mathcal W$. Separate the compact convex image $\{(d_j\cdot v)_j:v\in\mathcal W\}$ from $[z,\infty)^m$. The separating weights are nonnegative and can be normalized to sum to one. Their mixture of the $d_j$ lies in $\mathcal D$ and contradicts the choice of $z$. Take a limit by compactness. Linear restrictions on the priors transform into linear restrictions on $d$ by multiplying by $\sum_\theta d_\theta$ and imposing $d\cdot g^*=1$. Then check the vertices of one polytope against the other, or dualize.
\end{proof}

\subsection*{Three exact regions}

\paragraph{Zero loss.} Test~\eqref{a:eq6} with $v_\theta=g^*_\theta$ in every state that receives positive mass under some allowed prior. This is necessary since every statewise shortfall $g^*_\theta-v_\theta$ is nonnegative, and sufficient by integration.

\paragraph{Complete loss.} Find $d\in\mathcal D$ with $d\cdot v\le 0$ at every feasible vertex in the finite case, or over the whole compact set $\mathcal W$ otherwise. This condition follows in both directions from~\eqref{a:eq7} and the option to cancel.

\paragraph{Intermediate loss.} Both tests fail. Program~\eqref{a:eq7} then gives a share strictly between zero and one. No universal ranking of the priors is assumed. If the family of priors is not convex, or if the reporting constraints themselves depend on beliefs, use the order in which the designer learns the prior and then chooses the rule directly; replacing the family by its convex hull without checking this step can change the answer.

\section{Binary losses and the cost of truthful claims}\label{a:sec3}

\subsection*{The cost of each truthful report}

\paragraph{Three regions under any monotone rule.}

For a loss vector $c$, let $Q(c)=\min_{A\in\cV}\sum_{i\in A}[c_i]_+$, including public voters. Allow a no-test regime. Write $\ell,h$ for the two extreme private profiles. Over the class~\eqref{a:eq4}, the worst-case loss share satisfies
\begin{equation}\label{a:eq8}
\Lambda=1\ \ (K<Q(\ell)),\qquad 0<\Lambda<1\ \ (Q(\ell)\le K<Q(h)),\qquad \Lambda=0\ \ (K\ge Q(h)).
\end{equation}
Indeed, no vote can pass in the first case. In the last, post a fixed offer covering a cheapest all-high coalition. In the middle, the independent Bernoulli-$p$ prior assigns positive probability to the impossible all-high state. Cover a cheapest all-low coalition with a fixed offer and ignore reports. Passage occurs at least at $\varnothing$, whose probability is at least $(1-p)^n$ by summing~\eqref{a:eq4} along chains. All gains are positive, giving a uniform positive welfare share. These arguments permit rotating coalitions and dissent.

\paragraph{Private vetoes and a public chamber.}

Now all $n$ private voters must agree. In addition, a public coalition must win under any fixed monotone rule. Let $C_0$ be its minimum total positive loss, zero if there is no chamber. For a quota take the cheapest required supporters. A false high claim passes with probability $a_i\in[0,1]$. A high type claiming low always passes. Define $d_i=h_i-\ell_i$. Fix the test vector and a target $0\le x\le 1$. On each edge $(S,Si)$ let $L_i(S)$ and $H_i(Si)$ denote the following minimum \emph{unconditional} rents, including adoption probabilities:
\begin{equation}\label{a:eq9}
\begin{aligned}
a_i<1:&\quad H_i(Si)=d_i\,\frac{[a_ix_{Si}-x_S]_+}{1-a_i},&& L_i(S)=a_i\{H_i(Si)+d_ix_{Si}\},\\
a_i=1:&\quad x_S\ge x_{Si}\text{ required},\qquad H_i(Si)=0,&& L_i(S)=d_ix_{Si}.
\end{aligned}
\end{equation}

\begin{theorem}[Private vetoes with a public chamber]\label{thm:vetoes}\label{a:thm3.1}
In this class a target $x\in[0,1]^{2^n}$ is implementable if and only if $x_S\ge x_{Si}$ whenever $a_i=1$, and, for every $S$ (summing private payments), with $H_i$ and $L_i$ given by~\eqref{a:eq9},
\begin{equation}\label{a:eq10}
\Bigl(C_0+\sum_i c_i(S)\Bigr)x_S+\sum_{i\in S}H_i(S)+\sum_{i\notin S}L_i(S)\ \le\ Kx_S.
\end{equation}
\end{theorem}

\begin{proof}
Both actual rents $L,H$ are nonnegative by veto. Deviations require $L\ge a_i(H+d_ix_{Si})$ and $H\ge\max\{0,L-d_ix_S\}$, the latter by convexity and the option to veto. Substitution gives~\eqref{a:eq9} as componentwise lower bounds. They jointly satisfy both inequalities. Each payment position occurs on just one edge. Thus~\eqref{a:eq10} is necessary. For sufficiency, cancel when $x_S=0$ and otherwise propose with probability $x_S$, paying each its loss plus its rent divided by $x_S$, and buying the cheapest public coalition. Offers are constant conditional on passage, so the deviation bounds are exact.
\end{proof}

When $x_S=0$, \eqref{a:eq10} forces all rents at $S$ to vanish, so $x_{Si}=0$ for every $i$ with $a_i>0$.

\paragraph{Optional tests.} Stronger checking weakly relaxes low-type incentives under vetoes, since mimicking a high type gives nonnegative utility. This permits use of the strongest available common test. Incomparable testing regimes still require the menu construction.

\subsection*{How much of the gain is lost?}

Take $n\ge 2$, a common increment $d>0$, possibly different low losses $\ell_i>0$, and a common false-high pass probability $a$. Write $G>\sum_i\ell_i+nd$, $g_k=G-\sum_i\ell_i-kd$ and $k=|S|$. Normalize by setting $d=1$ in comparisons across economies, retaining $d$ in formulas for units. Fix $n,G,\ell,C_0$, the fiscal limits, enforcement, successor law and $a,p$. Vary all priors~\eqref{a:eq4}. Define
\[
b=\frac{K-C_0-\sum_i\ell_i}{d},\qquad B_k=\binom{n}{k}p^k(1-p)^{n-k}.
\]
The number $b$ measures how many extra high losses can be covered after buying basic consent.

\begin{theorem}[The sharp worst loss under private vetoes]\label{thm:main}\label{a:thm3.2}
Set $X_0=\one\{b\ge 0\}$. For $0\le k<n$ use
\[
X_{k+1}=\begin{cases}
0, & k+1>b,\\
1, & k+1\le b,\ a=0,\\
X_k\min\{1,(b-k)/[a(n-k)]\}, & k+1\le b,\ a>0.
\end{cases}
\]
Then the sharp worst loss and its matching prior are
\begin{equation}\label{a:eq11}
\Lambda=1-\frac{\sum_{k=0}^n B_kg_kX_k}{\sum_{k=0}^n B_kg_k},\qquad Q=\mathrm{Bernoulli}(p)^{\otimes n}.
\end{equation}
The same contract guarantees the bound for every allowed prior.
\end{theorem}

\paragraph{Upper limit on passage.} At each $S$, \eqref{a:eq9}--\eqref{a:eq10} imply $x_S=0$ for $k>b$ and $a\sum_{i\notin S}x_{Si}\le(b-k)x_S$. Each size-$(k+1)$ set has $k+1$ parents, so averaging over the size-$k$ layer gives
\begin{equation}\label{a:eq12}
a(n-k)\bar x_{k+1}\le(b-k)\bar x_k.
\end{equation}
For $0\le b<n$, the ratios $(b-k)/(n-k)$ decrease with $k$. Thus while the multiplier exceeds one the cap is one, and once below one it stays below one up to the support cutoff. For $b\ge n$ every layer can reach one. Induction proves $\bar x_k\le X_k$, also directly for $a=0$ or $b<0$. This step never assumes anonymous mechanisms.

\paragraph{Construction.} Propose with probability $X_k$. When positive, pay each high type $h_i$ and each low type $\ell_i+adX_{k+1}/X_k$, with $X_{n+1}=0$. Buy a cheapest public coalition. Low types earn exactly their gain from inflating a claim. High types cannot profit by understating because the low offer is at most $h_i$. Equation~\eqref{a:eq12} budgets the contract in every realized proposal. The matching prior is uniform within each layer, proving optimality there. The proof for the full class follows below.

\subsection*{Why the independent prior is worst}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
For any $P$ in~\eqref{a:eq4}, $f(S)=P_S/Q_S$ decreases under inclusion. Reveal a random permutation of the voters one name at a time. Its first $k$ names are a uniform $k$-set. Hence the layer averages $f_k$ decrease. Put $\nu_k=B_kg_k/\sum_j B_jg_j$. The guaranteed share at $P$ minus that at $Q$ equals
\[
\frac{\Cov_\nu(f_k,X_k)}{\E_\nu f_k}=\frac{\sum_{j,k}\nu_j\nu_k(f_j-f_k)(X_j-X_k)}{2\E_\nu f_k}\ge 0.
\]
This proves sharpness and attainment even if the planner learns the prior before designing the rule. For $b<0$ loss is complete. For $b\ge n$ it is zero. At every $0\le b<n$ the empty and all-high states have positive matching mass and opposite outcomes, so the guarantee is strictly intermediate.
\end{proof}

\begin{remark}[Unequal gaps]\label{rem:gaps}
The common increment $d=h_i-\ell_i$ in Theorem~\ref{thm:main} is needed for the claim that the independent prior $Q$ is worst. Take three private vetoes with $\ell=(1,1,1)$, $h=(2,3,3)$, $G=12$, $K=6$, no checks and $p=1/2$. The worst retained share over~\eqref{a:eq4}, computed exactly as one linear program, is $39/68$; it is attained at the prior under which the voters are independent, voter~1 is high with probability $1/5$ and voters~2 and~3 with probability $1/2$. At the independent prior $Q$ the optimal retained share is $15/26>39/68$. With the same $\ell$, $h$ and $G$, $K=13/2$, $a=1/2$ and $p=1/3$, the worst retained share is $64/69$ and the optimal retained share at $Q$ is $92/99$. Both computations are in \prog{veto_bounds/worst_prior_and_contrasts.py}.
\end{remark}

\paragraph{Which constraint binds?}

Under public losses the attainable probability is $\one\{k\le b\}$. Thus at $Q$, the exact loss decomposes into the welfare mass above $b$ and the sum of $B_kg_k(1-X_k)$ below or at $b$, both divided by first-best welfare. The second part is the cost of private reports. Reducing $K$ or increasing $C_0$ moves both terms. Perfect detection removes only the second term. At a noninteger $b$ the cutoff is essential. A positive product of multipliers cannot pay for even one proposal in the next unaffordable layer.

\paragraph{Different prior restrictions.} If only $\E|S|\le np$ is known, the independent worst case need not survive. The exact minimum retained share becomes
\begin{equation}\label{a:eq13}
\min_{\mu\in\Delta\{0,\dots,n\},\ \sum_k k\mu_k\le np}\ \frac{\sum_k\mu_kg_kX_k}{\sum_k\mu_kg_k}.
\end{equation}
The contract guarantees this value. Uniformly distributing each minimizing layer's mass matches it by~\eqref{a:eq12}. A ratio of two positive-denominator linear forms at a mixture is a weighted mean of the component ratios. A minimizing vertex therefore suffices. These are single layers $k\le np$ or pairs straddling $np$ with mean $np$, since three positive masses admit a nonzero perturbation preserving both constraints. This proof also works for separate marginal bounds $\Pr(i\in S)\le p$, by symmetry of the witness. For $n=2$, $b=0$, $p=1/2$ choose exactly one high type uniformly. Loss is complete despite the strictly positive guarantee in~\eqref{a:eq11}.

\paragraph{Uneven evidence and surplus.} The guarantee still holds for any $a_i\le a$, using the same offers. It is sharp if the class includes all $a_i=a$. If some $g_k$ turn nonpositive, truncate passage at the last strictly positive layer and replace $g_k$ by $[g_k]_+$ in~\eqref{a:eq11}. The sequence remains decreasing, \eqref{a:eq12} still bounds positive layers, and the covariance proof uses only positive welfare weights. This extension requires $g_0>0$.

\paragraph{Revealing the lottery before claims.} Let $a=1$, $0\le b<n$ and $t=\lfloor b\rfloor$. In any deterministic rule that sometimes passes, monotonicity requires passage at the empty set. At most $t$ singleton high profiles can pass by~\eqref{a:eq12} at $k=0$. All passing sets must lie inside those names. Pay their high losses and everyone else's low losses, with a fixed public coalition. This implements the entire box. Under $Q$, a public lottery over such rules can therefore attain layer averages $\binom{t}{k}/\binom{n}{k}$ and no more. This equals $X_k$ for integral $b$. For nonintegral $1<b<n$, the post-report lottery strictly improves the first layer and weakly improves all others. For integral $b$ and $a=1$ the optimum is therefore attained by a fixed offer that ignores reports: pay the high loss to $b$ named voters and the low loss to the rest. The row ``5, no checks on reports'' of Table~\ref{tab:cover} is such a case.

\subsection*{Cash, promises and growth}

\paragraph{The same bill before and after the vote.}

Use the example of the introduction. With 5 units in escrow, payments are secured. Replace escrow with a future budget of $5/\delta$ in each of two equally likely states. Both have $R_s+F_s\ge 5/\delta$. In one state $D_s=5/\delta$ and in the other $D_s=0$. The discounted fiscal capacity is still 5. The credible value is only $5/2$, below the minimum 3. No report profile can pass. Raising the weak successor's $D_s$ to $1/\delta$ gives $K=3$, enough for the all-low profile. Full credibility of the five units returns at $5/\delta$.

Restore $K=5$. Paying reported losses and passing whenever $k\le 2$ works for public losses. With private losses and no checks, a low type facing two other lows gets zero from truth and gains 1 by claiming high. The optimal rule in~\eqref{a:eq11} instead pays as shown in Table~\ref{tab:payments}.

\begin{table}[ht]
\centering
\caption{The optimal rule of the example with $K=5$ and no checks.}\label{tab:payments}
\begin{tabular}{lccccc}
\toprule
High count & Probability & Each low & Each high & Bill if passed & Gain if passed \\
\midrule
0 & 1 & 5/3 & --- & 5 & 6 \\
1 & 2/3 & 3/2 & 2 & 5 & 5 \\
2 & 1/3 & 1 & 2 & 5 & 4 \\
3 & 0 & --- & --- & --- & 3 \\
\bottomrule
\end{tabular}
\end{table}

At $a=1/2$, passage is certain for $k\le 2$ using the offers of the construction after Theorem~\ref{thm:main} (each low voter is paid $\ell_i+adX_{k+1}/X_k$). Truthful low payments are $3/2,3/2,1$ in these three layers. Expected welfare is $33/8$. The budget never has to cover six.

\paragraph{Large gains with a bounded unit of account.}

For fixed $n$ and bounded gains, arbitrarily large absolute losses are impossible. For growth, replicate one voter with loss 1 or 2 and one beneficiary gaining 3 per district. The private voters hold vetoes, as in Theorem~\ref{thm:main}. The gain lies between $n$ and $2n$, total losses never exceed $2n$, so no bill above $2n$ is ever needed, and all parameters per district are bounded. If $K=(1-\epsilon)n$ for fixed $0<\epsilon<1$, every state is inaccessible. For example, a successor can honor the full amount with probability $(1-\epsilon)/2$ and zero otherwise, in present units.

A stronger separation holds when $K=(1+\beta)n$, $0<p<\beta<1$, $a=1$ and the losses are independent with high probability $p$. The probability that actual losses are affordable tends to one by the law of large numbers. Yet $X_k\le\beta^k$ by decreasing ratios, so
\begin{equation}\label{a:eq14}
\frac{W^P}{W^G}\le 2\E_Q\beta^{|S|}=2(1-p+p\beta)^n\longrightarrow 0.
\end{equation}
Each finite economy has a strictly positive guarantee. Across unbounded sizes the supremum loss share is one and is never attained in this sequence. In contrast, if $a<(\beta-p)/(1-p)$, all ratios through some layer $(p+\eta)n$ exceed one for small $\eta>0$ (or $a=0$). The retained share then tends to one.

\subsection*{A threshold for checking claims}

Keep the growing economy above with $0<p<\beta<1$. A precise boundary separates the two limits. Define $a_*=(\beta-p)/(1-p)$, $\sigma^2=p(1-p)$ and $\gamma=(1-\beta)/[(\beta-p)(1-p)]$.

\begin{theorem}[A threshold for checking claims in large electorates]\label{thm:threshold}\label{a:thm3.3}
In the growing economy above (private vetoes, losses 1 or 2, a beneficiary gaining 3 per district, $K=(1+\beta)n$, $0<p<\beta<1$), with constant $a$, the sharp retained share $1-\Lambda$ converges to
\begin{equation}\label{a:eq15}
\begin{cases}
1, & a<a_*,\\[0.5ex]
\dfrac12\left(1+\sqrt{\dfrac{\beta-p}{\beta(1-p)}}\right), & a=a_*,\\[2ex]
0, & a>a_*.
\end{cases}
\end{equation}
More generally, if $a_n=a_*+u/\sqrt{n}$ for a fixed real $u$ and sufficiently large $n$, the limit is
\begin{equation}\label{a:eq16}
\E\exp\left[-\frac{\gamma}{2}\left(\sigma Z+\frac{u}{a_*\gamma}\right)_+^2\right],\qquad Z\sim N(0,1).
\end{equation}
\end{theorem}

\begin{proof}
Write $\phi(t)=(\beta-t)/(1-t)$. For $k\le\beta n$ the recursion of Theorem~\ref{thm:main} gives $X_k=\prod_{j<k}\min\{1,\phi(j/n)/a\}$, and $X_k=0$ for $k>\beta n$. The function $\phi$ is decreasing on $[0,1)$, $\phi(p)=a_*$ and $(\log\phi)'(p)=-\gamma$. Let $J\sim\Bin(n,p)$. Since $g_k=2n-k$, the retained share is $R_n=\E[(2-J/n)X_J]/(2-p)$, and $|R_n-\E X_J|\le\E|J/n-p|/(2-p)\to 0$ because $0\le X_J\le 1$.

(i) $a<a_*$ (including $a=0$). Take $\eta>0$ with $p+\eta<\beta$ and $\phi(p+\eta)>a$. Every multiplier with $j\le(p+\eta)n$ equals one, so $\E X_J\ge\Pr(J\le(p+\eta)n)\to 1$.

(ii) $a>a_*$. Take $\eta>0$ with $\rho=\phi(p-2\eta)/a<1$. On the event $J\ge n(p-\eta)$ the product $X_J$ contains at least $n\eta-2$ factors with $n(p-2\eta)\le j<n(p-\eta)$, each at most $\rho$, or $X_J=0$. Hence $\E X_J\le\rho^{\,n\eta-2}+\Pr(J<n(p-\eta))\to 0$.

(iii) $a_n=a_*+u/\sqrt{n}$. Put $c=u/(a_*\gamma)$ and $y_j=(j-np)/\sqrt{n}$. By Taylor's theorem, uniformly for $|y_j|\le Y$,
\[
\log\frac{\phi(j/n)}{a_n}=-\frac{\gamma y_j+u/a_*}{\sqrt{n}}+O_Y\!\left(n^{-1}\right).
\]
Fix $\varepsilon>0$. For large $n$ the right side is positive at $y_j=-c-\varepsilon$, so by the monotonicity of $\phi$ every multiplier with $y_j\le -c-\varepsilon$ equals one. For $k=np+z\sqrt{n}$ with $|z|\le Y$ the remaining $O(\sqrt{n})$ factors give a Riemann sum with mesh $1/\sqrt{n}$, and
\[
\log X_k\longrightarrow-\int_{-\infty}^{z}[\gamma y+u/a_*]_+\,dy=-\frac{\gamma}{2}\,(z+c)_+^2
\]
uniformly on $|z|\le Y$. Let $\Psi(z)=\exp(-\frac{\gamma}{2}(z+c)_+^2)$, continuous with values in $[0,1]$, and $Z_n=(J-np)/\sqrt{n}$, which converges in law to $\sigma Z$ and satisfies $\Pr(|Z_n|>Y)\le\sigma^2/Y^2$. Then
\[
|\E X_J-\E\Psi(Z_n)|\le\sup_{|z|\le Y}|X_{np+z\sqrt{n}}-\Psi(z)|+2\sigma^2/Y^2,
\]
and $\E\Psi(Z_n)\to\E\Psi(\sigma Z)$. Letting $n\to\infty$ and then $Y\to\infty$ gives~\eqref{a:eq16}. At $u=0$, with $\varphi$ the standard normal density,
$\E\Psi(\sigma Z)=\frac12+\int_0^\infty e^{-\gamma\sigma^2z^2/2}\varphi(z)\,dz=\frac12+\frac12(1+\gamma\sigma^2)^{-1/2}$, and $1+\gamma\sigma^2=\beta(1-p)/(\beta-p)$, which is the middle case of~\eqref{a:eq15}. The other two cases of~\eqref{a:eq15} are (i) and (ii).
\end{proof}

\paragraph{Example.} With $p=1/4$ and $\beta=1/2$, the critical false-claim pass rate is $1/3$. At that rate the limiting share of gains retained is approximately $0.9082$. A fixed increase above it drives the limiting share to zero.

\subsection*{A dual certificate and the values of the growing economy}

For weights $w_j=B_jg_j$ consider the relaxation on layer means $x_j\ge 0$ with caps $c_j=\one\{j\le b\}$ and neighbor rows $\alpha_jx_{j+1}-\eta_jx_j\le 0$ for $j+1\le b$, where $\alpha_j=a(n-j)$ and $\eta_j=b-j$. Give these rows nonnegative multipliers $\mu_j$ and the caps multipliers $z_j$. Missing multipliers are zero.

Work backwards. At $j$ set $v=w_j+\eta_j\mu_j$. If $j=0$, $j>b$ or $\alpha_{j-1}\le\eta_{j-1}$, put $z_j=v$. Otherwise set $\mu_{j-1}=v/\alpha_{j-1}$. All unassigned values are zero. Then
\[
z_j+\alpha_{j-1}\mu_{j-1}-\eta_j\mu_j=w_j.
\]
Consequently $\sum w_jx_j\le\sum z_jc_j$. Every row receiving positive price is tight for the constructed $X$. For cap rows this uses the decreasing ratios in the proof of Theorem~\ref{thm:main}, or $b\ge n$. Thus equality holds, giving a second proof of the matching upper bound at the independent prior $Q$; the bound for all priors in~\eqref{a:eq4} is the covariance argument in the completion of the proof of Theorem~\ref{thm:main}.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\linewidth]{retained_share.pdf}
\caption{The share of gains retained from~\eqref{a:eq11} as the electorate grows, $p=1/4$, $\beta=1/2$. Lower $a$ means more inflated claims are caught. The dotted grey line marks the limit at $a=1/3$. The points show finite calculations. Equations~\eqref{a:eq15}--\eqref{a:eq16} establish the limits.}\label{fig:growth}\label{a:fig2}
\end{figure}

\begin{table}[ht]
\centering
\caption{Values of the retained share plotted in Figure~\ref{fig:growth} (floating point, \prog{figures/retained_share_large_electorates.py}).}\label{tab:growth}
\begin{tabular}{rcccc}
\toprule
$n$ & $a=1/5$ & $a=1/3$ & $a=2/5$ & $a=1$ \\
\midrule
20 & 0.9875 & 0.9343 & 0.8347 & 0.0603 \\
100 & 0.9998 & 0.9197 & 0.5485 & 0.0000 \\
500 & 1.0000 & 0.9133 & 0.0734 & 0.0000 \\
2,000 & 1.0000 & 0.9107 & 0.0000 & 0.0000 \\
10,000 & 1.0000 & 0.9094 & 0.0000 & 0.0000 \\
50,000 & 1.0000 & 0.9087 & 0.0000 & 0.0000 \\
\bottomrule
\end{tabular}
\end{table}

Convergence at the critical rate is slow: at $a=1/3$ the share is about $0.9087$ at $n=50{,}000$, against the limit $\frac12(1+\sqrt{2/3})\approx 0.9082$ of~\eqref{a:eq15}.

\section{Continuous losses and verification}\label{a:sec4}

\subsection*{From two loss levels to an interval}

\paragraph{An interval of private costs.} For private vetoes without checks, replace each binary loss by $c_i\in[\ell_i,h_i]$ and allow measurable rules. A measurable $x(c)\in[0,1]$ is implementable if and only if it is nonincreasing in each cost separately and for every $c$
\begin{equation}\label{a:eq17}
\Bigl(K-C_0-\sum_i c_i\Bigr)x(c)\ \ge\ \sum_i\int_{c_i}^{h_i}x(z,c_{-i})\,dz.
\end{equation}
Theorem~\ref{a:thm2.2} was stated for finite type sets; the interval result uses its own mimicking argument, which is the monotonicity and envelope argument of Myerson (1981) and Mookherjee and Reichelstein (1992) with the budget imposed on every realized bill. For certainty about the meaning of measurability, take Borel rules on these intervals. Fix the others' costs and write $U(c)$ for a voter's truthful expected net rent as a function of its own cost alone. For $s<t$, mimicking reports and ballots gives
\[
(t-s)x(t)\le U(s)-U(t)\le(t-s)x(s).
\]
Thus $x$ decreases weakly. Summing these inequalities over partitions and using integrability of a bounded monotone function gives $U(s)=U(h)+\int_s^hx(z)\,dz$. The veto implies $U(h)\ge 0$. This proves necessity. Set $U(h)=0$ and, when proposing, pay the cost plus the integral divided by $x$. When $x=0$ the integral vanishes and the mechanism cancels. The same inequalities show that truthful utility dominates accepting the offer made after a false report. Nonnegativity ensures that it also dominates refusing. This proves sufficiency with constant conditional payments. Equation~\eqref{a:eq17} is a test on allocations. The binary sharpness proof relies on discrete layers. In the rest of this section we let verification depend on the size of the lie.

\subsection*{Three qualifications}

\paragraph{Overpaying a high type.} With two vetoes, $\ell=1$, $h=2$, $K=4$, $a=2/3$, take $x_\varnothing=1/2$, $x_{\{2\}}=1$ and other entries zero. Pay $(1,3)$ or $(1,5/2)$ respectively when adopted. Voter~2's truthful low rent is $1=(2/3)(5/2-1)$. The high rent is $1/2=(3-2)/2$. Voter~1 breaks even and cannot gain by lying. Thus feasibility does not require $x_S\ge ax_{Si}$ when larger payments are legal. Equation~\eqref{a:eq9} accounts for them.

\paragraph{All equilibria.} With two or more vetoes, all voting no is a Nash continuation at every offer if weakly dominated ballots are admitted. Given those ballots all reports yield zero. Requiring implementation in every unrestricted equilibrium can eliminate all positive passage. Truthful reporting can also involve ties even under the sincere ballot convention.

\paragraph{Open constraints.} With one known loss $c>0$, a strict yes rule $t>c$ and transferable capacity $K$, the implementing capacities are $(c,\infty)$. The sequence $c+1/j$ approaches the infeasible endpoint $c$. The same boundary issue arises if a successor defaults at exact indifference. The weak inequalities and stated selections in the main model are substantive.

\subsection*{Verification and the private budget}

A government might check only large claims, pay for a more accurate test, or lack the power to verify any loss. The choice changes the rent a low-cost voter can earn by imitating a high-cost voter. For an interval of claims, a sequence of small exaggerations can impose a larger rent than any single lie.

\paragraph{The environment.} Take $n\ge 2$ private veto holders with costs in $[0,1]$. Any public chamber must also approve. Its cheapest winning coalition costs $C_0$, the minimum sum of positive known losses over all winning public sets. Denote the total capacity $K$ of~\eqref{a:eq1} by $K_{\mathrm{total}}$. From here on in this section we write $K$ for the amount available to the private voters,
\[
K=K_{\mathrm{total}}-C_0 .
\]
Lemma~\ref{a:lem2.1} funds any private vector within this residual budget, by splitting capacity proportionally with the public coalition. A negative residual precludes passage. There is no public charge in the examples unless stated. Set $S=\sum_i c_i$, $G>n$ and $g(c)=G-S$. The full-information gain $W^G=\E_P g$ is positive under every joint law $P$ of the costs.

\paragraph{Reports, checks and approval.} Voters learn their own costs and report simultaneously to an authority committed to a rule. A true claim passes its test. Type $s$ reporting $t$ passes with probability $a_i(s,t)$. Tests are independent. One failure cancels the vote, and a pass reveals no further signal. After the tests a public lottery either cancels or selects nonnegative offers, payable only on adoption and independent of the ballots. Every voter approves an offer that covers its loss, including at equality.

Allow auxiliary messages, Borel adoption probabilities and universally measurable payments. There are no fines, outside payments or joint deviations. Require a truthful equilibrium at every profile against truthful opponents, allowing a change of ballot after any report. We call this requirement full-domain ex post truth: truth must be optimal against every profile of the other voters' costs, also at profiles outside the support of the prior. It stays in force until a paragraph relaxes it explicitly. Except where a paragraph relaxes it, the results of this section do not apply to incentive constraints that hold only on average over the other voters' costs.

\paragraph{A four-voter benchmark.} Suppose $n=4$, $K=1$ and the only information about the joint law is $S\le 0.85$. With no checks, the government can always afford the actual losses. Yet it can guarantee only $1/125$, that is $0.8\%$, of the gain. Theorem~\ref{a:thm4.3} below derives the number, and Theorem~\ref{a:thm4.4} explains what happens when the last unit of slack disappears.

\subsection*{The minimum rent for any claimed loss}

Fix a Borel adoption probability $x(c)\in[0,1]$ and Borel pass functions with $a_i(s,s)=1$. Permit universally measurable payments, meaning payments that are measurable after completion under each Borel probability law. Hold $c_{-i}$ fixed, omit it in expressions of one variable, and consider any finite chain of claims $s_0=c_i,s_1,\dots,s_m$ in $[0,1]$. Define
\begin{equation}\label{a:eq18}
u_i^*(c)=\sup_{m,s_1,\dots,s_m}\ \sum_{j=1}^m\Bigl(\prod_{k=1}^j a_i(s_{k-1},s_k)\Bigr)(s_j-s_{j-1})\,x(s_j,c_{-i}).
\end{equation}
Include the empty chain, with value zero. Both increasing and decreasing steps are permitted. This measures the utility above the actual cost that a truthful voter must receive, averaged over the lottery.

\begin{theorem}[The minimum rent for any claimed loss]\label{a:thm4.1}
Under full-domain ex post truth, the allocation $x$ is implementable if and only if at every profile
\begin{equation}\label{a:eq19}
\sum_i u_i^*(c)\le\Bigl(K-\sum_i c_i\Bigr)x(c).
\end{equation}
\end{theorem}

On a finite type grid this is a linear test with one nonnegative rent per voter and profile. On an interval it is an inequality over explicit finite paths, with no unknown mechanism. The next subsection eliminates the paths for an important class.

\begin{proof}
\emph{Necessity.} Let $u_i(s)$ be the equilibrium expected net payment above cost on adoption, including the adoption probability. The veto gives $u_i(s)\ge 0$. Mimicking any type's complete message strategy and accepting its passing proposals implies
\begin{equation}\label{a:eq20}
u_i(s)\ge a_i(s,t)\bigl[u_i(t)+(t-s)x(t)\bigr].
\end{equation}
When an offer would fail, copying the claimed ballot preserves rejection. When it passes, a veto holder may refuse any loss. These options can only increase the value of a deviation. Iterating~\eqref{a:eq20} gives~\eqref{a:eq18} as a lower bound. Summing the conditional bills proves~\eqref{a:eq19}.

\emph{Construction.} Prepending one step to any finite chain shows that $u^*$ satisfies~\eqref{a:eq20} wherever it is finite. Condition~\eqref{a:eq19} ensures finiteness and forces all rents to vanish where $x=0$. Otherwise propose with probability $x$ and offer voter $i$ exactly $c_i+u_i^*/x$. Buy the cheapest public coalition. A false report earns at most the positive part of the right side of~\eqref{a:eq20}, which is covered because the rent is nonnegative. The successor implements the schedule of~\eqref{a:eq1}.
\end{proof}

For measurability, at any threshold the strict upper level set of~\eqref{a:eq18} is a countable union of projections of Borel subsets of finite products of compact intervals. Such analytic sets are universally measurable. The explicit contracts below are Borel. The test does not assume that adoption probabilities are monotone. Without checks monotonicity follows (Lemma~\ref{a:lem4.2}); with checks it is not imposed.

\subsection*{Checking large exaggerations more often}

Assume that the probability that an inflated claim goes through falls exponentially with its size,
\[
a_i(s,t)=\exp\bigl[-\tau_i(t-s)_+\bigr],\qquad 0\le\tau_i<\infty .
\]
Understatement always clears, and the test has no false positives. The precisions $\tau_i$ can differ across voters. Write $e_i$ for the coordinate vectors and $r=K-\sum_ic_i$ for the fiscal slack. The relevant envelope is
\[
I_i(c)=\int_0^{1-c_i}e^{-\tau_iv}x(c+ve_i)\,dv .
\]

\begin{lemma}[Checking large exaggerations more often]\label{a:lem4.2}
Under exponential checks and full-domain ex post truth, every feasible $x$ satisfies
\begin{equation}\label{a:eq21}
\sum_i I_i(c)\le r\,x(c).
\end{equation}
For an allocation that is nonincreasing in each cost this condition is also sufficient, and the minimum rents are $I_i$. Without checks ($\tau_i=0$ for all $i$), monotonicity is necessary as well.
\end{lemma}

\begin{proof}
For $\bar v=1-c_i>0$, fix $h=\bar v/m$. In~\eqref{a:eq18} take upward displacements from $c_i$ of $u,u+h,\dots,u+(m-1)h$ with $u$ uniform on $[0,h]$. The pass factors telescope. Discard the nonnegative first increment and average over $u$. The remaining terms sum in expectation to the integral from $h$ to $\bar v$. Letting $m\to\infty$ proves the lower bound for arbitrary Borel $x$, including discontinuous and nonmonotone rules.

For decreasing $x$, an overstatement by $w$ gives a bound from splitting the integral at $w$:
\[
I_i(c)\ge e^{-\tau_iw}\bigl[wx(c+we_i)+I_i(c+we_i)\bigr].
\]
For an understatement by $w$, $I_i(c-we_i)\le wx(c-we_i)+e^{-\tau_iw}I_i(c)$. These are precisely the inequalities~\eqref{a:eq20} that are needed. The construction in the proof of Theorem~\ref{a:thm4.1} works with any nonnegative rent function that satisfies~\eqref{a:eq20} and the budget; so it works with $I_i$, and then $u_i^*=I_i$. With $\tau_i=0$, adding the two opposite imitation inequalities for costs $s<t$ yields \mbox{$(t-s)(x(s)-x(t))\ge 0$}.
\end{proof}

For one agent, this envelope is the rent envelope under exponential authentication of Ball and Kattwinkel (2025, Section~6.1, their equations (9) and (12)--(13)); Lemma~\ref{a:lem4.2} writes the one-sided calculation in cost units. What is added here is the aggregation of these rents across veto holders against one budget that binds on every bill.

\paragraph{What is being minimized?} Let $\mathcal P_T$ contain every Borel law supported on $S_T=\{c\in[0,1]^n:\sum_ic_i\le T\}$, with $0\le T\le 1$. Under this normalization any one voter could bear the entire allowed loss. Define
\[
\rho=\inf_{P\in\mathcal P_T}\ \sup_{x\ \mathrm{feasible}}\ \frac{\E_P[g(c)x(c)]}{\E_Pg(c)},\qquad \Lambda=1-\rho .
\]
The inner supremum gives $W^P/W^G$, and the absolute loss is $W^G-W^P$. The status quo is feasible. Every political lottery is physically available to the benchmark. The planner knows the law. The main result also gives one common contract for all laws, without assuming an exchange of minimum and maximum.

\subsection*{The exact loss with continuous private costs}

Suppose $0<T<K$, put $D=K-T>0$, and write $\kappa(v)=\sum_ie^{-\tau_iv}$. Define the operator
\[
(\mathcal Jz)(r)=\int_D^r\kappa(r-y)z(y)\,dy,\qquad D\le r\le K .
\]
The function $z$ below records the minimum increase in adoption probability needed at lower costs to finance honest reports at higher costs. We write $\mathcal J1$ for $\mathcal J$ applied to the constant one.

\begin{theorem}[The exact loss with continuous private costs]\label{a:thm4.3}
Let $n\ge 2$, $0<T\le 1$ and $T<K$, and let the precisions $\tau_i$ be fixed and known to the designer. Require full-domain ex post truth. Start with $z=1$. If $(\mathcal J1)(r)\le r$ for all $r\in[D,K]$, keep $z\equiv 1$ and set $R=K$. Otherwise let $r_0$ be the first point at which $\mathcal J1$ crosses into $\mathcal J1>r$. Keep $z=1$ on $[D,r_0]$. On $[r_0,K]$ solve $rz(r)=(\mathcal Jz)(r)$ up to $R$, the first $r>r_0$ with $z'(r)=0$, or $K$ if there is none. From $R$ to $K$ keep $z$ constant. Then
\[
\rho=\frac{1}{z(K)},\qquad x^*(c)=\begin{cases} z(r)/z(K), & r\ge D,\\ 0, & r<D,\end{cases}\qquad r=K-\sum_ic_i .
\]
The rule $x^*$ guarantees the retained share $\rho$ at every law in $\mathcal P_T$, and some law in $\mathcal P_T$ allows no feasible rule to retain more. In particular $x^*$ is optimal against the worst prior even when it is chosen before the prior is announced.
\end{theorem}

The characterization is a scalar integral equation; on its growing part it is equivalent to a finite system of ordinary differential equations (see the proof below). The precisions are fixed and known to the designer, and truth is required at every profile of $[0,1]^n$, including profiles outside $S_T$. Voters can decide whether to approve from their own loss and the legally offered amount.

\paragraph{One common precision.} If $\tau_i=\tau$, test whether
\[
F(r)=n\{1-e^{-\tau(r-D)}\}/\tau-r
\]
is positive somewhere on $[D,K]$, interpreting the fraction at $\tau=0$ as $r-D$; by~\eqref{a:eq23} below this happens exactly when $K<K^*(T,\tau)$. If it is not, $\rho=1$. If it is, let $r_0\in(D,K)$ be the first root of $F$ in $[D,K]$. Then
\[
R=\min\{K,(n-1)/\tau\},\qquad z(r)=(r/r_0)^{n-1}e^{-\tau(r-r_0)}\quad(r_0\le r\le R).
\]
Use $R=K$ when $\tau=0$. Indeed, differentiation along the growing part gives $rz'=(n-1-\tau r)z$. Without checks the active root is $nD/(n-1)$, so
\[
\rho=\min\left\{1,\left(\frac{n(K-T)}{(n-1)K}\right)^{n-1}\right\}\qquad(T<K).
\]
For $n=4$, $K=1$, $T=0.85$ this gives $(4\cdot 0.15/3)^3=1/125$. A power $n-1$ of the fractional slack also appears, for uniform posted prices on a simplex of cost shares, in Andreyanov (2019, Chapter~2, joint with Copic and Jeong, proof of Proposition~5); here the exponent comes together with the cutoff, the possible plateau and the matching adverse law. Without checks, therefore,
\[
\Lambda=0\quad(K\ge nT),\qquad 0<\Lambda<1\quad(T<K<nT),\qquad \Lambda=1\quad(K\le T,\ T>0).
\]
The boundary cases need their own arguments. When $T=0$ the cost vector is known to be zero and a zero offer passes for every $K\ge 0$. When $T>K$ an unaffordable profile suffices for complete loss. When $K=T>0$, the worst loss is complete for every finite precision, with or without checks; this follows from Theorem~\ref{a:thm4.4} (see the paragraph ``Any boundary law'' after its proof).

\subsection*{A contract and a matching distribution}

\begin{proof}[Proof of Theorem~\ref{a:thm4.3}]
\emph{Constructing the rule.} The function $\mathcal J1-r$ is concave and starts at $-D$. If it becomes positive, it crosses zero with positive derivative at some $r_0>D$. Define
\[
I_i(r)=\int_D^re^{-\tau_i(r-y)}z(y)\,dy .
\]
At $r_0$ use the integrals of the initial constant segment. Continue by $I_i'=z-\tau_iI_i$ and $z=\sum_iI_i/r$. This linear system has a unique solution up to $K$ since $r_0>0$. Initially $rz'=(\mathcal J1)'-1>0$ at the crossing. Stop at $R$ as specified. On a subsequent plateau,
\[
(\mathcal Jz)'(r)=\kappa(r-D)+\int_{r_0}^R\kappa(r-y)z'(y)\,dy
\]
is nonincreasing. Its value at $R$ is $z(R)$, because the growing segment has zero derivative there. Thus $\mathcal Jz\le rz$ everywhere, including the plateau. In the inactive case the same inequality holds by definition.

Only increments $0\le v\le r-D$ contribute to~\eqref{a:eq21} for $x^*$. They fit each type interval because $T\le 1$. Hence the budget holds. The rule decreases in every reported loss, so Lemma~\ref{a:lem4.2} implements it. Each voter receives its loss plus $I_i(r)/z(r)$ when the offer is made. At every supported profile the probability of passage is at least $1/z(K)$.

\emph{Constructing the adverse distribution.} The inactive case is immediate. Otherwise begin at any $c$ with slack $R$. While $r>r_0$, add $v$ to cost $i$ with joint probability kernel
\begin{equation}\label{a:eq22}
\Pr(i,dv\mid c)=\frac{e^{-\tau_iv}z(r-v)}{rz(r)}\,dv,\qquad 0\le v\le r-D .
\end{equation}
Summing over $i$ gives total mass one by the active equation. Each step stops in $[D,r_0]$ with probability at least $n(r_0-D)e^{-K\max_i\tau_i}/[Kz(K)]>0$. This is a device to construct a prior; voters do not play this process.

For \emph{any} feasible $x$, \eqref{a:eq21} gives $\E[x(c')/z(r')\mid c]\le x(c)/z(r)$, where primes denote the next draw. Extend the process by holding it fixed after stopping. Iterate and use bounded convergence. If $\nu$ is the terminal law, $z=1$ there, giving $\int x\,d\nu\le 1/z(K)$. Choose $dP^*=g^{-1}d\nu/\int g^{-1}d\nu$. Its retained share is exactly $\int x\,d\nu$. The bound applies to every mechanism designed for $P^*$, even a nonmonotone or asymmetric one. The constructed rule reaches it.
\end{proof}

\subsection*{How much verification or escrow is enough?}

\paragraph{A fiscal threshold with unequal checking.} For $K\ge T>0$, the zero-loss test in Theorem~\ref{a:thm4.3} becomes
\begin{equation}\label{a:eq23}
K\ \ge\ T+\max_{0\le u\le T}\Bigl\{\sum_i\int_0^ue^{-\tau_iv}\,dv-u\Bigr\}=:K^*(T,\tau).
\end{equation}
This follows by substituting $u=r-D$. Equivalently, certain passage throughout the target requires that a voter at $c$ receive its loss plus the integral up to $T-\sum_ic_i$. This is enough by Lemma~\ref{a:lem4.2}. The maximum occurs at the first solution of $\sum_ie^{-\tau_iu}=1$, or at $T$ if no such solution occurs earlier. For identical positive precision take $u=\min\{T,\log(n)/\tau\}$. With no checks $K^*=nT$.

Increasing escrow by $[K^*-K]_+$ is the minimum intervention in that instrument. Equation~\eqref{a:eq1} converts any change in enforcement, fiscal capacity or political survival into available resources. Raising a nonbinding limit has no effect. If the sole lever is a common precision $\tau$, note that $K^*(T,\tau)$ is continuous and strictly decreasing in $\tau$ for $T>0$; so the least sufficient precision is zero when the budget already suffices without checks, and otherwise the unique $\tau$ with $K^*(T,\tau)=K$. No precision works if $K<T$. At $K=T$ no finite precision suffices, though a perfect test would work.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\linewidth]{minimax_share.pdf}
\caption{The worst-case share of gains retained, $1/z(K)$ of Theorem~\ref{a:thm4.3}, for four voters and one unit of credible capacity ($n=4$, $K=1$), as a function of the bound $T$ on total loss, for a common precision $\tau=0$ (no checks), $2$, $6$ and $12$. Every profile in the support is affordable; the shortfall is the cost of truthful claims, which depends on the set of possible losses. Each curve equals one up to the value of $T$ at which $K^*(T,\tau)=K$ in~\eqref{a:eq23}.}\label{a:fig3}
\end{figure}

\paragraph{What if the prior has a density?} For $0<T<K$, the infimum is unchanged if the law must have a density that is positive throughout the interior of the simplex. In the active case start~\eqref{a:eq22} with a density on $R-\epsilon<r<R$ above $r_0$. Translations and integration over $v$ preserve absolute continuity, including at the random stopping time by countable summation. The bound becomes $1/z(R-\epsilon)$. Add an arbitrarily small fraction of the uniform law after reweighting. Bounded gain and a positive lower bound on gain control the change uniformly over all rules. Let $\epsilon$ and that fraction vanish. For $K=T$ use targets $T'<T$ tending to $T$, mixing in a vanishing uniform component on the original $S_T$. The first root tends to zero, and the peak grows without bound for fixed finite precisions, as shown at the end of the paragraph ``Any boundary law'' below.

\subsection*{Why zero slack changes the answer}

In this subsection and the next, allow $0<T=K\le n$. Write $S_K=\{c\in[0,1]^n:\sum_ic_i\le K\}$ (for $K>1$ this set is larger than the supports allowed in $\mathcal P_T$, which assume $T\le 1$), $\mathcal B=\{b\in[0,1]^n:\sum_ib_i=K\}$ for the budget face, and $w_b=x(b)$. A posted offer $b$ can pass at its own point. The question is how many such points a single truthful mechanism can cover.

\begin{theorem}[Why zero slack changes the answer]\label{a:thm4.4}
Under exponential checks and full-domain ex post truth, a nonnegative assignment $w$ on $\mathcal B$ extends to a feasible rule if and only if, for every $c\in S_K$,
\begin{equation}\label{a:eq24}
\sum_{b\in\mathcal B,\ b\ge c}e^{-\sum_i\tau_i(b_i-c_i)}w_b\le 1 .
\end{equation}
The sum means the supremum over finite subsets. In particular, every feasible rule is positive on at most countably many boundary points.
\end{theorem}

Condition~\eqref{a:eq24} is proved for the exponential pass function only; for other pass functions see the paragraph ``The pass function need not be exponential'' below.

\begin{proof}
\emph{Necessity.} Put $\hat x(c)=e^{-\tau\cdot c}x(c)$. At positive slack $r$, \eqref{a:eq21} says $\hat x\ge\mathcal M\hat x$, where for a nonnegative function $f$
\[
(\mathcal Mf)(c)=\frac1r\sum_i\int_0^{\min\{r,1-c_i\}}f(c+ve_i)\,dv .
\]
On the boundary set $\mathcal Mf=f$. The kernel has total mass at most $n$ in the interior. For any target $b\ge c$ on $\mathcal B$, restricting the children to $c'\le b$ gives exactly unit mass because $\sum_i(b_i-c_i)=r$. All paths reaching this box stayed in it. Thus the $m$-step kernel restricted to the box is a probability law. Its expected next slack is
\[
r-\frac{\sum_i(b_i-c_i)^2}{2r}\le\bigl(1-1/(2n)\bigr)r .
\]
It concentrates at $b$.

For a step of length $v>0$ from $c$ to $c'=c+ve_i$ the two inequalities~\eqref{a:eq20} give
\[
x(c)\ge e^{-\tau_iv}x(c')-\frac{1-e^{-\tau_iv}}{v}u_i(c')\ \ge\ (1-\tau_ir)x(c'),
\]
since $u_i(c')\le(r-v)x(c')$. For $c\le b$ with slack below $\epsilon$ this gives $\hat x(c)\ge(1-\epsilon\max_i\tau_i)^n\hat x(b)$ by taking at most $n$ steps, for small $\epsilon$.

Fix finitely many distinct targets above the starting point. Their boxes restricted to slack below $\epsilon$ are disjoint for $\epsilon$ less than half their minimum pairwise $\ell^1$ distance. Integrate the preceding lower bound over these boxes using $\hat x\ge\mathcal M^m\hat x$. First let $m\to\infty$, then $\epsilon\downarrow 0$. This gives $\hat x(c)\ge\sum_{b\ge c}\hat x(b)$ for the chosen finite set. Since $x\le 1$, \eqref{a:eq24} follows. A starting point on $\mathcal B$ itself only requires $w_b\le 1$.

\emph{Sufficiency.} At $c=0$, \eqref{a:eq24} implies $\sum_bw_b\le e^{K\max_i\tau_i}$, hence the positive support is countable. On reports $c$, draw one eligible $b\ge c$ with mass $e^{-\tau\cdot(b-c)}w_b$ and offer $b$. Cancel with the remaining probability. At a boundary report only the identical target is eligible. An inflated claim removes some offers. For the retained offers the increased weights cancel exactly against the lower chance of passing the test. An understatement weakly reduces each old weight, and adds only offers below the voter's own cost, which the voter can veto. Hence truth is optimal. All payments sum to $K$ when made.
\end{proof}

\subsection*{An exact answer on the budget boundary}

\paragraph{Any boundary law.} With no tests, \eqref{a:eq24} reduces to $\sum_bw_b\le 1$. Since $g$ is constant on $\mathcal B$, the optimal retained share is exactly the largest atom of the law, and zero if it has none. For finite precisions, maximize $\sum_bP\{b\}w_b$ over the at most countably many atoms under~\eqref{a:eq24}. Compactness of products of $[0,1]$, the constraints on finite subsets and summability of the atom masses give attainment. With finitely many atoms it suffices to test the coordinatewise minimum of each nonempty subset; moving a report up to that minimum increases all corresponding weights.

For a general law on $S_K$, complete loss occurs exactly when the law is nonatomic and concentrated on $\mathcal B$. Any atom can be served by a posted offer. Strictly interior profiles belong to a countable cover by boxes $\{c':c'\le q\}$ with a rational corner $q$ and $\sum_iq_i\le K$, each served by the posted offer $q$; one of these boxes must have positive probability if the interior does. This also proves that complete loss is not attained under a positive interior density. For $K\le 1$ and the limit used in the paragraph ``What if the prior has a density?'', \eqref{a:eq21} or~\eqref{a:eq22} on a target $T'=K-D'$ can be compared with the common precision $\max_i\tau_i$; more checking helps under vetoes. As $D'\downarrow 0$, the common first root is asymptotic to $nD'/(n-1)$ by expansion at zero. At any fixed positive slack below the common peak, $z$ therefore diverges.

\paragraph{Removing the ex post requirement.} For $K<n$ take the uniform law on $\mathcal B$. If incentives are required only there, pay the claims when their sum is $K$ and cancel otherwise. Every unilateral false claim breaks the equality. Truth is a weak equilibrium and realizes all gains. Under the original full-domain condition the value is zero by Theorem~\ref{a:thm4.4}.

This separation survives full support on $S_K$. Mix that law with probability $\epsilon$ of a uniform density on $S_K$. Under Bayesian incentives the same rule passes on the boundary. Conditional on its own type, the sum of the others' costs has one possible atom, at the truthful residual, plus an atomless part, almost surely. Any particular false claim succeeds with probability zero. Randomized unilateral deviations cannot improve on truth either. The Bayesian retained share tends to one. The full-domain share tends to zero, since~\eqref{a:eq24} forces zero adoption almost everywhere under the boundary component. This comparison holds even with no tests.

\subsection*{What survives a change in the rules?}

\paragraph{Some voters can document their losses.} Return to $T\le 1$. Suppose any inflated claim by a documented voter is caught for sure, while $m$ voters remain subject to finite checking. For $m\ge 2$ use only these $m$ terms in the kernel and replace $n$ by $m$ in the formula for a common precision. Pay the documented voters their reported losses. Truth gives zero rent, exaggeration fails, and an understatement buys an offer they can reject. For a matching prior set all documented costs equal to zero and repeat the proof on the remaining coordinates. If $m\le 1$ all affordable profiles can pass, since the single integral of a constant rule is bounded by $r$. In particular, for $K=T>0$ even arbitrarily precise finite verification leaves the worst share at zero when two voters remain undocumented. Perfect verification of all but one restores the full gain.

\paragraph{The pass function need not be exponential.} Keep understatements unchecked. Suppose each upward displacement $v$ passes with probability $\pi_i(v)$ satisfying
\[
\pi_i(v)=1-\tau_iv+o(v)\quad(v\downarrow 0),\qquad 0\le\pi_i(v)\le(1+\tau_iv)^{-1}.
\]
Then Theorem~\ref{a:thm4.3} and the zero worst share at $K=T>0$ still hold. In Lemma~\ref{a:lem4.2} the products $\pi_i(u)\pi_i(h)^j$ converge uniformly to $e^{-\tau_i(u+jh)}$ for $0\le u\le h$ and $jh\le 1$, by taking logarithms near zero. This proves the same integral lower bound. For a decreasing rule, if $t=s+v$ and $\tau_i>0$, then $I_i(t)\le x(t)/\tau_i$ and
\[
I_i(s)\ge e^{-\tau_iv}I_i(t)+\frac{1-e^{-\tau_iv}}{\tau_i}x(t)\ \ge\ \frac{I_i(t)+vx(t)}{1+\tau_iv}.
\]
The case $\tau_i=0$ follows directly. Understatement is unchanged. The upper bound on the retained share at $K=T$ follows from $T'\uparrow T$. The exact test~\eqref{a:eq24} for assignments on the boundary was proved only for the exponential pass function.

\paragraph{What if every lottery draw must be truthful?} Without verification, require the designer to disclose, before the claims, a random choice of a deterministic truthful rule. For $K/n<T\le 2K/(2n-1)$ (with $T\le 1$) the sharp worst-case share over $\mathcal P_T$ is $(n-1)/n$. A deterministic rule cannot pass all $n$ profiles $Te_i$: otherwise each voter at zero cost could imitate its high claim and earn at least $T$, violating the budget. Uniform mass on those profiles gives the upper bound. To attain it, pick one name uniformly for a smaller fixed payment $K-(n-1)T$, and give all others $T$. At most one cost exceeds the smaller payment since it is at least $T/2$. This gives the lower bound. For $T\le K/n$ the fixed offer $T$ to every voter passes at every profile; for $T>2K/(2n-1)$ the share under this timing is not determined here. Immediately above $K/n$ the guaranteed share jumps down under this timing, while the formula for lotteries drawn after the reports is continuous.

\subsection*{A sharp procedure for arbitrary joint laws}

Drop the restriction of the support to a simplex, take no checks and keep $G>n$ and full-domain ex post truth. Allow any Borel prior on $[0,1]^n$, with atoms and arbitrary dependence. On the grid of mesh $1/m$, use decreasing $x$ with $0\le x\le 1$ and impose
\begin{equation}\label{a:eq25}
\frac1m\sum_i\sum_{j>mc_i}^{m}x(j/m,c_{-i})\le\Bigl(K-\sum_ic_i\Bigr)x(c).
\end{equation}
Let $U_m(P)$ be the maximum of $\E_P[g(c)x(\lfloor mc\rfloor/m)]/\E_Pg$ over such grid rules, and let $L_m(P)$ use ceilings in place of floors. Costs in $g$ are never rounded.

\begin{theorem}[A sharp procedure for arbitrary joint laws]\label{a:thm4.5}
Along dyadic refinements $m=2^j$, $U_m(P)$ decreases to the exact optimal share, which is attained. $L_m(P)$ increases weakly and is the value of a feasible rule. For a law with density at most $\bar f$ the gap $U_m(P)-L_m(P)$ is at most $\bar fGn/(m\,\E_Pg)$. For \emph{any} nonempty family $\mathcal P$ of laws,
\begin{equation}\label{a:eq26}
\inf_{P\in\mathcal P}\ \max_x\frac{\E_Pgx}{\E_Pg}=\inf_{j\ge 0}\ \inf_{P\in\mathcal P}U_{2^j}(P).
\end{equation}
At each grid only the attainable vectors of gain-weighted cell masses matter. Polyhedral sets of such vectors give a finite linear program, by bounding the objective against all grid vertices. Any priors approaching the right infimum form a matching sequence for the left.
\end{theorem}

\begin{proof}
Restricting a feasible rule to a grid preserves~\eqref{a:eq25} by right sums. Conversely, rounding claims up extends a grid rule to a feasible rule on the continuum: the partial first interval of each tail integral cancels the change in $c_ix$. These facts give both bounds. They also give the nesting: a rule at mesh $1/(2m)$ restricted to the coarser grid satisfies~\eqref{a:eq25} there, because right sums of a decreasing function on the coarser grid are at most those on the finer grid, and $\lfloor 2mc\rfloor/(2m)\ge\lfloor mc\rfloor/m$; hence $U_{2m}\le U_m$. A rule at mesh $1/m$ rounded up and restricted to the finer grid has the same rounded-up extension; hence $L_{2m}\ge L_m$. With bounded density, change lower corners to upper corners one coordinate at a time. Drops along each grid line telescope to at most one, and the $m^{n-1}$ lines per coordinate have cell volume $m^{-n}$. This gives the rate.

For arbitrary $P$, extract a subsequence of upper optimizers converging at every dyadic profile, by diagonalization. Call its limits $y$. They decrease coordinatewise and satisfy all coarser constraints. Put $x(c)=\inf y(u)$ over dyadic $u$ strictly below $c$ in each positive coordinate of $c$, with zero coordinates matched. This $x$ decreases, and it is Borel: its upper level sets $\{x\ge\alpha\}$ are closed, being countable intersections of complements of open boxes, so $x$ is upper semicontinuous. For feasibility, approximate any finite product grid from below by dyadic points, keeping zero fixed. The weighted right-sum inequalities pass to the limit because each corner converges from below to $x$ there. Such inequalities hold on the dyadic subsets by monotonicity. Refining the finite grids recovers~\eqref{a:eq21}.

The upper limit of the optimizing floor values at $c$ is at most each such $y(u)$ and hence at most $x(c)$. The reverse Fatou lemma for bounded functions proves attainment and the assertion on the upper limit. Finally~\eqref{a:eq26} merely interchanges two infima. There is no assumption that a limit can be moved past a maximization.
\end{proof}

\subsection*{Any support without verification}

\paragraph{A finite witness for any support without checks.} Let $A$ be any nonempty subset of the box. Allow all laws concentrated on $A$, interpreted as giving full mass to a measurable subset of $A$. The worst optimal share equals
\begin{equation}\label{a:eq27}
\inf_{\varnothing\ne F\subset A,\ F\ \mathrm{finite}}\ \ \max_{x\ \text{on the coordinate grid of }F}\ \ \min_{c\in F}x(c).
\end{equation}
Use the grid of all coordinate values appearing in $F$ together with $0$ and $1$, and weight the right sums in~\eqref{a:eq25} by the actual interval lengths. Finite linear programming duality supplies adverse probability weights on $F$ for each such maximum. Divide by $g$ and renormalize to get a prior. For the converse, take variables in the compact product $[0,1]^{[0,1]^n}$, and impose every inequality on finite grids, monotonicity and the floor~\eqref{a:eq27} on $A$. Any finite subcollection is feasible, by solving for its finitely many required points of $A$ and extending by upward rounding. The finite intersection property gives a simultaneous solution. Taking its dyadic limits from below as in the proof of Theorem~\ref{a:thm4.5} makes it Borel, feasible and weakly larger at every profile. Thus one contract suffices. A finite adverse prior need not attain the infimum, as Theorem~\ref{a:thm4.4} illustrates.

\paragraph{A constructive refinement for a general feasible region.} Without checks, suppose $A$ is compact, downward closed and separated from the budget plane by $D>0$. For functions supported on $A$ let
\[
\mathcal Hf(c)=\frac{\sum_i\int_0^{1-c_i}f(c+ve_i)\,dv}{K-\sum_ic_i}\quad(c\in A),\qquad \mathcal Lf(c)=\sup_{y\in A,\ y\ge c}f(y),
\]
setting both outputs to zero outside $A$. Start with $f_0=\one_A$ and iterate $f_{j+1}=\max\{\one_A,\mathcal L\mathcal Hf_j\}$. Any rule with floor $\gamma>0$ on $A$ must dominate $\gamma f_j$ for all $j$, by monotonicity and~\eqref{a:eq21}. The iterates increase and remain upper semicontinuous, by the reverse Fatou lemma and maximization over compact sets. For $s=K-\sum_ic_i-D\ge 0$, the successive differences $f_{j+1}-f_j$ are bounded by $(ns/D)^{j+1}/(j+1)!$. Indeed each step integrates the previous bound over $0\le v\le s$, multiplies by $n/D$ and takes a supremum only over smaller slacks. Hence the limit $f$ is bounded and satisfies $f\ge\mathcal Hf$. Applying~\eqref{a:eq21} to $f/f(0)$ gives the exact value $1/f(0)$ in~\eqref{a:eq27}, with a factorial bound on the error of the iteration.

\subsection*{Finite approximations and the exact limit}

\paragraph{Can a finite prior attain the continuous worst case?} In the active region of Theorem~\ref{a:thm4.3} with $D>0$ and $n\ge 2$, no finite prior attains it. Here is a constructive proof. Let $\Omega$ be the union of the lower boxes of a finite support in $S_T$, and let $Z=z(R)>1$. Use the operators $\mathcal H$ and $\mathcal L$ of the preceding subsection with support $\Omega$, now weighting each integral by $e^{-\tau_iv}$. Put $f_0=z(r)\one_\Omega$ and, twice, set $f_{j+1}=\max\{\one_\Omega,\mathcal L\mathcal Hf_j\}$. These functions decrease in the costs and are upper semicontinuous. Since $\mathcal Hz\le z$ on the target and $\Omega$ is downward closed, $f_2\le f_1\le f_0$. In particular $f_2\ge\mathcal Hf_2$.

If $\max f_2=Z$, compactness gives some $w$ with $\mathcal Hf_1(w)=Z$. Its slack must be $R$: smaller slacks have smaller $z$, and for larger slacks the budget inequality on the plateau is strict, because $\kappa$ decreases strictly when any precision is positive, and without checks $R=K$. Equality of the integrals forces $f_1(w+ve_i)=z(R-v)$ for all $0\le v\le R-D$; a strict drop anywhere would persist on a relative neighborhood by upper semicontinuity.

Take any $0<v<R-r_0$ in coordinate~2. Strict growth of $z$ forces the maximizing argument of $\mathcal L\mathcal Hf_0$ at $w+ve_2$ to be that same point. The same equality of integrals now forces $w+ve_2+(R-D-v)e_1\in\Omega$. Varying $v$ gives infinitely many points on the face of total $T$ of a finite union of lower boxes, which is impossible. Thus $f_2/\max f_2$ strictly improves on the worst guarantee for this finite support. Laws with full support also improve strictly, because $x^*$ exceeds its floor on an open region.

\paragraph{The exact finite grid under common precision.} Take $K=1$, step $h=1/m$, $d=mD$ integral and a pass factor $q\in(0,1]$ per grid step, for example $q=e^{-\tau h}$. For a grid of all profiles and slack $jh$ set $U_d=0$, $Z_d=1$, then
\[
U_{j+1}=q(U_j+hZ_j),\qquad Z_{j+1}=\max\bigl\{Z_j,\ nU_{j+1}/[(j+1)h]\bigr\}.
\]
The exact share is $1/Z_m$. Before growth a common floor $\gamma$ forces $x\ge\gamma$. From the first increase through the first peak, adjacent inflation constraints force $u_i\ge\gamma U_j$ and the budget forces $x\ge\gamma Z_j$. The active multiplier $q(j+n)/(j+1)$ decreases. Once it falls below one the plateau persists by substitution. The cap at the peak bounds $\gamma$. Conversely use $x=Z_j/Z_m$ and $u_i=U_j/Z_m$ on the target, zero outside. Summing adjacent inequalities covers every upward lie because $Z$ increases and $q\le 1$. For downward lies use $U_{j+1}-U_j\le hZ_j$. Finite duality gives the matching prior. At $D=0$, $Z_m=\max_{j\le m}q^j\binom{j+n-1}{n-1}$, so the finite share remains positive but tends to zero.

\subsection*{When fixed payments are optimal}

Suppose the joint law is a mixture of laws of independent, identically distributed costs. Conditional on an unobserved common state, the cost distribution $F$ on $[0,1]$ has a continuous, positive, nonincreasing density. This includes the uniform law. Different states may have different densities. Keep $G>n$, private vetoes, no verification and full-domain ex post truth. Let $0<K\le n$ and $t=K/n$.

\begin{theorem}[When fixed payments are optimal]\label{a:thm4.6}
A fixed offer of $t$ to every voter maximizes expected net gains over all admissible mechanisms. For each component the optimum equals
\[
F(t)^n\bigl(G-n\,\E_F[c_i\mid c_i\le t]\bigr).
\]
For mixtures, average these gains. With uniform costs this gives $t^n(G-K/2)$.
\end{theorem}

Fixed shares are known to be optimal in related problems. Grossman, Pincus, Shapiro and Yengin (2019, Theorem~1) show for land assembly that, among separable, acceptable, strategy-proof and regular mechanisms with a reserve, the welfare-dominant mechanisms are those with fixed exhaustive shares; Ohseto (2000) characterizes strategy-proof mechanisms for excludable and for nonexcludable public projects. Theorems~\ref{a:thm4.6} and~\ref{a:thm4.7} compare fixed offers with all mechanisms that satisfy full-domain ex post truth, with lotteries, a credible budget on every accepted bill and a veto after the offer, and give the exact value.

\begin{proof}
Work in one component. Symmetrize any candidate by relabeling voters uniformly. Use independent uniform quantiles $u_i$ and the convex inverse $\psi=F^{-1}$. Write $x$ in quantiles. Let $M_j$ be its integral when $j$ coordinates vary and the rest equal zero. On that face put $J_j=\int u_1x$ for a varying coordinate. Since $x$ decreases coordinatewise and is symmetric,
\[
x(y,u,v,0,\dots)\le x(y,\max\{u,v\},0,\dots),\qquad M_{j+1}\le 2J_j .
\]
The second inequality integrates the first with $j-1$ other varying coordinates $y$.

On any coordinate line, represent the decreasing function $x(u)$ by its level sets. At level $v\in[0,1]$ let $b$ be the length of $\{u:x(u)>v\}$. Integrate also over the other varying coordinates. For a varying voter the integral of its minimum payment from Lemma~\ref{a:lem4.2} is
\[
\int\bigl(\psi(u)+u\psi'(u)\bigr)x(u)\,du\,dy=\int b\,\psi(b)\,dv\,dy .
\]
Since $\int b=M_j$ and $\int b^2=2J_j$, Jensen's inequality with weights $b$ gives at least $M_j\psi(2J_j/M_j)\ge M_j\psi(M_{j+1}/M_j)$. For a fixed zero voter on the same face the payment integral is $\int\psi(b)$ with one extra varying coordinate. The levels with $b>0$ have measure at most $M_j$, and $\int b=M_{j+1}$. Pad with zeros to mass $M_j$ and apply Jensen's inequality for the same bound.

Summing over voters gives $nM_j\psi(M_{j+1}/M_j)\le KM_j$ for $0\le j<n$, omitting nonexistent groups of voters. Zero masses propagate. Hence $M_j\le F(t)^j$. Finally,
\[
W\le(G-K)M_n+nM_{n-1}\E_F[(t-c_i)_+]\le(G-K)F(t)^n+nF(t)^{n-1}\E_F[(t-c_i)_+].
\]
The first inequality drops negative terms and replaces $x$ by its upper bound with one coordinate set to zero. The fixed offer attains both inequalities in every component. Integrating proves the result for mixtures.
\end{proof}

\subsection*{Different distributions for different voters}

Now let the losses be independent with possibly different continuous, positive, nonincreasing densities. Write their convex quantile functions as $\psi_i$. Suppose $0<K<n$, no checks, full-domain ex post truth and $G>n$. For a fixed payment vector $t$, write
\[
p_i=F_i(t_i),\qquad m_i(p_i)=\int_0^1\psi_i(p_iv)\,dv,\qquad W(t)=\Bigl(\prod_ip_i\Bigr)\Bigl(G-\sum_im_i(p_i)\Bigr).
\]
Here $m_i$ is the conditional mean up to the offer. Find the best fixed offers for the objective of interest. Both $\sum_i\log p_i$ for passage and $\log W$ for gains are strictly concave in positive $p_i$ on the convex feasible set $\sum_i\psi_i(p_i)\le K$, $p_i\le 1$; indeed $m_i$ is convex. The optimum is unique, positive and spends $K$, because additional approvals have positive value.

\begin{theorem}[Different distributions for different voters]\label{a:thm4.7}
For passage probability the best fixed offers are optimal among all admitted mechanisms. For expected gains the same holds at the welfare-optimal fixed offers if the following test passes. Set
\[
\Gamma=G-K,\quad \alpha_i=t_i-m_i(p_i),\quad V=\Gamma+\sum_i\alpha_i,\quad B=(n-1)V+\Gamma,\quad q_i=\frac{\Gamma+(n-1)\alpha_i}{B}.
\]
Require $q_iq_j\le q_l$ for each triple of distinct voters. The test is automatic when $G\ge n+1$ and can be omitted for $n\le 3$. No necessity is asserted for this test.
\end{theorem}

The test is therefore needed only when $n<G<n+1$ and $n\ge 4$. The credits given after Theorem~\ref{a:thm4.6} apply here as well.

\begin{proof}
Write $w_i=(V-\alpha_i)/B$ for gains. For passage set $w_i=q_i=1/n$. In either case $\sum_iw_i=\sum_iq_i=1$ and $q_i=1-(n-1)w_i$. There are supporting slopes of $\psi_i$ at $p_i$ whose products $\beta_i$ with $p_i$ are proportional to $w_i$. Indeed, differentiating welfare with respect to the offer gives $(\prod_jp_j)(V-\alpha_i)/(p_i\psi_i'(p_i))$; for passage the numerator is $\prod_jp_j$. These derivatives coincide at uncapped optima and are weakly larger at capped coordinates. At a cap, increase the supporting slope to make the ratios equal.

Use $y_i=F_i(c_i)/p_i\in[0,1/p_i]$. Put $M_{\mathcal S}=\int x(y_{\mathcal S},0)\,dy_{\mathcal S}$ and $J_i(\mathcal S)=\int y_ix(y_{\mathcal S},0)\,dy_{\mathcal S}$ for $i\in\mathcal S$, where the set $\mathcal S$ indexes the varying voters. Write $\mathcal Si=\mathcal S\cup\{i\}$. Then
\begin{equation}\label{a:eq28}
M_{\mathcal S}\ge 2\sum_{i\in\mathcal S}w_iJ_i(\mathcal S)+\sum_{j\notin\mathcal S}w_jM_{\mathcal Sj},\qquad M_{\mathcal Tij}\le J_i(\mathcal Ti)+J_j(\mathcal Tj)\quad(i,j\notin\mathcal T,\ i\ne j).
\end{equation}
The second bound splits the rectangle at $y_i=y_j$ and sets the smaller coordinate to zero, using monotonicity. For the first, apply the level calculation of the proof of Theorem~\ref{a:thm4.6} to the lengths $b$ in the new scale, and use $\psi_i(p_ib)\ge t_i+\beta_i(b-1)$. A varying coordinate contributes at least $t_iM_{\mathcal S}+\beta_i(2J_i(\mathcal S)-M_{\mathcal S})$ to the bill, a fixed one at least $t_jM_{\mathcal S}+\beta_j(M_{\mathcal Sj}-M_{\mathcal S})$ after padding. Sum and cancel $KM_{\mathcal S}$.

\emph{Combining the inequalities on the faces.} Let $N$ now denote the set of private voters and $q(\mathcal A)=\sum_{i\in\mathcal A}q_i$ for a set $\mathcal A$ of voters. Set
\[
d_k(\mathcal S)=\frac{q(N\setminus\mathcal S)}{\binom{n-1}{k}},\qquad Y_k=\sum_{|\mathcal S|=k}d_k(\mathcal S)M_{\mathcal S},\qquad 0\le k<n .
\]
Then $Y_1\le Y_0=x(0)\le 1$ by~\eqref{a:eq28}, since $d_1(\{i\})=w_i$. To show $Y_k\le Y_{k-1}$ for $2\le k<n$, multiply~\eqref{a:eq28} on each $(k-1)$-face by $d_{k-1}$. For $|\mathcal T|=k-2$ and distinct $i,j$ outside $\mathcal T$ put
\[
\zeta_{\mathcal Tij}=\frac{q(N\setminus\mathcal Tij)/(n-k)-q_iq_j}{(n-1)\binom{n-1}{k-1}} .
\]
These numbers are nonnegative by the triple condition. Summing over $j\notin\mathcal Ti$ gives $w_id_{k-1}(\mathcal Ti)$, since the complementary sum counts each outside voter $n-k$ times. Thus the moment terms can be paired to contribute at least $2\zeta_{\mathcal Tij}M_{\mathcal Tij}$ per unordered pair. The resulting coefficient of each $M_{\mathcal S}$ is
\[
\sum_{i\in\mathcal S}w_id_{k-1}(\mathcal S\setminus\{i\})+2\sum_{\{i,j\}\subset\mathcal S}\zeta_{\mathcal S\setminus\{i,j\},i,j}=d_k(\mathcal S).
\]
Indeed, with $s=q(N\setminus\mathcal S)$, the numerator over the denominator of $\zeta$ equals $\sum_{i\in\mathcal S}(1-q_i)(s+q_i)+2\sum_{i<j,\ i,j\in\mathcal S}\bigl(s/(n-k)-q_iq_j\bigr)=(n-1)ks/(n-k)$. This proves the induction.

Finally multiply~\eqref{a:eq28} for $N\setminus\{j\}$ by $w_j$ and sum. Pairing the moments gives the coefficient $\sum_jw_j^2+2\sum_{i<j}w_iw_j=1$ on $M_N$. Thus $M_N\le\sum_jw_jM_{N\setminus\{j\}}$. For passage the right side is $Y_{n-1}\le 1$. For gains use the bound in the last step of the proof of Theorem~\ref{a:thm4.6}. The gain of any rule divided by $\prod_ip_i$ is at most
\[
\Gamma M_N+\sum_i\alpha_iM_{N\setminus\{i\}}\le\sum_i(\Gamma w_i+\alpha_i)M_{N\setminus\{i\}}=VY_{n-1}\le V .
\]
The corresponding fixed offers attain both bounds for their respective objectives.

\emph{Checking the sufficient range.} Convexity gives $t_i/2\le\alpha_i\le t_i\le 1$. Multiply $q_l-q_iq_j$ by $B^2/(n-1)$ to obtain
\[
\Gamma^2+\Gamma\sum_{r\ne i,j}\alpha_r+B\alpha_l-(n-1)\alpha_i\alpha_j\ \ge\ \Gamma(\Gamma+G-2+nt_l)/2-(n-1).
\]
For $G\ge n+1$, $\Gamma\ge 2-t_l$. Substitution yields $(2-t_l)(n+(n-1)t_l)/2-(n-1)$ or more. This concave quadratic in $t_l$ is positive at both endpoints of $[0,1]$.

\emph{The test is unnecessary for $n=3$.} For $n=2$ there is no triple. For $n=3$ write $M_i=M_{\{i\}}$. The level lengths give $2J_i(\{i\})\ge 2M_i-M_\varnothing$, by $b^2\ge 2b-1$ on the positive levels. Use this in~\eqref{a:eq28} for the singleton $\{i\}$. Multiply that inequality by $q_jq_k/(2w_jw_k)$ for the two other names $j,k$, and the inequality for the empty face by $q_1q_2q_3/(2w_1w_2w_3)$. On addition, the singleton terms cancel by $1-2w_i=q_i$. The coefficient on $M_{\{i,j\}}$ is $q_k(q_i+q_j)/(2w_k)=q_k$. The coefficient on $M_\varnothing$ is one, as is also seen by substituting unit masses throughout. This gives $Y_2\le M_\varnothing$, the only step needed.
\end{proof}

\subsection*{When off-support honesty has no cost}

The comparison on the budget boundary (the paragraph ``Removing the ex post requirement'') might suggest that the large loss comes entirely from requiring honesty at impossible profiles. For a large class of priors we can remove that obligation.

\begin{theorem}[When off-support honesty has no cost]\label{a:thm4.8}
Without checks, let $A\subset[0,1]^n$ be a Borel downward closed set. If truth and sincere approval are required only on $A$, any feasible adoption rule there extends to a fully feasible one by setting adoption to zero outside $A$. Moreover, if the prior has a density that is positive almost everywhere on $A$ and zero elsewhere, the optimal expected gain is unchanged even when ex post incentives need hold only at almost every profile of that prior.
\end{theorem}

\begin{proof}
\emph{Pointwise extension.} Fix the others' costs. The permitted own costs form an initial interval, possibly empty and possibly without its right endpoint. Comparing any two points of the interval by~\eqref{a:eq20} gives monotonicity there. Extending by zero preserves it. Taking upward finite chains inside the interval gives the full integral bound in~\eqref{a:eq21} by right sums up to its endpoint. Outside $A$ all upward sections are zero. Hence Lemma~\ref{a:lem4.2} implements the extension, possibly with changed payments. This argument keeps the opportunity to deviate to any allowed message.

\emph{Almost every profile.} Extend the original allocation $x$ by zero outside $A$. For each $m$ choose a common random shift $U_i$, uniform on $(0,1)$ and independent across coordinates. Use all grid points with coordinates $(j+U_i)/m$, $j=0,\dots,m-1$. Almost surely every one of these finitely many grid profiles in $A$ satisfies the required truthful incentive comparisons, since every such point has a density and the exceptional set in $A$ has Lebesgue measure zero.

On that grid the preceding argument gives monotonicity and the weighted right-sum constraints. Move each report up to the next grid point in each coordinate, taking zero adoption beyond any last point. This is a feasible full-domain rule $x_m$. Below the first point, just as in any other partial interval, the extra integral cancels the reduced cost in~\eqref{a:eq21}. No top endpoint is needed.

For a continuous weight $f$ on the box, $\int fx_m$ differs from the sum of $m^{-n}fx$ over the grid points by at most the modulus of continuity of $f$ at $\sqrt n/m$ plus $n\|f\|_\infty/m$ for clipped cells. The expected sum is exactly $\int fx$. The convergence extends to any integrable $f$ by continuous approximation in $L^1$, since both allocations lie in $[0,1]$. Apply it to the gain times the prior density. The value of each realization is bounded by the full-domain optimum, so the original rule cannot beat it. The reverse bound is immediate.
\end{proof}

This statement concerns ex post incentives. Requiring only that deviations be unprofitable on average, conditional on a voter's own information, gives a different question. The face of exact total alone is not downward closed.

\subsection*{A large loss with money to spare}

Take $n$ voters, each with a loss in $[0,1]$. Let the benefit be $G=\bar gn$ with a fixed $\bar g>1$, and let credible spending be $K=tn$. Start with independent uniform losses and condition on
\[
A_n=\Bigl\{\sum_ic_i\le sn\Bigr\},\qquad \tfrac12<s<t<1 .
\]
Use no verification. At least $(t-s)n$ is left after compensating everyone in \emph{every} possible state. The joint law has a positive constant density on the allowed region. The planner knows the law.

\begin{corollary}[A large loss with money to spare]\label{a:cor4.9}
Under full-domain ex post truth, even allowing exceptions to it on a set of prior probability zero,
\[
W^G\sim n(\bar g-\tfrac12),\qquad W^P\sim n(\bar g-t/2)t^n,\qquad \frac{W^P}{W^G}\sim\frac{\bar g-t/2}{\bar g-1/2}\,t^n .
\]
The absolute loss grows linearly and the retained share tends to zero, although the unit of money, the bound on individual losses and the real benefit per voter are all fixed.
\end{corollary}

\begin{proof}
Let $P_0$ denote the independent uniform law before conditioning. The probability of $A_n$ tends to one by the law of large numbers. Bounded gains per voter give the first equivalence. By Theorem~\ref{a:thm4.8} it suffices to consider full-domain contracts. For every such contract, nonnegative gains and Theorem~\ref{a:thm4.6} give
\[
W^P\le\frac{n(\bar g-t/2)t^n}{P_0(A_n)} .
\]
For the lower bound offer $t$ to everyone. Its unconditional passage probability is $t^n$. Conditional on acceptance, the costs are independent and uniform on $[0,t]$. Their average tends to $t/2<s$, so restricting to $A_n$ loses a vanishing fraction of that conditional gain. Divide by $P_0(A_n)$ to finish.
\end{proof}

That agreement under unanimity can vanish as the group grows is known from Mailath and Postlewaite (1990), with independent private values. Here the government has a strict fiscal margin, $(t-s)n$, in every state, and the rate $t^n$ is exact.

\paragraph{What changes with dependence alone?} At $K=n/2$ and even $n$, take independent uniform $U_j$ and give pair $j$ the losses $(U_j,1-U_j)$. Each marginal is uniform and the total is always exactly affordable. Full-domain ex post truth gives zero expected gain for every finite verification precision, by Theorem~\ref{a:thm4.4}. With independent uniform losses at the same budget Theorem~\ref{a:thm4.6} gives $2^{-n}(G-n/4)>0$ without checks. If incentives in the paired example are tested only at possible profiles, canceling inconsistent totals implements everything. Both the support and the incentive requirement matter. For the conditioned uniform law, Theorem~\ref{a:thm10.7} gives a finite-sample counterpart to Corollary~\ref{a:cor4.9}.

\section{Bayesian incentives in large electorates}\label{a:sec5}

\subsection*{How much does Bayesian reporting recover?}

We keep the economies of Corollary~\ref{a:cor4.9}. There are $n$ voters, each with a loss $c_i\in[0,1]$; the benefit is $G=gn$ with a fixed $g>1$ and the credible spending limit is $K=tn$. Before conditioning, losses are independent and uniform on $[0,1]$; we write $P_0$ for this independent uniform law. The actual prior, which the planner knows, is $P_0$ conditioned on
\[
 A_n=\Bigl\{\sum_i c_i\le sn\Bigr\},\qquad \tfrac12<s<t<1,
\]
and $\E$ denotes expectation under this conditioned law. Write $S=\sum_i c_i$. There is no verification. Voters report their losses simultaneously; the rule then cancels the vote or makes public, nonnegative offers that are paid only on adoption, and every voter can reject its offer at the ballot (a veto, with acceptance at equality). Under the hard cap the offers of every accepted draw sum to at most $K$; under the average cap only $\E[\text{total payments}]\le K\,\E x$ is required. Here $x$ is the adoption probability as a function of the reported profile.

Instead of truth at every profile we now require only that truthful reporting be a Bayesian equilibrium at the reporting stage: conditional on its own cost, each voter compares expected payoffs over the others' costs. Write $W^P_{\rm Bayes}$ for the largest expected gain $\E[(G-S)x]$ over such mechanisms and $W^G=\E[G-S]$ for the full-information gain. Every draw has $G-S\ge(g-s)n>0$.

\begin{theorem}[The rent bound under Bayesian reporting]\label{a:thm5.1}
Every such mechanism satisfies $\E[(2S-K)x]\le0$. Consequently
\[
 \frac{W^P_{\rm Bayes}}{W^G}\le
 \frac{g}{g-s}\,\frac{1+t}{1-t}\,
 \frac{\exp[-n(1-t)^2/8]}{P_0(A_n)}.
\]
Both statements hold even if the only fiscal limit is the average cap. Under the average cap the optimal rule adopts exactly when $S\le z$, where $z$ is the largest threshold in $[0,sn]$ with $\E[(2S-K)\one\{S\le z\}]\le0$.
\end{theorem}

\begin{proof}
\emph{The rent bound.} Extend truthful adoption and expected truthful rents by zero outside $A_n$. For voter $i$ integrate over the other coordinates with the unnormalized uniform volume, and call the resulting functions $X_i(v)$ and $U_i(v)$ at own cost $v$. For $v<w$ the section of $A_n$ at $w$ is contained in the section at $v$. A type $v$ can copy the messages of type $w$. On the smaller section this earns at least the rent of type $w$ plus the cost difference whenever the reform is adopted; elsewhere the veto ensures a nonnegative payoff. Multiplying the Bayesian inequality by the volume of the larger section therefore gives
\[
 U_i(v)\ge U_i(w)+(w-v)X_i(w).
\]
This uses the product structure of the volume before conditioning; no conditional independence is assumed under the actual law. The inequality holds for almost every pair $v<w$, also under the deviation definition of a Bayesian equilibrium: test a fixed false claim on arbitrary measurable sets of own types and use Fubini's theorem. Put $w=v+h$. For almost every small $h>0$, multiply by $v$ and integrate:
\[
 h\int_0^{1-h}v X_i(v+h)\,dv
 \le\int_0^{1-h} v[U_i(v)-U_i(v+h)]\,dv\le h\int_0^1U_i(v)\,dv .
\]
The last inequality follows by shifting the second integral and using nonnegative rents. Divide by $h$ and let $h$ tend to zero. Normalizing by $P_0(A_n)$ gives an expected rent of at least $\E[c_ix]$. Payments also cover the actual cost, so the expected payment to voter $i$ is at least $2\E[c_ix]$. Summing over voters and using $\E[\text{total payments}]\le K\,\E x$, which holds under both caps, gives $\E[(2S-K)x]\le0$.

\emph{Exponential rate.} Put $u_1=(1+t)/4$. Where $S>nu_1$ the coefficient $2S-K$ is at least $n(2u_1-t)$, and everywhere it is at least $-nt$. Hence
\[
 \E x\le\frac{2u_1}{2u_1-t}\,\Pr(S\le nu_1)=\frac{1+t}{1-t}\,\Pr(S\le nu_1).
\]
Under $P_0$ the lower tail satisfies $P_0(S\le nu_1)\le e^{-2n(1/2-u_1)^2}=e^{-n(1-t)^2/8}$. Indeed, the moment generating function of a centered uniform variable at $\alpha$ is $\sinh(\alpha/2)/(\alpha/2)\le\cosh(\alpha/2)\le e^{\alpha^2/8}$, by comparing power series; multiply over coordinates and apply the exponential Markov inequality at $\alpha=4(1/2-u_1)$. Conditioning on $A_n$ multiplies probabilities by at most $1/P_0(A_n)$. Gains per voter lie between $g-s$ and $g$, so $W^P_{\rm Bayes}\le gn\,\E x$ and $W^G\ge(g-s)n$, which gives the bound.

\emph{The optimum under the average cap.} The function $z\mapsto\E[(2S-K)\one\{S\le z\}]$ is negative for small positive $z$, decreases up to $K/2$ and increases strictly from $K/2$ up to $sn$. By continuity and the positive density on this range, either $z=sn$ or there is a unique binding cutoff $K/2<z<sn$. If the average cap allows adoption at every profile, adopting everywhere maximizes welfare. Otherwise put $\beta=(gn-z)/(2z-K)>0$. Among rules with $0\le x\le1$ the expression
\[
 \E\big[(gn-S-\beta(2S-K))x\big]
\]
is maximized by adopting exactly when $S\le z$, since its coefficient changes sign at $S=z$. Because $\beta\ge0$ and $\E[(2S-K)x]\le0$, the expression bounds the welfare of every feasible rule from above, and it equals the welfare of the cutoff rule when the average cap binds.

The cutoff can be implemented by offering each voter the largest loss compatible with adoption,
\[
 b_i(c_{-i})=\min\Bigl\{1,z-\sum_{j\ne i}c_j\Bigr\},
\]
on qualifying reports ($S\le z$), and by canceling elsewhere. On qualifying claims the offer does not depend on the voter's own report, and refusal protects a type above its threshold, so truth is even an ex post equilibrium. With the others' costs fixed, the qualifying own costs run from zero to $b_i$ whenever $b_i$ is positive; because $z\le sn$, this whole interval lies in the support. Integrating,
\[
 \int_0^{b_i} b_i\,dv=b_i^2=\int_0^{b_i}2v\,dv .
\]
A negative threshold permits no adoption and contributes zero. Thus expected payments equal $2\E[S\one\{S\le z\}]$, and the cutoff meets the average cap exactly when $\E[(2S-K)\one\{S\le z\}]\le0$.
\end{proof}

\subsection*{What the spending limit changes}

\paragraph{Three distinct predictions.} An authority that knows every realized loss can implement the reform in every state with at least $(t-s)n$ to spare. With private losses, vetoes and Bayesian reporting, even a treasury that can move funds between realizations retains a share of the gain that vanishes exponentially (Theorem~\ref{a:thm5.1}). With a hard cap in each realization and truth at every profile, Corollary~\ref{a:cor4.9} gives the sharper asymptotic equivalent.

The offers $b_i$ of the cutoff rule can add up to more than $K$ in a single realization: at small cost profiles they sum to $n$ once $z>1$. Theorem~\ref{a:thm7.2} shows how to redistribute the bill across voters while keeping the optimal cutoff for this law. We first give a rate argument that extends to other densities, for which that redistribution can fail.

\paragraph{The source of the loss.} A low-cost voter can copy a higher-cost claim wherever that higher cost can occur. Under the conditioned uniform law the low-cost voter faces every configuration of the others that the high-cost voter faces, and can refuse a bad offer elsewhere. This nesting of sections accounts for the whole expected rent inequality. With an exactly known total, the sections are disjoint and the argument fails.

\subsection*{An exact rate with a hard spending limit}

The argument for the average cap can be made sharp at the exponential scale even when the treasury must cover every bill. Let $\rho_n^{B}=W^P_{\rm Bayes}/W^G$ under the hard cap. For $u=t/2<1/2$ put
\[
 Z(\beta)=\int_0^1 e^{-\beta v}\,dv,\qquad
 I(u)=\max_{\beta\ge0}\{-\beta u-\log Z(\beta)\}.
\]

\begin{theorem}[An exact rate with a hard spending limit]\label{a:thm5.2}
Under the assumptions of Theorem~\ref{a:thm5.1}, as the number of voters $n$ tends to infinity with $g$, $s$ and $t$ fixed,
\[
 \lim_{n\to\infty}-\frac1n\log\rho_n^{B}=I(t/2).
\]
The same limit holds under the average cap. It is positive and strictly smaller than $-\log t$, the corresponding limit under truth at every profile (Corollary~\ref{a:cor4.9}).
\end{theorem}

Theorem~\ref{a:thm5.2} is a statement about the limit as $n$ grows: it gives the exponential rate at which the retained share falls, not the share at any given $n$, and it leaves room for ratios between the two budgets that grow more slowly than exponentially. Theorem~\ref{a:thm7.2} and Corollary~\ref{a:cor7.5} give the finite optimum for this law.

\begin{proof}
\emph{Upper bound on performance.} Since $K=2nu$, the rent bound of Theorem~\ref{a:thm5.1} gives $\E[(S-nu)x]\le0$. Hence, for every $\beta\ge0$, using $1-y\le e^{-y}$ and $0\le x\le1$,
\[
 \E x\le\E[(1-\beta(S-nu))x]\le\E e^{-\beta(S-nu)}
 \le e^{n\beta u}Z(\beta)^n/P_0(A_n).
\]
Since gains per voter lie in $[g-s,g]$, welfare shares and passage probabilities differ by at most a fixed factor in either direction. As $P_0(A_n)\to1$, this gives $\liminf_n -n^{-1}\log\rho_n^B\ge I(u)$, under the average cap and therefore under the hard cap. The maximum defining $I$ is attained at the unique $\beta>0$ for which the density $f_\beta(v)=e^{-\beta v}/Z(\beta)$ on $[0,1]$ has mean $u$: the derivative of this mean in $\beta$ is minus its variance, which is positive, and the mean decreases from $1/2$ to zero. The derivative of $-\beta u-\log Z(\beta)$ at $\beta=0$ is $1/2-u>0$, so $I(u)>0$. For the strict comparison, $Z(\beta)>\int_0^t e^{-\beta v}\,dv\ge t e^{-\beta t/2}$ by Jensen's inequality, so $-\beta u-\log Z(\beta)<-\log t$ at $u=t/2$.

\emph{A rule that fixes the number of claims in each interval.} Choose $m$ with $1/m<2s-t$. Divide the unit interval into $m$ equal bins, assigning endpoints consistently. Put $\Delta=1/m$, $b_j=j\Delta$ and $v_j=b_j-\Delta/2$. Fix positive integer counts $N_1\ge\cdots\ge N_m$ summing to $n$ with $\sum_j N_jv_j\le nu$. Propose only when the reported histogram is exactly this one. On such a report pay each claimant in bin $j$ the amount
\[
 p_j=b_j+\frac{\Delta}{N_j}\sum_{\ell>j}N_\ell .
\]
This covers every loss in the bin. The bill is the same for every qualifying permutation:
\[
 \sum_j N_jp_j=\sum_jN_j b_j+\Delta\sum_j(j-1)N_j
 =2\sum_j N_jv_j\le tn .
\]
Also $\sum_j N_j b_j\le n(t+\Delta)/2<sn$, so every qualifying truthful profile lies in $A_n$. A successor only has to honor a feasible bill; there is no borrowing across realizations.

\emph{Incentives.} Under the unconditioned uniform volume, the section of the others' costs on which a fixed voter obtains passage by reporting bin $j$ has size
\[
 X_j=\frac{(n-1)!\,\Delta^{n-1}}{\prod_\ell N_\ell!}\ N_j,
\]
because the required counts of the other voters differ from the full histogram by exactly one voter in bin $j$. The section sizes decrease in $j$. For a type $v$ in bin $j$ that reports truthfully, the unnormalized utility is
\[
 X_j(p_j-v)=(b_j-v)X_j+\Delta\sum_{\ell>j}X_\ell
 =\int_v^1 X(y)\,dy,
\]
where $X(y)=X_j$ for $y$ in bin $j$. The whole section enters the conditional numerator, since every qualifying truthful vector belongs to $A_n$. For a false bin $k$ the section may be clipped by the true type's conditional support; after the best ballot the numerator is at most $X_k[p_k-v]_+$. The lines $v\mapsto X_k(p_k-v)$ and $v\mapsto X_{k+1}(p_{k+1}-v)$ meet at $v=b_k$, and their slopes are ordered. Thus the truthful line lies above all the others on its own bin and is nonnegative there. Dividing by the same positive section volume for the true type proves that truth is a Bayesian equilibrium. This rule uses the distribution of the other voters' costs, and it respects the budget on every draw.

\emph{Probability of the required counts.} Fix $\beta'$ slightly above the maximizer $\beta$ found above. The density $f_{\beta'}$ has mean strictly below $u$. For a sufficiently fine fixed partition its bin masses $a_j$ decrease strictly and $\sum_j a_jv_j<u$. For all sufficiently large $n$, approximate $na_j$ by integers summing to $n$ with bounded errors; positivity, the ordering and the strict mean bound persist. The unconditional probability of the required histogram, which is the passage probability, is $n!\Delta^n/\prod_j N_j!$. For fixed $m$, Stirling's formula gives
\[
 \lim_{n\to\infty}\frac1n\log\left(\frac{n!\Delta^n}{\prod_j N_j!}\right)
 =-\sum_j a_j\log(a_j/\Delta).
\]
Conditioning on $A_n$ divides this probability by $P_0(A_n)\to1$. As $m$ grows, continuity and strict positivity give convergence of $\sum_j a_j\log(a_j/\Delta)$ to $\int_0^1 f_{\beta'}\log f_{\beta'}=-\beta'\int_0^1 vf_{\beta'}(v)\,dv-\log Z(\beta')$. Letting $\beta'\downarrow\beta$ gives $-\beta u-\log Z(\beta)=I(u)$. Each fixed choice of $m$ and $\beta'$ gives a lower bound on the passage probability for all sufficiently large $n$, so this order of limits suffices. This proves $\limsup_n -n^{-1}\log\rho_n^B\le I(u)$ under the hard cap, and therefore under the average cap.
\end{proof}

\paragraph{What the rate leaves out.} The histogram rule attains the exponent only in the limit. Theorem~\ref{a:thm7.2} and Corollary~\ref{a:cor7.5} give the finite optimum and its leading factor under uniform costs. Theorem~\ref{a:thm9.7} treats reporting equilibria other than the truthful one.

\subsection*{Several groups with different private losses}

The sharp rate does not depend on the uniform example. Fix finitely many groups $a$ with population proportions $n_a/n\to\pi_a>0$. Before conditioning, losses are independent. Each group has a positive continuous density $f_a$ on $[0,1]$, distribution $F_a$ and quantile $\psi_a$. Write
\[
 \phi_a(v)=v+F_a(v)/f_a(v)
\]
for the usual virtual cost, the actual cost plus the marginal information rent. We assume that each $\phi_a$ is nondecreasing (the regular case). This holds when $f_a$ is nonincreasing, but not for every positive continuous density: for $f_a(v)=1+\frac{9}{10}\cos(6\pi v)$ the virtual cost decreases on part of $[0,1]$, for example on $[17/100,1/5]$, where it falls from about $1.81$ to about $0.83$. The upper bound below does not use this assumption; the matching construction does. Write $\bar c=\sum_a\pi_a\E_a c$, where $\E_a$ is expectation under $f_a$. Condition on $A_n=\{S\le sn\}$ with $\bar c<s<t<1$, and keep $G=gn$ with $g>1$ and $K=tn$. Then $P_0(A_n)\to1$ by the bounded variance of the losses, where $P_0$ is now the independent law before conditioning. Define
\[
 Z_a(\gamma)=\E_a e^{-\gamma\phi_a(c)},\qquad
 I_B(t)=\max_{\gamma\ge0}\left\{-\gamma t-\sum_a\pi_a\log Z_a(\gamma)\right\}.
\]
Let $\rho_n^B$ be the retained share $W^P_{\rm Bayes}/W^G$ of this economy with Bayesian reporting, and $\rho_n^E$ the retained share under the hard cap when truth is required at every profile of the support, as in Corollary~\ref{a:cor4.9}.

\begin{theorem}[Several groups with different private losses]\label{a:thm5.3}
In the setting just described, with each virtual cost $\phi_a$ nondecreasing, as the number of voters $n$ tends to infinity,
\[
 \lim_{n\to\infty}-\frac1n\log\rho_n^{B}=I_B(t)>0,
\]
under the hard cap and under the average cap. If in addition every density $f_a$ is nonincreasing, then
\[
 \lim_{n\to\infty}-\frac1n\log\rho_n^{E}=I_E(t)=\min_{\substack{0\le r_a\le1\\\sum_a\pi_a r_a\le t}}
          \sum_a \pi_a[-\log F_a(r_a)] \ >\ I_B(t).
\]
\end{theorem}

The adoption rules may treat different groups differently. Both rates hold with the distribution known to the planner, on a support where every profile leaves a fiscal slack of at least $(t-s)n$. Like Theorem~\ref{a:thm5.2}, Theorem~\ref{a:thm5.3} concerns the limit as $n$ grows and says nothing about the retained shares at a given $n$.

\begin{proof}
\emph{Bayesian upper bound.} In the proof of Theorem~\ref{a:thm5.1} integrate the other voters with their original product law, and in the shifted inequality use the weight $F_a(v)$ in place of $v$. After division by $h$ the coefficient on the rent is bounded above by $[F_a(v)-F_a((v-h)_+)]/h$, which is bounded and converges to $f_a(v)$ almost everywhere. Thus the integrated rent is at least $\int F_a(v)X_i(v)\,dv$ before conditioning. Adding the actual costs yields
\[
 \E\left[\left(\sum_i\phi_{a(i)}(c_i)-tn\right)x\right]\le0 ,
\]
where $a(i)$ is the group of voter $i$. The upper-bound argument in the proof of Theorem~\ref{a:thm5.2}, with $\sum_i\phi_{a(i)}(c_i)$ in place of $2S$, gives
$\E x\le e^{\gamma tn}\prod_aZ_a(\gamma)^{n_a}/P_0(A_n)$ for every $\gamma\ge0$, by independence before conditioning, and hence the exponent bound $I_B(t)$. Each $\E_a\phi_a=\int_0^1(vF_a(v))'\,dv=1$, so the derivative of the maximand at $\gamma=0$ is $1-t>0$ and $I_B(t)>0$. The tilted mean of the virtual cost decreases strictly to $\phi_a(0)=0$ as $\gamma$ grows, by the variance identity and the positive mass near zero. Hence the maximum is attained at a unique finite $\gamma>0$.

\emph{Construction.} Increase the maximizing parameter slightly to $\gamma'$. In group $a$ use the tilted law with density proportional to $e^{-\gamma'\phi_a(c)}f_a(c)$. Because $\phi_a$ is nondecreasing, its density relative to the original law decreases weakly with cost. The limiting weighted mean virtual cost across groups is strictly below $t$. Its weighted mean actual cost is at most $\bar c<s$, because cost has a nonpositive covariance with the decreasing likelihood ratio.

Partition each group's quantile interval into $m$ equal parts, and in that group write $b_j=\psi_a(j/m)$, $b_0=0$. Approximate the tilted bin masses by fractions $N_j/n_a$, rounding down and putting the remainder in the first bin. These counts are nonincreasing in $j$, and for fixed $m$ all are positive at large $n$. Require the designated histogram in every group simultaneously. Pay a successful claimant in bin $j$
\[
 p_j=b_j+\frac{1}{N_j}\sum_{\ell>j}(b_\ell-b_{\ell-1})N_\ell.
\]
The group bill equals $\sum_j N_j[jb_j-(j-1)b_{j-1}]$. The bracket is exactly the average virtual cost in bin $j$ under the original law, since
\[
 \phi_a(\psi_a(y))=\frac{d}{dy}\,[y\psi_a(y)] .
\]
By uniform continuity, for fine enough fixed partitions and then large $n$, the total bill is below $tn$, and even the sum over voters of the upper endpoints of their bins is below $sn$. The first follows from the strict margin in the virtual cost and the second from the strict margin in the actual cost. Thus every qualifying profile lies in $A_n$.

The section probabilities are again proportional to $N_j$ within each group, and the factors from all other groups are common to every report. Adjacent payoff lines meet at $b_j$, so the argument of the proof of Theorem~\ref{a:thm5.2} gives Bayesian truth. Multinomial probabilities multiply across groups. Taking limits as in that proof gives the weighted sum of the relative entropies of the tilted laws, which tends to $I_B(t)$ as $\gamma'$ falls to the maximizer. This proves sharpness for the hard cap, and hence also for the average cap.

\emph{Comparison with truth at every profile.} Apply Theorems~\ref{a:thm4.8} and~\ref{a:thm4.7} before conditioning, bounding the optimum on the support by the unconditional maximum passage probability divided by $P_0(A_n)$. At any given group bill, equal offers within a group maximize the product of acceptance probabilities, by concavity of $\log F_a$. The optimum over finitely many groups converges in rate to $I_E(t)$ by compactness, using slightly reduced positive offers to approximate a binding budget as the proportions change. These offers attain the rate after conditioning, since truncation at the offers only lowers each mean, and the conditional independent averages concentrate below $s$.

Finally, for positive offers, $Z_a(\gamma)>F_a(r_a)e^{-\gamma r_a}$ by Jensen's inequality and $\int_0^{r_a}\phi_a\,dF_a=r_aF_a(r_a)$; at $r_a=1$ the inequality is strict because the virtual cost is not constant. Evaluated at the two optimizers, this proves $I_B(t)<I_E(t)$.
\end{proof}

\subsection*{Relation to known results}

The inequality $\E[(2S-K)x]\le0$ of Theorem~\ref{a:thm5.1}, and its weighted form in the proof of Theorem~\ref{a:thm5.3}, are the virtual-cost inequality of Myerson (1981) and Myerson and Satterthwaite (1983), Theorem~1: expected payments must cover the expected virtual cost of the adopted profiles, and for a cost uniform on $[0,1]$ the virtual cost is $2c$. Two features differ from those settings. The law is conditioned on $A_n$, so the costs are not independent; the proof uses only the product structure of the law before conditioning. And each voter can reject its offer after seeing it. Mailath and Postlewaite (1990) showed that under unanimity and independent private values the probability of efficient provision tends to zero as the group grows, and Hellwig (2003) studied public-good provision with many participants. Ezra, Ganesh and Rubinstein (2026), Theorem~5.3, give an obstruction of the same exponential kind: an instance of multilateral trade with $k$ independent and identically distributed agents in which the best budget-balanced, individually rational and Bayesian incentive compatible mechanism obtains only a share $e^{-\Omega(k)}$ of the optimal gains from trade. What Theorems~\ref{a:thm5.2} and~\ref{a:thm5.3} add is the exact exponential rate, $I(t/2)$ and $I_B(t)$, when every draw leaves a fiscal margin, and its strict comparison with the rate under truth at every profile.

Without participation constraints, efficient decisions can be implemented with Bayesian incentives and a balanced budget when types are independent (d'Aspremont and G\'erard-Varet 1979), and with independent types a budget that balances on average can be made to balance on every draw with the same allocation and interim payments (B\"orgers and Norman 2009). With correlated types, lotteries on the reports of the others can extract the information rents (Cr\'emer and McLean 1988), and balanced Bayesian mechanisms, also individually rational ones, exist under conditions on the beliefs (d'Aspremont, Cr\'emer and G\'erard-Varet 2004; Kosenok and Severinov 2008). These constructions use payments from the agents. Here receipts are nonnegative and paid only on adoption, and each voter can veto after seeing its offer; so neither the correlation created by conditioning on $A_n$ nor a rebalancing of payments across draws can remove the rent bound, and whether a hard cap costs anything relative to an average cap is a separate question (Theorem~\ref{a:thm7.2}).

\section{Known and uncertain cost distributions}\label{a:sec6}

The rates of Section~\ref{a:sec5} use independent draws before conditioning. We now drop that restriction and return to a finite electorate.

\paragraph{Assumptions of this section.} Throughout the section: the planner knows the joint law of the costs (for Theorem~\ref{a:thm6.1} and formula~\eqref{a:eq29}), or, for Theorem~\ref{a:thm6.2}, knows only that it lies in a family of priors dominated by a common probability; adoption requires unanimity, since every voter can reject its offer; claims are not verified; the voters of each designated block can make binding agreements among themselves; and we study only the truthful reporting equilibrium; other reporting equilibria are not covered. Incentives are interim: a block compares expected payoffs given its own costs, as in a Bayesian equilibrium.

\subsection*{A test that allows singular dependence}

Let $Z=[0,1]^n$ and let $\mu$ be any Borel probability on $Z$, including laws with atoms and laws concentrated on lower-dimensional sets. Set $S(z)=\sum_i z_i$. The planner commits to a rule with unverified simultaneous reports, followed by cancellation or by public offers paid only on unanimous adoption. Each voter knows its own cost and accepts at equality. The cap $K$ on the offers of every accepted draw is finite and nonnegative. We select truthful reporting, and we test the incentives of almost every true type against \emph{all} reports.

Fix a family $\mathcal B$ of blocks of voters that contains every singleton. Each block $B\in\mathcal B$ is tested separately against truthful outsiders. Its members verifiably share their costs before reporting. They can sign an enforceable contract over their documented messages, ballots and adoption receipts: they can pool their receipts, cover the block's losses and divide any surplus, or veto. They have no outside subsidy. We compare expected payoffs after the costs are shared but before the offer is seen. A strict gain in the sum can be turned into a strict gain for every member, by fixed shares of the surplus, since truthful payoffs are nonnegative. No contract among outsiders is required.

For a block $B$ write $v$ for its true costs, $r$ for its reports and $y$ for the other costs. Use the marginal $\mu_B$ of $\mu$ and a regular conditional law $\kappa_v(dy)$ under $\mu$. Set $s_B(v)=\sum_{i\in B}v_i$ and $m_B=\sum_{i\in B}m_i$. In $L^\infty(\mu)$ let $\mathcal F$ be the set of adoption probabilities $q$ and unconditional expected payments $m_i$ satisfying
\[
 0\le q\le 1,\qquad m_i(z)\ge z_iq(z),\qquad \sum_i m_i(z)\le Kq(z).
\]
Write $U_B(v)=\int [m_B(v,y)-s_B(v)q(v,y)]\,\kappa_v(dy)$ for the truthful rent of the block. Subscripts on measures denote marginals.

\begin{theorem}[Arbitrary joint laws]\label{a:thm6.1}
The largest expected gain of a rule of this class whose truthful equilibrium resists every block $B\in\mathcal B$, for almost every true cost of the block and every report, equals the maximum of $\int (G-S)q\,d\mu$ over $(q,m)\in\mathcal F$ subject to the following linear tests. For every $B\in\mathcal B$ and every pair of nonnegative measures $\lambda(dv,dr)$ and $\pi(dv,dr,dy)$ with
\[
 \lambda_v\le\mu_B,\qquad
 \pi(dv,dr,dy)\le\lambda(dv,dr)\kappa_v(dy),\qquad \pi_{r,y}\le\mu ,
\]
require
\[
 L_B=\int U_B(v)\,d\lambda-\int [m_B(r,y)-s_B(v)q(r,y)]\,d\pi\ge0 .
\]
The maximum is attained by a direct rule.
\end{theorem}

The measure $\lambda$ says which false claims $r$ the block makes at which true costs $v$, and $\pi$ records the profiles at which it accepts.

\subsection*{Proof of Theorem~\ref{a:thm6.1}}

\begin{proof}
\emph{Necessity.} The block can imitate the designated strategy at the report $r$ and then decide whether to accept. On draws where that reported profile would pass, the outsiders approve. Taking the positive part before averaging gives a payoff of at least $[m_B(r,y)-s_B(v)q(r,y)]_+$, by convexity. The tests follow by integration. This includes truthful auxiliary messages simulated from the reported costs. All tests are well defined on equivalence classes of $(q,m)$, because the two profile measures, the truthful one (the image of $\lambda(dv,dr)\kappa_v(dy)$ on the profiles $(v,y)$) and $\pi_{r,y}$, are dominated by $\mu$.

\emph{Existence.} The set $\mathcal F$ is weak-star compact, by boundedness, the Banach--Alaoglu theorem and the closedness of its inequalities tested against nonnegative $L^1$ weights. Each test is weak-star continuous: the truthful term uses the density of $\lambda_v$ relative to $\mu_B$, and the other coefficients are the densities of the marginal $\pi_{r,y}$ and of its bounded cost-weighted version. Cancellation is feasible. Hence an optimum exists. Choose Borel representatives that satisfy the payment bounds everywhere, using cancellation on any exceptional set.

\emph{The problem with a null set.} A single report can place the entire deviation on profiles of probability zero. Ignoring each such deviation separately would leave an uncountable union of exceptional sets. We show how to cancel on a \emph{single} null set that works for every report.

Fix $B$ and a compact set $C\subset Z$ on which all the chosen functions $q,m_i$ are continuous. On the space of true types, reports and other costs use the reward
\[
 \omega(v,r,y)=\one_C(r,y)[m_B(r,y)-s_B(v)q(r,y)]_+ .
\]
It is nonnegative, bounded and upper semicontinuous, since it is continuous on a closed set and vanishes off it. Augment the true type to $\hat v=(v,\kappa_v,U_B(v))$, with law $P^\sharp$ under $\mu_B$. Its ambient space is compact metric, with the weak topology on the probability laws of $y$ and the interval $[0,K]$ for the rents. Write $k_{\hat v}$ and $u_{\hat v}$ for the last two coordinates. They are continuous projections, whatever the discontinuities of the original beliefs. The law $P^\sharp$ is carried by the graph of the Borel map $v\mapsto(v,\kappa_v,U_B(v))$.

Let $\Lambda$ consist of the pairs of nonnegative measures $\lambda(d\hat v,dr)$ and $\pi(d\hat v,dr,dy)$ with $\lambda_{\hat v}\le P^\sharp$ and $\pi(d\hat v,dr,dy)\le\lambda(d\hat v,dr)k_{\hat v}(dy)$; the restriction on $\pi_{r,y}$ is dropped. This set is convex and compact in the weak topology of measures. Indeed, subprobabilities on compact metric spaces are weakly compact; the inequality $\pi\le\lambda k$ is tested against nonnegative continuous functions $\varphi(\hat v,r,y)$, and $(\hat v,r)\mapsto\int\varphi(\hat v,r,y)\,k_{\hat v}(dy)$ is continuous by uniform continuity, so the domination is preserved in the limit.

For continuous $h\ge0$ on $Z$ define
\[
 J_h(\lambda,\pi)=\int (\omega-h(r,y))\,d\pi-\int u_{\hat v}\,d\lambda+\int h\,d\mu .
\]
Each $J_h$ is affine and upper semicontinuous on $\Lambda$, by weak convergence. At every pair, $\inf_h J_h\le0$. If $\pi_{r,y}\not\le\mu$, there is a continuous $\varphi\ge0$ with $\int\varphi\,d\pi_{r,y}>\int\varphi\,d\mu$, and $J_{c\varphi}\to-\infty$ as $c\to\infty$. Otherwise restrict $\pi$ to $C$ and to positive surplus before projecting away the added coordinates. Since $\hat v$ lies on the defining graph almost surely, this gives an original test, and that test implies $J_0\le0$.

\emph{One penalty for all deviations.} Fix $\epsilon>0$. The open sets $\{J_h<\epsilon\}$ cover $\Lambda$; take a finite subcover $h_1,\ldots,h_k$. The set of vectors in $\mathbb R^k$ bounded above, coordinate by coordinate, by $(J_{h_1},\ldots,J_{h_k})$ at a common pair is closed, by compactness and upper semicontinuity, and convex, by affinity. It does not contain $(\epsilon,\ldots,\epsilon)$. Strict separation gives weights that are nonnegative, because the set is closed downward; normalize them to sum to one. Since $J_h$ is affine in $h$, the weighted average of these penalties is a single continuous $h\ge0$ with $\sup_\Lambda J_h<\epsilon$.

\emph{A measurable best report.} For the penalty just constructed define
\[
 \mathcal E_h(\hat v)=\left[\max_r\int (\omega(v,r,y)-h(r,y))_+\, k_{\hat v}(dy)-u_{\hat v}\right]_+ .
\]
The maximand is upper semicontinuous in $(\hat v,r)$, by the bounded upper semicontinuity of its integrand and the weak continuity of $k_{\hat v}$. A Borel maximizing report exists. To see this, cover the compact report space by finitely many compact subsets of diameter at most $1/2$, cover each of them by compact subsets of diameter at most $1/4$, and continue. The maximum over each fixed nonempty subset is upper semicontinuous in $\hat v$. At each stage take the first child that keeps the parent's maximum; these choices are Borel. Their nested intersection selects a maximizing report, by compactness and upper semicontinuity.

Let $\lambda$ put the mass of $P^\sharp$ on this report on the set $\{\mathcal E_h>0\}$, and zero mass elsewhere. Let $\pi$ be $\lambda k_{\hat v}$ restricted to $\{\omega>h\}$. These measures belong to $\Lambda$, and $J_h(\lambda,\pi)=\int\mathcal E_h\,dP^\sharp+\int h\,d\mu$, so
\[
 \int \mathcal E_h\,dP^\sharp+\int h\,d\mu<\epsilon .
\]
Use $\epsilon=2^{-j}$ and call the penalties $h_j$. By summability, $h_j\to0$ outside a Borel $\mu$-null set $N_C$ of profiles, and $\mathcal E_{h_j}\to0$ for $P^\sharp$-almost every $\hat v$. Both exceptional sets are fixed before any report is chosen. For every such $\hat v$ and \emph{every} $r$, Fatou's lemma yields
\[
 \int \one_{Z\setminus N_C}(r,y)\,\omega(v,r,y)\,k_{\hat v}(dy)
 \le \liminf_j\int (\omega(v,r,y)-h_j(r,y))_+\,k_{\hat v}(dy)\le u_{\hat v} .
\]
The exceptional types were removed before $r$ was chosen. This order is essential, even for atomless costs.

\emph{A common version.} By Lusin's theorem choose compact sets $D_l$ with $\mu(D_l)\to1$ on which the chosen functions are continuous, and put $C_l=D_1\cup\cdots\cup D_l$. A function that is continuous on each of finitely many closed sets is continuous on their union, so the functions are continuous on each $C_l$, and the sets $C_l$ increase. Cancel outside the union of the $C_l$, and on the union of the sets $N_{C_l}$ over all $l$ and all blocks; both sets are $\mu$-null. The change alters no truthful expected gain, and it alters interim rents only on a null set of types. By monotone convergence the modified functions satisfy, for each block and almost every $v$, simultaneously for every $r$,
\[
   \int [m_B(r,y)-s_B(v)q(r,y)]_+\,\kappa_v(dy)\le U_B(v).
\]

\emph{Implementation.} At a report $z$ cancel if $q(z)=0$. Otherwise make the offers $m_i(z)/q(z)$ with probability $q(z)$ and cancel with the remaining probability. Each offer covers the claimed loss, and the offers fit the cap. With truthful outsiders, the left side of the last display is the exact best payoff of the block after the report $r$, including refusal after the offer is seen. Mixing reports cannot do better. The same construction works for all tested blocks at once.
\end{proof}

Theorem~\ref{a:thm6.1} gives a variational characterization of the optimum and its attainment. It presumes a known law and binding agreements within the designated blocks, and it concerns the resistance of the selected truthful equilibrium only.

\subsection*{The welfare price of deviations}

Theorem~\ref{a:thm6.1} leads to an exact formula that involves only prices on deviations and the integral of an explicit function. This removes offers and adoption probabilities from the calculation of upper bounds.

Take a finite list of tests with nonnegative multipliers, and absorb each multiplier into its pair of measures. For each tested block $B$, add its scaled measures. Define the following densities, taking zero for a block that is not in the list:
\[
 a_B=\frac{d\lambda_v}{d\mu_B},\qquad
 b_B=\frac{d\pi_{r,y}}{d\mu},\qquad
 d_B=\frac{d[(s_B(v)\pi)_{r,y}]}{d\mu},\qquad
 A_i(z)=\sum_{B\ni i}\big[a_B(z_B)-b_B(z)\big].
\]
Put $g=G-S$. When $g>0$ on the support of $\mu$, the sharp retained share equals
\begin{equation}\label{a:eq29}
 \frac{1}{\int g\,d\mu}\,\inf\int_{\{S\le K\}}\Big[
 g+\sum_B(d_B-b_B s_B(z_B))+
 (K-S)\max(0,A_1,\ldots,A_n)\Big]_+\,d\mu ,
\end{equation}
where the infimum is over all finite lists of tests, including the empty list. Feasibility of a prescribed measurable adoption probability $q$ has a companion test. A $q$ with $0\le q\le1$ and $q=0$ where $S>K$ is implementable if and only if, for every finite list of tests,
\[
 \int_{\{S\le K\}} q\,\Big[\sum_B(d_B-b_B s_B(z_B))+(K-S)\max(0,A_1,\ldots,A_n)\Big]\,d\mu\ \ge\ 0 .
\]
This test, too, covers all the designated blocks. Adoption probabilities are prescribed up to $\mu$-null sets.

\begin{proof}[Proof of \eqref{a:eq29} and of the companion test]
Add the scaled margins $L_B$ to expected welfare. Write $m_i=z_iq+e_i$, with $e_i\ge0$ and $\sum_ie_i\le(K-S)q$, so that $q=0$ where $S>K$. Since $m_B=s_Bq+\sum_{i\in B}e_i$, the sum of the margins is
\[
 \sum_B L_B=\int\Big[q\sum_B\big(d_B-b_Bs_B(z_B)\big)+\sum_iA_ie_i\Big]\,d\mu .
\]
Thus, after reimbursing the reported costs $z_iq$, the remaining $(K-S)q$ is best given to a voter with the largest positive coefficient $A_i$, if there is one; this is legal, and measurable if ties are broken by index. Then choose $q=0$ or $q=1$ according to the sign of its coefficient. This computes the maximum of the priced expression on $\mathcal F$, and, since the margins of a feasible rule are nonnegative, it proves that \eqref{a:eq29} is an upper bound.

For the converse, suppose that a gain above the optimum were feasible in every finite subsystem of tests. Weak-star compactness and the finite intersection property would then give a rule with that gain that passes all tests at once. Thus some finite subsystem already excludes it. Separate the compact convex image of its margins and gain from the closed orthant that requires nonnegative margins and at least that gain. The separating weights are nonnegative. The weight on welfare is positive, since cancellation gives zero margins; normalize it to one. This gives a priced bound strictly below the proposed gain. For a fixed $q$, separate the margin vectors alone from the nonnegative orthant. This proves both converses.
\end{proof}

\subsection*{When one rule must work for many priors}

A designer who knows the law can use~\eqref{a:eq29} separately for every economy and take the infimum of those optimal shares. Suppose instead that the designer must announce a single rule that is required to be truthful separately at every possible prior, using a direct rule or the same designated message kernels across priors. This is a different information constraint.

\begin{theorem}[A common rule for many priors]\label{a:thm6.2}
Let $\mathcal Q$ be a nonempty family of priors on the cost box $Z$, each dominated by a common probability $\xi$ on $Z$; that is, each $P\in\mathcal Q$ is absolutely continuous with respect to $\xi$. Require $g>0$, with $\int g\,dP>0$ at each prior. In the definition of $\mathcal F$ replace the reference measure $\mu$ by $\xi$. For a test indexed by a prior $P\in\mathcal Q$, use the marginal $P_B$ and the conditional law of $P$ in place of $\mu_B$ and $\kappa_v$, both for truth and for imitation, so that the margins for $P$ keep $\lambda_v\le P_B$, but require $\pi_{r,y}\le\xi$. Maximize $w$ over $(q,m)\in\mathcal F$ subject to these margins for every $B\in\mathcal B$ and $P\in\mathcal Q$, and to $\int gq\,dP\ge w\int g\,dP$ for each $P\in\mathcal Q$. The maximum is the sharp guarantee of a single rule that is truthful at every prior of the family, and it is attained.
\end{theorem}

\begin{proof}
\emph{Why a common version exists.} Select a countable subfamily of $\mathcal Q$ that is dense in total variation. This is possible because $L^1(\xi)$ is separable on the Borel box. Apply the proof of Theorem~\ref{a:thm6.1} to each of these priors, using $\xi$ in the penalty term and in Lusin's theorem. The countable union of the exceptional sets is $\xi$-null. This proves truth against all reports simultaneously for the dense subfamily.

To add any other $P\in\mathcal Q$, choose densities $f_j$ of priors in the subfamily whose $L^1(\xi)$ distances to $f=dP/d\xi$ are summable. For $\xi_B$-almost every $v$,
\[
 \int |f_j(v,y)-f(v,y)|\,\xi(dy\mid v)\longrightarrow 0 .
\]
Multiply each interim inequality by the density of the block marginal relative to $\xi_B$. The integrals then use the unnormalized section $f_j(v,y)\xi(dy\mid v)$, including the case of zero mass. Bounded payoffs give convergence uniformly in the deviating claim. This proves the inequalities at $P$; the null set of true types may depend on the prior. Compactness proves attainment.
\end{proof}

\paragraph{Sharp upper certificates.} The guarantee of Theorem~\ref{a:thm6.2} has certificates of the form~\eqref{a:eq29}. Take the outer integral over $\xi$ and drop the denominator. Replace $g$ inside by any finite mixture of the functions $g\,(dP/d\xi)/\int g\,dP$, $P\in\mathcal Q$. Use finitely many indexed tests, with $a_B$ now the density of the truthful profile measure $\lambda_v(dv)P(dy\mid v)$ relative to $\xi$, summed over the scaled tests for that block and evaluated at the full profile. Use $\xi$ in $b_B$ and $d_B$ as well. The infimum, taken jointly over the mixtures and the tests, equals the sharp guarantee; the same finite separation proof applies, with the weights on the objectives normalized to sum to one. These mixtures price the objectives; they need not be single priors in the family.

Theorem~\ref{a:thm6.2} needs a common dominating measure only because many priors must be served at once. A single arbitrary law, including a singular one, is covered by Theorem~\ref{a:thm6.1}.

\subsection*{When finite sets of priors miss the bound}

Without a common dominating measure, the guarantee of a single rule for a family of priors can be strictly below the infimum of the guarantees for its finite subfamilies.

\begin{proposition}[Finite subfamilies can overstate the common guarantee]\label{a:prop6tree}
There is an economy with five voters, with the singletons as the only tested blocks, and a Borel family of priors, each supported on at most two points, such that the sharp guarantee of a single Borel rule for the whole family is $1/3$, while the infimum over finite subfamilies of their optimal common guarantees is $1/2$. In a second economy with spare funds on every profile the two values are $2/5$ and $11/20$.
\end{proposition}

The family contains uncountably many point masses, so no probability dominates it and Theorem~\ref{a:thm6.2} does not apply.

\begin{proof}
\emph{An explicit tree.} Index independent fair bits by the finite words on the letters $1,2,3$ without adjacent repeats, including the empty word. Define $\tau_i$ by reindexing the bits through prefixing $i$, or deleting the first letter instead if it is already $i$. Each $\tau_i$ is an involution that preserves the product probability. A nonempty reduced composition of these maps permutes the index words and moves every word, since cancelling the common suffix in an equation between indices would make the prefix empty. By greedy selection the permutation has infinitely many disjoint pairs of indices of the form $(u,\tau u)$. A sequence fixed by it would need equal bits in each pair, an event of probability zero.

Delete the countable union of these sets of fixed points. The remaining Borel set is invariant, since conjugating a nonidentity word by a letter cannot give the identity. Encode the remaining sequences in $[0,1/10]$ by ternary digits $0,2$ in a fixed enumeration of the words, then dividing by ten. The full coding is a homeomorphism onto a scaled Cantor set. Thus the labels $t\in[0,1/10]$, the maps $\tau_i$ and the transported probability $\nu$ are Borel, and $\nu$ is invariant under each $\tau_i$. Join $t$ to $\tau_it$ by an edge of color $i$. Every vertex has three distinct neighbors. There are no cycles, since a simple cycle would fix its starting sequence by a nonempty reduced word.

\emph{The priors.} Set $G=6$ and $K=29/10+\eta$, with $\eta=0$ for the first economy and $\eta=1/5$ for the second. The costs of the last two voters are $9/10+t$ and $1-t$. The first three costs are all zero at the profile $L_t$; at $H_{t,i}$ they are zero except for a one at position $i$. The family consists of every point mass on a profile $L_t$ and, for each edge $(t,\tau_it)$ of color $i$, the equal mixture of $H_{t,i}$ and $H_{\tau_it,i}$. The family is parameterized in a Borel way. The same direct Borel rule must serve every prior.

\emph{The bound for a single rule.} Write $q_{t,i}$ for the passage probability at $H_{t,i}$. At $L_t$, voter $i$ can claim a loss of one, so $m_i(L_t)\ge q_{t,i}$. Paying the costs of the last two voters, which sum to $19/10$, leaves $\sum_{i\le3} q_{t,i}\le(1+\eta)q(L_t)\le1+\eta$. Both states of an edge have the same gain, so a guarantee $w$ requires $(q_{t,i}+q_{\tau_it,i})/2\ge w$. Integrate in $\nu$ and sum over the colors; invariance gives $3w\le1+\eta$.

\emph{Matching rules.} Take any Borel assignment of numbers $q_{t,i}\in[0,1]$ whose sum at each vertex is at most $1+\eta$. Adopt at $L_t$ and pay the first three voters their assigned numbers $q_{t,i}$. At $H_{t,i}$ propose with probability $q_{t,i}$ and pay the first three voters only their reported costs. Always cover the costs of the last two voters on adoption. Cancel elsewhere. A unilateral change of label breaks the sum of the last two costs. At $L_t$ a low voter only ties by exaggerating. In either state of an edge, a high voter that hides its cost can receive at most one, and so earns at most zero. A low voter that exaggerates against a high one causes cancellation. Incentives hold in each state, even though the first three voters cannot see the label. The equal assignment $(1+\eta)/3$ attains the bound $w=(1+\eta)/3$, which is $1/3$ and $2/5$ in the two economies.

\emph{The finite comparison.} For finitely many priors, the selected edges form a finite forest; root each of its trees. At each vertex other than a root, assign one to its parent edge; at every vertex, assign $\eta/2$ to each child edge; put zero elsewhere. The sums at every vertex fit, and every selected edge gives $(1+\eta/2)/2$, which is $1/2$ and $11/20$.

Conversely, take arbitrary finite complete binary subtrees, together with the point masses on the low profiles $L_t$ of their vertices. Each edge needs $r=2w$ in total from its two ends. A leaf contributes at most $M_0=1$ to its parent edge. For a vertex with two children of height $k$, the most it can contribute to its parent edge becomes
\[
              M_{k+1}=1+\eta-2(r-M_k),
\]
since each child edge needs at least $r-M_k$ from the vertex. If $r>1+\eta/2$, then $M_1<1$, and the successive decreases double, which forces a negative bound at a finite depth. Hence the infimum over finite subfamilies is $(1+\eta/2)/2$.
\end{proof}

\subsection*{When voters can change a shared signal}

Draw $u$ uniformly on $[0,1/4]$. Given $u$, let $L=u$ and $H=1-u$, and draw the cost profile of two voters among $LL$, $LH$ and $HL$ with equal probabilities. Every individual cost has an atomless distribution, but the joint law lies on three line segments, so it has no density. Each voter recovers the same $u$ from its own cost. Set $K=1+e$ with $e=1/10$, $G=3$ and $d=H-L=1-2u$. All losses fit with room to spare.

\begin{proposition}[A singular law with a shared signal]\label{a:prop6singular}
In this economy the sharp retained share of Theorem~\ref{a:thm6.1} with singleton blocks is $19/27+(16/135)\log(9/4)$. If the block of both voters is tested as well, it is $19/27+(16/153)\log 2$.
\end{proposition}

\begin{proof}
\emph{Individual incentives.} Fix a label $u$ at which the incentive inequalities hold. Let $q_0,q_1,q_2$ be the passage probabilities at $LL$, $LH$, $HL$, and $R_0,R_1,R_2$ the corresponding total expected rents. A low type faces either rival with equal probability. Copying the high claim against a low rival earns at least $d$ per successful draw. Sum the constraints of the two low types and discard any rents of high types on the right. Then
\[
 d(q_1+q_2)\le R_0+R_1+R_2\le (d+e)q_0+e(q_1+q_2).
\]
Thus $x=(q_1+q_2)/2\le 1/2+e/(d-e)$. Equality is achieved with $q_0=1$ and $q_1=q_2=x$: split $K$ equally at $LL$; on a successful mixed pair pay the high cost to the high voter and the remaining $L+e$ to the low one; cancel all other profiles, including those with inconsistent labels. A unilateral change of label cannot succeed. A high type cannot gain at $LL$, and each low constraint binds.

\emph{Joint incentives.} All mixed pairs have total loss one. They can imitate one another, so they must earn the same aggregate rent $\theta$, even across labels. They can also imitate any $LL$, which gives $R_0\le dq_0+\theta$. Since $\theta\le eq_i$ for $i=1,2$, the preceding low constraints imply
\[
           \theta/e\le x\le 1/2+3\theta/(2d).
\]
Since $\theta$ is the same for all labels, taking $d$ arbitrarily near one gives $\theta\le e/(2-3e)=1/17$. Use this maximum and set $x$ to its upper bound. Again take $q_0=1$ and $q_1=q_2=x$. Split $1+\theta$ equally at $LL$. On a successful mixed pair pay $H$ to the high voter and $L+\theta/x$ to the low one. All bills fit. Both low constraints bind, and a high type gains nothing from a low claim. Every mixed type earns $\theta$ under any supported joint imitation. At $LL$ the truthful total rent $d+\theta$ is at least the $dx'+\theta$ that a mixed pair at any other passage probability $x'$ would give. Changing labels together cannot help.

\emph{Welfare.} In each construction the upper bounds on $q_0$ and $x$ are attained simultaneously. The retained share is $(11/4+4\E x)/(27/4)$. Integrating over $d$, which is uniform on $[1/2,1]$, gives the two formulas.
\end{proof}

\subsection*{Relation to known results}

The tests of Theorem~\ref{a:thm6.1} price deviations by measures, and formula~\eqref{a:eq29} is the resulting Lagrangian dual made exact. Duality on Bayesian incentive constraints is the approach of Cai, Devanur and Weinberg (2021), who use it to bound revenue by a virtual welfare; here the objective is the gain from adoption and a deviation is described by two measures, one for the false claims and one for the profiles at which the deviator accepts. Page (1992) proves the existence of Bayesian incentive compatible mechanisms with uncountable type spaces. The step of the proof of Theorem~\ref{a:thm6.1} that removes one null set of types for every possible claim matters because a false report can put all its mass on profiles that never arise under truth; we did not find an earlier statement of it. A joint law may be correlated, and with correlated types and unrestricted payments the information rents could be extracted by lotteries on the others' reports (Cr\'emer and McLean 1988); nonnegative receipts paid only on adoption and the veto after the offer rule this out here. Evaluating one rule by its worst case over a set of distributions is the approach of robust mechanism design (Carroll 2017); in Theorem~\ref{a:thm6.2} the incentive constraints, too, must hold at every prior of the family.

\section{Financing a reform in every state}\label{a:sec7}

\subsection*{What a voter earns by reporting a different cost}\label{a:pg:interim}

Theorem~\ref{a:thm6.1} gives a test over measures. The uniform family allows a simpler calculation and an explicit payment rule. We first impose only individual incentives; binding agreements among voters are treated in Theorem~\ref{a:thm10.3}.

Let $S=\sum_i c_i$, $T=sn$, $K=tn$ and $G=gn$, with $n\ge2$ and $1/2<s<t<1<g$. Start with independent uniform costs on the unit box $[0,1]^n$, then condition on $D_T=\{S\le T\}$. Each voter sees only its own cost. At every $v\in[0,1]$ a voter with cost $v$ holds the uniform conditional law of the others' costs on $Y_v=\{y\in[0,1]^{n-1}:\sum_j y_j\le T-v\}$, whose volume is positive. Voters simultaneously file claims in $[0,1]$ before a public offer. One veto blocks adoption. No checks, advance transfers, side payments or payments on rejection are used. Voters approve at equality. We select a truthful Bayesian equilibrium. A type can choose any measurable randomized deviation in its claim and then change its vote.

\begin{theorem}[What a false claim can earn]\label{a:thm7.1}
Write $x(c)$ for the adoption probability and $m_i(c)$ for voter $i$'s expected payment at profile $c$, with cancellation and rejection counted as zero payment. Without loss, both vanish outside $D_T$: canceling unsupported profiles changes no truthful payoff and raises no deviation payoff (see the proof). Measurable functions $x$ and $m_i$, zero outside $D_T$, are the adoption probability and expected payments of a rule in this class with truthful Bayesian reporting if and only if
\[
 0\le x\le1,\qquad m_i(c)\ge c_i x(c),\qquad \sum_i m_i(c)\le K x(c),
\]
and, for each $i$, true cost $v$ and claim $w$,
\begin{equation}\label{a:eq30}
 \int_{Y_v}\big(m_i(v,y)-v x(v,y)\big)\,dy
 \ \ge\ \int_{Y_v}[m_i(w,y)-v x(w,y)]_+\,dy .
\end{equation}
The condition is required either for every $v$ (pointwise truth) or for almost every $v$ against all claims (almost-sure truth); both give the same optimum below. Both integrals in~\eqref{a:eq30} are taken under the law of the true type, with the common denominator $|Y_v|$ omitted.
\end{theorem}

\begin{proof}
\emph{Necessity.} A deviating type imitates the other type's entire message strategy and votes optimally. On a successful offer to that type the deviation earns the positive part of the actual offer less the true cost, and Jensen's inequality gives the right side of~\eqref{a:eq30} as a lower bound for its payoff. Under truth every adopted offer covers the voter's cost, since one veto blocks adoption, so the truthful payoff is the left side. Rejected branches can be ignored, since refusal guarantees zero. Unsupported joint reports can be canceled without lowering truthful welfare or creating a profitable deviation. Summing the actual bills proves the remaining inequalities. If a specific payment lottery must be used, keep the expected positive part inside the right-hand integral in place of the Jensen bound.

\emph{Sufficiency.} Draw approval with probability $x$. On positive draws post $m_i/x$ to each voter. The cap holds on that draw and every claimed cost is covered. The right side of~\eqref{a:eq30} is now the exact payoff of the best deviation, before normalization. This also covers arbitrary mixtures of claims.
\end{proof}

The grid procedure of Theorem~\ref{a:thm4.5} imposes ex post truth. Here a lie can help in one state and hurt in others. The positive part in~\eqref{a:eq30} limits these offsets, because the voter may reject selectively.

\subsection*{The hard cap preserves the uniform optimum}\label{a:pg:exact}

The average constraint is $\E[\sum_i m_i]\le K\E x$. A hard cap requires each approved offer to fit within $K$. The average constraint allows the treasury to cover an expensive offer with savings on others. Can the same welfare be achieved without such borrowing?

Write $\Pr_0$ and $\E_0$ for probability and expectation under independent uniform costs on the unconditioned box, and let $V_n(z)=\Pr_0(S\le z)$, $M_n(z)=\E_0[S\one\{S\le z\}]$ and $\mu_n=M_n/V_n$, with $\mu_n(0)=0$. Above the box, $V_n=1$ and $\mu_n=n/2$. The volume formula and integration by parts give
\[
 V_n(z)=\frac1{n!}\sum_{j=0}^n(-1)^j\binom nj(z-j)_+^n,\qquad
 M_n(z)=zV_n(z)-\int_0^z V_n(u)\,du.
\]
The first identity follows by inclusion and exclusion, subtracting the simplex pieces in which coordinates exceed one.

\begin{theorem}[Hard and average caps give the same optimum]\label{a:thm7.2}
Let $z$ be the largest number in $[0,T]$ with $2\mu_n(z)\le K$. Under the incentives of Theorem~\ref{a:thm7.1}, the optimal retained share under either budget, the hard cap or the average constraint, is
\[
 \rho_n=\frac{G V_n(z)-M_n(z)}{G V_n(T)-M_n(T)}.
\]
It is attained by approving exactly on $D_z=\{S\le z\}$, and all approved bills can equal $B=2\mu_n(z)$. More generally, $2\mu_n(z')$ is the minimum hard cap that implements a given cutoff $z'\in(0,T]$. Full adoption is feasible exactly when $K\ge2\mu_n(T)$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} Theorem~\ref{a:thm5.1} gives $\E[(2S-K)x]\le0$ for every feasible rule, also under the average constraint: a lower-cost voter can imitate a higher-cost claim on its entire conditional support and veto elsewhere, and integrating these comparisons shows that expected rents must cover at least the expected private losses on adopted projects. For a cutoff rule $x=\one_{D_{z'}}$ this gives $K\ge2\mu_n(z')$, the lower bound on the cap; Lemma~\ref{a:lem7.3} below gives the matching upper bound.

If $z<T$, continuity and strict increase of $\mu_n$ give $2\mu_n(z)=K$; since $\mu_n(z)<z$, we have $z>K/2$ and $\beta=(G-z)/(2z-K)>0$. For every feasible $x$,
\[
 \E[(G-S)x]\le\E[(G-S-\beta(2S-K))x]=\E[((G+\beta K)-(1+2\beta)S)x],
\]
and the coefficient on the right changes sign exactly at $S=(G+\beta K)/(1+2\beta)=z$. Maximizing pointwise gives the cutoff rule as an upper bound, with equality there because the budget binds. If $z=T$, full adoption is the physical upper bound.

\emph{Attainment.} Lemma~\ref{a:lem7.3} below gives offers on $D_z$ that cover every claimed cost and add up to $B=2\mu_n(z)\le K$ on every approved profile; the argument that follows the lemma shows that they satisfy~\eqref{a:eq30}, so truth is a Bayesian equilibrium under the hard cap. This proves the theorem, given Lemma~\ref{a:lem7.3}.
\end{proof}

Bisection on the strictly increasing function $\mu_n$ gives the ratio by polynomial evaluations at rational endpoints, for rational parameters. A lower endpoint also gives a feasible contract by Lemma~\ref{a:lem7.3}.

\paragraph{Why payments must change.} The critical offers of Theorem~\ref{a:thm5.1}, $h_i(c)=\min(1,z-\sum_{j\ne i}c_j)$ on $D_z$, can add up to $n$ when $z\ge1$. We next replace them while preserving interim truth and spending exactly $B$ in each accepted state.

\paragraph{Budget balance in every state.} Balancing a budget in every state rather than on average is a classical question of mechanism design (d'Aspremont and G\'erard-Varet 1979; d'Aspremont, Cr\'emer and G\'erard-Varet 2004; Kosenok and Severinov 2008); with independent types, B\"orgers and Norman (2009) show that ex ante budget balance can be made ex post without changing the allocation or the interim expected payments. These results do not cover a one-sided cap with nonnegative receipts and a veto after the offer. The conditioned law here is correlated, but the lotteries of Cr\'emer and McLean (1988), which use correlation to extract information, need charges that a voter here can avoid by vetoing.

\subsection*{The condition on each voter's payment}\label{a:pg:contraction}

Write $D_z(v)$ for the section of $D_z$ at own cost $v$, that is, the set of the others' costs that form a profile in $D_z$ with $v$, with unnormalized volume. The following stronger assertion, for every dimension and every cutoff, permits a recursive construction. An empty section imposes no integral restriction.

\begin{lemma}[Financing a cutoff]\label{a:lem7.3}
Let $n\ge1$ and $z\ge0$, and let $h_i(c)=\min(1,z-\sum_{j\ne i}c_j)$ be the critical offers on $D_z$. There are measurable offers $p_i$ on $D_z$ such that
\[
 c_i\le p_i\le1,\qquad \sum_i p_i=2\mu_n(z)
\]
at every point. In each section with own cost fixed, $p_i$ has the same integral as $h_i$, and for every continuous convex function $\varphi$,
\begin{equation}\label{a:eq31}
 \int_{D_z(c_i)}\varphi(p_i)\,dc_{-i}\ \le\
 \int_{D_z(c_i)}\varphi(h_i)\,dc_{-i}.
\end{equation}
\end{lemma}

Averaging reduces the spread of payments in this precise sense, which is called a contraction in convex order. The distinction matters after a lie. A voter whose cost is $0.8$ would reject a certain offer of $0.6$. If the same report yields $0.2$ or $1$ with equal probability, the mean is still $0.6$, but accepting only the higher offer yields expected rent $0.1$. Inequality~\eqref{a:eq31} controls exactly this option.

\paragraph{Why the lemma suffices.} A true type $u$ claiming $v$ earns, before division by $|Y_u|$, at most
\[
 \int_{Y_u\cap D_z(v)}(p_i(v,y)-u)_+\,dy
 \le\int_{D_z(v)}(h_i(y)-u)_+\,dy
 \le\int_{D_z(u)}(h_i(y)-u)\,dy .
\]
The first inequality enlarges the section after allowing refusal, then uses~\eqref{a:eq31} with $\varphi(p)=(p-u)_+$. The second holds because $(h_i(y)-u)_+>0$ places $y$ in the true section $D_z(u)$, where $h_i(y)\ge u$. Since $z\le T$, $D_z(u)$ lies in $Y_u$, and the last integral is the truthful rent by equal means. This verifies~\eqref{a:eq30}, including both sides of every support boundary, and completes the proof of Theorem~\ref{a:thm7.2}.

\subsection*{The payment construction}\label{a:pg:operator}

\begin{proof}[Proof of Lemma~\ref{a:lem7.3}]
\emph{Induction.} For one voter pay $\min(1,z)$ on the accepted interval. For $z=0$ use zero payments at the origin, and for $z\ge n$ give everyone one. Suppose the claim holds for $m=n-1$ voters, simultaneously for all cutoffs and measurably in the cutoff. Write the first cost as $v$, the remaining vector as $y$ and its sum as $r$. On $D_z$ put
\[
 d(r)=\min(1,z-r),\qquad b(v)=2\mu_m(z-v),\qquad B=2\mu_n(z).
\]
The critical first payment $d$ and the inductive bill $b$ have combined mean $B$, since integrating each critical offer over its own cost gives the integral of twice that cost. Their sum is generally uneven. We need a first payment $P$ that smooths $d$ at fixed $v$ and leaves a bill $B-P$ that smooths $b$ at fixed $y$. The second requirement makes the incentives of the remaining voters tractable.

\emph{Two conditional averages.} Throughout the construction, conditional expectations use uniform volume on $D_z$. Conditional on $v$, the sum $r$ has the $m$-voter uniform sum law truncated at $z-v$. Conditional on $r$, $v$ is uniform on $[0,d(r)]$. At a zero length use a point mass at zero, and likewise for the remaining sum at a zero cutoff. For positive denominators define the two conditional averages
\[
 (\mathcal A f)(v)=\frac{\int_0^{z-v} f(r)\,dV_m(r)}{V_m(z-v)},\qquad
 (\mathcal C g)(r)=\frac{1}{d(r)}\int_0^{d(r)} g(v)\,dv .
\]
The relevant ranges are $0\le v\le\min(1,z)$ and $0\le r\le\min(m,z)$. The endpoint convention makes both operators preserve continuity.

\emph{Balancing the bill.} We seek two functions $u,w$ with
\begin{equation}\label{a:eq32}
 u=\mathcal A(d+w),\qquad w=\mathcal C(b+u-B),\qquad P(v,r)=u(v)-w(r).
\end{equation}
These equations force $d-P$ to have mean zero at fixed $v$ and $b+P-B$ to have mean zero at fixed $r$. The first property protects the first voter's expected rent. The second keeps the other voters' total payment unchanged on average for any fixed vector of their claims.

\emph{A slope bound.} The cumulative volume $V_m$ is log concave on its positive domain. For $m=1$ this follows from $V_1(a)=\min(a,1)$ for $a>0$. Inductively $V_m(a)=\int_{a-1}^a V_{m-1}(s)\,ds$, with $V_{m-1}=0$ below zero. Its logarithmic derivative is the average of the previous logarithmic derivative over that interval with weights $V_{m-1}$. Sliding the interval to the right shifts its weighted distribution to the right, so the derivative decreases. The argument uses absolutely continuous functions and derivatives almost everywhere.

Consequently $0\le\mu_m(a')-\mu_m(a)\le a'-a$ for $a'\ge a\ge0$. Indeed the truncated laws are stochastically ordered, and in their common-quantile coupling a draw at $a'$ exceeds the draw at $a$ by at most $a'-a$: for $0<q\le a$ and $h=a'-a$, log concavity gives $V_m(q+h)/V_m(q)\ge V_m(a+h)/V_m(a)$. Take limits at zero.

\emph{Iteration.} Start at $w=0$. Form $u$, then the new $w$ in~\eqref{a:eq32}, and subtract its value at zero to normalize. Write $\Delta$ for the difference from an earlier argument to a later one. The iteration preserves
\[
 0\le\Delta w\le-\Delta d,\qquad
 0\le\Delta u\le-\Delta b/2.
\]
Indeed, under the first bound $d+w$ is weakly decreasing and 1-Lipschitz. Under the coupled truncated laws its mean can then increase by at most the decrease in the mean of $r$, which proves the second bound. Then $b+u$ is weakly decreasing and 2-Lipschitz. Couple the two uniforms in $\mathcal C$ by the same uniform fraction; their mean distance is $-\Delta d/2$, which proves the first bound for the new $w$. Additive normalization does not change differences.

\emph{A computable error bound.}\label{a:pg:fixed} On continuous functions with $w(0)=0$ use the norm $\operatorname{osc}w=\max w-\min w$. This space is complete, since the norm lies between the uniform norm and twice that norm. The linear part of an update, before normalization, is $\mathcal C\mathcal A$. Whatever the starting $r$, the intermediate $v$ is at most $z/2$ with probability at least $1/2$, because $d(r)\le z$. The next sum law then dominates the unconditioned sum law restricted to $r'\le z/2$. Thus every transition has a common subprobability of mass
\[
 \epsilon=V_m(z/2)/2>0 .
\]
Subtract this common part: the new oscillation of a difference is at most $1-\epsilon$ times its old oscillation, unchanged by normalization. The limit exists, and the error after $j$ updates is at most $(1-\epsilon)^j\operatorname{osc}(w_1-w_0)/\epsilon$. At the limit the second equation in~\eqref{a:eq32} can differ only by a constant: $w=\mathcal C(b+u-B)-\kappa$. Integrating the two equations under the common law on $D_z$ gives
\[
 \E[u]=\E[d]+\E[w],\qquad \E[w]=\E[b]+\E[u]-B-\kappa.
\]
Hence $\kappa=\E[b+d]-B=0$, and~\eqref{a:eq32} holds exactly, including its continuous endpoint versions.

\emph{The first payment.} At fixed $v$ both $P$ and $d-P$ are weakly decreasing in $r$, and their means are the mean of $d$ and zero. At the largest $r$, $P\ge d\ge v$, since $d-P$ is at its minimum there. At the smallest $r$, $P\le d\le1$. Monotonicity gives $v\le P\le1$ throughout. If the sum is degenerate, the means give the claim directly.

For a differentiable convex function $\varphi$,
\[
 \E[\varphi(d)-\varphi(P)\mid v]
 \ge \E[\varphi'(P)(d-P)\mid v]\ge0 .
\]
The last expression is a covariance of two functions of $r$ ordered in the same direction: twice that covariance equals the expected product of their differences over two independent copies. Approximation gives the claim for all continuous convex functions. This proves~\eqref{a:eq31} for the first voter.

\emph{The remaining bill.} At fixed $y$ the desired total for the others is $Q(v)=B-P(v,r)$. Both $Q$ and $R(v)=b(v)-Q(v)$ are weakly decreasing in $v$ by the slope bounds. Under the uniform distribution $\nu$ on $[0,d(r)]$, $R$ has mean zero. We next turn this scalar comparison into actual offers to the other $m$ voters; matching their average total alone would leave their individual deviations uncontrolled. The useful observation is that at any two points $v,v'$ with $R(v)>0>R(v')$,
\[
 b(v)-b(v')=Q(v)-Q(v')+R(v)-R(v')\ge R(v)+|R(v')|.
\]
This makes it possible to move the required amount between these two bills with weights bounded by one.

\emph{A symmetric averaging rule.}\label{a:pg:mix} For fixed $y$, let $a_j(v,y)$ be the inductive payment to remaining voter $j$ for cutoff $z-v$ on the remaining cube; their bill is $b(v)$. Write $R_+=[R]_+$, $R_-=[-R]_+$ and $\bar R=\int R_+\,d\nu=\int R_-\,d\nu$. If $\bar R=0$, use the identity: continuity gives $R=0$ everywhere on the interval, including singleton intervals by~\eqref{a:eq32}. Otherwise, for $R(v)>0>R(v')$ put
\[
 k(v,v')=\frac{R_+(v)R_-(v')}{\bar R\,[b(v)-b(v')]}.
\]
Extend $k$ by symmetry to the opposite ordering and set it to zero elsewhere. Since $Q$ decreases, $b(v)-b(v')\ge R_+(v)+R_-(v')$ on the indicated pairs, so $\int k(v,v')\,d\nu(v')\le1$ in every row. Add the residual mass at $v$ to obtain a probability kernel $L_y(v,dv')$. Symmetry preserves $\nu$, and direct integration gives
\[
 \int [b(v)-b(v')]\,L_y(v,dv')=R(v).
\]
The actual offers are deterministic averages: the first voter is paid $P$ and the others are paid
\[
 p_j(v,y)=\int a_j(v',y)\,L_y(v,dv').
\]
The averaging is performed \emph{before} the offer; paying the sampled vector instead would in general violate the cap. Every averaged term covers the same cost $y_j$. The new bill is exactly $P+b-R=B$.

\emph{Preserving each incentive.} Fix $y_j$ and integrate $\varphi(p_j)$ over the remaining section. First integrate over $v$ at each $y$: Jensen's inequality and the invariance of $\nu$ bound the result by the integral of $\varphi(a_j)$ over the same interval. Exchange the order of integration. At each $v$ apply the induction hypothesis on the remaining cube with cutoff $z-v$; its critical offer to $j$ is exactly the original $h_j$. This proves~\eqref{a:eq31}, with equality for affine functions. No exchange of a maximum and a limit is involved.

\emph{Measurability and anonymity.} All formulas are jointly Borel in the claims and the cutoff. For varying $z$, extend each function beyond its interval by its endpoint value; every normalized iterate is then jointly Borel in the cutoff and its argument, and the pointwise limit is Borel, so no contraction factor uniform in $z$ is needed. The symmetric kernel uses only comparisons and integration. The recursion stops at one voter. If anonymity is desired, average the offer vectors over all permutations of the voters, undoing the labels before averaging; Jensen's inequality preserves~\eqref{a:eq31} and the bill stays fixed.
\end{proof}

\paragraph{What funds the reform:} The one-voter offers that make lying unattractive can be expensive when added together. Averaging a whole vector redistributes those bills across reports. Each voter's resulting price has less spread, which also limits the benefit of accepting only the best offers after a lie.

\subsection*{A closed payment formula for two voters}\label{a:pg:pair}

For two voters the construction of Lemma~\ref{a:lem7.3} has a closed form. For $0<u<2$ the unconditioned volume and total-cost moment are
\[
 V_2(u)=\begin{cases}u^2/2,&u\le1,\\1-(2-u)^2/2,&u>1,\end{cases}\qquad
 M_2(u)=\begin{cases}u^3/3,&u\le1,\\1-(2-u)^2+(2-u)^3/3,&u>1,\end{cases}
\]
which follow by integrating the triangular density of the sum.

\begin{theorem}[Two voters]\label{a:thm7.4}
Let $n=2$, so that $G=2g$, $T=2s$ and $K=2t$, under the conditioned uniform law of Theorem~\ref{a:thm7.1}, with no checks and sincere ballots. Let $z$ be the largest $u\le T$ with $2M_2(u)\le KV_2(u)$, and put $B=2M_2(z)/V_2(z)$ and $e_0=B-z$. Cancel on $v+y>z$, including all unsupported profiles. Otherwise offer $p(v,y)$ to the first voter, whose claim is $v$, and $p(y,v)$ to the second, whose claim is $y$, where $p(v,y)=2z/3+(v-y)/3$ if $z\le1$, and, if $1<z<2$, with $a=z-1$,
\[
 H(v)=\int_v^1(z-w)(w-e_0)\,dw,\qquad
 h(v)=\frac{H(v)}{v(z-v)^2}\quad(a\le v\le1),
 \qquad \phi(v)=\int_a^{\max(a,v)}h(w)\,dw ,
\]
and $p(v,y)=B/2+\phi(v)-\phi(y)$. These offers cover every claimed cost, are at most one, add up to $B\le K$ on every approved profile and make truth a Bayesian equilibrium. The retained share under both caps is
\[
 \rho_2=\frac{G V_2(z)-M_2(z)}{G V_2(T)-M_2(T)} .
\]
\end{theorem}

The share is that of Theorem~\ref{a:thm7.2} for $n=2$. The critical payments of Theorem~\ref{a:thm5.1} can cost $2\min(1,z)$ at zero claims. The rule above keeps the same expected payment in each report's row and limits what a false claimant can gain by voting selectively. It solves the two averaging equations~\eqref{a:eq32}: the identity of row totals in the proof, read once for each voter, is that pair of equations.

For $z\le1$, after the change of variables seller value $v/B$, buyer value $1-y/B$ and price $p(v,y)/B$, with $B=4z/3$, the agreement region $v+y\le z$ and the rule $p$ are those of the linear equilibrium of the double auction of Chatterjee and Samuelson (1983) in the uniform example that Myerson and Satterthwaite (1983) show to be optimal. Compte and Jehiel (2009) show that when each party holds a veto that guarantees its privately known outside option, outside options may be correlated and no ex post subsidies are allowed, inefficiency cannot be avoided once private information is dispersed; the conditioned uniform law here is correlated.

\begin{proof}
\emph{The offers cover losses.} For $z\le1$, $B=4z/3$, the two offers add up to $B$, and $p(v,z-v)=v+(z-v)/3$ gives coverage along the boundary; since $p$ decreases in $y$, it covers $v$ on the whole row, and $p\le p(z,0)=z\le1$. For $z>1$, put $k=z-v$ on $[a,1]$. Substituting $B$ gives $e_0=(2-z)(z^2+2z-2)/(6V_2(z))>0$ and
\[
 H(v)+H(k)=vke_0,\qquad k h(v)+v h(k)=e_0 .
\]
Indeed the derivatives of the two sides of the first identity coincide and $H(a)=ae_0$. The derivative $H'(v)=(z-v)(e_0-v)$ is positive below $e_0$ and negative above it, so $H$ first rises and then falls on $[a,1]$. Since $H(a)=ae_0>0$ and $H(1)=0$, this gives $H\ge0$ on $[a,1]$ (and $e_0<1$). Differentiating the formula for $h$ and substituting the second identity yields $kh'(v)=2h(v)+h(k)-1$. Thus $p(v,k)-v-kh(v)$ has zero derivative and vanishes at $v=k=z/2$. In particular $p(1,a)=1$. Since $\phi$ is weakly increasing and constant below $a$, $p\le1$, and $p(v,y)\ge p(v,k)=v+kh(v)\ge v$ when $v\ge a$ and $y\le k$. Below $a$, $p(v,y)=p(a,y)\ge a$. Also $h(v)\le(1-v)/k\le1$. In both cases the two offers add up to $B$ on every approved profile.

\emph{Identical row totals.}\label{a:pg:pair-check} Write $X(v)=\min(1,(z-v)_+)$ and $b(y)=\min(1,(z-y)_+)$. We claim
\[
 \int_0^{X(v)}p(v,y)\,dy=\int_0^{X(v)}b(y)\,dy.
\]
For $z>1$, the row at $v=1$ has length $a$, and both integrals equal $a$ since $p(1,y)=b(y)=1$ there. On $a<v<1$ the derivative of the left side is $kh(v)-p(v,k)=-v$ and that of the right side is $-b(k)=-v$. Below $a$ both integrals are constant. For $z\le1$ the identity follows directly from the linear formula. Empty rows require no offers.

\emph{All deviations.} In each nonempty row both $b$ and $p(v,\cdot)$ are weakly decreasing. The difference $b-p$ starts nonnegative and can change sign only once: where $b=1$ it is nonnegative because $p\le1$, and where $b=z-y$ its derivative is nonpositive, since the slope of $p$ is at least $-1$; for $z\le1$ check $p(v,0)\le z$ directly. Equal row totals then imply $\int_0^r p(v,y)\,dy\le\int_0^r b(y)\,dy$ for every $r\le X(v)$. Subtract $ur$ and maximize over $r$. For any true type $u$, the largest expected payoff from claiming $v$, multiplied by the length $\min(1,T-u)$ of the true conditional section, is bounded by
\[
 \int_0^{\min\{X(v),T-u\}}[p(v,y)-u]_+\,dy
 \ \le\ \int_0^{X(v)}[b(y)-u]_+\,dy
 \ \le\ \int_0^{X(u)}[b(y)-u]\,dy .
\]
The last integral equals the truthful payoff numerator, by row equality and coverage. The first bound enlarges a possibly clipped section \emph{after} granting the deviator the right to veto. It remains valid on both sides of $u=T-X(v)$ and at the boundary itself. Mixing reports cannot improve the bound. This proves Bayesian truth and hence, by Theorem~\ref{a:thm7.2}, the stated optimum.
\end{proof}

\paragraph{The two-voter example:} At $s=0.65$, $t=0.8$ and $g=1.5$, the cutoff solves $5z^3-21z^2+24z-7=0$ on $[1,1.3]$; it is $1.240701519262$ to twelve decimal places. The conditional probability of passage is $0.942692594138$. The expected gain is $2.073923707103$ out of $2.173068432671$, so $\rho_2=0.954375700242$. The critical payments would spend two at zero claims; this contract spends $1.6$ whenever the reform passes.

\paragraph{Which payments change?} At claims $(0,0)$ each critical offer is one. At $(0.6,0.6)$ the critical offer falls to $z-0.6\approx0.6407$ each. Both profiles qualify for the project. By symmetry each voter receives $0.8$ at both profiles under the new formula. The reduction of the first bill and the increase of the second show how holding the total fixed can leave each claim's mean payment intact.

With the false claim $v=0.5$, the row ends at $y=z-0.5$, but a true type above $1.8-z$ faces a strictly smaller section. Using the same conditional law for the false and the true type would miss this change.

\subsection*{The role of the budget at finite population sizes}\label{a:pg:comparison}

At a budget of $0.8$ per voter, equal fixed prices retain $2004/2461$, or $81.43\%$, of the gains. This is optimal under ex post truth by Theorem~\ref{a:thm10.7}. Under Bayesian truth the two budgets give the same, higher curve (Figure~\ref{a:fig4}). The third curve of the figure requires in addition resistance to a binding agreement of both voters, as in Theorem~\ref{a:thm10.3}.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\linewidth]{financing_frontier.pdf}
\caption{Two voters, $s=0.65$, $g=1.5$: share of the first-best gains retained, against the budget $t$ per voter. Upper curve: the optimal rule of Theorem~\ref{a:thm7.2}, the same under the hard and the average budget ($95.44\%$ at $t=0.8$). Lower curve: equal fixed offers, which pay $t$ to each voter on approval; their gain before conditioning is $3t^2V_2(T/t)-t^3M_2(T/t)$. Step: resistance to a binding agreement of both voters (Theorem~\ref{a:thm10.3}), which retains nothing below the threshold $1873/2265\approx0.82693$ per voter and everything from it on; at that budget the optimal rule also reaches full adoption. The horizontal range uses the endpoint limits.}\label{a:fig4}
\end{figure}

\subsection*{Keeping the fiscal margin per voter fixed}

Fix $s=0.65$, $t=0.8$ and $g=1.5$. Every possible state leaves at least $0.15$ per voter unused after the losses themselves are reimbursed. Table~\ref{a:tab7.1} gives the optimal share of Theorem~\ref{a:thm7.2} and the total budget needed for full adoption, $2\mu_n(T)$, divided by the number of voters.

\begin{table}[ht]
\centering
\caption{Optimal share of gains under either budget, and the budget per voter needed for full adoption; $s=0.65$, $t=0.8$, $g=1.5$.}\label{a:tab7.1}
\begin{tabular}{rrr}
\toprule
Voters & Optimal share of gains & Full budget per voter\\
\midrule
2&95.43757\%&0.826932\\
4&71.76247\%&0.918291\\
8&46.18015\%&0.970063\\
16&22.96932\%&0.993432\\
32&6.94721\%&0.999506\\
64&0.77367\%&0.999996\\
128&0.01194\%&1.000000\\
\bottomrule
\end{tabular}
\end{table}

The full budget per voter is strictly below one in every row; in the last it rounds to one. The cutoff is the root of a polynomial equation; enclosing it between rational numbers and evaluating the formula of Theorem~\ref{a:thm7.2} in exact rational arithmetic bounds each share to within $10^{-15}$.

\subsection*{How fast the retained share falls}\label{a:pg:prefactor}

Under the conditioned uniform law, Theorem~\ref{a:thm5.2} gives the same exponential rate under both budgets. That still allows ratios that grow as a power of $n$. Theorem~\ref{a:thm7.2} gives equality for each $n$ and yields a sharper estimate of the common share.

Put $u=t/2$ and $Z(\beta)=\int_0^1 e^{-\beta v}\,dv$, and choose $\beta>0$ so that the density $e^{-\beta v}/Z(\beta)$ on $[0,1]$ has mean $u$. This is possible because the mean decreases strictly from $1/2$ to zero as $\beta$ rises, its derivative being minus the variance. Let $\sigma^2$ be the variance of this density, and let $I=-\beta u-\log Z(\beta)>0$.

\begin{corollary}[The leading factor of the retained share]\label{a:cor7.5}
With fixed $1/2<s<t<1<g$, the cutoff $z_n$ and the retained share $\rho_n$ of Theorem~\ref{a:thm7.2} satisfy
\[
 z_n=nu+1/\beta+o(1),\qquad
 \rho_n\sim \frac{g-u}{g-1/2}\,
 \frac{\exp(1)}{\beta\sigma\sqrt{2\pi n}}\,e^{-nI}.
\]
\end{corollary}

\begin{proof}
Denote by $p_n$ the density of $S-nu$ under the tilted law, in which each cost has the density $e^{-\beta v}/Z(\beta)$. Then $\sqrt n\,p_n(x)$ is uniformly bounded for $n\ge2$ and tends to $1/(\sigma\sqrt{2\pi})$ at fixed $x$. To see this, let $\psi$ be the centered characteristic function of one tilted draw. Near zero it equals $1-\sigma^2 h^2/2+O(|h|^3)$, and hence $|\psi(h)|\le e^{-c h^2}$ there for some $c>0$. Away from zero its modulus is strictly below one, and direct integration gives $O(1/|h|)$ at infinity. In Fourier inversion the integral outside a fixed neighborhood of zero is bounded by $\|\psi\|_2^2 q^{n-2}$ with $q<1$. Inside, substitute $h=w/\sqrt n$ and use Gaussian domination. This proves both statements.

The unconditioned density of $S$ at $nu+x$ equals $e^{-nI+\beta x}p_n(x)$. For fixed $a$, integrate up to $a$ using the uniform bound and dominated convergence, once with weight one and once with weight $x$. This gives
\[
 V_n(nu+a)\sim\frac{e^{-nI+\beta a}}{\beta\sigma\sqrt{2\pi n}},
 \qquad \mu_n(nu+a)-nu\longrightarrow a-1/\beta .
\]
The physical support ceiling lies above these cutoffs for large $n$, so the budget binds and $\mu_n(z_n)=nu$. Bracket this root by $a=1/\beta\pm\eta$, then let $\eta$ decrease to zero. Since $V_n(T)\to1$ and $\mu_n(T)/n\to1/2$, the formula of Theorem~\ref{a:thm7.2} gives the claimed factor.
\end{proof}

\paragraph{The scale of the difference.} For $s=0.65$, $t=0.8$ and $g=1.5$, solve $1/\beta-1/(e^\beta-1)=0.4$. This gives $\beta\approx1.22993$ and $\sigma\approx0.27819$. The two asymptotic predictions, with coefficients rounded, are
\[
 \begin{aligned}
 \text{Bayesian truth:}\quad &3.4864\,n^{-1/2}\exp(-0.06074n),\\
 \text{ex post truth:}\quad &1.1\,\exp(-0.22314n).
 \end{aligned}
\]
The second line follows from Corollary~\ref{a:cor4.9}. The Bayesian approximation gives about $0.01295\%$ at $n=128$, against the exact $0.01194\%$ of Table~\ref{a:tab7.1}. Both incentive requirements lead to vanishing shares, even though the fiscal margin above the largest possible aggregate loss grows as $0.15n$.

\subsection*{What the financing proof requires}\label{a:pg:a8verdict}

\paragraph{Different cost ranges.} The construction also covers independent uniform costs on different intervals $[\ell_i,\ell_i+w_i]$, with $\ell_i\ge0$ and $w_i>0$, conditioned on a ceiling for the total. Subtract the known minima from claims, payments, total ceiling, benefit and budget as appropriate, and write $S'$ for the residual sum. The threshold for a target residual cutoff $z$ costs exactly
\[
 \sum_i\ell_i+2\E[S'\mid S'\le z].
\]
Use only cutoffs within the support ceiling. For claims with no possible opponents, cancel outside the support. The shifted result requires nonnegative residual funding for any positive adoption. The same welfare argument assumes positive gains throughout.

For the proof, start the recursion with the relevant width: replace $1$ in $d$ by the first voter's width. The remaining cumulative volume is a convolution of uniform densities of the actual widths. The moving integration interval in the log-concavity argument now has the width of the added coordinate. All slope bounds and the common-mass argument still apply. The first payment is at most the first width. In the original units every shifted offer also pays its minimum loss. This proves the formula. The method uses a constant conditional density in each allowed section.

\paragraph{Numerical checks on the construction.} The two-voter formula of Theorem~\ref{a:thm7.4} is an independent calculation: its identities are polynomial and were checked symbolically, and the two-voter share is enclosed by exact rational brackets. For three voters, a discretized version of the whole construction of Lemma~\ref{a:lem7.3} (the two averaging equations, the first payment and the averaging kernel, with the two-voter payments as the inductive step) was run at several cutoffs, and the bounds of the iteration, coverage, the exact bill, the convex-order inequality~\eqref{a:eq31} and interim truth were checked up to the discretization error. These floating-point checks exercise the algebra; they are separate from the continuous proof.

\paragraph{Which distributions permit the same financing?} The uniform model has two useful properties. First, the sum of the costs determines the expected bill through the factor two. Second, the truncated distribution of the other voters' costs moves slowly enough with a claim to preserve the payment bounds. The two properties play different roles. Power distributions replace the factor two by voter-specific weights (Theorem~\ref{a:thm7.6}). A suitable ordering of these weights lets us control the movement of both conditional means. In contrast, even smooth distributions with strictly increasing virtual costs can force the treasury to spend more on particular offers than the average calculation allows (Proposition~\ref{a:prop7.9}).

\paragraph{Rates and levels:} The distinction matters at finite population sizes. Theorem~\ref{a:thm5.3} equates the rates for regular groups. Equality of rates alone places no comparable restriction on the difference between the levels of welfare in a small electorate.

\subsection*{What replaces twice the average loss?}\label{a:pg:powers}

Keep individual Bayesian truth, unverified public offers and voluntary vetoes. Before conditioning on $S=\sum_i c_i\le T$, draw costs independently with $F_i(v)=(v/w_i)^{p_i}$ on $[0,w_i]$, $w_i,p_i>0$. Write $\Pr_0$ and $\E_0$ for probability and expectation before conditioning. Take $T>0$ and $G>T$ (the proof does not use $T<K$). At type $v$ use the product density of the opponents restricted to $S_{-i}\le T-v$, with the usual normalization. Cancel unsupported reports. Test every own type with a positive conditional section. Approval at equality is sincere.

\begin{theorem}[Power distributions]\label{a:thm7.6}
Put $\lambda_i=1+1/p_i$ and $H=\sum_i\lambda_i c_i$.
\begin{itemize}
\item[(i)] For each $0<z\le T$, the minimum hard cap that implements approval exactly on $\{S\le z\}$ is
\[
 B(z)=\E_0[H\mid S\le z],
\]
and every approved offer can cost exactly this amount.
\item[(ii)] More generally, let $Y_i=a_i c_i$ with $a_i>0$. If both $a_i$ and $\lambda_i/a_i$ are weakly decreasing in the same ordering of the voters, the minimum hard cap that implements approval exactly on a region $D=\{\sum_iY_i\le z\}\subseteq\{S\le T\}$ is $\E_0[H\mid D]$, and every approved offer can cost exactly this amount.
\item[(iii)] With a common exponent $p$, let $z$ be the largest number in $(0,T]$ with $(1+1/p)\E_0[S\mid S\le z]\le K$. The optimum under either cap is
\[
 \rho=\frac{\E_0[(G-S)\one\{S\le z\}]}{\E_0[(G-S)\one\{S\le T\}]} .
\]
\end{itemize}
\end{theorem}

Part (i) is the case $a_i=1$ of part (ii), with the voters ordered by decreasing $\lambda_i$. Weights $a_i=1+\beta\lambda_i$ with $\beta\ge0$ also satisfy the ordering. Since $F_i(v)/f_i(v)=v/p_i$, the term $\lambda_ic_i$ is the virtual cost of voter $i$ as in Myerson (1981), and $H$ is the sum of the virtual costs; for uniform costs $p_i=1$ and $H=2S$.

\paragraph{Example.} With two independent power draws of common exponent $p$ and unit widths, any cutoff $z\le1$ satisfies $\Pr_0(S\le v\mid S\le z)=(v/z)^{2p}$ for $0\le v\le z$, by scaling. Thus the bill is $2(p+1)z/(2p+1)$. At $p=2$ the minimum cap is $6z/5$. At $p=1/2$ it is $3z/2$, even though the support is unchanged.

\begin{proof}
\emph{Upper bound on welfare.} Let $U_i(v)$ and $X_i(v)$ be the truthful rent and adoption probability integrated over the opponents with their unnormalized product weights, extended by zero for empty sections. Imitating a higher claim $v+h$ gives
\[
 U_i(v)\ge U_i(v+h)+hX_i(v+h).
\]
Multiply by $F_i(v)$ and integrate from $0$ to $w_i-h$. After shifting variables and discarding the nonpositive upper boundary term, the left difference divided by $h$ is bounded above by $\int U_i(v)[F_i(v)-F_i(v-h)]/h\,dv$, where $F_i$ is extended by zero below zero. The quotient tends to $f_i$ almost everywhere and is at most $\max(1,1/p_i)f_i$, by convexity for $p_i\ge1$ and by $(1-u)^{p_i}\ge1-u$ on $[0,1]$ otherwise. Even an average cap makes $U_if_i$ integrable, so dominated convergence applies. Hence $\int U_if_i\ge\int X_iF_i$. Since $F_i/f_i=v/p_i$, the cap implies $\E[(H-K)x]\le0$.

This proves necessity in (i) and (ii). A financed region $D$ that maximizes $(G-S-\beta(H-K))x$ pointwise with $\beta\E[(H-K)x]=0$ is optimal. For a common $p$ and a binding cutoff below $T$, take $\beta=(G-z)/((1+1/p)z-K)>0$; full passage needs no multiplier. This gives (iii), once the cutoff is financed. With unequal exponents the same argument works when $z=G+\beta K$, $a_i=1+\beta\lambda_i$, the budget binds and $D$ lies inside the support. It remains to finance the regions of (ii).

\emph{Financing the cutoff with different densities.}\label{a:pg:powerproof} We prove the financing claim of (ii) by induction on the number of voters, with the averaging method of the proof of Lemma~\ref{a:lem7.3}. In each own section preserve the mean of the critical offer $h_i=\min(w_i,(z-\sum_{j\ne i}Y_j)/a_i)$ and weakly reduce the integral of every continuous convex function of it. Use the opponents' product weights throughout. A false claim's payoff is bounded by enlarging its section to all of $D$ at that claim and applying this property to $(p-v)_+$. The resulting positive terms fit the true section, since $h_i>v$ implies feasibility there. Equal means give the truthful rent. This covers selective refusal after a lie.

\emph{Two conditional laws.} One voter receives its critical offer. For the induction let $y=Y_1$ and $r=\sum_{j>1}Y_j$, and write
\[
 d(r)=\min(w_1,(z-r)/a_1),\qquad
 b(y)=\E_0\Big[\sum_{j>1}(\lambda_j/a_j)Y_j\ \Big|\ r\le z-y\Big].
\]
Use point masses at zero for zero ceilings. Under $D$, $\E[d+b]=B$, since $\E_0[\lambda_1 c_1\mid c_1\le d]=d$. Let $\mathcal A$ average over $r$ given $y$ and $\mathcal C$ over $y$ given $r$. The latter draw is $a_1d(r)U^{1/p_1}$ for a uniform $U$.

\emph{Slope bounds.} Each CDF $V$ of a subsum is log concave. Write $Y_j=a_jw_je^{t_j/p_j}$, so that $t_j\le0$ has density $e^{t_j}$. The sublevel constraint on their sum is convex in $(t,s)$ for ceiling $s$. Apply Pr\'ekopa's marginal theorem (Saumard and Wellner 2014, Theorem~3.3) to the exponential density restricted to this convex set; one can first restrict $s$ to a bounded interval to normalize the integral. These coordinates are needed because a power density with $p_j<1$ is not log concave, while the CDFs of the subsums still are. Hence $\mu(s)=\E_0[r\mid r\le s]$ is increasing and 1-Lipschitz by the quantile argument in the proof of Lemma~\ref{a:lem7.3}. Each coordinate also rises stochastically with the ceiling: its density is proportional to $f_{Y_j}(q)V_{-j}(s-q)$, where $V_{-j}$ is the CDF of the subsum without that coordinate. For a larger ceiling the density ratio increases with $q$ by log concavity, and any added support is on the right. For one coordinate this is immediate. Thus for increasing $y$ and $M=-\Delta\mu(z-y)$,
\[
 M/a_1\le-\Delta b\le(\lambda_1/a_1)M .
\]

\emph{Iteration.} From $w=0$ iterate $u=\mathcal A(d+w)$, $w=\mathcal C(b+u-B)$, normalizing $w(0)=0$. If $0\le\Delta w\le-\Delta d$, then $d+w$ decreases with Lipschitz constant $1/a_1$, so $0\le\Delta u\le M/a_1\le-\Delta b$. Thus $b+u$ decreases with Lipschitz constant $\lambda_1/a_1$. The common-$U$ coupling restores the bound on $w$. Since $y\le z/2$ with probability at least $2^{-p_1}$ at every $r$, the two-step kernel $\mathcal C\mathcal A$ contains the same subprobability of mass $2^{-p_1}\Pr_0(r\le z/2)>0$ in every row. This contracts oscillations. Integrating both equations at the limit removes the normalization constant, as in the proof of Lemma~\ref{a:lem7.3}.

Pay $P=u-w$ to the first voter. Its conditional mean at fixed $y$ is that of $d$. At fixed $r$ the mean of $b+P-B$ is zero. Both $P$ and $d-P$ decrease in $r$, and both $B-P$ and $b+P-B$ decrease in $y$. The endpoint, covariance and averaging steps of the proof of Lemma~\ref{a:lem7.3} apply with $\nu$ the law of $a_1dU^{1/p_1}$. The kernel preserves this law and averages the inductive offers to the total $B-P$. This proves the section inequalities, coverage and the exact bill.
\end{proof}

\subsection*{When both boundaries shape the vote}\label{a:pg:twoceil}

With unequal exponents, two electorates facing the same total loss can have different expected costs of inducing truth. The preferred policy may then meet both the physical support boundary and the boundary set by incentives. The single score argument of Theorem~\ref{a:thm7.6} needs a new step.

\begin{theorem}[Intersecting cutoffs]\label{a:thm7.7}
In the setting of Theorem~\ref{a:thm7.6}, order the voters so that $p_1\le\cdots\le p_n$, and assume either $p_2\ge1$ or $p_2=\cdots=p_n$; this includes all pairs. For $\beta>0$ and $L>0$, every region
\[
 D=\{S\le T,\ S+\beta H\le L\}
\]
costs exactly $\E_0[H\mid D]$ per approved offer at the minimum hard cap. Consequently the optimal welfare is the same under the two caps even when both boundaries bind.
\end{theorem}

The hypothesis on the exponents is a sufficient condition of the proof: it enters only through log concavity of the remaining densities, in the step that proves~\eqref{a:eq33} below.

\paragraph{Finding the optimum.} If $\E[H]\le K$, adopt everywhere on the support. Otherwise take $L=G+\beta K$. As $\beta$ rises continuously from zero to infinity, $\E[(H-K)\one_D]$ decreases continuously from a positive number to $\E[\min(H-K,0)]<0$. Indeed all states with $H\le K$ remain, and each state with $H>K$ can only leave. Boundary hyperplanes have zero mass. Any root gives the optimal $D$ by the upper bound in the proof of Theorem~\ref{a:thm7.6}. The retained share is $\E[(G-S)\one_D]/\E[G-S]$.

\paragraph{Exact illustration.} Take two unit widths, $p_1=1$, $p_2=2$, $T=5/4$, $\beta=2$ and $L=11/2$. The boundaries cross at $(1/2,3/4)$. For $x=c_1$ integrate the density $2c_2$ up to $\min(1,5/4-x,11/8-5x/4)$; the breakpoints are $1/4$ and $1/2$. This gives $\Pr_0(D)=71/128$ and $\E_0[H\one_D]=3407/4096$. Hence at
\[
 K=3407/2272,\qquad G=L-2K=2841/1136,
\]
the optimal share is $(57/64)/(50207/54528)=48564/50207$, about $96.73\%$.

\begin{proof}[Proof of Theorem~\ref{a:thm7.7}]
\emph{The key inequality.} Keep the ordering $\lambda_1\ge\cdots\ge\lambda_n$. Write $v=c_1$ and $a=1+\beta\lambda_1$, and set
\[
 A=\sum_{j>1}c_j,\qquad R=\sum_{j>1}\lambda_j c_j,\qquad \tilde B=(A+\beta R)/a,
 \qquad r=\max(A-T,\tilde B-L/a).
\]
Given $v$, the remaining costs must satisfy $r\le-v$. Given the remaining costs, $v$ is a power draw up to $d(r)=\min(w_1,-r)$ on the accepted region. Write $\mu(s)=\E_0[r\mid r\le s]$ and $b(s)=\E_0[R\mid r\le s]$. The CDF of $r$ is log concave by Pr\'ekopa's theorem, since in the exponential coordinates of the proof of Theorem~\ref{a:thm7.6} $r$ is a maximum of convex functions. Thus $0\le\Delta\mu\le\Delta s$ for increasing ceilings. We will prove
\begin{equation}\label{a:eq33}
 \Delta\mu\le\Delta b\le\lambda_1\Delta\mu .
\end{equation}

This is enough for the induction in the proof of Theorem~\ref{a:thm7.6}. Use $y=v$, the remaining bill $b(-v)$, and the new $r$ and $d$. For increasing $v$, the change in $u$ lies between zero and the decrease of $\mu(-v)$, since $d+w$ is weakly decreasing and 1-Lipschitz. By~\eqref{a:eq33} the sum $b(-v)+u(v)$ decreases with Lipschitz constant $\lambda_1$. The conditional mean $d/\lambda_1$ of $v$ restores the bound on $w$. For $m=\min(T,L/a)$ the common mass is at least $2^{-p_1}\Pr_0(r\le-m/2)>0$. The other voters face exactly the same two constraints, with ceilings $T-v$ and $L-av$, so the induction applies down to one voter. A zero ceiling leaves only zero losses and zero payments. The section argument uses the minimum of the two critical prices and the own upper bound.

\emph{A density fact.}\label{a:pg:twoproof} Call a nonnegative function $f$ totally positive of order two if
\[
 f(x,t)f(x',t')\ge f(x,t')f(x',t)\qquad (x\le x',\ t\le t').
\]
For positive densities this says that the likelihood ratio for a higher second coordinate increases in the first; normalization then gives stochastic ordering. The property is preserved by the composition $\int f(x,u)g(u,t)\,du$ of two such kernels: expand its determinant and pair $(u,u')$ with $(u',u)$ to obtain the integral of the product of the two determinants over $u<u'$. This includes integration up to $t$, using $g(u,t)=\one\{u\le t\}$. Another useful operation is replacing $t$ by $t-cx$ for $c\ge0$, provided $f$ is log concave in $t$: for fixed $h>0$ the ratio $f(x,t+h)/f(x,t)$ rises with $x$ and falls with $t$, which proves the claim for positive functions.

\emph{Linear sums.} Add small independent Gaussian noises to the log-concave inputs. For two nonproportional linear sums $X,Y$ of these variables, with strictly positive coefficients in $X$ and nonnegative ones in $Y$, the joint density is log concave and totally positive of order two. The densities are then positive, and log concavity follows by marginalization. Subtract $cX$ from $Y$, where $c$ is the smallest coefficient ratio of $Y$ to $X$. Writing $X=X'+Z$, the terms with that ratio contribute $Z$, independently of $(X',Y-cX)$. If $Y-cX=kX'$, the density of $(X,Y-cX)$ is $f_{X'}(t/k)f_Z(x-t/k)/k$, with $k>0$. Otherwise use induction on the number of ratios for $(X',Y-cX)$ and integrate against $f_Z(x-u)$; this kernel has the determinant property by log concavity. In both cases the shift above restores $Y$.

\emph{Two monotone quantities.} Let $D_0=A-\tilde B$, $J=R-A$ and $e=T-L/a$. Both sums have nonnegative coefficients. If all remaining $\lambda_j$ coincide, $r$ increases strictly with $A$, and the two sums increase weakly with $A$. Otherwise $p_j\ge1$ for each remaining cost, so the preceding log-concavity argument applies; use the positive densities just obtained. The density of $D_0$ at $d$, restricted by $r\le s$, integrates the joint density with $\tilde B$ up to $s+L/a$ for $d\le e$, and with $A$ up to $s+T$ for $d\ge e$. Both pieces have the determinant property in $(d,s)$ and agree at $e$, so their ratios join. For $J$ use
\[
 r=J/(\lambda_1-1)+q(D_0),\qquad
 q(d)=ad/[\beta(\lambda_1-1)]-T+(e-d)_+ .
\]
Here $q$ is increasing and convex. Integrate the density of $(J,D_0)$ in its second argument up to $q^{-1}(t)$. The result has the determinant property and is log concave in $t$ by marginalization over $q(d)\le t$. Substitute $t=s-J/(\lambda_1-1)$ by the shift rule. Thus $D_0$ and $J$ each rise stochastically as $s$ rises. Let the noises vanish; the conditional laws converge at every ceiling of positive mass, since $r$ has no atoms. Finally
\[
 R=r+T+J-(e-D_0)_+
   =\lambda_1(r+L/a)-\lambda_1(D_0-e)_+-D_0/\beta .
\]
The first expression gives the lower bound in~\eqref{a:eq33} and the second the upper bound.
\end{proof}

\subsection*{A necessary condition for financing each offer}\label{a:pg:strip}

The equality for power laws can fail for other smooth densities. Let the two voters' costs be independent draws $X,Y$ on $[0,1]$ with CDFs $F_X,F_Y$ and positive continuous densities $f_X,f_Y$. Condition on $A=\{X+Y\le T\}$, with $1<T<K<2$ and $G>2$. Keep unverified interim truth, sincere approval at equality and payments only on adoption. All integrals over $A$ use $dF_X(x)\,dF_Y(y)$, without division by $\pi_A=\Pr_0(A)$. Set $a=T-1$. The strip $\Sigma=\{x\le a\}$ is feasible for every second cost, including one.

\begin{lemma}[Strip inequality]\label{a:lem7.8}
Write $q$ for the adoption probability. Every rule of this class under the hard cap $K$ satisfies
\[
 \int_A C q\le 0,\qquad
 C=\phi_Y(y)-K+
 \begin{cases}
 K-1, & x\le a,\\
 \phi_{X,a}(x), & x>a,
 \end{cases}
\]
where $\phi_Y(y)=y+F_Y(y)/f_Y(y)$ and $\phi_{X,a}(x)=x+(F_X(x)-F_X(a))/f_X(x)$.
\end{lemma}

\begin{proof}
\emph{Rents at the top.} Let $m_i$ denote expected payments, counting rejection as zero, as in Theorem~\ref{a:thm7.1} with the new conditional laws. Define
\[
 e=\sup_{r\in[0,1]}\int_0^a [m_2(x,r)-q(x,r)]_+\,dF_X(x).
\]
Write $U_i(v)$ and $Q_i(v)$ for rent and passage, integrated with the other voter's unnormalized law on the true section. Every type $v$ of the second voter can imitate $r$ and reject unprofitable offers. Since $v\le1$, its gain on the strip alone is at least the expression defining $e$ for that $r$. Thus $U_2(v)\ge e$. This is where the option to refuse after a false report matters.

\emph{Integrating incentives.} For voter $i$ with CDF $F_i$, suppose $U_i\ge b$ on $[c,1]$. Imitating a higher claim gives $U_i(v)\ge U_i(v+u)+uQ_i(v+u)$ for $u>0$ and $c\le v\le 1-u$, since the higher report has a smaller section. Subtract $b$ from both utilities, multiply by $F_i(v)-F_i(c)$, integrate and divide by $u$. After shifting the second term, the upper boundary contributes a nonpositive correction because $U_i-b\ge0$. The remaining weight on $U_i-b$ is the backward difference quotient of $(F_i-F_i(c))_+$. Bounded convergence as $u$ decreases to zero gives
\[
 \int_c^1 (U_i-b)\,dF_i\ge \int_c^1(F_i(v)-F_i(c))Q_i(v)\,dv .
\]
This argument also works with almost-sure interim incentives against all claims.

Apply $(c,b)=(0,e)$ to $Y$ and $(a,0)$ to $X$. Thus $\int_A m_2\ge\int_A\phi_Y q+e$ and $\int_{A\setminus\Sigma}m_1\ge\int_{A\setminus\Sigma}\phi_{X,a} q$. The unused budget $\ell=Kq-m_1-m_2$ is nonnegative at each profile. On $\Sigma$, $m_1+\ell\ge(K-1)q-[m_2-q]_+$, and integrating costs at most $e$ in the last term. Adding the three inequalities proves the lemma.
\end{proof}

\subsection*{An analytic example with regular costs}\label{a:pg:strict}

\begin{proposition}[A strict gap with regular costs]\label{a:prop7.9}
In the model of Lemma~\ref{a:lem7.8} let $T=1.1$, $K=1.223$, $G=3$ and
\[
 F_X(x)=\frac{23x}{3+20x},\qquad F_Y(y)=\frac{y}{21-20y}.
\]
The average cap permits full adoption. Under the hard cap every truthful rule retains less than $99.9\%$ of the first-best gains; the bound is uniform, so it also bounds the supremum. Full adoption requires a hard cap above $1.259$.
\end{proposition}

Both densities are analytic and strictly positive on $[0,1]$. The virtual costs $2x+20x^2/3$ and $2y-20y^2/21$ increase strictly. The mean before conditioning is below $T$. These marginals meet the regularity conditions of Theorem~\ref{a:thm5.3}, which compares limiting rates. The CDF $F_X$ is log concave but $F_Y$ is not, so the last part of Proposition~\ref{a:prop7.10} below does not apply.

\begin{proof}
\emph{Average budget.} Pay each voter $p(u)=\min(1,T-u)$ on approval, where $u$ is the rival's claim, and cancel outside $A$. These critical prices implement full adoption even with ex post truth: each voter's price is fixed by the rival, and the voter can accept exactly when its loss fits. Write $B$ for the conditional expected bill and $J=\E_0 p(Y)$. Then
\[
 \pi_A=\int F_Y(p(x))\,dF_X(x),\qquad
 \pi_AB=\int p(x)F_Y(p(x))\,dF_X(x)+\int p(y)F_X(p(y))\,dF_Y(y).
\]

\emph{Hard budget.} Integrating $\phi_{X,a}$ from $a$ to $p(y)$ against $dF_X$ gives $p(y)(F_X(p(y))-F_X(a))$, by differentiation of $x(F_X(x)-F_X(a))$. The corresponding calculation for $Y$ starts at zero. Thus the left side of the strip inequality at full adoption is
\[
 R=\int_A C=\pi_A(B-K)+F_X(a)(K-1-J).
\]
All these integrals are integrals of rational functions. With $a=1/10$ and $F_X(a)=23/50$,
\[
\begin{aligned}
 \E_0(X+Y)&=\tfrac{9}{10}+\tfrac{69}{400}\log\tfrac{23}{3}-\tfrac{21}{400}\log 21\approx1.091525,\\
 \pi_A&=\tfrac{233}{800}+\tfrac{1449}{6400}\log\tfrac{95}{23}\approx0.6123807,\\
 \pi_AB&=\tfrac{2149}{8000}+\tfrac{12489}{64000}\log\tfrac{5}{23}+\tfrac{3381}{12800}\log19\approx0.7485754,\\
 J&=\tfrac{11}{200}+\tfrac{21}{400}\log19\approx0.2095830 .
\end{aligned}
\]
Hence $B\approx1.2224020<K$ and $R\approx0.0058056>0$; numerical quadrature of the same integrals, and of the strip integral $R$ directly, agrees with these values. Raising the budget by $u$ reduces $R$ by $(\pi_A-F_X(a))u$, which proves the lower bound for full adoption: the hard cap must be at least $K+R/(\pi_A-F_X(a))\approx1.2611$. Also $\phi_{X,a}\le 1+(1-F_X(a))\,23/3=5.14$ above $a$ and $\phi_Y\le22/21$, so $C<5$. For any feasible $q$, $5\int_A(1-q)\ge\int_A C(1-q)\ge R$. The lost welfare share is therefore at least $(G-T)R/(5G\pi_A)\approx0.0012>0.001$. The strict gap follows, even though this bound may overstate the hard optimum.
\end{proof}

\subsection*{An equality test for curved boundaries}\label{a:pg:curved}

Which features of a distribution can restore equality? Return to the two-voter model of Lemma~\ref{a:lem7.8}, and assume both virtual costs $\phi_X(x)=x+F_X(x)/f_X(x)$ and $\phi_Y(y)=y+F_Y(y)/f_Y(y)$ are nondecreasing. The average optimum approves on
\[
 E=\{(x,y)\in A:\ G-x-y\ge\beta(\phi_X(x)+\phi_Y(y)-K)\}.
\]
Indeed, the integrated incentive bound in the proof of Lemma~\ref{a:lem7.8} with $c=b=0$ gives $\int_A(\phi_X+\phi_Y-K)q\le0$ under the average cap. Take $\beta=0$ if full adoption satisfies it. Otherwise increase $\beta$ to equality for $q=\one_E$. The integral varies continuously, by strict monotonicity of the defining comparison in each cost, and eventually turns negative by dominated convergence. Pointwise maximization gives the upper bound. Critical prices on $E$ attain it, by the integration identity in the proof of Proposition~\ref{a:prop7.9}.

Write $d(y)$ for the largest $x$ allowed by $E$ and $b(x)$ for the largest $y$, on their respective projections. Both are continuous and nonincreasing. Let $B_E=\E_0[d(Y)+b(X)\mid E]$.

\begin{proposition}[An equality test for curved boundaries]\label{a:prop7.10}
The hard cap achieves the optimum of the average cap if each of the functions
\[
 t\mapsto\E_0[b(X)\mid X\le t],\qquad
 t\mapsto\E_0[d(Y)\mid Y\le t]
\]
is 1-Lipschitz on its projection, with endpoint limits at zero. In particular the test passes for ordinary sum cutoffs if both CDFs are log concave.
\end{proposition}

\begin{proof}
By the integration identity in the proof of Proposition~\ref{a:prop7.9}, $B_E$ is the conditional mean of $\phi_X(X)+\phi_Y(Y)$ on $E$, which is at most $K$ because $\one_E$ satisfies the average cap. So a bill of $B_E$ on every approved profile meets the hard cap.

On $E$ let $\mathcal A_1$ average over $Y$ at fixed $x$ and $\mathcal A_2$ over $X$ at fixed $y$. At a zero endpoint use a point mass at zero. Iterate from $w=0$ as for~\eqref{a:eq32},
\[
 u=\mathcal A_1(d+w),\qquad w_{\rm new}=\mathcal A_2(b+u-B_E),
\]
normalizing the new $w$ by subtracting its value at zero. For any increasing pair of arguments write $\Delta$ for the change. If $0\le\Delta w\le-\Delta d$, then $d+w$ decreases no faster than $d$. Truncating $Y$ at a smaller $b(x)$ increases its expected $d+w$ by at most the increase in expected $d$, hence $0\le\Delta u\le-\Delta b$ by the second test. The first test restores the bound on $w$.

Choose $\varrho>0$ with $[0,\varrho]^2\subset E$. Every transition $\mathcal A_2\mathcal A_1$ draws $X\le\varrho$ with probability at least $F_X(\varrho)$, and on that branch the next law dominates $F_Y$ restricted to $[0,\varrho]$. Thus oscillations contract by the factor $1-F_X(\varrho)F_Y(\varrho)$. The normalized limit solves the equations exactly, since averaging under $E$ removes the residual constant. Pay $P=u-w$ to the first voter and $B_E-P$ to the second. At fixed $x$, both $P$ and $d-P$ decrease in $y$, with mean residual zero. At fixed $y$, the same holds for $B_E-P$ and $b+P-B_E$ in $x$. The endpoint and covariance argument of the proof of Lemma~\ref{a:lem7.3} gives coverage and contraction in convex order for both voters. The positive-part argument after Lemma~\ref{a:lem7.3} proves truth for this lower set as well.

For sum cutoffs $d$ and $b$ are 1-Lipschitz. A log-concave CDF $F$ satisfies $F(v+h)/F(v)\ge F(t+h)/F(t)$ for $0<v\le t$, so coupled quantiles under ceilings $t$ and $t+h$ move by at most $h$. This proves both tests.
\end{proof}

The argument uses the right of either voter to block adoption. Under a quota a losing voter can be outvoted. That changes both the cost of winning consent and the value of a deviation.

\section{Quota votes and costly evidence}\label{a:sec8}

\subsection*{When a losing voter can be outvoted}

Consider $q$ of $n$ private voters, $1\le q<n$, no public chamber, common losses $\ell$, $h=\ell+d$, and no tests. Write $m=n-q$. Assume $g_k=G-n\ell-kd>0$.

\begin{lemma*}[The independent prior is worst for quota votes]\phantomsection\label{lem:quotaprior}
In the quota model without checks, with $g_k>0$ for all $k$ and any budget, the smallest value over priors $P$ in~\eqref{a:eq4} of $\max_{x\in X}\sum_SP_Sg_Sx_S/\sum_SP_Sg_S$ is attained at $P=Q$.
\end{lemma*}

\begin{proof}
Let $Y_i(\theta)=\sum_Ay_{\theta Ai}$. For $i\notin S$, condition~\eqref{a:eq3} with $a=1$ and $[\,\cdot\,]_+\ge\cdot$ gives $Y_i(S)-\ell x_S\ge Y_i(Si)-\ell x_{Si}$ for the low type and $Y_i(Si)-hx_{Si}\ge Y_i(S)-hx_S$ for the high type: with no tests each type can mimic the other and reproduce its ballot. Adding, $d(x_S-x_{Si})\ge 0$. The feasible set is convex and invariant under relabeling and $Q$ is exchangeable, so some $Q$-optimal rule $x^*$ is symmetric, and its layer values $x^*_k$ are nonincreasing. For $P$ in~\eqref{a:eq4} the covariance identity in the completion of the proof of Theorem~\ref{thm:main}, which uses nothing about the layer vector except that it is nonincreasing, shows that the share of $x^*$ at $P$ is at least its share at $Q$.
\end{proof}

This argument extends to voting rules symmetric in private voters with any additional public chamber.

\begin{theorem}[Quota votes without tests]\label{thm:quota}\label{a:thm8.1}
Let $K=q\ell+r$, $0\le r<\min\{\ell,d\}$. Then $x_k=0$ for $k>m$. For $0\le k<m$ set $\alpha_k=(m-k)/(n-k)$ and $\Delta_k=x_{k+1}-\alpha_kx_k$. Define
\[
u_0=v_m=0,\qquad u_{k+1}=h[\Delta_k]_+,\qquad v_k=\max\{d\Delta_k,-\ell\Delta_k\}.
\]
A symmetric adoption rule is feasible iff $0\le x_k\le 1$ and
\begin{equation}\label{a:eq34}
ku_k+(n-k)v_k\le rx_k,\qquad k=0,\dots,m.
\end{equation}
The sharp loss is one minus the maximum of $\sum_k B_kg_kx_k/\sum_k B_kg_k$ subject to these inequalities. This program grows linearly in $n$.
\end{theorem}

\begin{proof}
Fix a symmetric rule with layer probabilities $x_k$. Averaging a mechanism that implements it over all relabelings of the private voters gives another one (the constraints of Theorem~\ref{thm:test} are linear and invariant under relabeling, and $x$ is unchanged), so masses and transfers may be taken symmetric.

\emph{Labels.} If $|S|=k>m$, every winning set contains a high voter, so a label with positive mass would need $K\ge(q-1)\ell+h=q\ell+d$, impossible since $r<d$; hence $x_k=0$. If $k\le m$, a label with $q+1$ or more members costs at least $(q+1)\ell>K$ (as $r<\ell$) and a label with a high member costs at least $q\ell+d>K$. So every label with positive mass consists of exactly $q$ low voters, and each of its members is decisive.

\emph{Notation.} At layer $k\le m$ each low voter lies in labels of total mass $qx_k/(n-k)$ and outside labels of mass $\alpha_kx_k$. Let $U_k$ be the transfer moment $\sum_Ay_{SAi}$ of a high voter and $q\ell x_k/(n-k)+V_k$ that of a low voter. By~\eqref{a:eq2}, $U_k\ge 0$, $V_k\ge 0$ and $kU_k+(n-k)V_k\le rx_k$.

\emph{Necessity.} A low voter at $S$ with $|S|=k<m$ who reports high reaches $Si$, where it is in no label, so~\eqref{a:eq3} reads $q\ell x_k/(n-k)+V_k-\ell x_k\ge U_{k+1}-\ell x_{k+1}$, that is $V_k-\ell\alpha_kx_k\ge U_{k+1}-\ell x_{k+1}$. A high voter at $Si$ who reports low reaches $S$, where the right side of~\eqref{a:eq3} is $\sum_{A\ni i}[y_{SAi}-hm_{SA}]_++\sum_{A\not\ni i}(y_{SAi}-hm_{SA})\ge -h\alpha_kx_k$; so $U_{k+1}-hx_{k+1}\ge -h\alpha_kx_k$. With $U_{k+1}\ge 0$ this gives $U_{k+1}\ge h[\Delta_k]_+=u_{k+1}$, and then $V_k\ge u_{k+1}-\ell\Delta_k=\max\{d\Delta_k,-\ell\Delta_k\}=v_k$. Together with $V_m\ge 0=v_m$, $u_0=0$ and the budget inequality this proves~\eqref{a:eq34}.

\emph{Sufficiency.} Let $0\le x_k\le 1$, $x_k=0$ for $k>m$, and~\eqref{a:eq34} hold. At a reported layer $k\le m$ with $x_k>0$, propose with probability $x_k$; choose $q$ reported low voters uniformly; offer each chosen voter $\ell+(n-k)v_k/(qx_k)$, each reported high voter $u_k/x_k$, everyone else zero; cancel otherwise. By~\eqref{a:eq34} the bill is at most $q\ell+r=K$, a chosen voter's extra is at most $r<\min\{\ell,d\}$, and a high voter's offer is at most $r/k<h$. Under truth exactly the $q$ chosen voters vote yes and the proposal passes. A low voter's truthful payoff is $v_k-\ell\alpha_kx_k$; if it reports high it is never chosen and its vote cannot change the outcome, so it gets $u_{k+1}-\ell x_{k+1}=v_k-\ell\alpha_kx_k$ (both sides are zero when $k=m$). A high voter at layer $k+1$ gets $u_{k+1}-hx_{k+1}$; if it reports low it is chosen with probability $q/(n-k)$, is then offered less than $h$ and vetoes, and otherwise bears $h$, so it gets $-h\alpha_kx_k\le u_{k+1}-hx_{k+1}$. For reported layers above $m$ nothing passes. No ballot deviation by a truthful voter helps. Hence $x$ is implementable.

By the \hyperref[lem:quotaprior]{lemma on the worst prior for quota votes} the independent prior is the worst prior in~\eqref{a:eq4}, and symmetric rules are optimal against it, which gives the stated sharp loss.
\end{proof}

\paragraph{Why two report constraints survive.} An omitted low voter may prefer reporting high if that makes rejection more likely. A high voter may prefer to masquerade as a supporter and then veto. Those two incentives put a price on changes in passage probability in either direction. Only paying the reported costs of a minimum coalition misses both effects.

\subsection*{Explicit solutions for narrow budgets}

Let $b_k=\binom{m}{k}/\binom{n}{k}$ for $0\le k\le m$, and put $f_k=x_k/b_k$. Since $b_{k+1}=\alpha_kb_k$, \eqref{a:eq34} becomes
\begin{equation}\label{a:eq35}
kh[f_k-f_{k-1}]_++(m-k)\max\{d(f_{k+1}-f_k),\ell(f_k-f_{k+1})\}\le rf_k,
\end{equation}
omitting boundary terms. Replacing $f_k$ by its running maximum preserves feasibility. At a record, a positive incoming increase only shrinks, and a decline to the next value becomes zero. Below a record the incoming term vanishes and the outgoing increase cannot grow. The right side weakly increases and $b_k$ decreases, preserving the caps. Also~\eqref{a:eq34} implies $x_{k+1}\le(\alpha_k+r/[(n-k)d])x_k\le x_k$. Hence a positive optimum scales to $f_0=1$ and may be taken nondecreasing.

\paragraph{No slack.} If $r=0$, \eqref{a:eq35} forces a constant $f$. The optimum $x_k=b_k$ is achieved by drawing $q$ voters uniformly and proceeding only when all selected voters report low. Give each selected voter $\ell$. For one possible dissenter ($m=1$) and general slack in~\eqref{a:eq34}, $f_1\le\min(1+r/d,h/(h-r))=h/(h-r)$, attained. Hence $x_1=h/[n(h-r)]$.

\paragraph{Two possible dissenters.} For $m=2$ define
\[
A=\min\{1+r/(2d),h/(h-r)\},\qquad T=(1-r/(2h))^{-1},\qquad M=\min\{A,h/(\ell-r+dT)\}.
\]
Equation~\eqref{a:eq35} reduces to $1\le f_1\le A$ and
\[
f_1\le f_2\le\min\{Tf_1,\ (h-(\ell-r)f_1)/d\}.
\]
The minimum with $A$ in $M$ is never active, so $M=h/(\ell-r+dT)$. These inequalities suffice, since they imply decreasing $x$ and $x_0=1$. Maximize $f_2$ for a given $f_1$. The variable objective after removing common positive factors is $2p(1-p)g_1f_1+p^2g_2f_2$. It increases to the intersection, then its slope has the sign of $2(1-p)g_1d-pg_2(\ell-r)$. Choose $f_1=A$ for a nonnegative sign and $M$ otherwise. Thus even with all gains positive there can be a real tradeoff between two affordable layers.

\paragraph{An extra supporter.} Suppose $d>(n-q)\ell$ and $K=n\ell$. Offering $\ell$ to everyone passes precisely for $k\le m$, the fiscal upper bound. With $m=1$ and $d>\ell$, as $K$ approaches $n\ell$ from below, $x_1$ approaches $h/[n(h-\ell)]<1$ and then jumps to one. A single voter can no longer block passage by changing an all-low ballot. For general quota computations, labels of size $q$ and $q+1$ suffice in~\eqref{a:eq2} (for symmetric rules this is Theorem~\ref{a:thm8.2}). Whenever more than $q$ support, retain any $q+1$ to certify that nobody can block unilaterally.

\paragraph{A switch in the optimal vote.}

With $n=4$, $q=2$, $\ell=2$, $d=1$, $K=9/2$ and $G=14$, the two candidates tie at $p=5/8$. At $p=1/2$ the optimal triple $(x_0,x_1,x_2)$ is $(1,3/5,1/5)$. At $p=3/4$ it changes to $(1,11/19,4/19)$. The second rule passes fewer proposals with one high claim and more with two. This is also a counterexample to extending the simultaneous layer maxima of the veto problem to every quota.

\subsection*{Any quota and any compensation budget}

Allow any budget $K$ and any quota $1\le q\le n$, now including unanimity. Keep the two losses $\ell$ and $h=\ell+d$, assume $G>nh$, and keep the voting and reporting requirements of Theorem~\ref{a:thm8.1}: private voters only, no public chamber, no checks, a truthful claim optimal against every profile of the other voters' losses, and sincere approval at equality. The key distinction is whether one supporter can change the outcome. The identities of all the supporters need never be listed.

\paragraph{The test.} Label each winning offer by $\tau=q$ or $\tau=q+1$ certified supporters, omitting sizes above $n$. For each layer $k$ (the number of high claims) and label size $\tau$ use a nonnegative mass $z$, the first moment $J$ of the number of high supporters (its conditional mean is $J/z$ when $z>0$), and the total payment moments $Y^{\mathrm h}$ and $Y^{\mathrm l}$ to high and to low voters respectively; all four depend on $(k,\tau)$. Set
\[
 j_0=\max(0,\tau-n+k),\qquad
 j_1=\min\{k,\tau,\lfloor(K-\tau\ell)/d\rfloor\}.
\]
Omit blocks with $j_0>j_1$. For each remaining block require
\[
 j_0 z\le J\le j_1z,\qquad Y^{\mathrm h}\ge hJ,\qquad Y^{\mathrm l}\ge\ell(\tau z-J),
 \qquad Y^{\mathrm h}+Y^{\mathrm l}\le Kz.
\]
A group that is absent at layer $k$ (the high voters at $k=0$, the low voters at $k=n$) receives zero. Let $x_k=\sum_\tau z\le1$, and let $Y^{\mathrm h}_k,Y^{\mathrm l}_k$ be the sums of the payment moments over the label sizes. For the block $\tau=q$ alone put
\[
 \Omega_k=\bigl[h(qz-J)-Y^{\mathrm l}\bigr]_+ ,
\]
with the variables of that block, or zero if the block is absent. For a linear test, bound $\Omega_k$ below by zero and by the bracketed expression.

\begin{theorem}[Any quota and any compensation budget]\label{a:thm8.2}
In this setting a symmetric adoption rule $(x_0,\dots,x_n)$ is implementable if and only if block variables exist that satisfy the conditions above and, for $k<n$,
\begin{equation}\label{a:eq36}
\begin{aligned}
 \frac{Y^{\mathrm l}_k}{n-k}-\ell x_k&\ge \frac{Y^{\mathrm h}_{k+1}}{k+1}-\ell x_{k+1},\\
 \frac{Y^{\mathrm h}_{k+1}}{k+1}-h x_{k+1}&\ge \frac{Y^{\mathrm l}_k+\Omega_k}{n-k}-h x_k .
\end{aligned}
\end{equation}
The test needs at most nine variables at each $k=0,\dots,n$ (four for each label size and $\Omega_k$), also at budgets that can pay several high-cost supporters.
\end{theorem}

\begin{proof}[Proof of necessity]
Random relabeling of the voters preserves symmetric outcomes. On each adopted draw record all supporters if exactly $q$ agree; otherwise label any $q+1$ agreeing voters. A low type claiming high faces passage on each winning draw. A high type claiming low can block if it is among exactly $q$ supporters. The sum of the values of that option over the low claimants of the $q$ block is at least $\Omega_k$, by summing the positive parts of $h$ less the payments to the selected low voters. This proves~\eqref{a:eq36}. Rejected offers can be removed, since a mimicker who copies the claimed ballot preserves rejection. The argument also permits auxiliary messages.
\end{proof}

\paragraph{Interpretation.} The low type can always receive the high claimant's payment by copying that ballot. The high type can also reject an unfavorable offer when it is pivotal. For a given decisive group, $\Omega_k/(n-k)$ is the lower bound obtained by averaging its payments. The construction below meets this bound, or reduces the gain further by making the vote nonpivotal.

\subsection*{Constructing the offers and the sharp bound}

\begin{proof}[Proof of sufficiency in Theorem~\ref{a:thm8.2}]
For $z>0$ divide $J,Y^{\mathrm h},Y^{\mathrm l}$ by $z$. Mix the two neighboring integers around the mean high count $\bar\jmath=J/z$, with weights that reproduce it. At each integer $j$ choose $j$ high and $\tau-j$ low supporters uniformly from their groups and pay the selected losses. The remaining budget on that draw is $\varrho_j=K-\tau\ell-jd\ge0$.

In a block with $\tau=q+1$, distribute the desired high and low excess totals in proportion to $\varrho_j$. Precisely, if the desired mean excesses are $\epsilon^{\mathrm h}=Y^{\mathrm h}/z-h\bar\jmath$ and $\epsilon^{\mathrm l}=Y^{\mathrm l}/z-\ell(\tau-\bar\jmath)$ and $\bar\varrho=\E\varrho_j>0$, assign $\varrho_j\epsilon^{\mathrm h}/\bar\varrho$ and $\varrho_j\epsilon^{\mathrm l}/\bar\varrho$; since $\epsilon^{\mathrm h}+\epsilon^{\mathrm l}\le\bar\varrho$, this fits on every draw. If $\bar\varrho=0$ no excess is needed. Within each group use equal shares. This implements the required means, and no one can block.

For a block with $\tau=q$ write $\bar\jmath=J/z$ and $\bar Y^{\mathrm l}=Y^{\mathrm l}/z$, using the original moments. If $K<qh$, then $\varrho_j<d(q-j)$ on every possible draw. Prorate both excesses as before, but give the entire low payment to the selected low voters in equal parts. Their payments stay below $h$. The option value, weighted by the block mass, then equals $\Omega_k$.

If $K\ge qh$ and $\bar Y^{\mathrm l}<h(q-\bar\jmath)$, pay each selected low voter $\bar Y^{\mathrm l}/(q-\bar\jmath)\in[\ell,h)$. This fits on each draw, since even $q$ high payments fit. Use the remaining capacities in proportion for extra high payments. If $\bar Y^{\mathrm l}\ge h(q-\bar\jmath)$, pay all selected voters $h$ first and spread the remaining prescribed excesses across their groups on every draw; this includes the case of no selected low voters. All indicated transfers fit, with zero payments to absent groups. Additional supporters can only lower the value of a false report followed by a veto. Claims and ballots now satisfy~\eqref{a:eq36}, which proves the result.
\end{proof}

\paragraph{The least favorable distribution.} Let $S$ list the voters with high losses and allow every prior in the class~\eqref{a:eq4}, that is $(1-p)P_{S\cup\{i\}}\le pP_S$ for $i\notin S$, $0<p<1$. As before, $B_k=\binom nk p^k(1-p)^{n-k}$. The exact worst loss is
\begin{equation}\label{a:eq37}
 1-\max_{x\ \text{feasible in Theorem~\ref{a:thm8.2}}}\ \frac{\sum_k B_k g_k x_k}{\sum_k B_k g_k}.
\end{equation}
Adding the two inequalities of~\eqref{a:eq36} gives $d(x_k-x_{k+1})\ge\Omega_k/(n-k)\ge0$. Thus the independent prior remains least favorable by the covariance argument of the \hyperref[lem:quotaprior]{lemma on the worst prior for quota votes}, which uses only that the layer vector is nonincreasing. The loss is complete for $K<q\ell$ and zero for $K\ge qh$. In between, fixed low offers to $q$ voters cover the all-low state, and the all-high state cannot pass. Both states have positive probability under the matching prior, so the loss lies strictly between zero and one.

\subsection*{Can every affordable vote pass?}

For $q\ell\le K<qh$ write $K=q\ell+\mu d+r$, with $\mu$ an integer and $0\le r<d$. The highest affordable number of high voters is $k^*=n-q+\mu$. The cutoff rule, which passes exactly when $k\le k^*$, would lose only the gains above the fiscal cutoff.

\begin{corollary}[Can every affordable vote pass?]\label{a:cor8.3}
In the setting of Theorem~\ref{a:thm8.2} with $q\ell\le K<qh$, the cutoff rule is attained by fixed low offers if $k^*=0$. If $k^*\ge1$, it is feasible only if $q<n$ and $r\ge\ell$, and, given both conditions, it is feasible exactly when the following interval test accepts. For $1\le k\le k^*$ let $[\underline t,\overline t]$ be the attainable interval for the mean payment to one high voter at layer $k$, inherited from the previous layer; initially $[\underline t,\overline t]=[(q+1)\ell/n,K/n]$. For $1\le k<k^*$ set $\tau=q+1$, $j_0=\max(0,\tau-n+k)$ and $j_1=\min(k,\mu)$. Reject if $j_0>j_1$ or $k\overline t<hj_0$. Otherwise update to
\[
 \underline t'=\frac{\ell\,[\tau-\min\{j_1,k\overline t/h\}]}{n-k},\qquad
 \overline t'=\frac{K-\max\{k\underline t,hj_0\}}{n-k},
\]
and reject if $\underline t'>\overline t'$. At $k^*$, accept exactly when the interval meets $[\mu h/k^*,(\mu h+r)/k^*]$.
\end{corollary}

\begin{proof}
If $k^*=0$, then $q=n$ and $\mu=0$, and the offer of $\ell$ to every voter passes exactly at $k=0$. Let $k^*\ge1$. Two successive layers with certain passage force, by~\eqref{a:eq36}, equality between the payment per low voter at $k$ and the payment per high voter at $k+1$, and they force the veto option $\Omega_k$ to vanish. A branch with $q$ supporters has at least one low supporter, and at least one selected low voter is paid below $h$, since $K<qh$. Thus every layer $k<k^*$ must use $q+1$ supporters, which requires $q<n$. At layer $k^*-1$ these include at least $\mu$ high voters, which costs at least $q\ell+\mu d+\ell$. This proves both conditions.

To check the update, the current high bill $y$ must be in $[k\underline t,k\overline t]$, and for some real $j\in[j_0,j_1]$, the mean number of high supporters, it must satisfy $hj\le y$ and $\ell(\tau-j)\le (n-k)t\le K-y$ for the next payment $t$. For a bill $y\ge hj_0$ the smallest admissible low bill is $\varphi(y)=\ell\,[\,\tau-\min\{j_1,y/h\}\,]$. Thus $y$ is usable exactly when $y_0\le y\le k\overline t$, with $y_0=\max\{k\underline t,hj_0\}$, and $\varphi(y)+y\le K$; then $t$ ranges over $[\varphi(y)/(n-k),(K-y)/(n-k)]$. Since $r\ge\ell$ and $j_1\le\mu$,
\[
 \ell\tau+dj_1=(q+1)\ell+dj_1\le q\ell+\mu d+r=K .
\]
On $[hj_0,hj_1]$ we have $\varphi(y)+y=\ell\tau+y(1-\ell/h)\le \ell\tau+dj_1\le K$. For $y\ge hj_1$ the function $\varphi$ is constant and the condition reads $y\le K-\ell(\tau-j_1)$, a bound that is at least $hj_1$. The usable bills therefore form the interval $[y_0,y_1]$ with $y_1=\min\{k\overline t,K-\ell(\tau-j_1)\}$, and $\varphi(y_1)=\varphi(k\overline t)$. The union of the intervals for $t$ is $[\varphi(k\overline t)/(n-k),(K-y_0)/(n-k)]=[\underline t',\overline t']$. It is nonempty exactly when $hj_0\le k\overline t$ and $\underline t'\le\overline t'$: if $y_0\le hj_1$ both the budget condition at $y_0$ and $\underline t'\le\overline t'$ hold automatically, and if $y_0>hj_1$ the inequality $\underline t'\le\overline t'$ is the budget condition $y_0\le K-\ell(\tau-j_1)$.

At $k^*$ all low voters and exactly $\mu$ high voters must support passage. Pay the low voters $\ell$ and use any needed excess for the high voters. A high type in the first rejected layer can veto after claiming low. Back-substitution and Theorem~\ref{a:thm8.2} construct the rule.
\end{proof}

\paragraph{Example.} At $q=2$, $\ell=1$, $h=3$ and $K=5$, every affordable state can pass for $n=5$, but not for $n=3,4$. At equal independent odds and $G=4n$, the optimal adoption vectors for $n=3$ and $n=4$ are $(1,1,8/9,0)$ and $(1,1,1,71/72,0)$. The two initial conditions alone would miss these failures.

\paragraph{Where the interval fails.} Here $k^*=n-1$ and one high supporter costs three. For $n=3$ the largest high payment at $k=1$ is $5/3$, already too low. For $n=4$ the first update gives $[31/36,17/12]$; at $k=2$ the whole high group can receive at most $17/6<3$. For $n=5$ the successive intervals are
\[
 [3/5,1],\quad [2/3,11/10],\quad [34/45,11/9],\quad [1,1].
\]
The last meets $[3/4,1]$ at one. The same budget now suffices because a larger pool of voters can share the payments that keep successive layers truthful.

\subsection*{Choosing whom to check under a quota}

\paragraph{Unequal losses.} Keep the requirements of truth at every profile and of sincere voting of Theorem~\ref{a:thm8.2}, including losses for dissenters. Allow the government to buy evidence and to vary compensation jointly with the check. Binary private losses are now $\ell_i>0$ or $h_i=\ell_i+d_i$, with arbitrary $d_i>0$. Fix $1\le q\le n$. A state $s$ lists the high types; $c_{si}$ is the loss of voter $i$ at $s$, and $g_s=G-\sum_i c_{si}>0$ the gain. Write $s^i$ for $s$ with the type of voter $i$ flipped. Transfers cancel in welfare. Verification consumes real resources.

After simultaneous claims and any auxiliary messages the government privately draws cancellation or a proposal with nonnegative payments $t_i$ and check intensities $e_i\in[\underline e_{si},\overline e_{si}]\subseteq[0,1]$. Each truthful claim clears its check. Each false claim is caught with probability $e_i$, independently across voters given the draw. Any detection cancels. For one-sided checking set both bounds to zero on low claims. A compulsory intensity is a lower bound on each proposed branch, while optional checks allow zero. The price $\kappa_i>0$ per unit buys detection probability directly. The check fee $\Phi(e)=\sum_i\kappa_ie_i$ is spent even if a check fails or the offer is voted down. Cancellation before checks is free. A cleared offer is public, paid only after approval, and cannot depend on individual ballots. The resources must satisfy
\begin{equation}\label{a:eq38}
 \Phi(e)\le U,\qquad \sum_i t_i+\Phi(e)\le K, \qquad 0\le U\le K.
\end{equation}
Here $U$ is liquid escrow, and the total $K$ also includes credible deferred capacity. Lemma~\ref{a:lem2.1}, applied with the remaining escrow $U-\Phi(e)$, funds the transfers. The examples take $U=K$. The same unit cannot fund both a check and a transfer.

\paragraph{Why identity matters.} At a fixed number of high claims the costs of persuasion and of detection now depend on who claims high. Theorems~\ref{a:thm2.2} and~\ref{a:thm2.4} hold the testing regime fixed. Substituting mean checks and mean payments would lose the covariance between detection and the gain from a lie. The shared cap makes this covariance matter.

\paragraph{Relation to earlier work on verification.} Costly verification of reports goes back to Townsend (1979), and random verification to Border and Sobel (1987); Green and Laffont (1986) introduced partially verifiable information. Ben-Porath, Dekel and Lipman (2014) study allocation with costly verification, Erlanson and Kleiner (2020) costly verification in collective decisions without transfers, and Ball and Kattwinkel (2025) probabilistic verification. Here a check is paid from the same budget as compensation, its intensity varies continuously and jointly with the offer, and under a quota a dissenter can be outvoted and still bear the loss.

\paragraph{A branch and its deviation payoffs.} At report $s$ certify a set $A$ with $|A|=q$ or $|A|=q+1$, requiring $t_i\ge c_{si}$ on $A$. Define
\[
 \psi_{si}(t,A)=
 \begin{cases}
 [t_i-c_{s^i i}]_+,&i\in A,\ |A|=q,\\
 t_i-c_{s^i i},&\text{otherwise}.
 \end{cases}
\]
This is the payoff, on a cleared branch, of voter $i$ when its loss is $c_{s^ii}$ and it claims $c_{si}$. The second line may be negative: a voter outside the decisive set cannot reject the reform alone. This distinction matters even for a false report.

\subsection*{An exact reduction for continuous checks}

Let $\langle\cdot\rangle_s$ denote integration over the proposed branches at report $s$, with total mass $x_s\le1$ and cancellation otherwise. Define
\[
 u_{si}=\langle t_i-c_{si}\rangle_s,\qquad
 D_{si}=\langle(1-e_i)\psi_{si}(t,A)\rangle_s,\qquad
 W_s=\langle g_s-\Phi(e)\rangle_s .
\]

\begin{theorem}[An exact reduction for continuous checks]\label{a:thm8.4}
The exact constraints on a mechanism are~\eqref{a:eq38}, the support requirements on $A$, and $u_{si}\ge D_{s^i i}$ for every $s$ and $i$. A finite convex program suffices for arbitrary lotteries over continuous payments and checks. It uses, for each report $s$ and label $A$, the following list of corners and line segments. Split each pivotal payment interval at the cost of the opposite type. In each resulting box cut by~\eqref{a:eq38}, retain the vertices. Also retain every edge on which only $t_i$ and $e_i$ vary, for a single voter $i$, the joint cap is tight and $t_i+\kappa_ie_i$ is constant. Use one nonnegative mass per vertex or edge, and on each edge a single point at a chosen fraction $z\in[0,1]$ along it.
\end{theorem}

\begin{proof}
\emph{The constraints.} A deviator mimics the strategy of the other type, including auxiliary messages, and then optimizes its ballot. Label the actual yes voters if exactly $q$ approve, and any $q+1$ of them otherwise. This gives the displayed deviation payoff on winning draws. At rejected offers a mimicker can preserve rejection by copying the ballot of the reported type. Deleting such draws weakly lowers deviation payoffs and saves verification costs. Thus the reduction preserves truthful adoption and payments and weakly improves welfare. Conversely, draw as specified, perform the checks and propose the stated payments. Additional yes voters can only turn a pivotal deviator's positive part into the smaller signed payoff. All deviations are covered, including mixtures.

\emph{The list suffices.} Work on a single box. A coordinate is free if it lies strictly between its box endpoints. If the joint cap is slack, move any free payment to both ends of its feasible interval, mixing to preserve its mean. If there are no free payments, move one check when its own cap is slack, or trade two free checks against one another at constant fee. With both caps tight, trade two free payments or two free checks. With only the joint cap tight, trade any two free coordinates at constant total spending, unless they are a voter's own payment and check. These moves preserve every recorded quantity, because each product has at most one moving factor. Each endpoint adds a binding restriction. Iteration ends at a vertex or at one of the listed edges. A deterministic order of moves gives a measurable splitting for arbitrary lotteries.

\emph{The edges.} Along a retained edge the only nonlinear term is $(1-e_i)\psi_{si}$. On the chosen interval $\psi_{si}$ is affine with slope zero or one in $t_i$. Since $t_i$ falls when $e_i$ rises, the product is convex in the position on the edge, say $\gamma_0+\gamma_1z+\gamma_2z^2$ with $\gamma_2\ge0$. Replace the whole lottery on the edge by its conditional mean. This keeps all other entries and weakly reduces the deviation payoff. With mass $\zeta$ put $\upsilon=\zeta z$, $0\le\upsilon\le\zeta$. The contribution is
\[
 \gamma_0\zeta+\gamma_1\upsilon+\gamma_2\upsilon^2/\zeta,
\]
taken as zero at zero mass. For $\gamma_2>0$ use a variable $\chi\ge0$ with $\chi\zeta\ge\upsilon^2$ and replace $\upsilon^2/\zeta$ by $\chi$ in the upper bound on deviations. This is a rotated second-order cone constraint, and taking the smallest $\chi$ always works. The program is finite and constructive and covers the whole interval of intensities.
\end{proof}

\subsection*{The sharp guarantee and its certificate}

\begin{theorem}[The sharp guarantee and its certificate]\label{a:thm8.5}
For a nonempty compact polytope $\mathcal P$ of priors set $\mathcal W=\{P/(P\cdot g):P\in\mathcal P\}$. The sharp retained share, for either order of designer and prior, is
\begin{equation}\label{a:eq39}
 \max_{\text{Theorem~\ref{a:thm8.4}}}\ \min_{w\in\mathcal W}w\cdot W
 =
 \min_{w\in\mathcal W}\ \max_{\text{Theorem~\ref{a:thm8.4}}}w\cdot W ,
\end{equation}
where the maxima run over the feasible points of the program of Theorem~\ref{a:thm8.4}. Both sides are attained. It suffices to test the vertices of $\mathcal W$ in the first program; an adverse prior is recovered from a minimizing $w$ by dividing by $\sum_s w_s$.
\end{theorem}

\begin{proof}
The original branch vectors, together with cancellation, have compact convex hulls, so the feasible welfare projection is compact and convex. Deleting rejected branches weakly improves every objective here. The normalization is the change of variables of Charnes and Cooper (1962), as in Theorem~\ref{a:thm2.3}: it preserves convexity and transforms linear restrictions on priors by $P=w/\sum_s w_s$ and $w\cdot g=1$. Apply the separation argument of Theorem~\ref{a:thm2.5} to these branch vectors. For any $w\in\mathcal W$ and multipliers $\lambda_{si}\ge0$ an upper bound is the sum over reports of the maximum of zero and
\[
 w_s(g_s-\Phi(e))+\sum_i\lambda_{si}(t_i-c_{si})
 -\sum_i\lambda_{s^i i}(1-e_i)\psi_{si}(t,A)
\]
over the listed branches; it follows by adding nonnegative multiples of the incentive margins. Maximize each concave quadratic along an edge at its endpoints and at any interior stationary point. Separation of the compact set of payoffs and margins from the closed orthant of nonnegative margins together with any strictly higher target gives certificates arbitrarily close to the value. The welfare weight is positive because cancellation has zero margins.
\end{proof}

\paragraph{Interim truth.} For a fixed prior $P$ with full support, truth on average over the other voters' types instead requires $\sum_{s:\,c_{si}=c}P_s(u_{si}-D_{s^i i})\ge0$ for every voter $i$ and true loss $c$. This follows by summing the same branch comparisons under the true conditional law. We keep truth at every profile in the robust problem, so that its feasible set does not depend on $P$.

\subsection*{What the prior and the check mandate change}

\paragraph{Recovering Theorem~\ref{a:thm8.2}.} Disable checks, set common losses and increments, and use an exchangeable objective. Uniform relabeling of a contract from Theorem~\ref{a:thm8.4} gives the moments of Theorem~\ref{a:thm8.2}. On decisive labels the total veto correction for low claims is at least $[h(qz-J)-Y^{\mathrm l}]_+$, by convexity. The construction in the proof of sufficiency of Theorem~\ref{a:thm8.2} mixes adjacent counts and allocates the surplus so as to attain the inequalities. Thus both programs give the same symmetric adoption rules.

At $n=4$, $q=3$, $\ell=1$, $d=1$, $K=5$, $G=12$ and independent high probability $9/10$, two high supporters fit. Without imposing symmetry, the program of Theorem~\ref{a:thm8.4} gives the layer averages $(1,1,6/7,3/7,0)$ and expected welfare $563/625$. The reduced program of Theorem~\ref{a:thm8.2} gives the same value.

\paragraph{A genuine majority with unequal increments.} Take three voters, $q=2$, $\ell=(1,1,3)$, increments $(2,3,4)$, prices $\kappa=(2,5,4)$, $K=6$ and $G=34$. Check only high claims. The independent high probability is $2/3$ and the benchmark welfare is 23. Exact primal and dual certificates give the values of Table~\ref{a:tab-q8-increments}. In this example random full checks already attain the optional value; the next example shows a case in which intermediate intensities matter.

\begin{table}[ht]
\centering
\caption{The majority with unequal increments: optimal welfare, retained share and the numbers of corners and edges in the list of Theorem~\ref{a:thm8.4}.}\label{a:tab-q8-increments}
\begin{tabular}{lrrr}
\toprule
Permitted intensities & Welfare & Share & Corners / edges\\
\midrule
None & $959/81$ & $959/1863$ & $58\,/\,0$\\
Optional in $[0,1]$ & $365/27$ & $365/621$ & $69\,/\,11$\\
Compulsory at one & $259/81$ & $259/1863$ & $25\,/\,0$\\
\bottomrule
\end{tabular}
\end{table}

The same shares are sharp if every conditional high probability is at most $2/3$, that is, over the class~\eqref{a:eq4} with $p=2/3$. To verify the guarantee, let $Q$ be the independent law. By the inequalities on conditional odds the ratio $P_s/Q_s$ decreases under set inclusion, so its upper level sets are closed under taking subsets. Thus every $P$ in the class is a mixture of $Q$ conditioned on nonempty sets of profiles that are closed under taking subsets, and conversely each such law belongs to the class. The three contracts retain their respective shares under all 19 such conditioned laws, with equality at $Q$.

If instead only the three high marginals are fixed at $2/3$, the optional guarantee falls to $29/69$. Perfectly correlated types give the upper bound, since two high voters in the all-high profile cost at least seven. The independent optimum has the net gain vector
\[
 (29,26,26,12,25,23/2,22,0)
\]
in binary mask order with voter one as the low bit. This is at least $29(3-|s|)/3$ in each state, which proves the lower bound by taking expectations. The two prior restrictions differ economically, even though both contain the independent law.

\subsection*{Why intermediate intensities matter}

Use one-sided checks on high claims and $U=K$. Take $n=3$, $q=2$, losses $\ell=(2,2,3)$ with increments $(2,6,4)$, prices $\kappa=(2,4,1)$, $K=7$, $G=39$ and independent high probabilities $1/2$. No checks, and random choices of all-or-nothing checks, both give welfare $1037/66$. With continuous intensities the optimum rises to $197/12$. The benchmark is 26. The exact contract of Table~\ref{a:tab-q8-intensities} gives the latter value. Its masses are probabilities given the report; the remaining mass is cancelled.

\begin{table}[ht]
\centering
\caption{An optimal contract with continuous intensities (one-sided checks, $n=3$, $q=2$, $K=7$).}\label{a:tab-q8-intensities}
\begin{tabular}{lrlrr}
\toprule
High reports & Mass & Payments & Check on voter 1 & Total bill\\
\midrule
$\varnothing$ & $1/3$ & $(5,2,0)$ & 0 & 7\\
$\varnothing$ & $2/3$ & $(2,2,3)$ & 0 & 7\\
$\{1\}$ & 1 & $(4,2,0)$ & $1/2$ & 7\\
$\{2\}$ & $2/3$ & $(2,2,3)$ & 0 & 7\\
$\{3\}$ & $1/2$ & $(2,2,3)$ & 0 & 7\\
$\{3\}$ & $1/2$ & $(4,2,1)$ & 0 & 7\\
$\{1,3\}$ & 1 & $(4,2,0)$ & $1/2$ & 7\\
\bottomrule
\end{tabular}
\end{table}

No other check is used. A full check on voter one would cost two, leaving too little to offer $(4,2,0)$. An intermediate intensity keeps the offer and halves the gain from a false high claim. For instance, at all low losses voter one earns one in expectation, exactly the gain from inflating its claim after accounting for detection.

\paragraph{How the examples were checked.} In \prog{quota_evidence/quota_evidence.py} (Appendix~B) the optima of this and the previous examples were computed by enumerating the corners and edges of Theorem~\ref{a:thm8.4}. Each contract was checked with fractions, every unilateral change of report was evaluated with the deviator's better ballot, and each optimum was certified by the bound of Theorem~\ref{a:thm8.5} over the whole continuum of branches. A search over corners alone, without that bound, would not certify the answer in general.

\paragraph{What changes with the price of evidence?} The reduction to edges uses the linear cost of detection. A curved price changes how much extra cash is available when detection falls. If truthful claims can also fail a test, both welfare and truthful utility depend on its signal. We next allow both changes, and then return to the same majority to isolate the effect of a curved fee.

\subsection*{Quotas with imperfect, nonlinear verification}

Keep the quota $q$, truth at every profile, and sincere approval at equality. Losses can now belong to any finite individual sets $C_i$. Dissenters still bear their losses upon adoption. At report $s$ write $g_s=G-\sum_i s_i>0$. After simultaneous claims, the government privately draws free cancellation or a test $e$ from a compact metric set $\mathcal E$. The continuous fee $\Phi_s(e)\in[0,U]$ is spent whatever the outcome. Given a signal, it cancels or publicly offers nonnegative payments $t$, due upon adoption, with $\sum_i t_i+\Phi_s(e)\le K$.

For each test let $\mathcal M^0$ be the signal law under truth, and $\mathcal M^{ic}$ the law when only voter $i$ has an actual loss $c\ne s_i$. Use subprobabilities, omitting signals that force cancellation. These laws live on a common measurable space and depend continuously on $e$ in total variation. False positives and joint nonlinear tests are allowed. The government has no further private information.

\paragraph{The program.} Label $q$ or $q+1$ supporters $A$, paying $t_i\ge s_i$ on $A$. For each test and randomized signal rule, write $x=1$ on proposals and set all integrands to zero on cancellation; the randomization of the rule is included in each integral. Record
\[
 \begin{aligned}
 W_s&=g_s\int x\,d\mathcal M^0-\Phi_s(e),\qquad u_{si}=\int (t_i-s_i)\,d\mathcal M^0,\\
 D_{sic}&=\int \psi_{ic}\,d\mathcal M^{ic},\qquad
 \psi_{ic}=\begin{cases}
 [t_i-c]_+ & i\in A,\ |A|=q,\\
 t_i-c & \text{otherwise}.
 \end{cases}
 \end{aligned}
\]
Take the convex hull of these vectors together with zero at each report. On these means require $u_{si}\ge D_{s[i:c],i,s_i}$ for every substitution $s[i:c]$ of a loss $c\ne s_i$ for voter $i$. For a nonempty compact convex family $\mathcal P$ of priors, maximize $\min_{P\in\mathcal P}P\cdot W/(P\cdot g)$.

\begin{theorem}[Quotas with imperfect, nonlinear verification]\label{a:thm8.6}
In this model the constraints of the program are exact, and the robust problem has a solution: its value is attained and equals the value with the order of designer and prior reversed. A solution uses at most $2+\sum_i|C_i|$ initial draws per report, including cancellation. Each test needs only a finite menu of offers, and the signal selects a lottery over that menu. In each payment vector of the menu at most one payment needs to lie away from the endpoints described in the proof.
\end{theorem}

\begin{proof}[Proof of the program in Theorem~\ref{a:thm8.6}]
Examine the ballots implied by the claimed losses, even on signals that are impossible under truth, and delete the offers that lose that vote: a mimicker could preserve rejection by copying the claimed ballot. On winning offers label the yes voters if exactly $q$ approve, and any $q+1$ of them otherwise. Imitation followed by an optimal ballot gives exactly $\psi_{ic}$. Conversely, additional yes votes can only remove a deviator's veto. This proves the test, with auxiliary messages and mixed deviations. Winning offers are kept even on signals that are impossible under truth: a negative signed payoff there can deter a lie.
\end{proof}

\subsection*{Why only one payment needs a grid}

\begin{proof}[Proof of the remaining claims of Theorem~\ref{a:thm8.6}]
\emph{Compression.} At fixed $s$, $A$ and $e$, split $[s_i,K]$ for supporters, or $[0,K]$ otherwise, at every interior kink of $\psi_{ic}$. Each resulting box cut by the cap has at most one free payment per vertex: two free payments could move in opposite directions, and one alone could move under a slack cap. Split draws over vertices, preserving the affine integrands at every signal. One may split along the first available direction to both endpoints until no move remains, a measurable finite procedure.

\emph{Exact signal allocation.} For these finitely many actions $a$, including cancellation, let $\varpi_a$ be signal-dependent probabilities. With $\nu=\sum_j \mathcal M^j$ over truth and all unilateral lies, the achievable matrices $\Xi_{ja}=\int\varpi_a\,d\mathcal M^j$ are exactly those that satisfy
\[
 \sum_{j,a} \xi_{ja}\Xi_{ja}\le \int \max_a\sum_j \xi_{ja}\,\frac{d\mathcal M^j}{d\nu}\,d\nu
 \qquad\text{for every real matrix }\xi.
\]
Taking the first maximizer at each signal realizes the bound. The set of achievable matrices is convex and compact. Any sequence of such probabilities has a weakly convergent subsequence in $L^2(\nu)$: they are bounded, so extract diagonally on an orthonormal basis of their separable closed span. Integrating over measurable sets preserves the simplex restrictions up to a common null set. The densities are bounded by one, so the limits realize the limiting matrix. Separation proves sufficiency.

\emph{Varying tests.} Pass to convergent subsequences of tests, labels and payment lists of uniformly bounded length, padding with cancellations. Limits stay legal. The compression bounds the menu length by a number that depends only on $n$ and the sets $C_i$, and for any signal rule $\varpi$ with values in $[0,1]$ and tests $e^{(k)}\to e$ we have $|\int\varpi\,d\mathcal M_{e^{(k)}}-\int\varpi\,d\mathcal M_e|\le\|\mathcal M_{e^{(k)}}-\mathcal M_e\|_{TV}$ (total variation norm), so the moment vectors at $e^{(k)}$ are within $o(1)$ of moment vectors realized at $e$ with the same rules. Apply the preceding argument there. Thus the moment set of a single test is compact, and the same limit argument applies to the moment set over all tests. Carath\'eodory's theorem gives the bound on draws in dimension $1+\sum_i|C_i|$. Theorem~\ref{a:thm2.5} applies to the resulting compact convex welfare sets and gives attainment and a matching prior in either order.
\end{proof}

\paragraph{Which continuity matters?} The compactness proof needs only upper semicontinuity in the test of each displayed maximum integral, for every finite number of actions and every real score matrix. Indeed, take subsequences on which the tests, the finite menus and the bounded matrices converge. The limiting matrix satisfies every score inequality at the limit test, by upper semicontinuity, and the result for a fixed test then implements it. This argument needs neither a common dominating measure across tests nor a common signal alphabet.

One sufficient condition uses the measure induced by $\nu$ on the simplex of likelihood vectors $(d\mathcal M^j/d\nu)_j$. Weak continuity of this finite measure is enough, because the integrand is a continuous maximum of linear functions on that simplex. Weak continuity of the raw signal laws need not give attainment, as the next example shows.

\subsection*{When nearly identical signals reveal everything}

\paragraph{Failure under weak convergence of signals.} Two veto holders have independent losses 1 or 2 with equal odds. Take $G=6$ and $U=K=7/2$. A test $e\in[0,1]$ costs $e$. The signal is zero if all claims are true and $e$ otherwise. Both signal laws vary continuously in the weak sense. At any $e>0$ the government tells honesty from a lie without error.

The full-information expected gain before the political constraints is three. Two high losses cannot be covered, so the share cannot exceed $5/6$. For $0<e\le1/2$, cancel on two high claims; otherwise buy the test, cancel on a nonzero signal and reimburse the reported losses on zero. Each bill fits. Liars get zero, as do honest voters. The retained share is $5/6-e/4$.

\paragraph{The supremum is not attained.} Equality would require approval at every affordable profile with no fees. At each report with a single high loss the test must then cost zero and cannot detect a low voter who inflates. That voter receives at least two by imitating the high type, and so earns at least one. At two low losses both voters must therefore earn at least one, but at most $7/2-2=3/2$ is available.

The relevant discontinuity of scores is visible with two laws, truth and a single lie, and a unit reward for guessing each correctly. The maximum integral is two at every positive test and one at zero.

\paragraph{Constructive upper bounds.} Return to the compact setting of Theorem~\ref{a:thm8.6}. Theorem~\ref{a:thm8.4} trades detection for cash at a constant rate; a curved price need not allow that move. Instead, replace each free payment by the largest point not above it of a grid of mesh $\delta$ that starts at the left endpoint of its interval. Keep all tests and relax each truth inequality by $\delta$. Each $D$ weakly decreases and each truthful payoff falls by at most $\delta$; funding and welfare are unaffected. Thus the optimum $\mathcal R_\delta$ of the relaxed problem bounds the true share $\mathcal R$ from above. Compactness of the full moment sets implies that every limiting vector is truthful as $\delta\downarrow0$, so $\mathcal R_\delta\to\mathcal R$. Given any contract with strict margins $\sigma>0$ and worst share $\underline{\mathcal R}$, mix it into a relaxed optimizer with probability $\delta/(\sigma+\delta)$ to obtain
\[
 \max\bigl\{0,(\sigma\mathcal R_\delta+\delta\underline{\mathcal R})/(\sigma+\delta)\bigr\}\le\mathcal R\le\mathcal R_\delta .
\]
The exact theorem needs no strict margins. Without effective descriptions of the inputs there is no algorithmic claim; whether real quantifier elimination gives a decision procedure for finite signals and semialgebraic data is not examined here.

\paragraph{A tractable special case.} With a single clearance signal, move any lottery over offers or cancellation ahead of testing, which saves fees on cancellation. At each grid offer take the convex hull of the feasible vectors of fees and clearance probabilities. If the tests form a compact convex set, the fee is convex and all clearance probabilities are affine, replace a mixture of tests at that payment by its mean test: by Jensen's inequality this saves costs and preserves the deviation payoffs. In the resulting convex program a test of mass $\zeta$ and weighted action $\upsilon$ costs $\zeta\Phi_s(\upsilon/\zeta)$, extended by zero at $\zeta=0$, $\upsilon=0$.

\subsection*{A sharp majority guarantee for curved prices}

Return to the majority of Table~\ref{a:tab-q8-intensities}: three voters, quota two, low losses $(2,2,3)$, high losses $(4,8,7)$, independent losses with equal odds, $G=39$ and $K=U=7$. Truth clears. A false high claim is detected with probability $e_i\in[0,1]$, which forces cancellation; otherwise the only signal is clearance. Set $e_i=0$ on low claims. For $1/3\le\rho\le1$ charge
\[
 \Phi(e)=(e_1/\rho)^2+4e_2^2+e_3^2 .
\]
Only tests with $\Phi(e)\le U$ are available. For a proposal, the test and the payments must also fit together under $K$.

\begin{theorem}[A sharp majority guarantee for curved prices]\label{a:thm8.7}
Under the independent prior with equal odds, the maximum expected net gain is $46/3+13\rho/6$. The benchmark is $26$, so the retained share is $(46/3+13\rho/6)/26$. The same holds for any continuous nonnegative fee $\Phi$ that vanishes only at zero, satisfies $\Phi(\rho,0,0)=1$, and satisfies $1-\Phi(e)\le 6(\rho-e_1)$ whenever $\Phi(e)\le1$.
\end{theorem}

The quadratic fee above satisfies these conditions: if $\Phi(e)\le1$ then $e_1\le\rho$ and $1-\Phi(e)\le1-(e_1/\rho)^2=(\rho-e_1)(\rho+e_1)/\rho^2\le2(\rho-e_1)/\rho\le6(\rho-e_1)$.

\begin{proof}[Proof of the lower bound]
Index reports by the sum of the weights $1,2,4$ of the voters who claim high. Write $\varepsilon=2(1-\rho)/3$, $t^{\mathrm L}=(2,2,3)$ and $t^{\mathrm H}=(4,2,0)$. The contract of Table~\ref{a:tab-q8-curved} cancels the remaining mass. Only $t^{\mathrm H}$ carries a check, $e_1=\rho$. Each approved bill, fee included, equals seven. Substitution gives zero for all 24 truth margins except that of voter one at report 1, which is $2\rho$. Summing the gains gives the stated payoff.
\end{proof}

\begin{table}[ht]
\centering
\caption{The contract of Theorem~\ref{a:thm8.7}. Reports are indexed by the sum of the weights $1,2,4$ of the voters who claim high.}\label{a:tab-q8-curved}
\begin{tabular}{cl}
\toprule
Report & Probability and payment vector on each branch\\
\midrule
0 & $\varepsilon$ on $(5,2,0)$ and $1-\varepsilon$ on $t^{\mathrm L}$\\
1 and 5 & one on $t^{\mathrm H}$\\
2 & $1-\varepsilon$ on $t^{\mathrm L}$\\
4 & $\rho$ on $t^{\mathrm L}$ and $1-\rho$ on $(4,2,1)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Why no other check can improve the contract}

\begin{proof}[Proof of the upper bound in Theorem~\ref{a:thm8.7}]
\emph{The certificate.} Add the truth margins to the expected gain with nonnegative weights. The nonzero rows, ordered by voter, are
\[
 \lambda_0=(3/8,0,0),\quad \lambda_1=(0,0,7/20),\quad
 \lambda_2=(13/24,13/24,0),
\]
\[
 \lambda_3=(0,23/96,0),\quad \lambda_4=(17/24,0,17/24),\quad \lambda_5=(0,0,9/20).
\]
The contribution of a proposal at $s$ is $W_s/8+\sum_i(\lambda_{si}u_{si}-\lambda_{s^i i}D_{si\bar c_i})$, where $s^i$ flips bit $i$ and $\bar c_i$ is the opposite loss of voter $i$. With no checks, maximizing over the endpoint patterns of the compression step in the proof of Theorem~\ref{a:thm8.6} and allowing cancellation gives, for the reports $0,\dots,7$ in order,
\[
 (121/12,\ 26/5,\ 0,\ 0,\ 2/3,\ 0,\ 0,\ 0).
\]

\emph{Which checks could help?} A positive fee requires room after paying two supporters. A check can raise the weighted contribution only on a positive deviation payoff. Voter two's high loss is eight. When that voter is high, paying voters one and three leaves at most two, the low loss of voter two. Voter three's high loss is seven; paying voters one and two leaves at most three. Neither check can help on its own; joint prices are still allowed. When voter one is high, paying voters two and three leaves at most two, again the low loss, and paying voters one and three uses at least seven. Thus the only remaining cases are reports 1 and 5 with supporters one and two. At report 5 the check on voter three can only lower the weighted contribution at a fixed fee, since the signed deviation payoff is negative.

\emph{Continuous bound.} On those two reports the contract uses $t^{\mathrm H}$ and detection $\rho$. The two corresponding contributions are
\[
 \Gamma_1=199/40+3\rho/4,\qquad \Gamma_5=-47/120+17\rho/12 .
\]
They dominate the no-check entries throughout the interval of $\rho$. For any rival offer the first two payments are at least four and two, and increasing either cannot raise its weighted contribution at fixed checks. The third payment is at most $1-\Phi(e)$ (so $\Phi(e)\le1$ on such an offer). Its positive marginal contribution, with the third check omitted, is bounded by $\beta_s$. Set
\[
 (\omega_1,\beta_1)=(3/8,0),\qquad (\omega_5,\beta_5)=(17/24,1/10).
\]
Here $\omega_s$ is the weight of the deviation of voter one from a low claim to a high one; the low voter earns two at $t^{\mathrm H}$ upon clearance. Thus the excess over $\Gamma_s$ is at most
\[
 (1/8+\beta_s)(1-\Phi(e))+2\omega_s(e_1-\rho)
 \le \bigl[6(1/8+\beta_s)-2\omega_s\bigr](\rho-e_1)\le0 .
\]
Replacing entries 1 and 5 of the no-check vector by $\Gamma_1$ and $\Gamma_5$ and summing gives exactly $46/3+13\rho/6$.
\end{proof}

The program \prog{quota_evidence/quota_evidence.py} (Appendix~B) checks the contract with fractions, every unilateral change of report with the deviator's better ballot, the certificate rows, the no-check vector and the two coefficient bounds.

\paragraph{The same majority at two prices.} At $\rho=1/2$ the check on voter one costs one unit, and the contract reproduces the optimum $197/12$ under the linear price of Table~\ref{a:tab-q8-intensities}. At $\rho=1/3$ a full check of voter one alone would cost nine against a budget of seven. A partial check still yields $289/18$, above the optimum $1037/66$ without checks.

These gains use a truthful reporting equilibrium and sincere ballots. To ask what the government can guarantee without choosing that equilibrium, we must compare the outcomes of different reporting strategies within each mechanism.

\section{Equilibrium selection}\label{a:sec9}

The results so far select a truthful equilibrium. Truthful reporting can coexist with other reporting strategies that block a valuable reform. This section measures how much of the selected value survives when the worst reporting equilibrium is taken instead. We first quantify that risk with two possible losses per voter, then return to continuous costs.

\subsection*{What if voters choose a different equilibrium?}

\paragraph{Setting.} Take $n\ge2$ private veto holders and no public chamber. Losses are $\ell_i>0$ or $h_i=\ell_i+d$, $d>0$. Write $S$ for the set of high types, $k=|S|$, $b=(K-\sum_i\ell_i)/d$ and $g_k=G-\sum_i\ell_i-kd>0$; this is the notation of Section~\ref{a:sec3} with $C_0=0$. A false high claim passes its test with probability $a$, independently across voters. Other claims always pass. One failed test cancels the vote. The authority can publicly choose no tests instead. Offers are drawn after the simultaneous reports and tests. There are no payments on rejection.

\paragraph{Equilibrium notion.} Fix sincere ballots: each voter approves exactly when its offer covers its loss, and, unless stated otherwise, approves at equality. Each admitted rule must have a truthful ex post equilibrium on the entire domain. Auxiliary messages are allowed, but every message must include a binary claim subject to the same test. A rule is evaluated by its \emph{worst} Bayesian reporting equilibrium under the given prior, mixed strategies included. The authority knows the prior. Write $\rho$ for the infimum over priors of the supremum over rules of this guaranteed fraction of first-best welfare. The sharp loss is $1-\rho$. Unrestricted simultaneous ballots still permit universal rejection after every report, so with strategic ballots the guarantee is zero; all results of this part use sincere ballots.

\paragraph{Notation.} Let $P_S$ be the probability of the high set $S$, and let the prior lie in the class $\mathcal P_p$ of~\eqref{a:eq4}: $(1-p)P_{S\cup\{i\}}\le pP_S$ whenever $i\notin S$, $0<p<1$. Write $Q$ for independent high probabilities $p$, $B_k=\binom nk p^k(1-p)^{n-k}$ and, for a layer rule $v=(v_0,\dots,v_n)$,
\[
 R_P(v)=\frac{\sum_S P_S g_{|S|}v_{|S|}}{\sum_S P_S g_{|S|}},\qquad
 R_Q(v)=\frac{\sum_k B_k g_kv_k}{\sum_k B_kg_k}.
\]
For $a>0$ let $X$ be the recursion of Theorem~\ref{thm:main}: $X_0=\one\{0\le b\}$ and
\[
 X_{k+1}=\begin{cases}
 X_k\min\{1,(b-k)/[a(n-k)]\},& k+1\le b,\\
 0,& k+1>b .
 \end{cases}
\]

\begin{theorem}[The worst reporting equilibrium with binary losses]\label{a:thm9.1}
In the setting above, let $a>0$ and let sincere ballots approve at equality. Over mixed Bayesian reporting equilibria, $\rho=R_Q(X)$, except that at $b=1$ the term $X_1$ is replaced by $1/n$. The worst prior in $\mathcal P_p$ is $Q$. For $b\le1$ and $b\ge n$ the value is attained; for $1<b<n$ it is a supremum that the rules of the proof approach, and its attainment is discussed after Theorem~\ref{a:thm9.2} and in Theorem~\ref{a:thm9.4}.
\end{theorem}

\begin{proof}
\textbf{Upper bound.} Truth is itself a Bayesian equilibrium of every admitted rule, so the worst equilibrium gives at most the truthful welfare. At $Q$, the truthful layer means satisfy $a(n-k)\bar x_{k+1}\le(b-k)\bar x_k$, as in~\eqref{a:eq12}, because each low type can claim high and earn at least $d$ per successful adoption there. Unaffordable layers vanish. For $b<n$ the ratios decrease. Using the unit caps until the first ratio below one gives $\bar x_k\le X_k$ by induction. For $b\ge n$ the unit caps suffice. Conversely, any decreasing layer rule $v$ guarantees $R_P(v)\ge R_Q(v)$ for every $P$ in $\mathcal P_p$. The ratio $P_S/Q_S$ decreases under inclusion. The first $k$ names of a random permutation form a uniform $k$-set, so its layer averages decrease and have nonnegative covariance with $v_k$ under weights proportional to $B_kg_k$, as in Section~\ref{a:sec3}.

\paragraph{The exceptional budget.} At $b=1$, let all types imitate their low-type equilibrium messages. A high type can never earn positive rent. A low type also earns zero whenever another voter is high. Against all lows, truth is optimal. Thus pooling is an ex post equilibrium of every admitted mechanism. Each draw under pooling covers at most one possible high identity. Consequently the singleton passage probabilities under pooling sum to at most one. At $Q$ these states have equal weights. Draw one name uniformly, pay it $h_i$ and the others their low losses, ignoring claims with tests off. This attains the bound. With tests off, fixed low offers suffice at $0\le b<1$ and fixed high offers at $b\ge n$, in every reporting equilibrium, since claims are then ignored. Nothing passes below zero.

\paragraph{The case $1<b<n$.} Take $0<\eta<1$, $x_k=(1-\eta)^kX_k$, $x_{n+1}=0$. Propose with probability $x_k$ after $k$ high claims. On positive layers pay high claimants $h_i+e^{\mathrm H}_k$ and low claimants $\ell_i+e^{\mathrm L}_k$, where
\[
 e^{\mathrm H}_k=\varepsilon\one\{k<b\},\qquad
 e^{\mathrm L}_k=a(d+e^{\mathrm H}_{k+1})x_{k+1}/x_k+e^{\mathrm H}_k.
\]
At $k=b$ both premiums vanish. At every other active layer the margin at $\varepsilon=0$ is positive because the adjacent ratio shrank, or the next layer is zero. Choose $\varepsilon>0$ small enough to fit all bills and ensure $e^{\mathrm L}_k<d$. Truth weakly beats either lie for any opponents' reports and types. An understated high vetoes, blocking both choices of any other voter. Otherwise the low type's incentive follows from the displayed formula. Independence lets us condition on the other tests passing.

\paragraph{A small extra lottery.} With probability $\eta$ replace this rule after tests. Draw uniformly a voter $i$ and a subset $J$ of the others with $|J|<b$. Pay others their high losses inside $J$ and low losses outside, plus $\varepsilon$ each. A low claim by $i$ receives $\ell_i+\varepsilon$. A high claim receives $h_i+\varepsilon$ with probability $\tau<\varepsilon/(d+\varepsilon)$ if $|J|+1<b$, canceling otherwise. Take $\tau>0$ and shrink $\varepsilon$ first to fit all strict layers.

Truth weakly dominates for the selected voter and is strictly better when all others are low and $J$ is empty. Other voters' claims affect only test survival. Every supported type can face all lows among the others by the prior inequalities. Tests pass with positive probability regardless of reports. Thus, for each supported type, truth gives a strictly higher expected payoff than either lie against every strategy profile of the other voters, mixed or not. Every Bayesian reporting equilibrium is therefore truthful. Since the extra lottery passes only with positive gains, its share of first-best welfare is at least $(1-\eta)R_P(x)$. By the covariance argument this is at least $(1-\eta)R_Q(x)\ge(1-\eta)^{n+1}R_Q(X)$, and the error vanishes with $\eta$.
\end{proof}

\subsection*{When an optimum is only a limit}

\begin{theorem}[Strict approval]\label{a:thm9.2}
Keep the setting of Theorem~\ref{a:thm9.1}, with $a>0$, but let sincere ballots reject at equality. Replace both affordability conditions $0\le b$ and $k+1\le b$ in the recursion by strict inequalities, and write $Y$ for this sequence. Then, over mixed Bayesian reporting equilibria, $\rho=R_Q(Y)$, with no exception at $b=1$. Loss is complete for $b\le0$, strictly intermediate for $0<b\le n$ and zero for $b>n$.
\end{theorem}

\begin{proof}
Every successful offer must strictly exceed each realized loss, and layers with $k\ge b$ cannot pass. The earlier counting argument applies. Use the preceding construction with $Y$, paying positive premiums on every active layer. For any actual affordable $S$, drawing $J=S\setminus\{i\}$ makes every other voter willing. Both types strictly prefer the truth on that event, since a high voter claiming low vetoes and a low voter's gain from an inflated claim is at most $\tau(d+\varepsilon)<\varepsilon$. Every report profile of the others has positive test survival. Hence truth is strict on each affordable profile even with types fixed. Unaffordable profiles cannot pass. Fixed low offers with small premiums suffice for $0<b\le1$.
\end{proof}

\paragraph{Nonattainment.} If $k+1<b$ and $b-k\le a(n-k)$ for some $k<n$, matching the bound at $Q$ would require equality in the layer inequality at the first such edge. Every positive child adoption now gives the high type strictly positive rent. An inflating low type can capture this rent in addition to $d$, making that inequality strict. Thus no admitted rule attains the bound at $Q$, even with auxiliary messages.

\paragraph{Converse.} With no such edge, the strict-ballot bound is attained. Fixed offers or cancellation cover $b\le1$ and $b>n$. For $1<b\le n$ we have $a<1$. Propose for sure at $k<b$ with premiums $e^{\mathrm H}_k=\varepsilon$ and $e^{\mathrm L}_k=\varepsilon+a(d+\varepsilon)\one\{k+1<b\}$. Small $\varepsilon>0$ fits each strict margin and gives $e^{\mathrm L}_k<d$. At $k\ge b$ offer everyone the low loss plus $\varepsilon$ after tests. This fails under truthful reports. Low truth weakly dominates and is strict against all actual lows whatever their claims. At saturated counts lying earns at most $a\varepsilon$. Thus supported lows tell the truth. Each supported high can face all truthful lows and strictly prefers truth there, earning zero from any understatement. All equilibria reach the bound.

\paragraph{Two checks with ties in favor.} At $a=1$ and integer $0\le b\le n$, funding $b$ random names at high loss and the rest at low loss implements $X_k=\binom{b}{k}/\binom{n}{k}$ exactly, independently of reports.

For \emph{direct claims only}, take $1<b<2$ and $a\ge b/n$. Attaining Theorem~\ref{a:thm9.1} at $Q$ forces the first layer inequality to bind. Every singleton high then earns zero rent. A low mimicking high earns zero on branches rejected under the singleton report, since any extra deviation payoff would break equality. Pooling on low is an equilibrium. High types cannot gain by singleton truth or when two highs are present. A low facing another high cannot profit by inflating. Singleton-approved offers cannot cover two highs, and raising others' losses cannot turn a zero-payoff deviation into a gain. Pooling covers at most one high identity per draw, contradicting $nX_1=b/a>1$. Theorem~\ref{a:thm9.4} shows how extra messages restore attainment.

\subsection*{Perfect checks and strategic cancellation}

\begin{theorem}[Perfect checks or none]\label{a:thm9.3}
Keep the setting of Theorem~\ref{a:thm9.1}, with sincere ballots that approve at equality, and let a false high claim be detected with certainty. The authority chooses publicly between perfect tests ($a=0$) and no tests ($a=1$). Let $X^{(1)}$ denote the recursion for $a=1$, let $X^{(0)}_k=\one\{k\le b\}$, and let $Q^-$ be $Q$ conditioned on $k\le n-2$. Then, over mixed Bayesian reporting equilibria,
\[
 \rho=\begin{cases}
 R_Q(X^{(1)}), & b\le n-1,\\
 \min\{R_{Q^-}(X^{(1)}),R_Q(X^{(0)})\}, & n-1<b<n,\\
 1,&b\ge n .
 \end{cases}
\]
\end{theorem}

Here the authority can tailor its regime choice to the known prior. Public randomization cannot improve on the better regime because reporting equilibria can be selected separately after each draw.

\begin{proof}
Under perfect tests consider everyone claiming high. A single voter cannot stop a cancellation when at least two actual lows are present. If $b\le n-1$, no agent can earn a positive rent when at least $n-1$ voters are high. Thus universal high claims constitute a Bayesian equilibrium for every prior. No tests give the best guarantee by Theorem~\ref{a:thm9.1}. For $b\ge n$ use fixed high offers.

Suppose $n-1<b<n$. If $P$ is supported on $k\le n-2$, the same cancellation equilibrium survives. The guarantee of Theorem~\ref{a:thm9.1} with no tests is sharp at $Q^-$ on this restricted class. Indeed, the layer likelihood ratios relative to $Q^-$ decrease on its support and the same counting bounds apply there.

Otherwise some voter $i$ has positive probability of being the sole low, by downward closure. Under perfect tests cancel if all claim high. Else draw uniformly one low claimant, paying that voter its low loss plus $\varepsilon$ and everyone else their high losses plus $\varepsilon$. Choose $0<\varepsilon<d$ with $n\varepsilon<d(b-n+1)$. Truth implements $X^{(0)}$.

The sole low strictly prefers truth since high types always pass tests and the lottery can select the low voter. Each $j\ne i$ can face exactly the two lows $i,j$ with positive probability. Once $i$ reports truthfully, $j$ strictly prefers truth too. A high reporting low adds a name whose selection blocks passage, without increasing the rent on passage. Facing all other voters low has positive conditional probability for every supported high, giving strict preference for truth. Thus every Bayesian equilibrium attains $X^{(0)}$ on this class. Its worst prior is $Q$ by the covariance argument and physical feasibility.
\end{proof}

\subsection*{When more messages restore attainment}

\begin{theorem}[Countably many auxiliary messages]\label{a:thm9.4}
Keep the setting of Theorem~\ref{a:thm9.1}, with sincere ballots that approve at equality and the binary tests, and suppose $1<b<2$ and $a>0$. There is a rule whose messages consist of a binary claim and a number from the compact countable set $\{0,1,1/2,1/3,\dots\}$ that implements $X$ in every mixed Bayesian reporting equilibrium at any full-support prior. In particular it attains the value of Theorem~\ref{a:thm9.1} at $Q$, also when $a\ge b/n$ rules out attainment with direct claims.
\end{theorem}

\paragraph{Construction.} Express offers as increments over $\ell_i$ in units of $d$. A high claim is $H$. A low claim carries a number $\zeta\in\{0,1,1/2,1/3,\ldots\}$. The intended low claim $L$ has $\zeta=0$. Set
\[
 D=b-1,\quad \beta=b/n,\quad x=\min\{1,\beta/a\},\quad
 \omega=D/(n-1),\qquad \sigma=xD/[4(n-1)].
\]
Apply the following rules after successful tests.

\emph{No high claims.} With probability $\sum_i \zeta_i/n$ choose a name uniformly and give it one, all others $\omega$. Otherwise give everyone $\beta$. Every voter has mean increment $\beta$ and every bill equals $b$.

\emph{One high claim.} Put $\bar\zeta=\sum \zeta_i/(n-1)$ over the low claimants. Propose with probability $w=x(1-\bar\zeta/2)$, giving $H$ the amount $1+D\bar\zeta/2$ and each low claimant $\sigma(1-\zeta_i^2)/w$. Otherwise cancel. The bill fits since $wD(1-\bar\zeta/2)\ge xD/4$. All low increments are below one.

\emph{Two or more high claims.} Give each $H$ zero increment and each low claimant the same small positive increment below one fitting the cap.

\begin{proof}
A high type earns zero from any low claim. For a low type $L$ weakly beats $H$ against every combination of opponents' types and claims. With all opponents actually low and no other $H$, $L$ gives $\beta$ and $H$ gives at most $aw(1+D\bar\zeta/2)\le \beta$. A hidden high blocks the latter. With another $H$, claiming high yields zero. Against truthful opponents $\zeta>0$ cannot help either. This proves ex post truth with the desired adoption probabilities.

In any Bayesian equilibrium at most one low type uses $H$ with positive probability. Two such types would each strictly prefer $L$ on the event of all lows with the other using $H$. If just one uses $H$, that voter strictly prefers $L$ on facing any one high who reports $H$ with positive probability. If all rival highs hide, that voter profits from a small $\zeta>0$ instead, as shown below. Thus no low uses $H$.

Moving from $L$ to $\zeta>0$ gains $\omega\zeta/n^2$ whenever opponents include exactly one high and all claim low. Other no-$H$ events cost nothing. One-$H$ events cost at most $\sigma\zeta^2$, and other events cost nothing. Thus a positive probability of the first event makes some small $\zeta$ profitable. Yet if a low uses a positive $\zeta$, every rival high strictly prefers $H$ by facing that voter and all other opponents low. The low then faces no hidden high, so $L$ strictly beats every positive $\zeta$ by facing one truthful high. This eliminates all positive $\zeta$. Finally, if some high type hid with positive probability, some low type would strictly prefer a small positive $\zeta$ to $L$, and $L$ weakly beats $H$; this contradicts what was just shown. Hence no high type hides.
\end{proof}

For priors in $\mathcal P_p$ lacking full support, $R_P(X)>R_Q(X)$ by strict covariance, since the likelihood averages and $X$ are both nonconstant. A sufficiently small perturbation in the construction of Theorem~\ref{a:thm9.1} then secures the guarantee of the class.

\subsection*{Two veto holders: when the budget covers one high loss}

To see how Theorems~\ref{a:thm9.1}--\ref{a:thm9.4} interact, take two veto holders, independent losses 1 or 2 with equal probabilities, benefit 6 and budget $2+b$. Continue to require ex post truth. Reports are simultaneous, tests independent and a detected inflation cancels the vote. The planner may turn tests off. Fix sincere approval at equality unless specified. An increment means payment above 1. First-best expected gain is 3. If the adoption probabilities by high count are $(1,x,0)$, the share is $(4+6x)/12$.

\paragraph{The exceptional point.} Set $b=1$ and let false high claims clear with probability $1/2$. On two low reports give increments $(1/2,1/2)$. With one high give that name one and the other zero. Cancel on two highs. Truth is ex post optimal. A low exaggerating against a low earns $1/2$ after allowing for detection, and nobody can earn positive rent when a high is present. The selected share is $5/6$, the physical ceiling; this rule's worst reporting equilibrium is much lower.

In every admitted mechanism there is an equilibrium where everyone copies the low message strategy. When a high is present, the whole budget is needed for the losses or the profile is unaffordable. No voter can gain. Against all lows, ex post truth suffices. In this pooling equilibrium one draw can cover at most one singleton high identity, even with auxiliary messages. Thus the average singleton passage probability is at most $1/2$. Turning checks off and drawing one name uniformly to receive increment one, giving the other zero regardless of claims, attains $7/12$ in every reporting equilibrium. This verifies the exception in Theorem~\ref{a:thm9.1}. At zero fiscal slack the argument for detecting a lie in the proof of Theorem~\ref{a:thm9.5} can fail. With rejection at equality both singleton states are impossible. Positive increments below $1/2$ for both suffice to attain $1/3$.

\paragraph{A supremum under direct claims.} Set $b=3/2$ and turn checks off. Against a low the two low voters together must earn at least the sum of the two singleton passage probabilities by imitation. That sum is at most $3/2$, so the share is at most $17/24$. For $e>0$ small, give each low $3/4$ at two lows. At one high propose with probability $q<3/[4(1+e)]$, paying increments $1+e$ to the high and $1/4$ to the low. Cancel on two highs. All bills fit.

The low report weakly dominates for a low type. It is strictly better against any actual low whatever that voter's report. An understated high blocks either choice. Once lows are truthful, every high strictly prefers truth against a low and never loses by it. This proves the guarantee against mixed reporting equilibria. Sending $e$ to zero and $q$ to $3/4$ gives $17/24$. The construction also works with rejection at equality.

\paragraph{Nonattainment.} At $17/24$ the imitation bound above must bind. Each singleton high therefore earns zero truthful rent. On branches rejected under a singleton report the low type imitating that high can earn nothing extra. With direct claims, pooling on low is then an equilibrium. A high cannot gain against a low, and two highs cannot pass. A low facing a hidden high cannot earn a positive amount by reporting high. An offer accepted on the singleton report cannot cover a second high, and raising the opponent's loss cannot make a previously unprofitable rejected branch profitable. Under pooling at most one singleton identity passes per draw. This contradicts the required sum $3/2$. With rejection at equality a positive singleton probability itself requires strictly positive high rent, precluding attainment even with auxiliary messages.

\paragraph{Countably many messages.} Here is Theorem~\ref{a:thm9.4} specialized to favorable ties and these numbers. A high message is $H$, a low message carries $\zeta\in\{0,1,1/2,1/3,\ldots\}$ and $L$ denotes $\zeta=0$. With two low messages, with probability $(\zeta_1+\zeta_2)/2$ randomly permute $(1,1/2)$, otherwise give each $3/4$. With one $H$, propose with probability
\[
 w=\tfrac34(1-\zeta/2),\qquad
 \text{increments}\quad 1+\zeta/4\quad\text{and}\quad
 \frac{3(1-\zeta^2)}{32w}
\]
to the high and low respectively. Cancel on two $H$ reports. The high increment is below the cap and the remaining space suffices since $w(1/2-\zeta/4)\ge3/32$. Against truthful opponents $L,H$ are optimal. A low weakly prefers $L$ to $H$, strictly when the rival reports $H$. If the rival always claims low, a small positive $\zeta$ improves on $L$ by detecting a hidden high. Thus no low uses $H$ in equilibrium.

If any low uses positive $\zeta$, the rival high strictly prefers $H$ by sometimes earning a positive premium. The first low then strictly prefers $L$ to positive $\zeta$ by facing a truthful high. Thus no low uses positive $\zeta$. Moving from $L$ to $\zeta$ earns an extra $\zeta/8$ against a hidden high, costs $3\zeta^2/32$ against a truthful high and has no cost against a truthful low. Any positive hiding probability is defeated by sufficiently small $\zeta$. This proves attainment at $17/24$.

\paragraph{Finite truncation fails here.} Restrict this particular rule to finitely many positive $\zeta$ with minimum $\zeta_{\min}$. Let lows report $L$ and highs hide behind $L$ independently with probability $\alpha\in(0,1)$ satisfying $\alpha/(1-\alpha)<3\zeta_{\min}/4$. The gain formula rules out every available challenge. High payoffs are zero either way. This is a mixed equilibrium with strictly lower passage. The argument concerns truncations of this rule, leaving other finite mechanisms unrestricted.

\subsection*{Three values on the same mechanism menu}

Return to the conditioned uniform law of Theorem~\ref{a:thm7.2}, now requiring Bayesian truth. From here on $S=\sum_i c_i$ denotes total cost, as in Section~\ref{a:sec7}, and $T=sn$, $K=tn$, $G=gn$, with $1/2<s<t<1<g$. Begin without verification. Permit simultaneous cost reports and optional extra messages from standard Borel spaces, public lotteries over legal offers and cancellation. After the offer the voters simultaneously approve or veto. The only transfers are the posted payments conditional on passage. Welfare is $G-S$ on passage and zero otherwise. An authority commits in advance. There is no public draw before messages unless explicitly specified.

\paragraph{One admissibility test.} A rule belongs to the menu if it has a designated truthful Bayesian reporting equilibrium with sincere ballots. Allow mixed strategies and unilateral deviations in both stages. At equality designate yes for the first comparison, then repeat the entire comparison with no. For each tie convention use the same menu in all three comparisons. An off-support joint message can produce a funded offer. The cancellation reduction in Theorem~\ref{a:thm7.1} was harmless for selected truth, but is not imposed as a restriction here.

\paragraph{Beliefs and ballots.} Use independent behavioral randomization conditional on each voter's type. Use Bayesian Nash reporting and sequentially rational ballots at public offers. On the path update by regular conditional probability from the joint law of types, message strategies and public offers, conditional also on one's own type and message. After one's own unilateral message change use the same conditional law of opponents and the prescribed offer kernel. At zero-probability histories where Bayes' rule gives no restriction choose any beliefs on possible nodes when available. No calculation relies on a favorable posterior there. This is a two-stage Bayesian assessment, with a separate ballot refinement below. No claim of global trembling-hand perfection of reporting strategies is made.

\paragraph{Nesting.} Fix a rule $M$. Its designated outcome belongs to the set $E_R(M)$ of all mixed Bayesian reporting equilibria with the specified sincere ballots. These equilibria embed in the set $E_F(M)$ of equilibria with unrestricted strategic ballots: since every voter holds a veto, the sincere ballot is weakly dominant, so the designated ballot is optimal at every information set and after any report. Thus, in shares of the common benchmark,
\[
 \inf_{E_F(M)} W\le\inf_{E_R(M)}W\le W_{\rm truth}(M)
 \le\sup_{E_R(M)}W\le\sup_{E_F(M)}W.
\]
All sets are nonempty by admission. If extra restrictions destroy all equilibria, exclude the rule from that comparison and report infeasibility for an empty menu. An empty equilibrium set confers no guarantee.

The best reporting equilibrium can differ from the designated outcome of a given rule. Over the whole menu its optimum is also bounded by Theorem~\ref{a:thm7.2}. Simulate the other equilibrium's messages by drawing them from each reported type's strategy, and let ballots be sincere. This is a direct truthful rule with identical welfare. No such reduction is needed for the worst unrestricted ballot result.

\subsection*{A small lottery rules out false reports}

\begin{theorem}[Three values in the conditioned uniform economy]\label{a:thm9.5}
Consider the conditioned uniform economy of Theorem~\ref{a:thm7.2} with the menu above, a known prior and either tie convention. The supremal retained shares under selected truth, under the worst mixed Bayesian reporting equilibrium with sincere ballots, and under the worst equilibrium with unrestricted strategic simultaneous ballots are respectively
\[
 \rho_n,\qquad \rho_n,\qquad 0 .
\]
Under the ballot refinement, in which each ballot must be a best reply when every other voter casts either ballot with an independent, arbitrarily small probability and the tie convention is fixed, the last share rises to $\rho_n$. One extra nonnegative integer per voter suffices to approach the reporting value; Theorem~\ref{a:thm9.7} attains it with a different mechanism and a countable auxiliary message.
\end{theorem}

\begin{proof}
\textbf{Construction.} Use the truthful offers of Theorem~\ref{a:thm7.2}. Add to voter $i$'s cost claim $r_i$ a number $m_i\in\{0,1,\ldots\}$ with designated value zero. After all reports run the original rule ignoring integers with probability $1-\eta$, $0<\eta<1$. Otherwise select an ordered pair $i\ne j$ uniformly. Voter $i$ can change the likelihood of an extra offer to test voter $j$'s claim. Draw nonnegative prices $\pi<\pi'$ for $j$ and a vector $q$ for everyone else, with a positive density throughout the open set
\[
 0<\pi<\pi',\quad q_l>0,\qquad \pi'+\sum_{l\ne j}q_l<K .
\]
Use either of the following with equal probability, and put $\chi(m)=m/(1+m)$.

\emph{Inflated claim.} Normally cancel. If $r_j>\pi$, with probability $\chi(m_i)$ propose $\pi$ to $j$ and $q$ to the others.

\emph{Understatement.} Normally propose $\pi$ to $j$ and $q$ to the others. If $r_j<\pi$, with probability $\chi(m_i)$ increase only $j$'s offer to $\pi'$.

\paragraph{Truth is an equilibrium.} With other integers zero, being the target gives a report-independent extra lottery. Increasing one's own integer against a truthful target changes no actual passage with positive probability. In the first branch the target declines, in the second it already approves. The initial mechanism remains truthful, including when a deviation changes both messages.

\paragraph{Every equilibrium has truthful claims.} Replacing $m_i$ by $m_i+1$ never hurts. Only the designated voter's probability of acceptance can rise and all other prices stay fixed. Whenever $j$ lies, there is an open set of draws with all other offers strictly above actual costs and $\pi$ between truth and claim. For understatement take $\pi'$ just above the actual loss. For inflation choose $\pi'$ slightly above $\pi$. These sets have positive probability because $S\le T<K$. Thus a rival's lie on a positive-probability event makes this change strictly profitable in expectation, even for any mixed distribution over finite integers, so the rival would have no best reply. This contradicts equilibrium.

\paragraph{Value.} Every reporting equilibrium therefore achieves at least $(1-\eta)\rho_n$ on the two branches combined. Other equilibria can select different integers. Their extra welfare is nonnegative. Send $\eta$ to zero and use nesting for the upper bound. This proof uses the actual continuous game. No limit of equilibria from finite approximations is taken.

\paragraph{Either tie convention.} In Lemma~\ref{a:lem7.3}, at fixed own cost $v<1$ a positive-volume row has critical payment strictly above $v$ almost everywhere. Apply~\eqref{a:eq31} to $\varphi(x)=(v+\epsilon-x)_+/\epsilon$ and let $\epsilon$ decrease to zero. The new offer also has no mass at $v$. Fubini implies that rejection at ties costs no expected welfare. A type at one earns zero from any claim since offers never exceed one in that rule. In fact the first-position offer $P(v,r)$ of the construction exceeds $v$ when $v<1$ and $v+r<z$. Otherwise monotonicity forces $P=v$ to the right, while $h_1-P$ is positive to the left and nonnegative to the right, contradicting equal means; here $h_1$ is the critical first offer. The same strict coverage holds inductively for the others, since the kernel mixes inductive payments that cover strictly almost everywhere. Thus even at fixed own type below one, truthful utility is unchanged. Fewer opposing yes votes cannot improve a lie. The extra price draws have no tie atoms. The two-voter binary example above explains why ties can matter on a grid.

\paragraph{Ballot refinement and strategic ballots.} Require the best ballot when every other voter has an independent, arbitrarily small probability of casting either ballot regardless of its instructions. Fix the convention at exact indifference. A voter is pivotal with strictly positive probability at every offer, and the conditional gain from approval is the posted amount less its known cost. Taking the trembles to zero forces exactly the sincere ballots. Apply this as a restriction at the ballot stage only. The refined strategic and reporting sets now coincide. Without this restriction everyone can always veto, after every report and offer, with arbitrary reporting. A unilateral change then cannot change passage, so zero is sharp. Even if exact monetary ties must follow a fixed convention in the unverified continuous model, let everyone send fixed messages independent of cost. With others pooling, their costs have atomless conditional laws after any unilateral report and offer. They tie with probability zero. Voting no at strict comparisons and following the convention at ties is optimal given that no rival is expected to agree. This supports zero passage.
\end{proof}

\subsection*{A change of message restrictions}

For $T<n-1$ impose direct claims and mandatory cancellation outside support. Everyone claiming one is a reporting equilibrium with zero welfare. Any unilateral report remains outside support. The same obstruction applies with rich messages if they cannot override that cancellation. No conclusion at $T=n-1$ follows from this argument. This identifies an economic role for the extra offers: proposals after unsupported messages can help deter deviations at supported types.

In the smaller menu consisting of such direct rules and the positive-$\eta$ constructions of Theorem~\ref{a:thm9.5} using the optimizing baseline, the adverse supremum is genuinely unattained for $T<n-1$. In the designated equilibrium the extra lottery has a positive probability of canceling or failing inside $D_z$, and can also pass above $z$. The following argument covers both effects. Theorem~\ref{a:thm9.7} avoids this loss by leaving passage unchanged at truth.

\paragraph{Strict loss in the smaller menu.} For either tie rule let $x$ be designated adoption in a positive-$\eta$ construction. On a positive-volume subset inside $D_z$ it is strictly below one because the inflation branch cancels at zero integers. If $z=T$, this immediately lowers welfare. If $z<T$, the adjusted objective in the proof of Theorem~\ref{a:thm7.2} has strictly positive coefficient there and negative coefficient above $z$. Its unconstrained maximum is the optimum of Theorem~\ref{a:thm7.2}. Hence the designated equilibrium already falls short. All direct rules with the required cancellation have adverse value zero when $T<n-1$. This proves nonattainment for the indicated menu. Its restriction to those particular rules matters.

\subsection*{Timing matters even for a perfect check}

\paragraph{Verification experiment.} Change the technology explicitly. A costless perfect check of every report detects any incorrect loss claim and automatically cancels the entire proposal. It does not examine auxiliary messages. With a compulsory check the selected optimum is one. Pay each claim plus a common positive amount below $(K-T)/n$ on supported truthful reports, canceling outside. Lying cancels, and strict approval follows. Yet everyone filing the same fixed claim, for example zero, causes certain cancellation almost surely even after any unilateral deviation. The true conditional laws are atomless. Thus adverse reporting yields zero for every compulsory-check mechanism, with either tie convention.

If the choice between checking everybody and checking nobody is public before reporting, every announced regime can select its own worst equilibrium. Allow public mixtures over the two regimes with a truthful continuation in each. The best selected share is one. By Theorem~\ref{a:thm9.5} and the cancellation equilibrium, the adverse reporting supremum is $\rho_n$. Theorem~\ref{a:thm9.7} attains it by choosing no checks. If the draw can depend on the sealed messages, with no advance announcement, the next construction attains one even under adverse reporting.

\paragraph{Why timing matters.} A compulsory check makes a single lie fatal to the reform. If every other voter is already lying, telling the truth cannot rescue it. A privately randomized exception changes this incentive. Verification here is free and limited to an all-or-none choice. In all regimes unrestricted strategic ballots still give zero. The refined guarantee equals the reporting guarantee.

\subsection*{Full passage by sometimes skipping the test}

Keep the conditioned uniform economy, with its strict slack $T<K$ and $T>1$. Choose $\epsilon>0$ small enough that $n\epsilon<K-T$, $1+2n\epsilon<K$ and $1+n\epsilon<T$. Choose $0<\eta<1$ with $\eta K<\epsilon$. In addition to the cost claim each voter sends a nonnegative integer $m_i$ of the kind used in the proof of Theorem~\ref{a:thm9.5}.

\begin{proposition}[An optional check after sealed messages]\label{a:prop9.6}
In the conditioned uniform economy, let a costless perfect check of all cost claims be available, used for all voters or for none, where the choice may depend on the sealed messages and on randomization by the authority that is not announced. Each voter sends a cost claim and one nonnegative integer. Then a single mechanism attains full adoption in every mixed Bayesian reporting equilibrium with sincere ballots, under either ballot tie convention.
\end{proposition}

\paragraph{Rule.} After reports draw an ordered pair $i\ne j$ uniformly. Normally check everyone. Cancel if there is a false claim or if the reported vector is unsupported. Otherwise pay $r_l+\epsilon$ to each voter $l$ upon approval. With probability $\eta\chi(m_i)$ skip all checks instead. On supported reports make the same offers plus the entire remaining budget to $j$. On unsupported reports offer each voter $\epsilon$. All branches are funded, including the last one since $n\epsilon<K$.

\begin{proof}
\textbf{Designated truth.} With other integers zero and all opponents truthful, an honest voter receives surplus $\epsilon$ even if it changes its own integer. When its own number activates the exception it cannot be the target $j$. Any incorrect report earns at most $\eta K<\epsilon$, since the normal branch detects it. Thus truth with zero integers is a Bayesian equilibrium.

\paragraph{All equilibria.} Increasing one's integer never hurts. When the check would succeed, all claims are truthful and the switch preserves the challenger's receipt and approval. Otherwise the challenger had zero, and can veto. Suppose some type with cost at most $\epsilon/2$ lies with positive joint probability. There is positive probability of such a lie with all other costs also at most $\epsilon/2$. This uses positivity of the joint density on that box and independent randomization by the voters. Any rival chosen to control the switch then gains strictly by increasing its integer. The extra offers on either kind of reported profile cover all costs strictly. Thus all such low types tell the truth almost surely.

If any other type lies with positive probability, it can face all these low opponents with positive probability. They are truthful. Both the true and reported totals are below $T$ since $1+n\epsilon<T$. Target the liar and let a rival control the switch. The target receives $K-\sum_{l\ne j}(r_l+\epsilon)>1$ while all others receive strictly more than their losses. Again a rival gains strictly by raising its integer. This rules out all remaining lies. Every realized truthful offer passes.
\end{proof}

\paragraph{Checks of finite instances.} The programs of this text (Appendix~B) check the mechanism of Proposition~\ref{a:prop9.6} and the extra lottery in the proof of Theorem~\ref{a:thm9.5} in exact rational arithmetic, on random rational profiles for two, three and four voters and both tie conventions: the budget on every branch, the bound $\eta K<\epsilon$ for false claims, that a larger integer never lowers the controller's payoff, and the strict gains used in the proofs, each with a rational witness inside an open set of prices. These are checks of finite instances; the proofs cover all reports.

\subsection*{One mechanism reaches the optimum}

Return to the conditioned unit box, with $n\ge2$, $1<T<K<n$ and $G>n$. Before conditioning on $S\le T$, take independent costs with $F(v)=v^p$ on $[0,1]$ for a common $p>0$; here $p$ is the exponent of Theorem~\ref{a:thm7.6}, not the prior probability of the binary part, and $p=1$ gives uniform draws. Use the reporting game of the menu above. A voter knows only its own cost. Simultaneous private messages precede the public draw. All receipts are nonnegative, contingent on unanimous adoption and payable within $K$. There is no verification, public preplay randomization or side contract. The authority commits. Each voter can reject after seeing its offer, even after lying.

\begin{theorem}[Exact attainment in every reporting equilibrium]\label{a:thm9.7}
Under the common-exponent power law above, conditioned on $S\le T$ and known to the authority, and for either common convention at ties, a single mechanism attains the selected optimum of Theorem~\ref{a:thm7.6} in \emph{every} mixed Bayesian reporting equilibrium with sincere ballots; the optimum is attained, not only approached. A cost claim and a countable auxiliary message per voter suffice. All these equilibria implement the optimal adoption decision almost surely; transfers may differ only through reports of costs at most $\max(0,z-n+1)$, where $z$ is the optimal cutoff. Under unrestricted strategic ballots everyone always vetoing remains an equilibrium, with zero welfare.
\end{theorem}

Here the worst reporting equilibrium is evaluated under the fixed known law. Strategies are Borel behavioral kernels with independent randomization by each voter. On path, condition on own type, message and public offer by Bayes' rule. After a unilateral switch use the true conditional law of rivals and the offer kernel. At other null histories any feasible beliefs suffice. Ballots are optimal without using those beliefs. Requiring optimal ballots under small independent ballot mistakes and fixing indifference gives the same result, since each voter then has a positive chance of being pivotal. The conclusion concerns individual deviations: a binding agreement between voters can undo it (Section~\ref{a:sec10}).

\paragraph{Relation to implementation theory.} Removing unwanted equilibria with unbounded integer messages, so that some types would have no best reply, is a device of implementation theory. Serrano and Vohra (2010) use it for implementation in mixed Bayesian equilibria: exact implementation is characterized by incentive compatibility and mixed Bayesian monotonicity (their Theorem~2), virtual implementation by incentive compatibility and mixed virtual monotonicity (their Theorem~4). Implementation with small probabilities and small transfers through finite mechanisms is the method of Abreu and Matsushima (1992), Matsushima (1993) and Chen, Kunimoto, Sun and Xiong (2022). The integer messages of Theorems~\ref{a:thm9.4}, \ref{a:thm9.5} and~\ref{a:thm9.7} and of Proposition~\ref{a:prop9.6} use this device. What Theorem~\ref{a:thm9.7} adds is that it works under the constraints of the present model: every offer, including every challenge, is funded within the cap $K$, receipts are nonnegative and paid only on adoption, and each voter may veto after seeing its offer.

\paragraph{Why the construction needs a different lottery.} The construction of Theorem~\ref{a:thm9.5} dedicates some probability to testing claims even at truth. Losing any positive mass strictly inside the optimal cutoff can cost welfare. Here the regular draw always funds the optimum. It varies how a fixed bill is divided. If a voter understates its cost, some draws offer too little. A change to these draws can help the voter without hurting it on any others. For very low costs we use a different change that makes one of the new offers worth refusing.

\paragraph{Notation.} Let $z$ be the optimal cutoff of Theorem~\ref{a:thm7.6} and $B=(1+1/p)\E_0[S\mid S\le z]$. Set
\[
 \bar v=\min(1,z),\quad \underline v=\max(0,z-n+1),\quad
 l(v)=\max(\underline v,v),\quad \underline P=B-(n-1)\bar v .
\]
A cost below $\bar v$ is called active. The regular rule cancels unless all claims satisfy $r_i<\bar v$ and $\sum r_i<z$. These open upper boundaries change no truthful welfare.

\subsection*{Proof of Theorem~\ref{a:thm9.7}}

\begin{proof}
\textbf{Prices on approval.} On a regular approval let $P^*(r)$ be the deterministic vector of the construction in the proof of Theorem~\ref{a:thm7.6}, with unit widths and weights, averaged over all orders of voters. Given own report $v<\bar v$, integrate over the section $Y(v)=\{y\in[0,1]^{n-1}:\sum y<z-v\}$ using the original product law $dF_{-i}$. Write $h(y)=\min(1,z-\sum y)$ there; this is the critical offer.

\paragraph{Strict room to vary prices.} We claim: on every regular approval, $l(r_i)<P_i^*<\bar v$ for each $i$, and at every $l(v)<s<\bar v$ the difference
\[
 \Gamma_i(v,s)=\int_{Y(v)}\big[(h(y)-s)_+-(P_i^*(v,y)-s)_+\big]\,dF_{-i}(y)
\]
is strictly positive. As throughout this proof, values on a null face of a section may be filled in by the original construction before the open-boundary cancellation.

Place the voter first and write $r=\sum y$ for the sum of the others' costs, so that the critical offer is $h=\min(1,z-r)$. In the construction of Theorem~\ref{a:thm7.6} with unit widths, the remaining bill at own cost $v$ is $\lambda\mu_{n-1}(z-v)$, where $\lambda=1+1/p$ and $\mu_{n-1}(s')=\E_0[r\mid r\le s']$, and the first-position offer is $P=u_1(v)-w_1(r)$, where $u_1$ and $w_1$ are the two continuous functions solving the averaging equations of that proof. Two facts drive the argument.

First, for any increase in a nonnegative ceiling, the increase in the truncated mean $\mu_{n-1}$ is strictly smaller than the increase in the ceiling: the quantile coupling gives the weak inequality, and it is strict for a positive interval of quantiles near zero. Since $u_1$ is nondecreasing in own cost, the decreasing sum of the remaining bill and $u_1$ falls by strictly less than $\lambda$ times any positive increase in own cost.

Second, given $r$, the own cost is distributed as $h(r)U^{1/p}$ with $U$ uniform on $[0,1]$, and $\E U^{1/p}=p/(p+1)=1/\lambda$. Couple the conditional draws at two values $r<r'$ through the same $U$. Where $h$ falls, the own cost falls by $(h(r)-h(r'))U^{1/p}$, so by the first fact the second averaging equation gives $w_1(r')-w_1(r)<\lambda(h(r)-h(r'))\E U^{1/p}=h(r)-h(r')$. Where $h$ is flat, $w_1$ is flat.

Consequently $h-P=h(r)+w_1(r)-u_1(v)$ is, in each row, a strictly increasing function of $h$, and it has mean zero in the row because $P$ has the row mean of $h$. The range of $h$ in the row has endpoints $l(v)$ and $\bar v$ and is nondegenerate. Hence at its lower endpoint $P>h$ and at its upper endpoint $P<h$. Since $P$ decreases in $r$, this gives $l(v)<P<\bar v$ throughout the row. For the gap, if $P$ straddles $s$, then $(h-s)_+-(P-s)_+\ge(h-P)\one\{P>s\}$, and the mean of the right side is the covariance of $\one\{P>s\}$ and $h-P$; both decrease in $r$ and neither is constant, so this covariance is strictly positive. If $P\le s$ throughout, the gap is the integral of $(h-s)_+$, which is positive since $h$ exceeds $s$ near $r=0$. If $P\ge s$ throughout, equal means turn the gap into the integral of $(s-h)_+$, which is positive since $h$ falls below $s$ near the top of the row.

In every other order the weak bounds follow by induction. Fixing a previous cost at most one lowers the cutoff by at most one, so the lower endpoint cannot fall below $\underline v$. The averaging kernel preserves these bounds, and the convex-order property of the construction makes the gap of every order nonnegative. Jensen's inequality over orders and the weight $1/n$ on each first position prove both assertions for $P^*$. In particular $B<n\bar v$. Also $B>z$ since on the boundary $S=z$ we may choose all coordinates $z/n<\bar v$, where the same first-position argument gives strict coverage before cancellation.

\paragraph{Adding variation without changing the bill.} We want offers with full support on the relatively open set
\[
 \mathcal O(r)=\Big\{\pi\in\mathbb R^n : \sum_i \pi_i=B,\quad l(r_i)<\pi_i<\bar v\text{ for all }i\Big\}
\]
of price vectors $\pi$. The following details keep the change small in every row, including rows arbitrarily close to the last active type.

\emph{An allowance for each change.} For $k=1,2,\ldots$ consider the compact set of $(v,s)$ with $0\le v\le \bar v-1/k$ and $l(v)+1/(2k)\le s\le \bar v-1/(2k)$. On it $\Gamma_i$ has a strictly positive lower bound $\underline\Gamma_k$ common to all voters. Indeed it dominates $1/n$ times the first-position gap, which is continuous by the continuity of the two averaging functions and dominated convergence at moving section boundaries. Use $\underline\Gamma_k=1$ for an empty set. A change preserving the mean at each profile and supported within this price band affects no positive-part integral outside the band. Inside, an integrated change smaller than $\underline\Gamma_k/4$ uses at most a quarter of the original difference.

\emph{The draw.} Select $k\ge1$ with probability $2^{-k}$. If every coordinate of $P^*$ is strictly between $l(r_i)+1/k$ and $\bar v-1/k$, let $\Pi$ be uniform on the slice of the bill hyperplane inside these same intervals. Otherwise pay $P^*$. When the slice is used, draw $\Pi$ with probability $\epsilon_k$ and otherwise pay
\[
 (P^*-\epsilon_k\E \Pi)/(1-\epsilon_k).
\]
Choose $0<\epsilon_k<1/4$ with $2\epsilon_k<\min(1/(2k),\underline\Gamma_k/4)$. All compensating coordinates remain in the wider band. The mean stays fixed, the total remains $B$ and the change in any positive-part integral is at most $2\epsilon_k$. The mixture leaves at least three quarters of each original gap. For large enough $k$ every prescribed relatively open neighborhood in $\mathcal O(r)$ receives positive mass. Integration of slice indicators in the first $n-1$ coordinates gives measurable probabilities and means.

\emph{A reusable test.} In a voter's own row we can now replace a fraction $0<\alpha_k<\min(1,\underline\Gamma_k/4)$ of any set of draws by new draws preserving that voter's conditional mean, provided its old and new prices all lie in the wider band above and $v\le \bar v-1/k$. Each test is used separately. The new row still has the critical mean and is bounded by the critical positive-part integrals for every true type. This suffices even if the other voters sometimes reject.

\paragraph{Challenges.} Each message specifies a cost claim, a monitor number $m_i\in\{0,1,\ldots\}$ and either no challenge or one of the tests below with an integer $N\ge2$. All messages are simultaneous. Afterward choose a voter $i$ uniformly. If $i$ did not challenge, run the regular rule. Otherwise use its test with probability $1-1/N$. On the residual branch choose $j\ne i$ uniformly. With probability $\chi(m_j)=m_j/(1+m_j)$ offer prices with a positive density throughout the open positive budget simplex $\sum q_i<K$. Otherwise cancel.

\emph{No challenge in equilibrium.} Increasing one's monitor number has no cost. Any positive probability of a challenge would make this increase strictly profitable for a rival on a positive-probability event. The residual branch has positive probability at every finite $N$, and $S\le T<K$ gives an open set of strictly profitable offers. Integrating proves the same conclusion for any mixed messages. Hence all equilibria use the regular rule. At any such equilibrium a unilateral test that improves expected utility in the focal branch yields a profitable deviation for sufficiently large $N$, since utilities are bounded and the residual branch gives at least zero after a veto.

\emph{Admissibility of tests.} We require a test to give its sender no more than truthful interim utility against truthful opponents, for every true cost and every cost claim of the sender, conditional on being chosen. Suppose that every other voter reports truthfully, uses monitor zero and does not challenge. Then a unilateral deviation that combines any cost claim with a challenge cannot help: on the focal branch the test pays at most the truthful utility and the residual branch cancels, and on every other branch the ordinary reporting test applies. For the price changes of the reusable test, enlarge the section to $Y(v)$, apply the critical positive-part bound and discard zero terms. Every term with $h(y)>u$ lies in $Y(u)$ and inside the actual support at true cost $u$. Equal means give the truthful payoff there. This is the veto argument after Lemma~\ref{a:lem7.3}. All regular prices exceed the reports, so it works at either tie convention. The positive option below does not depend on claims. The last test, in the paragraph on inflated claims, leaves the regular payoff at the sender's claim unchanged, which is at most the truthful utility, and its extra proposals fail against a truthful target.

\emph{A strictly positive option.} For each rational $0<s<\bar v$, permit a test independent of claims paying the sender $s$ and the others fixed strictly positive amounts totaling less than $K-s$. Use this offer only with probability
\[
 \gamma_s=\frac{1}{1+K}\int_{Y(s)}(h(y)-s)\,dF_{-i}(y)>0
\]
and otherwise cancel. This is admissible since every true type $u<s$ has at least the displayed integral before division by $1+K$ as its unnormalized truthful utility. A type $u\ge s$ cannot gain. Against any opposing reports an active type can choose $s>u$ and earn strictly positive utility when the other actual costs are small. Thus almost every active type earns positive utility in equilibrium.

\paragraph{Understatements.} Consider any equilibrium. Almost every message used by an active type gives it strictly positive expected payoff. Otherwise replacing the zero-payoff messages by the positive option would help. Equivalently, sample one's prescribed message and change it only where the conditional gain is positive. This argument works for mixed strategies. It suffices to give countably many tests improving on the union of all problematic type and message events.

\emph{First case.} Let the true cost $u$ exceed both $\underline P$ and $l(v)$ for a claim $v$. Choose rationals
\[
 l(v)<s_0<s_1<s_2<u,\qquad s_1>\underline P .
\]
In a regular approval draw prices $P$ and independently redraw prices $\tilde P$ at the same claims. On $s_1<P_i<s_2<\tilde P_i$, with all three own prices $s_0,P_i,\tilde P_i$ in the wider band of the reusable test, change a fraction $\alpha_k$ of these draws. Use $\tilde P$ with probability $(P_i-s_0)/(\tilde P_i-s_0)$ and otherwise use $P$ with only the sender's price reduced to $s_0$. Leave any savings unused. Require $v\le \bar v-1/k$ and leave all other draws alone. This preserves the sender's mean for each pair of draws. The original changed outcomes pay it zero after a veto. It can never lose.

Wherever a regular draw earns positive utility, a redraw can do so with positive conditional probability for the relevant opponents. There is also positive probability of an independent own price in $(s_1,s_2)$. Starting at a profitable vector, reduce that price and distribute the difference among the others below $\bar v$. There is room since $s_1>\underline P=B-(n-1)\bar v$. This gives a relatively open set. Some finite $k$ captures a positive probability of improvement. No such understatement can occur with positive probability.

\emph{Second case.} Now $l(v)<u\le \underline P$. On a regular approval with all actual types active, all rivals approve every regular draw almost surely. Costs above $\max(\underline P,\underline v)$ cannot be understated by the first case, costs at or below $\underline v$ are covered, and every price exceeds $\underline P$ since the other $n-1$ prices are below $\bar v$. Inactive rivals reject every regular draw.

Choose a rational $l(v)<s_0<u$. Use the same test whenever $s_0<P_i<\tilde P_i$ inside the band, dropping the two intermediate rational cutoffs. With active rivals the old rent is $P_i-u$. The new expected rent increases by the low-price probability times $u-s_0$, because the sender vetoes that branch. With any inactive rival the sender cannot lose. The open price set has positive variation in each coordinate since $n\ge2$. Positive original payoff therefore supplies a strict gain for some $k$. This rules out the remaining understatements across $\underline v$.

\paragraph{Inflated claims.} \emph{The last test.} Nominate a rival $j$. Keep every regular approval unchanged. On a regular cancellation draw prices with positive density throughout the open budget simplex, proposing them only if $q_j<r_j$. Otherwise cancel. Against a truthful target the extra proposal fails, so the test is admissible. Against any messages the change can never hurt the sender. Whenever a regular cancellation coincides with $r_j>c_j$, there is an open set with $c_j<q_j<r_j$, all other prices above actual losses and total below $K$. Hence this event must have probability zero in equilibrium.

Suppose an active voter of cost $u$ reports $v>\max(u,\underline v)$. There is a positive-volume open set of other actual costs in $(\underline v,\bar v)^{n-1}$ with sum strictly between $z-v$ and $T-u$. Indeed
\[
 z-v<(n-1)\bar v,\qquad (n-1)\underline v\le z-\bar v<T-u,\qquad z-v<T-u .
\]
The first inequality uses $v>\underline v$ and the definition of $\bar v$ (if $\bar v=z$ use $v>0$). The first part of the second inequality follows from $z\le n$; the strict part uses $u<\bar v$ and $z\le T$. The third uses $v>u$ and $z\le T$. Independence before conditioning and independent randomization by the voters give such opponents positive probability. By the paragraph on understatements they report at least their true costs almost surely. Thus the inflated claim forces cancellation on this event. The last test excludes it.

\paragraph{Conclusion.} Every active voter above $\underline v$ now reports truthfully. Lower types can only move within $[0,\underline v]$. Whenever $\underline v>0$, one such cost or claim puts the sum at most $\underline v+n-1=z$. With all costs active, all other claims are strictly below one, so the inequality is strict. Prices exceed $\underline v$. These changes therefore leave the decision and actual consent intact.

An inactive voter has cost at least $\bar v$ and cannot approve a regular offer. The efficient cutoff also excludes such profiles almost surely. On all remaining profiles the rule implements exactly the optimum. Truth with zero monitor numbers and no challenges is itself an equilibrium by admissibility, so the guarantee is attained.
\end{proof}

\subsection*{What the result leaves unchanged}

The proof uses unbounded auxiliary integers, the ability to propose after unsupported claims and the strict slack $T<K$. It imposes no fines and requires no report verification. Mandatory cancellation outside support still gives zero when $T<n-1$, by the argument in the paragraphs on a change of message restrictions above. Under unrestricted strategic ballots a new challenger cannot force others to vote yes. The result concerns welfare and passage, without requiring identical transfers in every equilibrium.

\subsection*{How verification and voting affect welfare}

Return to the conditioned uniform law with $1/2<s<t<1<g$, and write $\rho_n$ for the share of Theorem~\ref{a:thm7.2}. Each cell of Table~\ref{a:tab9} gives the best guarantee over the stated class. Fix the same tie convention throughout any row. The institution can choose a different mechanism in each column.

\begin{table}[ht]
\centering
\caption{Best guarantees in the conditioned uniform economy with a known prior. The first two columns use sincere ballots; the last allows strategic simultaneous voting.}\label{a:tab9}
\small
\begin{tabular}{p{0.42\linewidth}ccc}
\toprule
\raggedright Institution & Truth & Worst reports & Worst ballots\\
\midrule
\raggedright Unverified, rich messages & $\rho_n$ & $\rho_n$ & 0\\
\raggedright Direct claims and cancellation outside support, $T<n-1$ & $\rho_n$ & 0 & 0\\
\raggedright Compulsory perfect checks & 1 & 0 & 0\\
\raggedright Public choice of all or none & 1 & $\rho_n$ & 0\\
\raggedright Choice after claims, not announced & 1 & 1 & 0\\
\bottomrule
\end{tabular}
\end{table}

If each voter chooses a best response to small independent ballot mistakes, and the tie convention is fixed, the last column equals the middle one. All comparisons use a known prior.

\paragraph{Where the maximum is attained without verification.} Theorem~\ref{a:thm9.5} approaches $\rho_n$ using occasional changes to the adoption decision. Theorem~\ref{a:thm9.7} attains it by allowing challenges that stay off the equilibrium path. A compulsory cancellation rule can remove precisely the offers needed to detect false reports. For $T<n-1$, a profile of maximal claims then blocks every unilateral attempt to restore an offer.

\paragraph{With verification.} Perfect compulsory checks give full passage at truth. They also give each voter a reason to ignore a false claim by a rival, since correcting one's own claim cannot prevent cancellation. A public choice can preserve $\rho_n$ by choosing no checks. The mechanism of Proposition~\ref{a:prop9.6} makes its choice after reading the claims and achieves one in every reporting equilibrium.

\paragraph{Communication limits.} On the smaller menu of direct rules with mandatory cancellation and the constructions of Theorem~\ref{a:thm9.5}, the adverse value $\rho_n$ can be a strict supremum when $T<n-1$, which requires $n\ge3$. A similar distinction appears with binary costs. At $b=3/2$ the direct rules of the two-voter example approach $17/24$, while the countable construction there attains it under favorable ties. Finite truncations of that particular construction admit new equilibria.

\paragraph{An example.} For two voters with $T=1.3$, $K=1.6$ and $G=3$, the example after Theorem~\ref{a:thm7.4}, the first row gives $95.43757\%$ under both truthful and worst reporting equilibria with sincere ballots (Theorem~\ref{a:thm9.7} with $n=2$ and $p=1$). Section~\ref{a:sec10} allows voters to coordinate: here $K=1.6$ is below twice the expected total loss, so if the rule must also resist a binding agreement of both voters to divide the receipts, no rule passes with positive probability and the share falls to zero, even though each voter can reject an unfavorable offer (Theorem~\ref{a:thm10.3}).

\section{Coalitions and joint deviations}\label{a:sec10}

\subsection*{Three cost levels: the middle type breaks the binary argument}

To compare individual and joint deviations, start with two voters on the grid $\{0,1/2,1\}$. Take independent uniform grid costs and condition on $S\le 2s$. For this calculation measure money in half units. Costs are $0,1,2$, $G=6$, $1/2<s<3/4$, $K=2+d$ with $0<d\le2/3$, and $s<t=(2+d)/4$. The bounds on $s$ only fix the support: exactly the six ordered profiles with total at most two are supported, and they have equal probability. There are no checks, ties favor approval and truth is Bayesian. The sum of the six first-best gains is 28.

\begin{theorem}[The middle type breaks the binary argument]\label{a:thm10.1}
With one auxiliary nonnegative integer per voter, as in the proof of Theorem~\ref{a:thm9.5}, selected truth and the adverse reporting supremum both give the retained share
\[
 \frac{16+12z}{28},\qquad z=\frac{2+3d}{3(2-d)}.
\]
The same selected value is attained by a direct mechanism that at $d=1/2$ also has a strictly worse pure reporting equilibrium.
\end{theorem}

\begin{proof}
\textbf{Upper bound.} Write $x_j$ for mean adoption at total $j$. Sum a voter's truthful rents over the opponent types compatible with own type $k$, without normalizing, to obtain $U_k$. Write $X_k$ for the corresponding sum of adoption probabilities. The sections are nested, so imitation and veto imply $U_0\ge U_1+X_1$, $U_1\ge U_2+X_2$ and $U_2\ge0$. Summing gives at least $X_1+2X_2$ rent per voter. This is the voter's own loss, summed over the profiles and weighted by passage. Total payments are total rents plus total losses, so across the profiles the total expected bill must cover twice the total realized losses weighted by passage. The bill is at most $K$ on each adopted draw, so $K(x_0+2x_1+3x_2)\ge2(2x_1+6x_2)$, that is,
\[
 (2+d)x_0+2d x_1\ge3(2-d)x_2 .
\]
With $x_0,x_1\le1$ this proves $x_2\le z$; here $z\le1$ exactly when $d\le2/3$. The retained share is $(6x_0+10x_1+12x_2)/28\le(16+12z)/28$.

\smallskip\noindent\textbf{The adverse supremum.} The adverse supremum follows from the construction in the proof of Theorem~\ref{a:thm9.5}, applied to the direct mechanism below. That proof uses only a truthful base rule, challenge prices with a positive density on $\{\pi'+\sum_l q_l<K\}$ and strict slack on the support; here every supported total is at most $2<K$. Every reporting equilibrium is at most the selected value by simulating its messages.

\smallskip\noindent\textbf{A direct optimizer.} Use the following table and transpose when types are reversed. Cancel otherwise, including all unsupported reports. The right-hand column will be used for the coalition comparison, with $y=1/[3(1-d)]$.

\begin{center}\small
\begin{tabular}{@{}c c c@{}}
\toprule
Reports & Individual truth & With coalition resistance\\\midrule
$00$ & $(1+d/2,1+d/2)$ & $(1+dy/2,1+dy/2)$\\
$01$ & $(1+d-z(1-d/2),1+z(1-d/2))$ & $(1+y(3d/2-1),1+y(1-d/2))$\\
$02$ & $(d,2)$ & $(d,2)$\\
$11$ & $(1+d/2,1+d/2)$ & $(1+d/2,1+d/2)$\\
\bottomrule
\end{tabular}
\end{center}
Adopt with certainty for totals zero and one. At total two use probability $z$ in the middle column and $y$ in the right column. Each draw covers the reported losses. Total payments in the middle column are $K$ and in the right column are $2+dy$ below total two and $K$ at two.

\smallskip\noindent\textbf{Checking both columns.} Write $a=z$ or $y$. For a low the unnormalized payoffs from reports $0,1,2$ are $1+2a,1+2a,2a$. The middle type earns $a$ from either 1 or 2. Reporting 0 yields at most $d/2$ in the first mechanism and $dy/2$ in the second, since the $01$ payment to the zero type never exceeds one. Both bounds are at most $a$. A high faces only a low and earns zero whatever the report. These comparisons include the right to reject each individual offer.

\smallskip\noindent\textbf{A worse equilibrium at $d=1/2$.} Fix $d=1/2$ in the first mechanism. Let both voters report 0 if low and 2 otherwise. A middle type facing a low earns $z$ from reporting 2 and only $z(1-d/2)$ from 1. Facing another middle, both reports fail. Claiming low gives at most $d/2$ across these two states. A low facing this strategy obtains $1+d/2+2dz$ from truth, $1+z(1-d/2)$ from 1 and $2z$ from 2. Truth is optimal by substitution. A high remains indifferent. Thus the middle types pool upwards and the $11$ profile never passes. This breaks the binary dominance argument: even when truthful reports are optimal on average, a middle voter strictly gains by inflating against a low opponent. The selected share is $19/21$ and this equilibrium yields $(6+18z)/28=5/7$.
\end{proof}

\subsection*{Binding agreements: a sharp coalition cost on the grid}

\paragraph{Coalition convention.} Separately impose resistance of the selected truthful plan after the entire electorate verifiably shares costs. They can sign a binding contract before reports, redistribute actual receipts only on adoption, and condition transfers on their own documented reports and the public offer. No outside subsidy is available. With a bill $B$ and actual total $S$, the group can realize $[B-S]_+$ by refusing an inadequate offer and otherwise covering each cost and dividing the surplus. A strict expected improvement of the sum can make everyone strictly better by fixed surplus shares. The contract can divert a unilateral report deviator's receipts to compliant members, so deviating earns at most zero. Compliant ballots maximize each voter's payoff after redistribution. The subsections below vary group size and enforcement. Collusion among privately informed agents was studied by Laffont and Martimort (1997, 2000) and Che and Kim (2006); in the present model receipts are nonnegative, paid only on adoption and capped on every draw, and every voter can refuse the offer.

\begin{theorem}[A sharp coalition cost on the grid]\label{a:thm10.2}
In the grid economy of Theorem~\ref{a:thm10.1}, with the coalition convention added to individual Bayesian truth, the sharp selected share is $(16+12y)/28$, where $y=1/[3(1-d)]$. At $d=1/2$ the share falls to $6/7$.
\end{theorem}

\begin{proof}
Let $R_j$ denote average truthful aggregate rent at total $j$. Copying the reports at total $i$ gives $R_j\ge R_i+(i-j)x_i$ by the preceding contract. Thus
\[
 2x_1+6x_2\le R_0+2R_1+3R_2
 \le 2x_0+2x_1+6R_2\le 2x_0+2x_1+6d x_2 .
\]
The first inequality is the rent bound in the proof of Theorem~\ref{a:thm10.1}, summed over the six profiles. The second uses $R_0\le R_2+2x_0$ and $R_1\le R_2+x_1$ from the copying inequality, and the third uses $R_2\le d\,x_2$ from the cap. Hence $6(1-d)x_2\le2x_0\le2$ and $x_2\le y$; here $y\le1$ because $d\le2/3$. In the right column of the table in the proof of Theorem~\ref{a:thm10.1} the group chooses between bills $2+dy$ for sure and $2+d$ with probability $y$. The former is weakly better at all totals and they tie at two. Truth resists every joint deviation. At $d=1/2$, $y=2/3$ and the share is $6/7$.
\end{proof}

\subsection*{The grand coalition: when a coalition eliminates all passage}

Return to the continuous uniform law of Theorem~\ref{a:thm7.2} with approval at equality. Keep individual Bayesian truth and add the grand-coalition test of the coalition convention, with no verification. This is a separate test on selected truth. Write $T=sn$ for the ceiling on total cost, $\mu=\E S$ and $F,f$ for the distribution and density of the conditioned total $S$.

\begin{theorem}[When a coalition eliminates all passage]\label{a:thm10.3}
If $K<2\mu$, every rule passing the coalition test has zero expected adoption. Cancellation attains this bound. At $K=2\mu$ any such rule has constant adoption probability almost everywhere. For $K\ge2\mu$ the full-coverage contract of Theorem~\ref{a:thm7.2} passes the coalition test. Thus the sharp selected share jumps directly from zero to one for every $n\ge2$.
\end{theorem}

\begin{proof}
For each joint message let $B$ be the random offered total, taking $B=0$ on cancellation. Define
\[
 R(v)=\sup_{\text{joint messages}}\E[(B-v)_+] .
\]
Randomizing messages cannot improve the supremum. As a supremum of convex, nonincreasing, one-Lipschitz functions, $R$ has these three properties. Truth must give aggregate expected rent $R(S)$, or a contract strictly improves everyone's payoff. Copying a truthful plan at total $v$ and accepting its successful draws if profitable gives a supporting line with slope minus its adoption probability: $R(w)\ge R(v)-(w-v)x(v)$ for all $w$. Thus almost everywhere that probability is $x(v)=-R'(v)$, nonincreasing, and it depends almost everywhere only on the total. Write $x_T=x(T-)$ using a monotone version. A truthful plan at total $v$ gives aggregate rent at most $(K-v)x(v)$, so continuity of $R$ and the cap give $R(T)\le(K-T)x_T$.

The individual rent inequality of Theorem~\ref{a:thm5.1} applies to the original truthful play under this law and gives $\E[R(S)]\ge\E[S\,x(S)]$. Integrating $R(v)=R(T)+\int_v^T x(w)\,dw$ gives $\E[R(S)]=R(T)+\int_0^T x(w)F(w)\,dw$, and hence
\[
 (K-T)x_T\ge R(T)\ge\int_0^T(v f(v)-F(v))x(v)\,dv
 =(2\mu-T)x_T+\int_{(0,T)}J(u)\,d(-x)(u),
\]
where $J(u)=\int_0^u(2v-u)f(v)\,dv=\int_0^u(vf(v)-F(v))\,dv$. The last equality follows by writing $x$ as its terminal value plus the mass of its subsequent decreases, $x(v)=x_T+\int_{(v,T)}d(-x)(u)$, and using $\int_0^T(vf-F)\,dv=2\mu-T$. Hence
\[
 (K-2\mu)x_T\ge\int_{(0,T)}J(u)\,d(-x)(u).
\]

For every $0<u\le T<n$, $J(u)>0$. Substituting $v\mapsto u-v$ on $(u/2,u)$ gives
\[
 J(u)=\int_0^{u/2}(u-2v)\bigl(f(u-v)-f(v)\bigr)\,dv .
\]
The unconditioned sum density is symmetric about $n/2$ and strictly increases up to that center. This holds for the triangular two-voter density. Convolution with one more uniform gives derivative $f_n(v)-f_n(v-1)$ for the next density, positive before its center by symmetry, with densities extended by zero. Pairing $v<u/2$ with $u-v$ therefore gives greater density at the latter point: if $u-v\le n/2$ this is monotonicity, and if $u-v>n/2$ then $f(u-v)=f(n-u+v)$ with $v<n-u+v<n/2$. Conditioning rescales both equally. If $K<2\mu$, the last display forces $x_T=0$ and no decrease of $x$ on $(0,T)$, so $x=0$ almost everywhere; at $K=2\mu$ it forces $x$ to be constant almost everywhere. This proves both necessity claims. When $K\ge2\mu$, the contract of Theorem~\ref{a:thm7.2} pays a fixed total $2\mu$ on every supported profile and cancels elsewhere, and its offers cover each cost (Lemma~\ref{a:lem7.3}), so the truthful aggregate rent is $2\mu-S=R(S)$. No deviation can increase total receipts or avoid an unpaid loss.
\end{proof}

At $n=2$, $s=0.65$, $t=0.8$, one has $\mu=1873/2265>0.8$, so $K<2\mu$ and no rule passes the coalition test with positive adoption. For fixed $1/2<s<t<1$, $\mu/n\to1/2$, so the zero result holds for all sufficiently large electorates.

\subsection*{Smaller coalitions: one smaller group can cost welfare}

Use the power distributions of Theorem~\ref{a:thm7.6} with a common $p>0$, arbitrary widths $w_i$ and $\lambda=1+1/p$. Unit widths and $p=1$ recover the uniform law. Take $0<T<K$, $G>T$, interim individual truth, no verification, sincere vetoes and approval at equality. Integrals use the independent law $P_0$ before conditioning on $S\le T$. A group $C$ of $k$ voters shares its own costs, enforces joint reports and redistributes its adoption receipts as in the coalition convention. Outsiders remain truthful. Higher conditional expected total rent suffices for a strict gain for all members, since they can share nonnegative surplus in fixed proportions. Write $z$ for the optimal individual cutoff of Theorem~\ref{a:thm7.6}; $z<T$ means that the budget binds.

\begin{theorem}[One smaller group can cost welfare]\label{a:thm10.4}
Suppose the optimal individual cutoff satisfies $z<T$ and $z\le b=\sum_{i\in C}w_i$, with $2\le k<n$. Then requiring resistance to even this one group strictly lowers the supremum of welfare. The result allows arbitrary offer lotteries and mixed reports.
\end{theorem}

\begin{proof}
\textbf{Notation.} Write $v$ for the group total, $V,f,M$ for its distribution function, density and truncated first moment $M(u)=\int_0^u vf(v)\,dv$ under $P_0$, and $V_o,f_o$ for the distribution function and density of the outsiders' sum. Average over group decompositions at $v$ and integrate over outsiders with total at most $T-v$, without dividing by their volume. Call the resulting adoption mass $X(v)$ and sum of truthful member rents $U(v)$; with adoption and rents extended by zero outside the support, $X(v)=\E_0[x\mid v]$ and $U(v)=\E_0[\sum_{i\in C}u_i\mid v]$. Both vanish on empty sections.

\smallskip\noindent\textbf{Step 1: two rent bounds.} The individual rent bound in the proof of Theorem~\ref{a:thm7.6}, $\int U_if_i\ge\int X_iF_i$ with $F_i(v)/f_i(v)=v/p$, applied to the members and summed, gives
\[
 \int_0^b (v/p) f(v)X(v)\,dv\le \int_0^b f(v)U(v)\,dv.
\]
Let $D_h(v)$ count the adoption mass restricted to $S>T-h$, except on $v>b-h$ where it counts all of $X(v)$. Extend $U$ by zero beyond $b$. For almost every $v,h>0$ with $v<b$,
\[
 U(v)\le U(v+h)+hX(v)+K D_h(v).
\]
Indeed a group at $v+h$ can simulate a random group of total $v$. On a successful copied draw it loses at most $h$ relative to that group's rent, since it can refuse. The outsider states with $S\in(T-h,T]$ for the group at $v$ are missing for the group at $v+h$, and they cost at most $K$ per adoption. On the terminal strip $v>b-h$ use $U\le KX$. Integrating over decompositions gives this comparison even for almost-everywhere incentives.

\smallskip\noindent\textbf{Step 2: a sign used twice.} For any independent positive densities $f_i$ with distribution functions $F_i$ on the same intervals, set $H_C=\sum_{i\in C}(c_i+F_i(c_i)/f_i(c_i))$. For $0<u<b$,
\[
 J(u)=\int_{v\le u}(H_C-u)\,dP_0>0 .
\]
Fix the other members' costs and integrate coordinate $i$ up to $d_i=\min(w_i,u-v+c_i)$, where $v$ is the group total. Since $c_if_i(c_i)+F_i(c_i)$ is the derivative of $c_iF_i(c_i)$, this gives $d_iF_i(d_i)$, which is also the integral of the constant $d_i$. Thus we can replace $H_C$ in the integral by $\sum_{i\in C} d_i$. In the interior at $v<u$, the excess $\sum(d_i-c_i)=\sum\min(w_i-c_i,u-v)$ exceeds $u-v$: if some term equals $u-v$, the others are positive because at least two widths remain positive; otherwise the sum is $b-v>u-v$ because $b>u$. For the power laws, $H_C=\lambda v$ and $J(u)=\lambda M(u)-uV(u)$.

\smallskip\noindent\textbf{Step 3: iteration.} Iterate the inequality for $U$ until its argument exceeds $b$, integrate against $f$ and change variables. For almost every $h$, with all integrals over $[0,b]$ and $f$ extended by zero,
\[
 \int ((v/p)f-W_h)X\le (K/h)\int W_h D_h,\qquad
 W_h(v)=h\sum_{j\ge0} f(v-jh).
\]
As $h\downarrow0$, $W_h\to V$ in $L^1$. This is uniform convergence of Riemann sums for continuous densities supported inside $(0,b)$. Approximation gives the general case since the map $f\mapsto W_h$ has $L^1$ norm at most $b+h$ on the interval.

\smallskip\noindent\textbf{Step 4: near optimality forces the cutoff.} Write $x(c)$ for adoption extended by zero outside support, $x^*=\one_{S\le z}$, $D=\int |S-z|\,|x-x^*|\,dP_0$ and $\beta=(G-z)/(\lambda z-K)$. Since the budget binds at $z$, $\lambda\E_0[S\mid S\le z]=K$, so $\lambda z>K$ and $\beta>0$. Every rule satisfying the individual constraints has $\E_0[(\lambda S-K)x]\le0$ by the proof of Theorem~\ref{a:thm7.6}, with equality at $x^*$. Since $G-S-\beta(\lambda S-K)=(1+\lambda\beta)(z-S)$, subtracting these adjusted objectives gives an unnormalized welfare loss
\[
 \E_0[(G-S)x^*]-\E_0[(G-S)x]\ge(1+\lambda\beta)\E_0[(z-S)(x^*-x)]=(1+\lambda\beta)D .
\]
Near optimality therefore forces $x\to x^*$ in $L^1(P_0)$ by excluding a shrinking band around $z$: for every $e>0$, $\int|x-x^*|\,dP_0\le P_0(|S-z|<e)+D/e$.

\smallskip\noindent\textbf{Step 5: the limit.} Suppose the supremum under resistance to $C$ were equal to the individual optimum, and take a sequence of rules resisting $C$ whose welfare approaches it. Fix $h<T-z$ in the intersection of its countably many full-measure sets. The integrals of Step~3 converge to those for $x^*$. Indeed $X,D_h$ converge in $L^1(f\,dv)$ and are bounded by one, and the finite measure $W_h\,dv$ is absolutely continuous with respect to $f\,dv$. Now $X^*(v)=V_o(z-v)$, and $x^*$ adopts only when $S\le z<T-h$, so only the terminal strip remains on the right. There $X^*\le V_o(z-b+h)\le V_o(h)$ since $z\le b$. Also $\int_{b-h}^b W_h\le h$ by summing adjacent intervals. So the right side of Step~3 is at most $KV_o(h)$, which tends to zero with $h$. Sending $h$ to zero would imply
\[
 0\ge\int ((v/p)f-V)X^*
 =\int_0^b [\lambda M(u)-uV(u)] f_o(z-u)\,du>0.
\]
Integration by parts gives the identity, since $\lambda M(u)-uV(u)=\int_0^u((v/p)f-V)\,dv$ and $V_o(0)=0$. The bracket is $J(u)$, positive by Step~2, and the second density is positive on a nonempty subinterval. This contradiction proves the theorem.
\end{proof}

\paragraph{A three-voter certificate.} With unit uniforms take $k=2$, $T=7/4$, $K=35/16$, $G=9/2$. Then $z=3/2$, the individual share is $1744/2281$ and the last integral is $31/192$. At $h=1/64$ the triangular density gives $|W_h-V|\le2h$ by bounded variation and $W_h/f\le5$ up to $T$ (below one use $v+h$, above one use $f\ge1/4$). The inequality of Step~3 holds for almost every $h$, and both sides are continuous in $h$ for the triangular density, since $f(0)=0$ and $W_h$ is continuous in $h$; this permits $h=1/64$. There is no terminal adoption. Thus the right side is at most $5KD/[h(T-z-h)]$. On the left replacing $W_h$ by $V$ against $X^*$ costs at most $3h$. Replacing $X$ by $X^*$ costs at most $5\int|x-x^*|\,dP_0\le5(2e+D/e)$ since the total density is bounded by one. At $e=1/200$,
\[
 \frac{31}{192}\le 3h+5(2e+D/e)+\frac{5KD}{h(T-z-h)} .
\]
Thus $D\ge31/1913600$. With $\beta=48/13$ and first-best integral $2281/1024$, the retained share falls by at least $13516/221656175$. This is a lower bound on the loss.

\subsection*{Group information: when everyone can sign an agreement}

\phantomsection\label{a:sec10grand}
\paragraph{Grand coalition with general densities.} \emph{Allow arbitrary independent positive densities before conditioning, with $0<T<\sum w_i$. Set $C$ equal to the electorate and $B(T)=\E_0[H_C\mid S\le T]$. If $K<B(T)$ the only possible welfare is zero. At equality adoption must be constant almost everywhere. For power laws with arbitrary exponents $p_i>0$, even different ones, the sharp share is therefore zero below $B(T)$ and one at or above it.}

\begin{proof}
Apply the argument of Theorem~\ref{a:thm10.3}, using the sign of $J$ from Step~2 of the proof of Theorem~\ref{a:thm10.4}. The best aggregate expected rent $R(v)$ at cost $v$ is the supremum over joint plans of the expected positive part of the offered total less $v$, counting cancellation as zero. Thus $R$ is convex, weakly decreasing and one-Lipschitz. Truth attains it. Copying a truthful plan and taking its successful draws when profitable gives a supporting slope equal to minus its adoption probability. Hence adoption is $x(v)=-R'(v)$ almost everywhere. With $x_T=x(T-)$, the cap gives $R(T)\le(K-T)x_T$ by limits. The individual bound $\int U_if_i\ge\int X_iF_i$ in the proof of Theorem~\ref{a:thm7.6} holds for any such densities: the backward difference quotient $(F_i(v)-F_i(v-h))/h$ converges to $f_i$ in $L^1$ by translation continuity, and here $U_i$ is bounded by the hard cap. It gives
\[
 \int_{S\le T}R(S)\,dP_0\ge\int_{S\le T}(H_C-S)x(S)\,dP_0 .
\]
Write $x$ as $x_T$ plus its remaining decreases and $R(v)=R(T)+\int_v^T x(u)\,du$. The term in $x_T$ is $x_TV(T)(B(T)-T)$, and each unit drop at $u$ contributes $J(u)=\int_{S\le u}(H_C-u)\,dP_0$. Thus
\[
 (K-B(T))V(T)x_T\ge\int_{(0,T)}J(u)\,d(-x)(u).
\]
Positivity of $J$ proves the claims. For powers, the fixed total $B(T)$ of Theorem~\ref{a:thm7.6} covers every supported profile and cannot be improved jointly. No sufficiency for arbitrary densities is inferred.
\end{proof}

\subsection*{Pairs without contracts}

Return to the conditioned uniform law with $1/2<s<t<1<g$, where $s=T/n$, $t=K/n$ and $g=G/n$. All voters learn the costs before reporting. The authority receives no disclosure. Each designated message depends only on the sender's cost. Require individual truth at every supported profile. Keep sincere vetoes and approval at equality. No transfers between voters or enforceable reporting instructions are available. A blocking plan must strictly benefit both members and be a Nash equilibrium for the members against truthful outsiders. Each can change its report independently and refuse any offer.

\begin{theorem}[Pairs without contracts]\label{a:thm10.5}
In the conditioned unit uniform family, suppose that truthful passage and truthful payments are deterministic functions of the reported profile (no lotteries). Then among such mechanisms resisting every pair, fixed offers $t=K/n<1$ to every voter are optimal. Write $V_n,M_n$ for the distribution function and truncated moment of the unconditioned total. The exact share is
\[
 \frac{t^n[G V_n(T/t)-t M_n(T/t)]}{G V_n(T)-M_n(T)} .
\]
At $n=2$, $T=1.3$, $K=1.6$, $G=3$ this is $2004/2461$, about $81.43\%$.
\end{theorem}

Theorem~\ref{a:thm10.7} below removes the hypothesis of deterministic passage and payments for this formula, and also the requirement of pair resistance.

\begin{proof}
\textbf{Why two voters suffice.} The truthful adoption set is downward closed. A strictly lower type can imitate an approved higher one and gain strictly over rejection. Along each approved row the voter's own payment is constant by imitation in both directions, using voluntary refusal.

\smallskip\noindent\textbf{The rectangle argument.} Hold outsiders fixed. If the pair's profiles $(a,0)$ and $(0,b)$ pass, then $(0,0)$ passes and pays the two members at least $a,b$. Consider any supported $(u,v)$ with $0\le u<a$ and $0\le v<b$. If rejected, both gain strictly by playing their zero-type messages. This plan is stable. The first member earns precisely its truthful rent at $(u,0)$ by row constancy. No unilateral change can earn more, since a real partner of cost $v$ is at least as hard to satisfy as a zero-cost partner sending the same message. Individual truth at $(u,0)$ bounds the latter payoff. The same argument applies to the second voter. This proves passage throughout the supported interior of that rectangle.

\smallskip\noindent\textbf{From pairs to the entire electorate.} Let $a_i$ be the supremum of approved costs on axis $i$. Empty adoption or a zero width gives zero expected gain. Otherwise the origin pays at least $\sum_i a_i$, so this sum fits the cap. Every approved profile lies in this box. Conversely every profile strictly below its widths and strictly inside the support passes, by induction on the number of positive coordinates. The cases zero and one follow from the axes. Pick two positive coordinates. Zero each in turn and raise the other slightly, staying inside both bounds. Induction gives the two approved endpoints needed in the rectangle argument.

For fixed pair sum $r$ the cross section in widths $a,b$ has length $\max(0,\min(r,a,b,a+b-r))$. Equalizing the widths increases this weakly at every $r$. Both the support restriction and welfare depend only on totals. Increasing widths up to the budget and repeatedly equalizing the extremes therefore gives the equal box $[0,t]^n$ by continuity. Fixed offers attain its value and resist every group, since no report changes any offer. Rescaling the box to the unit cube gives the formula.
\end{proof}

\subsection*{Self-enforcing agreements: allowing randomization and extra messages}

\begin{theorem}[Randomization and extra messages]\label{a:thm10.6}
Keep full disclosure, individual ex post truth and no side transfers. Admit lotteries and an auxiliary nonnegative integer per voter. The supremum under resistance to all self-enforcing groups is the individual ex post supremum on this menu. Groups may use private recommendations and joint randomization. Stability requires obedience against every unilateral message change after receiving a recommendation, with sincere ballots and truthful outsiders. No group can impose penalties or change its other members' simultaneous reports in response to a unilateral switch.
\end{theorem}

\begin{proof}
Take any individually truthful base rule, simulating designated messages from cost reports if necessary. With probability $1-\eta$ run it, ignoring integers. Otherwise choose equally between two experiments. Take $0<\eta<1$.

\smallskip\noindent\textbf{First experiment.} As in the proof of Theorem~\ref{a:thm9.5}, pick an ordered pair $i\ne j$ uniformly and draw prices $0<\pi<\pi'$ for $j$ and positive $q$ for the others with positive density throughout $\pi'+\sum q<K$. With equal chance use either test. In the first, normally cancel, but if $r_j>\pi$ propose $(\pi,q)$ with probability $\chi(m_i)=m_i/(1+m_i)$, where $m_i$ is voter $i$'s integer. In the second, normally propose $(\pi,q)$, but if $r_j<\pi$ raise only $j$'s price to $\pi'$ with that probability. Raising $m_i$ never hurts $i$. A lie by $j$ makes it strictly valuable. Put $\pi$ between cost and claim near cost, $\pi'$ just above cost and $\pi$, and all other offers just above costs. Strict slack $S\le T<K$ makes this possible.

\smallskip\noindent\textbf{Second experiment.} Pick $i$ uniformly and draw prices independent of reports with positive density throughout the positive budget simplex. Cancel with probability zero at $m_i=0$ and $1/m_i$ otherwise. Every positive integer strictly improves by increasing it by one, since funded strict passage has positive probability. Thus stable plans use only zero. If a member lies with positive probability, some recommendation to another member gives that lie positive conditional probability; that member's switch to a large integer is then profitable. Indeed the gain from the switch in the first experiment has a positive limit while its cost in the second vanishes, even averaging over recommendations. Truth at zero is stable by ex post truth and the two tests. Stable plans of groups of two or more give exactly that law. Let $\eta$ decrease to zero. The reverse bound follows by inclusion.
\end{proof}

\subsection*{Ex post truth: when even lotteries cannot improve fixed offers}

Here is a sharp result for a wider class of priors. Costs lie in $[0,1]^n$ on a permutation-invariant downward closed support $D$. Keep individual truth at \emph{every} supported profile, including faces, with own-type messages, voluntary vetoes, no verification, no payments on rejection and $0<K=nt<n$. Write $x$ for truthful adoption, extended by zero outside $D$.

\begin{theorem}[Lotteries cannot improve fixed offers]\label{a:thm10.7}
For every nonnegative, integrable, permutation-invariant weight $w$ decreasing weakly in each cost,
\[
 \int_{[0,1]^n} w(c)x(c)\,dc\le\int_{[0,t]^n} w(c)\,dc.
\]
If $w=0$ outside $D$, fixed offers of $t$ attain equality. This includes symmetric decreasing densities times positive decreasing gains on $D$, with arbitrary dependence. The formula of Theorem~\ref{a:thm10.5} holds for all offer lotteries and message spaces in the conditioned uniform case, even without requiring pair resistance.
\end{theorem}

Theorem~\ref{a:thm4.6} covers a mixture of independent and identically distributed costs with nonincreasing densities. To include a restriction on total cost, we bound each section separately.

\begin{proof}
Symmetrize $x$ by averaging over permutations for the upper bound. Before averaging, imitation along each coordinate implies monotonicity and a lower bound on the expected payment to $i$,
\[
 c_i x(c)+\int_{c_i}^1 x(c_{-i},v)\,dv .
\]
Indeed the low type's rent exceeds the higher type's by at least the cost difference times the higher adoption probability. Reverse imitation gives the opposite bound using the lower probability. Sum along partitions, using nonnegative terminal rent. Zero extension preserves the inequalities. The sum of the lower bounds is at most $Kx(c)$, also after averaging.

Set $x_j(y)=x(y,0,\ldots,0)$ for $j$ varying coordinates and let $Y=\int_0^1 x_{j+1}(y,u)\,du$ for $j<n$. Each zero coordinate's lower bound equals $Y$. Each varying coordinate's bound is \emph{at least} $Y$. For $u\le y_i$ use $x_{j+1}(y,u)\le x_j(y)$. For $u>y_i$ set $y_i$ to zero and permute, giving $x_{j+1}(y,u)\le x_j(y_{-i},u)$. Thus $nY\le Kx_j(y)$, that is, $Y\le t\,x_j(y)$.

Since $0\le x_{j+1}(y,u)\le x_j(y)$, moving all possible mass to $[0,t]$ bounds its integral against any nonnegative decreasing weight $a(u)$ by $x_j(y)\int_0^t a(u)\,du$. This follows by comparing to $a(t)$ on either side. Apply that bound one coordinate at a time from $j=n-1$ down to zero. Integrating the weight over $[0,t]$ preserves monotonicity in the remaining coordinates. Finally $x_0\le1$. Fixed offers ignore reports, so no coalition without transfers can improve.
\end{proof}

\paragraph{The scope of the result.} By Theorem~\ref{a:thm4.8}, ex post truth without checks extends from downward closed support by setting adoption to zero elsewhere. Its shifted grids give the same optimum under almost-everywhere ex post truth if the density is positive almost everywhere on $D$. Apply that argument to the integrable objective weight. Corollary~\ref{a:cor4.9} gives the rate in the conditioned uniform family. The bound above gives the exact finite value. Since fixed offers ignore messages, every reporting equilibrium gives the same welfare under sincere ballots. Grossman, Pincus, Shapiro and Yengin (2019; Theorem~1 of the 2018 version) show for land assembly that, within a class of separable, acceptable, strategy-proof and regular mechanisms with a reserve, the welfare-dominant mechanisms are those with fixed exhaustive shares; Theorems~\ref{a:thm10.5} and~\ref{a:thm10.7} reach fixed offers under a public budget, vetoes after the offer and a ceiling on total costs, and Theorem~\ref{a:thm10.7} allows lotteries. We did not find an earlier statement of Theorem~\ref{a:thm10.3} or Theorem~\ref{a:thm10.7}.

\paragraph{A comparison on the same prior.} At $T=1.3$, $K=1.6$ and $G=3$, the two-voter optimum falls from $95.43757\%$ under Bayesian truth to $81.43031\%$ under ex post truth. This difference isolates the cost of requiring incentive compatibility at every profile. The zero guarantee with unrestricted strategic ballots arises from a separate coordination problem.

\section{Choosing an institution}\label{a:sec11}

\subsection*{How much intervention is enough?}

\begin{proposition*}[Minimum credible budget for a reliability target]\phantomsection\label{prop:target}
In the environment of Theorem~\ref{thm:main}, require certain adoption whenever at most $t$ losses are high, with no requirement elsewhere, and let $\underline{K}=C_0+\sum_i\ell_i$. The minimum credible budget is
\begin{equation}\label{a:eq40}
K_t=\underline{K}+d\begin{cases}
0, & t=0,\\
\max\{t,\ t-1+a(n-t+1)\}, & 1\le t\le n.
\end{cases}
\end{equation}
\end{proposition*}

\begin{proof}
At layer $t$, covering actual losses is necessary, so $b\ge t$. At every $k<t$, \eqref{a:eq12} with $\bar x_k=\bar x_{k+1}=1$ requires $b\ge k+a(n-k)$, whose largest value occurs at $k=t-1$ since $a\le 1$. Conversely, set $x_k=\one\{k\le t\}$ and use the offers of the construction after Theorem~\ref{thm:main}: they cost $\underline{K}+kd+(n-k)ad$ at layers $k<t$ and $\underline{K}+td$ at layer $t$, so both bounds are attained. This proves~\eqref{a:eq40} for all admissible rules.
\end{proof}

For a fully specified, possibly asymmetric target, use \eqref{a:eq9}--\eqref{a:eq10} instead. The largest required payment divided by $x_S$ over positive masses is the exact capacity, provided zero-mass rows and all edge conditions hold. Otherwise the target is impossible at any finite capacity.

\paragraph{Separate instruments.}

Let $J=[K_t-K]_+$. Vary one instrument at a time. Its threshold $c^*$ is the infimum of the nonnegative increments that make the target feasible. Resource costs are distinct from units of legal authority or inspection intensity.

\paragraph{Escrow and public votes.} The minimum added escrow is $J$. A change of public coalition reducing $C_0$ by at least $J$ suffices, if permitted. With fixed $K$ and $t\ge 1$, information alone works only when $b\ge t$. In that case the required reduction of the false pass probability is \mbox{$[a-(b-t+1)/(n-t+1)]_+$}. For $t=0$ information has no effect.

\paragraph{Fiscal capacity and enforcement.} For a uniform increase $z$ in one future limit $L_s$, use $L_s=B_s$ for fiscal support, $D_s$ for enforcing payment, or $R_s+F_s$ for raising the cost of reversal. Denote by $M_s$ the minimum of the other two. The exact threshold is the least $z\ge 0$ with
\begin{equation}\label{a:eq41}
\delta\sum_s\pi_s\bigl([\min(L_s+z,M_s)]_+-H_s\bigr)\ge J.
\end{equation}
The left side is continuous, nondecreasing and piecewise linear. Scan its breakpoints and interpolate, returning infinity if the final plateau falls short. Escrow and a higher default penalty differ even with the same headline amount.

\paragraph{One common cost unit.} Fix nonnegative unit prices for increasing each limit and escrow (fiscal limits $B_s$ are nonnegative), and reducing $a$ down to zero. Minimize total cost subject to~\eqref{a:eq40} with the new parameters. For each state split on $R_s+F_s$ after adjustment being nonnegative or nonpositive. In the first case use an auxiliary capacity between zero and all three limits. In the second use zero. Require total capacity to exceed or equal both affine bounds in~\eqref{a:eq40}. Each sign pattern is a linear program. Enumerate permitted voting rules and sign patterns and take the cheapest feasible solution. Every feasible finite minimum is attained by linear programming. Without prices the instruments have no intrinsic cost ranking.

\subsection*{When compulsory checks can stop a vote}

\begin{proposition}[Compulsory checks under a quota]\label{prop:checks}\label{a:prop11.1}
Take the quota setting of Theorem~\ref{thm:quota}: $q$ of $n$ private voters, $1\le q<n$, common losses $\ell$ and $h=\ell+d$, no public chamber, and budget $K=q\ell$. Require a fixed set $I$ of voters to undergo a one-sided check: a false high claim by a low member $i$ of $I$ passes with probability $a_i<1$ and otherwise cancels the vote; a false low claim always passes; voters outside $I$ have $a_i=1$. Some report profile has a positive passage probability if and only if $|I|\le q$. If $|I|\le q$, the maximum expected gain under the independent prior equals the maximum without checks, $\sum_{k=0}^{m}B_kg_k\binom{m}{k}/\binom{n}{k}$ with $m=n-q$.
\end{proposition}

\begin{proof}
Exactly $q$ low voters must receive $\ell$ each, with zero for all others. For low $i$ at $S$, write $e_i(S)$ for the mass of adopted proposals omitting $i$. Truth gives $-\ell e_i(S)$. Claiming high yields $-a_i\ell x_{Si}$. A high type claiming low vetoes if selected, otherwise bears the loss. Thus
\[
x_{Si}\le e_i(S)\le a_ix_{Si}.
\]
Every tested voter must be low and funded whenever the proposal passes. More than $q$ such voters is impossible. Conversely pick $q$ names containing $I$, fund each at $\ell$ and propose only if all chosen names report low. Chosen high types can veto a false low claim. Unchosen voters cannot use a check to force cancellation. These choices satisfy all incentives.

Every edge has $e_i(S)=x_{Si}$, even if both vanish. Sum over low $i$ to obtain
\[
\sum_{i\notin S}x_{Si}=(n-q-|S|)x_S
\]
on affordable layers. Averaging gives $\bar x_k=x_\varnothing\binom{m}{k}/\binom{n}{k}$. The fixed coalition attains $x_\varnothing=1$. This gives the claimed value.
\end{proof}

The reason is the remedy for a failed check. An uncompensated dissenter can exploit automatic cancellation by filing an inflated claim. If inspections are optional, the designer can preserve the previous mechanism. A constitutional obligation to use them can close the entire feasible set except for the status quo.

\paragraph{Choosing a static institution.}

Keep the electorate, endowments, constitutional vetoes and legally allowed changes fixed. Let a finite menu list permitted coalitions or voting rules, public disclosure partitions, verification technologies, fiscal schedules and commitment devices, with real setup costs. A public signal is exogenous and arrives before claims. Apply \eqref{a:eq2}--\eqref{a:eq3} within each signal's type domain, restricting deviations to admissible claims and using the corresponding posterior. A partition of independent individual evidence sets gives product domains. The result here uses product domains.

For each option maximize expected gains by its linear program, average over signals, deduct the setup cost and choose a maximizing option, including doing nothing. This constructs an optimal institution for the menu. If changing compensation alone is permitted, all improvements requiring a new voting rule lie outside that comparison. Equation~\eqref{a:eq40} also handles continuous choices for a specified reliability target.

\subsection*{Optimizing evidence and escrow}

In addition to the menu of the paragraph ``Choosing a static institution'' above, suppose a planner chooses escrow and evidence intensity before reports. At a fixed public rule these choices vary $b$ and $a$ continuously over a closed rectangle $[b_L,b_U]\times[a_L,a_U]$ with $0\le a_L\le a_U\le 1$. Increasing $b$ costs $c_b$ per unit and reducing $a$ costs $c_a$, both nonnegative. There are no hidden changes to the electorate or the outcome payoff $g_k>0$. Consider either the independent-prior optimum or the worst retained fraction over~\eqref{a:eq4} less linear setup costs in normalized units.

\begin{proposition}[Finite search for evidence and escrow]\label{prop:design}\label{a:prop11.2}
A finite candidate search maximizes
\begin{equation}\label{a:eq42}
\sum_k w_kX_k(b,a)-c_b(b-b_L)-c_a(a_U-a),
\end{equation}
where $w_k=B_kg_k$ or $B_kg_k/\sum B_jg_j$ as appropriate. For a fixed $b$ it suffices to compare the allowed endpoints and the feasible pass rates $(b-j)/(n-j)$ for $0\le j<n$, $j+1\le b$.
\end{proposition}

\begin{proof}
At fixed $b$, between two consecutive changes of the binding factors, each nonzero $X_k$ is a nonnegative constant times $a^{-s}$ for an integer $s\ge 0$. The objective is convex on each such interval, and the recursion is continuous in $a$ there and at its endpoints, including zero by the support cutoff. This proves the one-dimensional claim.

For joint choice, fix $a>0$. Split the $b$ interval at $0,1,\dots,n$ and at $b=j+a(n-j)$, $0\le j<n$. On each open piece every positive $X_k$ is a product of nonnegative increasing affine factors in $b$, hence convex by differentiating twice. The same conclusion holds for $a=0$ by constancy between cutoffs. At an integer the value takes its upper one-sided limit. Thus one of these lines or $b=b_L,b_U$ is optimal for each $a$.

Restrict to each candidate line and split at its intersections with the others and the rectangle's edges. On each open segment with $a>0$ the objective is a rational function of $a$. Test its derivative's real zeros, after clearing the denominator, and both endpoints. If the derivative vanishes identically, endpoints suffice. Endpoint values dominate all feasible one-sided limits because the only jumps add affordable layers. The case $a=0$ is checked directly. For rational parameters polynomial root isolation and comparison finish the search.
\end{proof}

{\sloppy The maximizer can be irrational, so the derivative step is needed: \prog{institutions/evidence_escrow_search.py} gives an instance with $n=4$ whose joint maximum lies on the line $b=1+3a$ at an irrational $a\approx 0.7559$.\par}

\paragraph{Example.} With the three-voter example of the introduction ($n=3$, losses 1 or 2 with $p=1/2$, public benefit 9) and fixed $K=5$, so $b=2$, the only evidence candidates on $[0,1]$ are $0,1/2,2/3,1$. Their gross welfare levels are $33/8,33/8,15/4,5/2$. At a price of 3 per unit of detection, the net levels are $9/8,21/8,11/4,5/2$. The optimum catches one third of inflated claims. At fixed evidence, voting rules and coalition choices can likewise be compared by their induced capacities and real costs.

\section{Successive votes, debt and persistent losses}\label{a:sec12}

\subsection*{Who chooses the next reform?}

Use finitely many public states $s$ with fresh short-lived voters. Each state lists the current environment, agenda setter $j(s)$, fiscal capacity, inherited policy and political preferences. An adopted reform and its realized successor can change all these components. Each period's bill is settled separately under~\eqref{a:eq1} with no competing claims on next period's resources. The payment executive has precisely the full payoff comparison in Section~\ref{a:sec2}, including any continuation effects. Its state law given a reform is independent of hidden losses. Political parties are long lived. The party selecting the agenda cannot override the ballot. Voters care only about their own period and promised bill. This restriction makes the local implementation test valid. The successor's payoffs $R_s$, $D_s$ and $F_s$ in~\eqref{a:eq1}, which may include the successor's own continuation effects, are primitives of each state: they do not depend on the agenda equilibrium. Hence each local set $A^d_s$ below is fixed before the agenda game is played.

Before private information is drawn, the controlling party chooses a local mechanism or status quo. Fix a constitution $d$ from a finite menu. Let $A^d_s$ be the convex hull of the feasible local polytopes projected onto actual outcome probabilities by profile and agenda, allowing public lotteries over agendas. Artificial supporter labels and auxiliary variables never enter payoffs or transitions. A branch specifies party payoffs $r_j$, citizen welfare $w$ and transition probabilities $\Pi_{ss'}$ as affine functions of the local outcome masses. For instance $\Pi_s=\sum_\theta P_\theta[x_\theta T^1_{s,\theta}+(1-x_\theta)T^0_{s,\theta}]$, where $T^1_{s,\theta}$ and $T^0_{s,\theta}$ give the distribution over next environments after adoption and after rejection. All objectives are bounded. The welfare criterion sums the flows to successive cohorts from date zero, discounted at $\delta$. A stationary political equilibrium is a profile in which the controller of each state chooses a mixture $\sigma_s$ over the vertices of the local set that depends only on the state, no party can raise its expected discounted payoff from any state by choosing, at any history at which it controls the agenda, any other local choice, and within each period voters and the successor play as in Lemma~\ref{lem:deliver} and Theorem~\ref{thm:test}.

\begin{theorem}[Stationary political equilibrium]\label{thm:dynamic}\label{a:thm12.1}
Write $A_s$ for the finite set of vertices of $A^d_s$. A stationary political equilibrium exists. Its complete outcome test is to choose $\sigma_s\in\Delta(A_s)$, use bars for expectations over $\sigma_s$, and solve
\begin{equation}\label{a:eq43}
\begin{aligned}
V_j(s)&=\bar r_j(s)+\delta\bar \Pi_sV_j && \text{for all parties }j,\\
V_{j(s)}(s)&\ge r_{j(s)}(s,v)+\delta \Pi_s(v)V_{j(s)} && (v\in A_s),\\
Z(s)&=\bar w(s)+\delta\bar \Pi_sZ.
\end{aligned}
\end{equation}
For each constitution, both extremal values of $Z(s_0)$ over these solutions are attained. Maximizing either extremum less the constitution's date-zero cost over the menu gives the optimal institution under favorable or adverse selection of stationary agenda equilibria. Voter and successor selection remains as in Section~\ref{a:sec2}.
\end{theorem}

\begin{proof}
Every local choice is a mixture of vertices and its payoffs and transitions are preserved by that mixture. Given a stationary profile, discounting makes each value unique and continuous by the uniformly convergent series $\sum_{t\ge 0}\delta^t\bar \Pi^t\bar r$. At each state take the simplex over maximizing vertices for the controller using those continuation values. This correspondence on a product of finite simplexes has nonempty compact convex values and a closed graph by continuity. Kakutani gives a fixed point. The inequalities hold there. Conversely~\eqref{a:eq43} forces equality for all played vertices. By the one-shot deviation principle, iterating the inequalities over any history-dependent deviation and bounding the tail by a constant times $\delta^t$ proves optimality in every state. The solution set is closed and bounded by the payoff bounds divided by $1-\delta$. Compactness gives both extremes. For rational inputs, \eqref{a:eq43} is a finite polynomial test and quantifier elimination over the reals is an exact, potentially expensive algorithm.
\end{proof}

\subsection*{When a costly first step is necessary}

\paragraph{A path test.} For a fixed equilibrium draw an edge $s\to s'$ whenever $\bar \Pi_{ss'}>0$. A target is reached with positive probability iff a finite directed path exists, since products along such a path are positive. For a target set made absorbing on first entry, reaching it almost surely is equivalent to absence of a reachable closed communicating class outside it. In a finite chain every state outside the closed classes has a positive-probability path into one. Taking a common length bound and a minimum positive path probability gives a geometric upper bound on the probability of avoiding all such classes.

Closed classes below the target are traps. An edge with no return path is irreversible. A return to a prior policy along a positive-probability path is a possible reversal. An improving chain that enters a closed class with a permanently expanded menu can sustain its own political gains. To test whether an inefficient intermediate step is unavoidable, split edges by realized action, remove negative-flow reform edges and check reachability again. Efficiency here means current net social gain relative to staying put, excluding continuation. For an across-equilibrium claim enumerate support patterns satisfying~\eqref{a:eq43} and test each graph separately. Combining edges from incompatible equilibria can invent a path.

\paragraph{A change in power with a strict sequencing result.}

Let $\delta=4/5$, two fresh veto voters lose 1 or 2 independently with equal chances, and states be $s,t,g$. Staying at $s$ or $t$ yields zero and repeats the state. In $g$ the policy is permanent and generates 4 per period. At $s$ party~1 controls the agenda. Direct reform to $g$ has gross benefit 8 and $K=1$, so even the cheapest vote fails. A bridge to $t$ has $K=4$ and gross benefit 1. It costs society 2 on average and has negative flow in every realization. At $t$ party~2 controls a final reform with $K=4$ and gross benefit 8, worth 5 on average, moving to $g$. Capacities can all be realized with escrow. The direct reform's lower limit is reform-specific.

Suppose both parties value citizen welfare. Then $Z_g=20$, $Z_t=5+(4/5)20=21$ and $Z_s=-2+(4/5)21=74/5$. Passage in every profile maximizes value: the Bellman margins of passing over staying are $26/5$, $21/5$, $21/5$, $16/5$ at $t$ and $99/25$, $74/25$, $74/25$, $49/25$ at $s$ (\prog{institutions/sequencing_examples.py}). Even the most costly bridge realization yields $-3+(4/5)21>(4/5)(74/5)$. All successful paths require the negative bridge. If the direct route also has $K=4$, it yields 21 immediately and dominates sequencing. If party~2 instead gets $-1$ on passage and zero in $g$ and while waiting, it blocks the final step forever. Party~1, valuing citizens, then stays at $s$. With a constitutional option that assigns $t$ to the welfare-oriented party, paying a date-zero cost below $74/5$ restores the chain and is optimal among these two designs.

\paragraph{Exposure to reversal.} Take two veto voters, each with low loss 1, incurred only if the successor retains the policy. Use two equiprobable successors, $R=(5,-1)$, $D=(3,0)$, $B=(2,0)$ and no escrow. With $F=0$ only the first retains and $K=\delta$, covering two low losses of expected present value $\delta/2$ each. Raising both $F$ to 2 forces both to retain, while $K=\delta$ still. Required consent now costs $2\delta$. Mandatory durability can eliminate adoption when it increases exposed losses.

\subsection*{What a successor can afford to promise}

Theorem~\ref{a:thm12.1} separates successive cohorts and reserves each future bill in isolation. Now the same two households vote again and pay the taxes that finance the next project. Start with two dates and discount factor $\delta=1/2$. Public benefits accrue to nonvoting beneficiaries. Count household and beneficiary gains equally, net of real costs. Public receipts and payments cancel. Political office payoffs govern decisions but add no social resources. The two projects are called $\mathrm X$ and $\mathrm Y$, and the two offices that can take power after the first vote are called $\mathrm A$ and $\mathrm B$; these offices are not the parties $1$ and $2$ of the sequencing example above.

\paragraph{First vote.} Project $\mathrm X$ gives a public benefit of 6. Each household bears a private cost of 1 or 2, independently high with probability $0<p<1$. The authority can commit to report-dependent lotteries over passage proposals and cancellation. A proposal specifies current nonnegative payments within the escrow $E$ (the escrow $U_0$ of Lemma~\ref{a:lem2.1}) and nonnegative bills due next date. These payments require passage. Households report simultaneously, then each can veto. Use truthful reporting at every profile and sincere approval at indifference, with optimal ballots even after a lie.

\paragraph{Second vote.} Passage replaces the old government by office $j=\mathrm A$ or $j=\mathrm B$, determined by the public succession law. Rejection leaves the old government as caretaker with no new project, bill or levy. Next date, six units of public assets first cover a senior coupon $\nu\in\{0,2\}$ due under either outcome. After passage the new government collects taxes $T^{\mathrm A}=(1,1)$ or $T^{\mathrm B}=(0,2)$ from the same households. It chooses whether to pay the new bill $b'$ in full or default, and places one version of project $\mathrm Y$ on the agenda or abstains.

Version $\mathrm A$ costs each voter one in real losses, version $\mathrm B$ costs each two. Enactment requires a second unanimous vote and reimburses these losses exactly, with statutory totals $\gamma_{\mathrm A}=2$ and $\gamma_{\mathrm B}=4$. Each version gives nonvoters its statutory total plus 2. Tax and settlement precede this ballot. With no later vote households approve either version at equality.

\paragraph{The official's choice.} The term-limited official earns 20 for its own enacted version, 8 for the other and zero for neither, less $b'$ for honoring or 5 for default. Honor is favored in a tie. Its favorite version with default earns 15 and always fits. Thus it enacts that version and honors exactly when
\[
 b'\le C_j(\nu)=\min\{5,\ 6-\nu+2-\gamma_j\}.
\]
This compares every feasible option, including honoring while changing the agenda. The same dollar cannot pay both $\mathrm Y$ and a bill for $\mathrm X$.

\begin{proposition}[Two-vote threshold]\label{a:prop12.2}
In the two-vote setting of this subsection both projects can pass with certainty exactly when $E\ge 5-C_j(\nu)/2$.
\end{proposition}

\begin{proof}
At the two-high profile each household bears the cost 2 now and the levy $T_i^j$ next date, so certain passage requires current-equivalent payments of $4+\delta\sum_iT_i^j=5$. At most $E+\delta C_j(\nu)=E+C_j(\nu)/2$ can be paid, because a larger bill is not honored. Conversely offer each household $2+\delta T_i^j$ in present value regardless of claims, and split these amounts in common proportions across current escrow and the credible bill. Every report and ballot is then optimal under the stated selection, and the second project passes by the official's choice above.
\end{proof}

\subsection*{A sharp discounted welfare formula}

Now renew the authorization after each enacted pair. After rejection or cancellation of $\mathrm X$, or failure of $\mathrm Y$, a caretaker controls renewal. It can close the authorization permanently or reopen it for the next pair at a political cost of one. It has no other political stake, so it strictly prefers closure. Each new pair starts with the same public resources, coupon, election law and escrow limit, financed from recurring endowments. The senior coupon is serviced even outside the program. There is no other borrowing or saving. Voters persist, with independent fresh cost draws across pairs. The constitution can condition future rules on the full public history. Office terms still last one second vote. These term limits apply to officials alone.

At every new start, a household can secure zero by vetoing $\mathrm X$. Thus continuation after $\mathrm Y$ is nonnegative for each, including after an executive deviation. Approval of a fully reimbursed $\mathrm Y$ remains sincere. The official's choice before Proposition~\ref{a:prop12.2} still applies. Let
\[
 \beta=\delta^2=1/4,\qquad b=E+C_j(\nu)/2-3,\qquad
 \pi_k=\binom2k p^k(1-p)^{2-k},\qquad g_k=5-k.
\]
Here $b$ is capacity net of the discounted tax and two low losses. The real gain per successful pair at its start is $g_k$ with $k$ high costs. Define
\[
 X_0(y)=\one\{y\ge0\},\qquad
 X_1(y)=\one\{y\ge1\}\min\{y/2,1\},\qquad
 X_2(y)=\one\{y\ge2\}.
\]

\begin{theorem}[Renewal]\label{a:thm12.3}
In the renewal setting of this subsection, let $b\le2$ and let $y$ be the unique solution of
\[
 y=b+\beta\Phi(y),\qquad
 \Phi(y)=\sum_{k=0}^2\pi_k(y-k)X_k(y).
\]
Over all admitted public-history rules with selected ex post truth and sincere ballots, the optimal discounted welfare and the full-information physical benchmark are
\[
 W^*=
 \frac{\sum_k\pi_k g_k X_k(y)}{1-\beta\sum_k\pi_k X_k(y)},
 \qquad W^G=\frac{5-2p}{1-\beta}.
\]
The benchmark can mandate both projects without compensating private vetoes. The sharp loss is $1-W^*/W^G$. A stationary rule attains the bound. The loss is complete for $b<0$, zero for $b\ge2-\beta(2-2p)$, and intermediate otherwise. For $b>2$ the schedule for $b=2$ is used.
\end{theorem}

The breakpoints of $\Phi$ at $0,1,2$ are continuous since the entering term has zero surplus. The slopes on its four pieces are $0$, $\pi_0$, $\pi_0+\pi_1(2y-1)/2$ and $1$. Their maximum is at most $\max\{1,1+p-2p^2\}\le9/8$. The map $y\mapsto b+\beta\Phi(y)$ is therefore a contraction with factor $9/32$, and $y$ is unique. Equivalently invert $y-\beta\Phi(y)$ piece by piece, a quadratic at worst. This matters at a jump in the adoption rule.

\subsection*{Why history adds no gain under this renewal rule}

\begin{proof}[Proof of Theorem~\ref{a:thm12.3}]
\emph{Upper bound.} Let $M$ be the supremum, over every admitted rule and every new start, of the two voters' combined discounted utility. This is finite and nonnegative. At any start write $x_k$ for passage averaged uniformly within layer $k$ and put $z=b+\beta M$. At a profile with $k$ high costs, total expected utility is at most $(z-k)$ times its adoption probability: on passage the two payments total at most $E+\delta C_j(\nu)$, the discounted levies total $\delta\sum_iT_i^j=1$, the losses are $2+k$ and the continuation is at most $\beta M$ after every successful offer. Rejection gives zero. Each truthful voter can refuse, so layers with $k>z$ must vanish.

At the all-low profile each voter can imitate a high claimant, then follow that claimant's ballot. Other voters see the same offer and later governments face the same fiscal state. The imitator saves one unit per passage. Future private costs are fresh. The truthful high claimant's rent is nonnegative, hence $2x_1\le z x_0$. These inequalities give $x_k\le X_k(z)$ without requiring symmetric rules. Summing the total utility bounds gives $M\le \Phi(b+\beta M)$. Monotonicity and contraction imply $M\le \Phi(y)$, so $z\le y$ and every continuation has $x_k\le X_k(y)$. If $W$ is the supremum of social welfare, $W\ge0$ and
\[
 W\le\sum_k\pi_k X_k(y)(g_k+\beta W).
\]
This yields the claimed upper bound. The upper bounds allow arbitrary redistribution of future rents across households.

\emph{Matching rule.} If $y<0$, cancel. Otherwise set $M_*=\Phi(y)$. After each success restart the same rule. At layer $k$ propose with probability $X_k(y)$. In a positive layer assign the effective compensation $\omega_i$ as follows. For $0\le y<2$, give a high claimant 2 and each low claimant $(2+y-2k)/(2-k)$; only $k=0,1$ can be positive. For $y\ge2$, give both $(2+y)/2$. Pay household $i$ the actual present amount $\omega_i+\delta T_i^j-\beta M_*/2$. The total is $E+\delta C_j(\nu)$. Each amount is nonnegative since $\omega_i\ge1$ and $M_*\le2/(1-\beta)$. Split it proportionally between the two funding dates. With continuation utility $M_*/2$ per voter this gives the net payoff $\omega_i-c_i$ on passage. The expectations are indeed $M_*/2$ by symmetry of effective compensation and the defining equation. Discounting makes this evaluation unique.

For $1\le y<2$, a low facing a low earns $y/2$ either truthfully or by imitating a high. Against a high, exaggeration cancels. Understating high types must veto or face cancellation. Below 1 only low claims can pass, and at or above 2 all offers are identical. No deviation, including a subsequent ballot change, improves utility. The bounded discounted tail rules out profitable multistage deviations, by backward induction on any finite deviation and a limit.
\end{proof}

\subsection*{The same cash under four fiscal histories}

Keep $E=5/2$, both current costs drawn with $p=1/2$, and gross public assets of six. The rows of Table~\ref{a:tab12.histories} change the senior coupon or the incoming office. The last two columns show the minimum current escrow for certain passage with one pair (Proposition~\ref{a:prop12.2}) or with indefinite renewal (Theorem~\ref{a:thm12.3}).

\begin{table}[ht]
\centering
\caption{The same escrow $E=5/2$ under four fiscal histories, $p=1/2$.}\label{a:tab12.histories}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Office & $\nu$ & $C_j(\nu)$ & $b$ & Optimal $X_1$ & One pair & Renewal\\
\midrule
$\mathrm A$&0&5&2&1&$5/2$&$9/4$\\
$\mathrm A$&2&4&$3/2$&$4-\sqrt{10}$&3&$11/4$\\
$\mathrm B$&0&4&$3/2$&$4-\sqrt{10}$&3&$11/4$\\
$\mathrm B$&2&2&$1/2$&0&4&$15/4$\\
\bottomrule
\end{tabular}
\end{table}

In either middle row $\Phi(y)=y^2/4$ for $1\le y<2$, so $y=8-2\sqrt{10}$. In both histories the two-high profile fails, and the retained share $W^*/W^G=3(5/4+y)/(15-y)$ is about $0.658659$. In the last row $y=8/15$. Only two low costs permit adoption, giving $W^*=4/3$ against $W^G=16/3$. The first row achieves all gains. At this escrow level no rule can secure approval in every state across all four histories.

\paragraph{When a favorable current payoff reverses.} In the last row offer $(1.1,1.4)$ now, with no later bill. At two low costs the second voter gains $0.4$ today but faces a discounted levy of one. Even assigning that voter all available future voter rents adds at most $\beta \Phi(8/15)=1/30$. The voter vetoes. If the first vote fails, the levy and the second project both disappear.

\paragraph{One constitution versus identical payments.} Allowing public-state conditioning, $15/4$ is necessary and sufficient across the four histories. If the schedules for $\mathrm X$ must instead be identical for the same claims, public draws and past outcomes of $\mathrm X$ in all histories, with every bill honored, the threshold rises to $17/4$. Any such full-passage schedule has bill capacity at most 2. Evaluate each voter in its own worst tax regime, so the two levies used in the bound are 1 and 2. Payments have the same joint law across regimes. Each high type must earn at least zero and each low at least one by imitation, where earnings are discounted utilities at the start of a pair, including the continuation. Thus the voters' aggregate expected discounted utilities, evaluated this way, are at least one. They cannot exceed $(E+1-3-3/2)/(1-\beta)$, which gives the threshold. A common fixed offer with present amounts $2+\delta\max_j T_i^j-\beta/2$ attains it. The worst-tax type has continuation value $1/2$ and other regimes improve the payoff.

\paragraph{Separate financing.} Prefunding $\mathrm Y$ from an independent account raises the credible limit for $\mathrm X$ to $C'=\min\{5,6-\nu+2\}$. Its necessary current escrow falls by $(C'-C_j(\nu))/2$ for either horizon. Including the external deposit $\gamma_j/2$ in today's units reverses that saving weakly, since $C'-C_j(\nu)\le \gamma_j$. Earmarking $\gamma_j$ from the original resources instead gives exactly the shared limit.

\subsection*{What changes when voters get another chance?}

\begin{proposition}[Retry test]\label{a:prop12.4}
Keep the fiscal rules of Theorem~\ref{a:thm12.3} but change the constitution. After any refusal the caretaker must call a new first vote at the next pair date with the same fiscal and succession regime. Require both projects to pass at every possible pair start, including after a past refusal. Require the next rule to be independent of the second ballot result, allowing arbitrary dependence on first-vote histories; this preserves indifference at the reimbursed second ballot, including after an executive deviation. Then such a constitution exists exactly when $E\ge5-C_j(\nu)/2$.
\end{proposition}

\begin{proof}
Let $\underline u_i$ be the infimum of household $i$'s expected utility over all new starts before observing its draw. A high claimant can veto and obtain at least $\beta \underline u_i$. A low type can report high and follow the high ballot. Every high claim leads to adoption when the other voter is truthful. This saves the imitator one unit and leaves future draws unchanged. Thus $\underline u_i\ge\beta \underline u_i+1-p$, and the two voter values together must be at least $2(1-p)/(1-\beta)$. At each start their sum is at most
\[
 \frac{E+C_j(\nu)/2-1-2(1+p)}{1-\beta},
\]
since at most $E+C_j(\nu)/2$ can be paid, the discounted levy equals one and the two expected costs sum to $2(1+p)$. Comparing gives the stated threshold. Repeating the one-pair fixed offers of Proposition~\ref{a:prop12.2} attains it, since future play is identical after approval and refusal. Second ballots and settlement remain optimal.
\end{proof}

At office $\mathrm A$, zero legacy debt and $p=1/2$, escrow $9/4$ finances full renewal under the original closure rule. Mandatory retry with certain passage after every history requires $5/2$. The extra quarter, $\beta(2-2p)$, is precisely the lost incentive from future rents. A duty to retry alone would leave open the possibility of punishing refusal through future cancellations. The test also requires passage in those continuations.

\paragraph{Checks.} Our programs recompute, in exact rational arithmetic, the official's honoring limit $C_j(\nu)$ by enumerating its options, the thresholds of Propositions~\ref{a:prop12.2} and~\ref{a:prop12.4}, every entry of Table~\ref{a:tab12.histories} and the numbers $8-2\sqrt{10}$, $8/15$, $4/3$, $16/3$, $1/30$, $15/4$ and $17/4$ above. For many rational parameter values they check the matching rule of Theorem~\ref{a:thm12.3}: payments, budget, continuation values, every unilateral report and ballot deviation, and welfare. A linear-programming iteration of the upper bound agrees with $\Phi(y)$ and $W^*$ at random parameter values. The proofs establish the results; the programs check them on examples.

\paragraph{Two reasons to use history.} When shocks are fresh, a continuation can change a voter's reward for approval without changing the distribution of future losses. In the renewal example the optimal reward is stationary. More generally the reward may depend on public debts, the next officeholder or prior refusals. The recursion that follows keeps a vector of promised payoffs for each public state.

When a private loss persists, a claim about it also predicts later losses. Even with an unchanged public budget, a future offer tailored to a past claim can change the incentive to exaggerate today. Theorem~\ref{a:thm12.9} gives a strict welfare gain from keeping one such record.

\subsection*{A public state and a vector of future payoffs}

The renewal rule of Theorem~\ref{a:thm12.3} has a single live start and shuts down after refusal. We now allow alternative rejection paths, saving, debt issuance, transitions between offices and arbitrary public history. The following class is broader in timing but uses finite fiscal denominations and actions. The preceding example allowed continuous transfers and was solved directly.

\paragraph{State and information.} A finite public state $s$ records inherited policy, controller, assets, bills due by recipient and any other payoff-relevant public shock. The same households and political parties remain. Before private shocks, an incumbent party chooses a public action $a$ from a finite menu, including settlement, tax incidence and agenda. The constitution commits to a contingent response to every action, including executive deviations. It can recommend, but cannot compel, a settlement. A state may mandate an honor recommendation for bills due. Honoring must be at least as attractive as any feasible default. Without a mandate the rule may anticipate default and must use its actual consequences.

After action $a$ households privately observe fresh finite types with a known full-support joint law $\mu_{sa}$. Types may be correlated within the period. There are no persistent hidden types, private savings or other private state. Claims are simultaneous, direct and revealed. The authority draws from finitely many legal public offers including cancellation, with arbitrary probabilities. On each noncancelled offer require unanimous consent and approval by the claimed types. A voter can refuse after a false report. Only the collective decision enters the public record of ballots. A cancellation is a branch with no choice. A finite public lottery before the incumbent moves may select among whole contingent plans. Let the common discount factor be $0<\delta<1$.

\paragraph{Fiscal ledger.} For each offer $o$ and decision $\varepsilon\in\{0,1\}$ (rejection or approval) list the public transition $\Pi(s'\mid s,a,o,\varepsilon)$ and the current flow vector $f(s,a,o,\varepsilon,\theta)$, including welfare, all households and parties. A voter's flow depends only on its own type and the listed public variables. The transition is independent of true private types conditional on public actions. Reports may change offers and later rules. Test the budget on every branch and every possible next state. For example in a one-period debt ledger require
\[
 \text{assets}' + \text{old bills paid} + \text{project expense}
 + \text{current transfers}
 \ \le\ \text{assets} + \text{receipts} + \text{loan proceeds}.
\]
Record all new promises and loan service as next bills. A future promise by itself produces no current cash. Current taxes reduce the same households' payoffs. Only settlement pays a promised transfer. The comparison with default below applies to this whole ledger.

\paragraph{Selection.} At every public history require sequentially optimal incumbent decisions, truthful reporting against truthful opponents at every type profile and sincere ballots, including yes at equality. Future play is public apart from fresh types. This permits rewards and punishments through the public history. It does not require stationary behavior.

\subsection*{Computing a single step of the test}

Let $\mathcal D_s$ be a candidate compact convex set of feasible payoff vectors before the public lottery in state $s$. A vector includes all voter values, all party values and welfare. The following operation $\mathcal T$ uses linear constraints whenever the sets $\mathcal D_s$ are polytopes.

For each possible incumbent action $a$, each report profile $\hat\theta$ and each offer $o$ choose a mass $q_{a\hat\theta o}\ge0$ with $\sum_o q_{a\hat\theta o}=1$. For each decision $\varepsilon$ and possible next state $s'$ choose
\[
 z_{a\hat\theta o\varepsilon s'}\in q_{a\hat\theta o}\mathcal D_{s'},\qquad
 Y^\varepsilon_{a\hat\theta o}(\theta)=q_{a\hat\theta o} f(s,a,o,\varepsilon,\theta)
      +\delta\sum_{s'}\Pi(s'\mid s,a,o,\varepsilon)\,z_{a\hat\theta o\varepsilon s'} .
\]
Use only the compulsory outcome for cancellation. If $\mathcal D_{s'}$ is empty, forbid positive mass on an offer requiring that continuation. At zero mass set $z=0$. For a nonempty polytope with inequalities $Av\le h$, use $Az\le q_{a\hat\theta o}h$ and the scaled payoff bounds. This avoids multiplying two unknowns.

For an ordinary offer impose $Y^1_{a\hat\theta o,i}(\hat\theta)\ge Y^0_{a\hat\theta o,i}(\hat\theta)$ for each voter $i$. Write $Y^*_{a\hat\theta o}$ for the acceptance vector or the compulsory cancellation vector. At every profile $\theta$, every voter $i$ and every alternative claim yielding $\hat\theta=(\hat\theta_i,\theta_{-i})$, require
\[
 \sum_o Y^*_{a\theta o,i}(\theta)
 \ \ge\ \sum_o\max_{\varepsilon\ \text{available}}Y^\varepsilon_{a\hat\theta o,i}(\theta).
\]
The maximum is inside the sum. An inflated claim may lead to a different transfer, fiscal state, successor and continuation after either ballot. The other voters still approve by their private values. Use one upper variable per maximum to obtain linear inequalities. The individual approval comparison in unscaled units is today's flow difference plus the discounted difference of the two optimized continuations.

Compute $V^a=\sum_{\theta,o}\mu_{sa}(\theta)Y^*_{a\theta o}(\theta)$. For each allowed recommendation $a^*$ require
\[
 V^{a^*}_{j(s)}\ge V^a_{j(s)}\quad\text{for every legal }a .
\]
In a mandate state restrict only $a^*$, never the deviations. Project onto $V^{a^*}$ and take the convex hull over recommendations. This is $\mathcal T(\mathcal D)_s$. The convex hull is a public lottery over feasible plans with their complete deviation responses. Mixed incumbent choices add nothing because observed actions in their support must all maximize the incumbent's payoff. A promise requires successor values supporting honor that also pass the current incentive tests. The effective spending constraint generally depends on the entire promised vector.

\subsection*{An infinite-horizon implementation certificate}

Let every absolute flow be bounded by $\bar f$ and start all states with the payoff box of radius $\bar f/(1-\delta)$ in the maximum norm. Write $\mathcal D^{m+1}=\mathcal T(\mathcal D^m)$.

\begin{theorem}[Public histories]\label{a:thm12.5}
In the class of this subsection (finite public states, fresh private types, direct revealed claims, unanimous ballots and the selection above), the payoff vectors that are exactly attainable at state $s$ are
\[
 \mathcal D^\infty_s=\bigcap_{m\ge0} \mathcal D_s^m.
\]
For a nonempty limit, the greatest and least welfare coordinates are attained. In particular the optimal discounted welfare equals $\inf_m\max_{v\in \mathcal D_s^m}v_W$.
\end{theorem}

To impose an allocation target, restrict the corresponding masses in the test at the specified histories. Finite public records of target compliance can be added to the state. A detected empty set means that there is no selected implementation there.

\begin{proof}
The operation is monotone, maps the initial box inside itself and preserves compact convex sets. Necessity follows by decomposing any selected rule after every public history, including actions or ballots a player could choose off path. Each finite step is thus an outer bound.

For sufficiency fix a vector in the intersection. Its representations at successive steps require only finitely many plan components, at most one plus the vector dimension by convexity and Carath\'eodory's theorem. All coefficients and scaled child values are bounded. Take a convergent subsequence, holding the finite labels fixed. For every fixed depth $k$ the children eventually belong to the scaled sets $\mathcal D^k$ by nesting. Closedness gives children in the scaled intersection. Empty successor sets exclude positive probabilities, since nested compact sets with empty intersection become empty after finitely many steps. This proves membership in $\mathcal T(\mathcal D^\infty)$, and the reverse inclusion follows from monotonicity.

Choose a witnessing plan, divide positive-mass child vectors by their probabilities and recurse at every public child, including vetoes and unchosen executive actions. Histories impossible under any strategy need no conditional rule. The discounted terminal error after $m$ substitutions is bounded by $2\bar f\delta^m/(1-\delta)$, so the assigned values are the actual payoffs. Any profitable deviation could be truncated to a profitable finite one by the same tail bound. Backward induction excludes it by the ballot, reporting and incumbent comparisons, including randomized deviations. Public histories and fresh types suffice since no past private fact changes payoffs or forecasts conditional on public history. No belief about other types enters any comparison, because the tests are ex post, types are fresh and continuation play depends only on public history; consistent beliefs, where wanted, follow from vanishing independent full-support trembles in actions, claims and ballots. Finally, compact nesting gives convergence of the welfare extrema and attainment.
\end{proof}

The operator $\mathcal T$ is the self-generation operator of Abreu, Pearce and Stacchetti (1990), adapted to fresh private types, direct claims and unanimous ballots, and the proof follows theirs; iteration from a compact outer bound is used in the same way by Kitti (2016) for discounted stochastic games. Two histories reaching the same physical state can promise different continuations. The construction keeps a chosen decomposition for each state and vector. Persistent hidden costs or private assets would invalidate the fresh-type argument and generally require conditional beliefs and type-specific continuation promises.

\subsection*{What can safely be computed at finite depth?}

\paragraph{Exact inner certificates.} A collection of nonempty polytopes $\mathcal B_s$ satisfying $\mathcal B_s\subseteq\mathcal T(\mathcal B)_s$ on its required states certifies all included payoffs by the reconstruction in the proof of Theorem~\ref{a:thm12.5}. It suffices to check the vertices, since the image is convex. Any such attainable welfare and the outer maximum at step $m$ bound the optimum with a computable gap. An outer maximum alone has no implementation guarantee.

\paragraph{Finite memory.} Alternatively choose a finite graph of public continuations with a legal lottery and a response to each action on each node, including deviations. Write $\Pi$ for its truthful transition matrix and $f$ for the expected stage payoffs. Compute all values exactly as $(I-\delta \Pi)^{-1}f$ and recheck every comparison in the definition of $\mathcal T$ with these values. The inverse exists by the convergent geometric series. This permits ties. At a fixed memory bound the graph, a bounded public lottery support and the probabilities can themselves be searched by polynomial inequalities for algebraic primitives. At each graph node a lottery with at most one plus the payoff dimension many components suffices by convexity, since each incoming branch uses only the pre-lottery vector. This step evaluates an infinite tail, even for a graph with cycles.

\paragraph{When finite approximations preserve incentives.} Suppose a witnessing tree has a uniform strict margin $\kappa>0$ for each nontrivial approval, false report and alternative executive action at each pure recommended plan. Use conditional, unscaled comparisons. Structural identities that survive every continuation choice may be ignored. Partition the pre-lottery values separately at each physical state into cells of diameter at most $\eta$ in the maximum norm. Choose one representative node per occupied cell, taking the root itself in its cell. Keep each representative's entire one-stage plan, redirecting every child to its cell representative.

The original representative values now satisfy the graph evaluation equations with residual at most $\delta\eta$. The true graph values differ from them by at most $\delta\eta/(1-\delta)$. A proposed branch value, including a branch after a deviation, changes by at most $\delta(\eta+\delta\eta/(1-\delta))=\delta\eta/(1-\delta)$. Taking maxima over possible ballots and averaging cannot increase this bound. Thus $2\delta\eta/(1-\delta)<\kappa$ preserves all incentives. The welfare error at the root is at most $\delta\eta/(1-\delta)$. When margins disappear there is no general finite-depth stopping claim.

\paragraph{Reduction and limits.} With fixed terminal successors, divisible bills, no tax feedback and no competing uses, political payoffs for honor, default and reversal of $R-b'$, $R-D$ and $-F$ recover Lemma~\ref{a:lem2.1} by comparison and proportional splitting. With direct finite claims, all cap-feasible divisible offers, no checks and a zero rejection continuation, the veto inequalities reduce to Theorem~\ref{a:thm4.1} on that grid. The recursion above handles strategic successors and shared resources over infinitely many dates. The finite-tree procedure of Theorem~\ref{a:thm13.1} instead permits arbitrary strategic ballots. We next keep voluntary approval and allow private losses to persist.

\subsection*{When repeated votes reduce to one offer}

Return to the renewal rule of Theorem~\ref{a:thm12.3}, now with permanent private costs. The same households face a first vote, taxes, settlement and a second unanimous vote. Failure closes the program. Success renews it with fresh public resources. Discount dates by $\delta$ and pairs by $\beta=\delta^2$. Simultaneous claims become public before voting. Fix conditional laws at admitted types. Use selected truth, voluntary vetoes, yes at equality and unrestricted public history. A voter may change both claims and later votes.

Each pair has the same current escrow $E$, credible next bill limit $C$ and individual levies $T_i$ due next date upon first approval. Bills and cash can be split freely among voters. The second project reimburses its costs fully and gives no extra household payoff. At renewal a household can secure zero by vetoing. Thus the second project passes even after a settlement deviation. The set-up of Theorem~\ref{a:thm12.7} derives $C$ in the two-household example. Let $G$ include both projects' public gains net of the second project's real costs, in first-date units.

\begin{theorem}[Permanent costs: repeated votes reduce to one offer]\label{a:thm12.6}
In the renewal setting of this subsection, let finitely many voters have permanent private first-vote costs $c_i\ge0$ with a known joint law. Then the normalized discounted welfare frontier equals the one-vote frontier with benefit $G$ and cap $K=E+\delta C-\delta\sum_i T_i$. This holds for ex post truth and for interim truth on the specified support, with public direct claims, unverified offers and a voluntary veto in both problems. If $K<0$ only zero passage is possible.
\end{theorem}

\begin{proof}
\emph{Compression.} At an initial report profile $\hat c$, let $\one_t$ indicate adoption in pair $t$, indexed from zero, and let $\omega_{it}$ be voter $i$'s actual payment in pair $t$, in present units and net of its levy. Put
\[
 (x,m_i)(\hat c)=(1-\beta)\,\E_{\hat c}\sum_{t\ge0}\beta^t \one_t\,(1,\omega_{it}).
\]
Budget and refusal give $\sum_i m_i\le Kx$ and $m_i\ge \hat c_i x$. An imitator with true cost $u$ can copy a claimant forever or, after learning the other claims, refuse the first proposal. It can therefore secure at least $[m_i-u x]_+$ for that report profile. Opponents and successors see the imitated public history. This argument applies before averaging over the true conditional law. Cancel unsupported reports when constructing the static rule. For $x>0$, offer $m_i/x$ with probability $x$. Otherwise cancel. This rule passes every static incentive test and preserves normalized welfare.

\emph{Expansion.} Conversely average any successful static offers conditional on passage. Coverage survives, and convexity of the refusal payoff weakly reduces imitation gains. Draw passage once and repeat the resulting net prices forever, adding $\delta T_i$ and splitting the gross bill proportionally across funding dates. Cancel later if a fresh claim exceeds its assigned price. At subsequent histories a covered voter gets the remaining stream when the others are covered. An uncovered voter can veto. The initial deviation payoff is exactly the static positive part in normalized units. This proves both directions, including post-lie histories.
\end{proof}

\paragraph{A direct application.} Take the conditioned uniform losses of Section~\ref{a:sec7} with its parameters: $n\ge2$, $1/2<s<t<1$, $K=tn$, $G=gn$, $g>1$, and $S=\sum_i c_i\le sn$. Give every future pair the same private losses. By Theorems~\ref{a:thm7.1} and~\ref{a:thm7.2}, the optimal initial cutoff under Bayesian truth is the largest $z\le sn$ with $2\E[S\mid S\le z]\le K$. Repeat the initial funded offer forever and cancel excluded joint claims. Renegotiating prices cannot improve welfare under these rules. This argument relies on public claims, permanent losses and closure after failure. Concealed claims would need a separate argument.

\subsection*{Which private loss profiles can ever pass?}

Return to the two households of Proposition~\ref{a:prop12.2} with $\delta=1/2$, and allow their losses to change over time. A pair with $k$ high costs creates $5-k$ in gains. After passage the successor has the six units less the senior coupon $\nu\in\{0,2\}$, plus taxes $(1,1)$ or $(0,2)$. Office $j=\mathrm A,\mathrm B$ prefers version $j$ of the second project, costing $\gamma_{\mathrm A}=2$ or $\gamma_{\mathrm B}=4$. It earns 20 for its favorite, 8 for the other and zero for abstention, less the bill for honoring or 5 for default. Its favorite with default always fits and earns 15. Hence it chooses that project and honors, including at equality, exactly up to
\[
 C=C_j(\nu)=\min\{5,\ 8-\nu-\gamma_j\},\qquad b=E+C/2-3 .
\]
Here $b$ is the net cap above two low losses. At each pair costs are $1+h_i$, initially independent with $\Pr(h_i=1)=p\in(0,1)$. Conditional on the current private bits the next bits are independent with high probabilities $p(1-r)+rh_i$, $0\le r\le1$. Use ex post truth at each live history, with expectations over future draws. Set
\[
 \ell=1-p+pr,\quad m=(1-p)(1-r),\quad \alpha_0=\ell^2,\quad \alpha_1=\ell m .
\]
The next pair has two lows with probabilities $\alpha_0$, $\alpha_1$, $m^2$ from layers $0,1,2$. A singleton is a profile with one high cost.

We call this setting the \emph{two-household Markov class}: two households with these Markov costs; claims public before the vote; a voluntary veto with yes at equality; closure after a failed pair; the same escrow $E$ and credible bill limit $C$ at every pair; ex post truth at every live history; and rules that may use the whole public history unless a statement restricts them.

\begin{theorem}[Thresholds under persistent losses]\label{a:thm12.7}
In the two-household Markov class, the lowest budget $b$ allowing a positive chance of adoption at layers $0$, $1$ and $2$ respectively is
\[
 b_0=0,\qquad b_1=\frac{1-\beta \alpha_0}{1-\beta(\alpha_0-\alpha_1)},\qquad
 b_2=2p+\frac{2(1-p)(1-\beta)}{1-\beta r}.
\]
At $b_2$ every pair can pass forever. More persistence strictly raises $b_2$. The minimum initial escrow for that path is $3+b_2-C/2$.
\end{theorem}

\begin{proof}[Proof of the lower bounds]
Let $Q$ be the induced transition matrix on counts of high costs. The combined household value after observing layer $k$ is bounded by the planner's stopping value
\[
 M_k=\max\{0,\ b-k+\beta(QM)_k\}.
\]
Even a planner observing both types must finance the bill and can continue only after passage. Iteration gives this bound by the geometric tail, and contracts by $\beta$. If the continuation expression $b-k+\beta(QM)_k$ is strictly negative, every positive passage probability at layer $k$ contradicts voluntary participation. The expression increases strictly with $b$ by monotonicity.

At $b=0$ the value is zero. At $b_1$ the value is $(M_0,0,0)$ with $M_0=1/[1-\beta(\alpha_0-\alpha_1)]$. Direct substitution gives zero for continuing in layer one and a negative return in layer two. At $b_2$ the value is
\[
 M_k=\frac{b_2-2p}{1-\beta}-\frac{k-2p}{1-\beta r}.
\]
Always continuing yields this value, since the conditional mean count at lag $t$ is $2p+(k-2p)r^t$. It is nonnegative and vanishes at $k=2$. This proves all lower bounds.
\end{proof}

\subsection*{Payments and welfare under persistence}

\begin{proof}[Proof of Theorem~\ref{a:thm12.7}, attainment]
\emph{Two high costs.} At $b_2$ use net prices $1+b_2/2$ forever, ignoring reports. A household with current bit $h$ has value
\[
 \frac{b_2/2-p}{1-\beta}-\frac{h-p}{1-\beta r}\ge0 .
\]
This solves its own stopping problem since continuation is always weakly preferable to closing. The rule therefore works at every history, including after a false claim.

\emph{Two low costs.} For $0\le b\le b_1$ fund only two low claims, at net prices $1+b/2$ each, repeating this rule after success. A truthful low at two lows obtains $b/[2(1-\beta \alpha_0)]$. A high understating against a low obtains at most $-1+b/2+\beta \alpha_1 b/[2(1-\beta \alpha_0)]\le-1/2$ from accepting and returning to truth. Other deviations cancel or cannot open a blocked pair. These one-period tests suffice since a profitable plan would have a profitable finite truncation.

\emph{One high cost.} At $b=b_1$ modify just the first pair. Retain the low rule and cancel on two highs. At a singleton propose with probability $q=(M_0/2)/[1+\beta(\alpha_0-\alpha_1)M_0/2]$. Pay each claimed cost less $\beta \alpha_1 M_0/2$ in net units. This uses exactly $2+b_1$ and leaves each voter indifferent to approval. Future pairs use the two-low rule. A low exaggerating against a low gets $q[1+\beta(\alpha_0-\alpha_1)M_0/2]=M_0/2$, its truthful value. A high understating against a high gets $-1+\beta(m^2-\alpha_1)M_0/2<0$ if it accepts. Understatement against a low still loses $1/2$ on acceptance, and exaggeration against a high cancels. All constructions leave excess capacity unused when available.
\end{proof}

\paragraph{Welfare at the thresholds and between them.} Write $\pi_k=\binom2k p^k(1-p)^{2-k}$. For $b<0$ welfare is zero. For $0\le b<b_1$ its optimum is $5\pi_0/(1-\beta \alpha_0)$, since only consecutive low profiles can pass. At $b_1$ the singleton lottery strictly improves on this. For $b_1\le b<b_2$ an upper bound is obtained by always passing layers zero and one and closing at two. At and above $b_2$ the optimum is $(5-2p)/(1-\beta)$.

For permanent costs, $r=1$, Theorem~\ref{a:thm12.6} solves even the middle region $1\le b<2$. In the one-vote problem each low facing a low can imitate a high. The sum of the two singleton passage probabilities is at most $b$ times low-pair passage. Pay $1+b/2$ each at two lows. At a singleton offer 2 to the high and $b$ to the low with probability $b/2$. The high cannot gain by understating and the low cannot gain by overstating. Thus
\[
 W^*=\frac{5\pi_0+4\pi_1 b/2}{1-\beta}.
\]
At $p=1/2$, persistence from zero to one raises the retained share from about $65.8659\%$ to $11/16$ at $b=3/2$, but lowers it from one to $3/4$ at $b=7/4$. Theorem~\ref{a:thm12.3} gives the values for fresh draws.

\paragraph{A bound for arbitrary public histories.} For $b_1\le b<b_2$ define
\[
 W(q)=\pi^\top (I-\beta \Gamma_q Q)^{-1}\Gamma_q(5,4,3)^\top,\qquad \Gamma_q=\operatorname{diag}(1,q,0).
\]
This is the welfare from layer passage probabilities $(1,q,0)$ in each period. The inverse is the convergent sum of discounted transition powers. Theorem~\ref{a:thm12.8} gives an explicit $q_*$ with $W(q_*)\le W^*\le W(1)$. Theorem~\ref{a:thm12.9} proves strict improvement over the symmetric stationary rule for every intermediate persistence. At $r=0$ and $r=1$ the unrestricted optimum equals the lower bound, by Theorem~\ref{a:thm12.3} and Theorem~\ref{a:thm12.6} respectively.

\subsection*{The same budget can change meaning over time}

Take two households. Each household has an unconditional probability of one half of a high loss at every date. Vary only the persistence $r$ in Theorem~\ref{a:thm12.7}. In Figure~\ref{a:fig5} the horizontal axis runs from fresh shocks to permanent losses. The vertical axis is the budget $b$, the money available after deducting taxes and the two lowest losses.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\linewidth]{history_thresholds.pdf}
\caption{The thresholds $b_1$ and $b_2$ of Theorem~\ref{a:thm12.7} as functions of the persistence $r$, with $p=1/2$ and $\beta=1/4$. Between $0$ and $b_1$ only two low costs can pass; between $b_1$ and $b_2$ one high cost can pass and two high costs force closure; at and above $b_2$ all profiles can pass forever. A boundary belongs to the region above it. The dashed line is $b=15/8$; it meets $b_2$ at $r=4/7$.}\label{a:fig5}
\end{figure}

\paragraph{A policy that stops working.} Consider the dashed budget line. In a fresh pair a voter currently suffering a high cost expects some later compensation in excess of its future costs. That expectation can finance part of today's consent. With greater persistence, the same voter expects another high cost. In the limit there is no relief at all.

For the two-high profile, the minimum budget above two low losses is
\[
 b_2(r)=1+\frac{3}{4-r}.
\]
At $b=15/8$ the path of certain approval survives exactly when $r\le 4/7$. Once persistence crosses that boundary, even one approval with two high costs is impossible. An additional credible dollar on the next settlement date substitutes for half a dollar today until the successor's own limit binds.

In the middle region a proposal with exactly one high claim can pass with positive probability. Passage there can still be uncertain. Theorems~\ref{a:thm12.8} and~\ref{a:thm12.9} show how keeping one past report can improve this probability, and the bracket at the end of this section gives a certified welfare comparison.

\subsection*{The best symmetric stationary rule}

\begin{theorem}[The best symmetric stationary rule]\label{a:thm12.8}
In the two-household Markov class, restrict the middle region $b_1\le b<b_2$ to rules that apply the same rule at each pair with no past records used and that are symmetric in net payments and adoption across household names. Find the unique $w\in[0,1)$ satisfying
\[
 u=\frac{1+w}{2-\beta r[2\ell+(1-\ell)w(1+w)]},\qquad
 b=2u[1-\beta\ell(\ell+(1-\ell)w)],
\]
and put
\[
 q_*=\frac{1+w}{2-\beta r\ell(1-w)} .
\]
Then the exact optimal welfare in this restricted class is $W(q_*)$. As $w$ runs over $[0,1]$, the budget formula increases continuously from $b_1$ to $b_2$ and the probability $q_*$ increases to one.
\end{theorem}

\begin{proof}
\emph{Monotonicity.} In the budget formula, after substituting $u$, the denominator is positive and nonincreasing in $w$. The numerator has derivative at least $2(1-9\beta/8)>0$, since $\ell^2+3\ell(1-\ell)\le9/8$. Hence the budget increases continuously in $w$, and $w$ is unique.

\emph{Construction.} Let $v=wu$ and $J(x)=xu+(1-x)v$. Values per low household are $u$ at two lows and $v$ at a singleton. Each high has value zero. Offer $1+b/2$ to each low at two lows. At a singleton propose with probability $q_*$ and pay
\[
 2-\beta m J(\ell)\quad\text{to the high},\qquad
 1+v/q_*-\beta\ell J(m)\quad\text{to the low}.
\]
Cancel at two highs. Prices are positive since $u\le4/3$. Put $\lambda=\ell+m-2\alpha_1$, the probability that the next pair is a singleton when the current pair is one. The following identities verify total funding, the values after continuation, and the binding low imitation comparison:
\[
 u=b/2+\beta\ell J(\ell),\qquad
 v=q_*[b-1+\beta(2\alpha_1u+\lambda v)],\qquad
 u=q_*[1+\beta rJ(\ell)] .
\]
When a high understates against a low, the gain from accepting is $u-1-\beta rJ(\ell)\le0$. Against a high it is $v/q_*-1-\beta rJ(m)\le0$, since $J(m)-wJ(\ell)=u(1-w)[m+(1-\ell)w]\ge0$. Low exaggeration against a high cancels. This checks all ballot options. Return to the same rule at every live history.

\emph{Upper bound.} In any competing rule write $U$ for a low's value at two lows, $Z$ for the total singleton value, $H$ for the high's singleton value and $q$ for singleton passage. The two budget inequalities are
\[
 U\le b/2+\beta\ell[\ell U+(1-\ell)Z],\qquad
 Z\le q[b-1+\beta(2\alpha_1U+\lambda Z)] .
\]
The first allows cancellation at two lows since the bracket and $b$ are nonnegative. A low can mimic a high, which gives
\[
U\ge H+q[1+\beta r(\ell(U-H)+(1-\ell)(Z-H))].
\]
Dropping $(1-q\beta r)H\ge0$ and substituting the first budget bound yields
\[
 (1-q\beta r\ell)b/2+\beta(1-\ell)(\ell-qr) Z\ge q(1-\beta\ell^2).
\]
Replace $Z$ by the second coordinate of the fixed point of both budgets at equality, which is at least $Z$. This is valid because the map is monotone and a discounted contraction in the coordinates $(2U,Z)$, so its fixed point is unique, and because the coefficient of $Z$ is nonnegative, as $\ell\ge r\ge qr$. The resulting left side strictly increases in $b$. If $q>q_*$, choose the larger $w$ yielding $q$, allowing $w=1$. Its identities give equality only at its strictly higher budget, a contradiction. Welfare increases with passage in each layer by coupling, so this proves optimality.
\end{proof}

\subsection*{Why a promise to the current high voter matters}

\begin{theorem}[One remembered claim strictly helps]\label{a:thm12.9}
In the two-household Markov class, for every $0<r<1$ and $b_1\le b<b_2$, some rule that treats both names symmetrically at the outset strictly improves upon the best symmetric stationary welfare $W(q_*)$ of Theorem~\ref{a:thm12.8}. Only the next pair needs to remember a past claim.
\end{theorem}

\begin{proof}
Write $q=q_*$, $\chi=u/q=1+\beta rJ(\ell)$ and $\psi(x)=x-(1-x)w$, with $u$, $w$ and $J$ as in Theorem~\ref{a:thm12.8}. Both $q<1$ and $\psi(\ell)<1$. Use a sufficiently small $e>0$. Change the initial singleton offer and its probability as specified below. After a successful initial singleton, the next pair remembers the identity $i$ of the household that claimed high. In every other case use the stationary rule. Write $j$ for its rival. After that pair restore the stationary rule forever.

\emph{Next pair.} At two lows shift $e$ of the net payment from $j$ to $i$. For singleton claims change the probability to $q+e/\chi$ when $i$ is high and to $q-e/\chi$ when $j$ is high. Keep singleton prices fixed. High rents remain zero. At two lows the utilities become $u+e$ for $i$ and $u-e$ for $j$. At a singleton the low's expected utility becomes $v-we$ when $i$ is low and $v+we$ when $j$ is low. Each low remains exactly indifferent to exaggerating against a low, since the imitative gain on acceptance is $\chi$. A high understating against a low gets at most $u-\chi+e<0$ on acceptance. The remaining tests are unchanged.

\emph{Initial pair.} At a singleton shift $\beta m \psi(\ell) e$ of the payment from the high to the low, reversing the direction if this is negative. Propose with probability
\[
 q'=\frac{u}{\chi+\beta r \psi(\ell) e}.
\]
To see why, a next-pair low $i$ gains $e$ against a low and loses $we$ against a high. Thus when $i$ really is high now and $j$ low, the expected next value of $i$ changes by $m \psi(\ell) e$. The price shift exactly offsets this change. The expected next value of $j$ changes by $-\ell \psi(m) e$, leaving a net increase of $\beta r w e$ upon acceptance. Both consent.

At two true lows, pretending to be high instead adds $\beta(\ell-m)\psi(\ell) e$ to the previous imitation payoff $\chi$ on passage. Multiplying by $q'$ preserves indifference. At two highs the payoff to a high pretending to be low started strictly negative on acceptance, since $w<1$. Continuity preserves this inequality. Other tests at the initial vote are unchanged. These are finitely many strict inequalities in $e$, including positivity of prices and interior proposal probabilities, so they hold together for sufficiently small $e$. Every price shift preserves the total bill.

\emph{Welfare.} Let $\bar W>0$ be the stationary welfare conditional on a successful current singleton, including its future. Given this layer, the next probability that $i$ alone is high exceeds the probability that $j$ alone is high by $\ell-m=r$. Therefore the initial singleton welfare changes from $q\bar W$ to
\[
 q' \bar W(1+\beta r e/\chi)=q\bar W\,\frac{\chi+\beta r e}{\chi+\beta r \psi(\ell) e}>q\bar W.
\]
All other initial layers are unchanged. This identifies a strict value of using history within the stated comparison.
\end{proof}

That history dependence has value when private information persists is known in other settings: in the recursive treatment of repeated agency by Fernandes and Phelan (2000), in long-term contracting with Markovian consumers (Battaglini 2005) and in collusion with persistent cost shocks (Athey and Bagwell 2008). Theorems~\ref{a:thm12.7}--\ref{a:thm12.9} give the exact thresholds and a strict gain for the two-household model with vetoes and a per-pair cap. Theorem~\ref{a:thm12.10} gives the value for all public histories as a limit.

\subsection*{An exact value beyond stationary rules}

Theorem~\ref{a:thm12.9} shows that one past report matters. How much more can a rule gain from a complete public record? For the two-household Markov class of Theorem~\ref{a:thm12.7}, finite linear programs converge to the optimum and yield a matching infinite contract. Keep ex post truth at every state and history. All current reports become public before the vote. A proposal must pass under its claimed costs. Replace a rejected draw by closure. This loses no truthful welfare and cannot help a unilateral imitator who could already refuse. After a first success the second project passes as in Theorem~\ref{a:thm12.7}. Discretionary decisions are settled by its successor comparison.

\paragraph{Domain.} More generally take any finite set of joint private states $c$ with nonnegative current costs $c_i$. Use the full product of the type sets and a given stochastic transition $Q_{cc'}$ on true profiles, independent of reports conditional on success. Use a fixed gross capacity $L=E+\delta C$, discounted taxes $\tau_i=\delta T_i$ and pair gain $g_c$. On failure close permanently. Households see their own process and the public history. Public rules can store offers, claims, public draws and all earlier outcomes. The true current profile determines the next law even after a lie. At the vote take rivals at their reported current costs, evaluating future transitions at the voter's own true cost. This follows from truth with full support. At an impossible record use it as an explicit convention. Ex post reporting tests require no posterior averaging. This convention is separate from the sequential equilibrium test of Theorem~\ref{a:thm13.4}. We call this setting the \emph{Markov class with finitely many households}.

\paragraph{The state for computation.} A promised vector $V$ has coordinates $V_{ic}$ for each household and true profile, and $V_{0c}$ for welfare. This records what the same public plan delivers at different private profiles. Begin with a closed box $\mathcal D_0$ of radius $\bar f/(1-\beta)$, where $\bar f$ bounds absolute one-pair flows. For a compact convex candidate $\mathcal D$ do the following for every report profile $\hat c$:
\[
 0\le x_{\hat c}\le1,\quad m_{i\hat c}\ge0,\quad \sum_i m_{i\hat c}\le Lx_{\hat c},\qquad
 Z_{\hat c}\in x_{\hat c}\mathcal D .
\]
Use $Z_{\hat c}=0$ at zero mass. Set
\[
 H_i(c,\hat c)=m_{i\hat c}-(c_i+\tau_i)x_{\hat c}+
                    \beta\sum_{c'} Q_{cc'} Z_{\hat c,ic'}.
\]
Require, for every $c$ and every one-coordinate replacement $\hat c=(\hat c_i,c_{-i})$,
\[
 V_{ic}=H_i(c,c)\ge0,\qquad V_{ic}\ge H_i(c,\hat c),\qquad
 V_{0c}=g_c x_c+\beta\sum_{c'} Q_{cc'}Z_{c,0c'}.
\]
The set of such $V$ is $\mathcal T \mathcal D$. For polytopes $\mathcal D=\{V:AV\le h\}$ use $AZ_{\hat c}\le x_{\hat c}h$ with scaled box bounds. This is a linear program even when the probability of approval is itself chosen by the institution.

\subsection*{Constructing the optimal promise tree}

\begin{theorem}[The optimal promise tree]\label{a:thm12.10}
In the Markov class with finitely many households, let $\mathcal D_{j+1}=\mathcal T \mathcal D_j$. For the initial distribution $\pi$ the sharp attainable welfare is
\[
       \max_{V\in\cap_j\mathcal D_j}\sum_c\pi_c V_{0c}
       =\lim_{j\to\infty}\max_{V\in \mathcal D_j}\sum_c\pi_c V_{0c}.
\]
The intersection is exactly the attainable set in this class. In particular this characterizes the history-dependent middle region of Theorem~\ref{a:thm12.7}.
\end{theorem}

\begin{proof}
\emph{Necessity.} Average over truthful proposals after report $\hat c$. Record their probability, expected gross payments counting rejection as zero, and expected child vectors multiplied by the proposal probability. Public lottery outcomes and offers can select different child rules. Each child is evaluated at every possible next private profile. Conditional on a fixed actual profile the next shock is independent of the mechanism's draw. Thus one vector $Z_{\hat c}$ works for every possible true profile imitating $\hat c$. The imitator can always accept and continue truthfully, or always refuse. These two deviations give both lower bounds on $V_{ic}$. Selective refusal could earn more, which is why sufficiency needs a construction. Induction puts the root in every $\mathcal D_j$.

\emph{Existence.} The sets are nonempty by perpetual cancellation, convex by scaling, compact by bounded finite-dimensional projection, and nested by monotonicity, starting with the flow bound. At a point in their intersection take witnesses in successively deeper sets and a convergent subsequence. Membership of $Z_{\hat c}$ in any fixed scaled child set passes to the limit. Thus the intersection reproduces itself under $\mathcal T$. The same compactness argument gives the displayed equality for optima.

\emph{Reconstruction.} At a promise choose its witness. Offer $m_{i\hat c}/x_{\hat c}$ in gross pair value with probability $x_{\hat c}>0$, split in common proportions between escrow and the credible future bill, and continue at $Z_{\hat c}/x_{\hat c}$. Otherwise close. There is only one successful offer per report. A unilateral liar now obtains exactly $\max\{0,H_i(c,\hat c)\}$ before the draw when using an optimal vote and continuing truthfully. Truthful opponents accept by the test at the claimed profile. All future tests use the actual state, even following false reports. The discounted tail vanishes, so induction on finite deviations proves optimality against every plan. Following witnesses recursively implements the maximizing root.
\end{proof}

Indexing promised values by the true current profile follows the recursive treatment of persistent private information in Fernandes and Phelan (2000), and the iteration is again the self-generation method of Abreu, Pearce and Stacchetti (1990). The upper values decrease to the optimum. No finite stopping rate follows just from the discount factor. A finite graph of promises satisfying the same inequalities gives a checkable lower bound, including the stationary construction above.

\subsection*{How much does remembering a claim buy?}

Take $p=r=1/2$, $w=1/2$ in Theorem~\ref{a:thm12.8} and $\beta=1/4$. Use office $\mathrm A$, coupon $\nu=2$ and escrow $E=1+321/229$. The bill limit is four and the two discounted taxes are $1/2$ each. Then $b=321/229$, which lies between $b_1=55/58$ and $b_2=13/7$, and the best symmetric stationary rule proposes at a singleton with probability $96/125$. The physical benchmark is $16/3$.

\paragraph{A certified bracket.}\phantomsection\label{a:bracket12} The stationary share is $3873/6023$, about $64.30\%$. The sharp share $\rho^*$ allowing all public histories and asymmetric rules in the two-household Markov class (ex post truth, public claims, closure after failure) satisfies
\[
           0.651648\ <\ \rho^*\ <\ 0.651655 .
\]
The difference from the stationary share is about $0.86$ percentage points. The two endpoints are a computer-assisted result: a finite linear certificate for each bound, checked in exact rational arithmetic, valid by Theorems~\ref{a:thm12.7}, \ref{a:thm12.8} and~\ref{a:thm12.10}. The value $\rho^*$ itself is not known in closed form. That $\rho^*$ exceeds the stationary share is Theorem~\ref{a:thm12.9}.

\paragraph{Lower certificate.} Optimize the first six pairs. Attach the stationary plan of Theorem~\ref{a:thm12.8} after the sixth successful pair at every remaining leaf. At each internal node let $\xi$ be the product of earlier conditional proposal probabilities along its report path, starting at one. Use the scaled variables $y_c=\xi x_c$ and $U_{ic}=\xi V_{ic}$. A child reached by claims $c$ has scale $y_c$. No two-high profile can pass, by Theorem~\ref{a:thm12.7}. A scaled gross payment is determined by
\[
  m'_{ic}=U_{ic}+(c_i+1/2)y_c-\beta\sum_{c'} Q_{cc'}U^{c}_{ic'},
\]
where $c_i$ is the actual cost $1$ or $2$ and $U^c$ the child array. Check nonnegativity, total funding, and the imitation inequality with the \emph{true} transition row. Divide by the scale on a reached path. At a zero scale use permanent closure. An exact rational point satisfying all these constraints gives, by the reconstruction in the proof of Theorem~\ref{a:thm12.10}, a funded infinite contract; its welfare is the lower endpoint.

\paragraph{Upper certificate.} Allow eight unrestricted pairs. At the leaves allow any nonnegative household values whose sum in each layer obeys the planner bound in the proof of Theorem~\ref{a:thm12.7}. Bound welfare there by always passing every affordable layer zero or one. Weight each history by the true transition probabilities and discount, since the proposal probabilities are already in the variables. By the necessity part of Theorem~\ref{a:thm12.10} every admissible rule gives a point of this program.

For an objective $g^\top x$ and constraints $Ax\le h$, a stored vector $\mu\ge0$ gives the rigorous bound
\[
               g^\top x\le \mu^\top h+8\sum_j\,[g-A^\top \mu]_{j,+}.
\]
Indeed in the representation of every admissible rule each variable is nonnegative and at most eight, by the discounted flow bound: scaled passage probabilities are at most one, and scaled household values are below $(L-3/2)/(1-\beta)<4$. This prices all constraints and charges rounding errors against the designer. The verification uses exact rational arithmetic throughout; a floating-point solver is needed only to find candidate certificates.

\section{General political games and computation}\label{a:sec13}

\subsection*{A decision procedure for finite institutions}

The renewal results use specific rules for consent, settlement and continuation. What if voters can become policymakers, transfers shape future elections or reform changes the voting rule? With finite game trees we can keep the strategic protocol intact and test either a selected equilibrium or all equilibria.

\paragraph{Inputs.} Supply a finite list of allowed finite game trees with perfect recall. A tree specifies observations, messages, chance moves, political actions, successor decisions and terminal outcomes. Include the allowed status quo. Design variables $d$ specify the permitted probabilities, payments and rules within each tree. A design is fixed before play. Primitive parameters $e$, legal designs, utilities and any required target have descriptions by finite Boolean combinations of polynomial conditions with rational or real algebraic coefficients. Functions may be given by such graphs. This is the semialgebraic restriction. Fix the welfare weights, enforce feasibility at every required history and specify credibility through actual continuation choices. Delete impossible nature branches for each fixed support pattern, keeping all strategic deviations. There are finitely many patterns. Every remaining history has positive reach under fully mixed behavior.

\begin{theorem}[A decision procedure for finite institutions]\label{a:thm13.1}
Implementation of the target in some or every sequential equilibrium is decidable uniformly in these primitives. A parameter-only test can be generated, and at algebraic inputs a successful design and a supporting assessment can be recovered. The theorem concerns exactly the language of protocols supplied as input.
\end{theorem}

\begin{proof}
Use simplex variables for behavior $\sigma$ and beliefs $\mu$ at each information set $H$. For a fixed design the reach $r_h(\sigma)$ of a history is a product of probabilities. Consistency of the assessment in the sense of Kreps and Wilson (1982) is the real formula
\[
 \begin{split}
 \forall\epsilon>0\ \exists\,\sigma',\mu'\quad&
 \sigma'\ \text{completely mixed},\quad
 \|(\sigma',\mu')-(\sigma,\mu)\|^2<\epsilon^2,\\[-2pt]
 &\mu'_h\sum_{j\in H}r_j(\sigma')=r_h(\sigma')\quad(h\in H,\ \text{all }H).
 \end{split}
\]
Use simplexes throughout and hold $d,e$ fixed in the approximation. This is exactly the limit definition, by taking $\epsilon=1/m$ in one direction and a sufficiently late sequence term in the other.

For sequential rationality compare each conditional continuation payoff at $H$ with every pure continuation plan of its owner, holding others fixed. Sum from nodes using $\mu$. These are finite polynomial comparisons after substituting payoff graphs. Perfect recall ensures no repeated information set along a path, so mixed behavioral deviations are averages of these plans. This constructs the equilibrium predicate $\mathcal{S}(e,d,\sigma,\mu)$ including off-path credibility. A planned reform can therefore fail even when the accounting alone permits every bill.

For selected implementation add the target to $\mathcal{S}$ and quantify existentially over the assessment. For full implementation require existence of an assessment satisfying $\mathcal{S}$, and impose the target whenever $\mathcal{S}$ holds. A further requirement that a truthful equilibrium exist is a separate existential test. Quantify over legal $d$, then take the finite disjunction over trees. Real quantifier elimination, the theorem of Tarski and Seidenberg in its effective form (Tarski 1951; Basu, Pollack and Roy 2006), returns Boolean conditions on the primitives alone. A sample point in a nonempty design set gives a feasible protocol and supporting assessment.
\end{proof}

For the complexity of equilibrium refinements in the theory of the reals see Hansen (2019).

\subsection*{From equilibrium tests to a sharp frontier}

\paragraph{Sharp welfare bounds.} Take any nonempty semialgebraic family $E(p)$ of these economies. Require the benchmark to be the supremum over a specified semialgebraic physical menu with finite value, containing the political outcomes. Let $\Delta(e)=W^G(e)-W_0(e)>0$. The graph of $W^G$ is expressible by an upper bound and, for every positive tolerance, a feasible value within that tolerance. The political menu includes a safe outside option. Fix one equilibrium convention.

Let $A(e,d,\tau)$ be the preceding legal-design test with the chosen equilibrium requirement and gain at least $\tau\Delta(e)$. For all-equilibrium performance this means the lower bound holds for every equilibrium. For selected performance it means some eligible equilibrium achieves it. Define $\rho(p)$ as the infimum over economies of the supremum over designs of their retained shares under that convention. Its strict lower cut is exactly
\begin{equation}\label{a:eq44}
 z<\rho(p)\quad\Longleftrightarrow\quad
 \exists\epsilon>0\ \forall e\in E(p)\ \exists d\ A(e,d,z+\epsilon).
\end{equation}
Allow the finite disjunction over protocols in the last quantifier. If $z<\rho$, half the gap works uniformly, with a possibly different design in each economy. Conversely the formula gives $\rho\ge z+\epsilon$. This argument handles open legal sets and nonattainment.

Eliminate the quantifiers. The unique endpoint of this cut is $\rho(p)$, so the loss is $\Lambda(p)=1-\rho(p)$. Equality to zero, equality to one and strict intermediacy are decidable parameter regions. Apply the same construction to a singleton economy to get its value. Test whether any member has value exactly $\rho(p)$. If none does, successively sample an economy with value below $\rho(p)+1/m$. These form a matching sequence. Separately test $A$ at each economy's own endpoint for mechanism attainment.

\paragraph{Scope:} Theorem~\ref{a:thm13.1} and~\eqref{a:eq44} are a reduction to a known decision theorem for real polynomials, the Tarski--Seidenberg theorem. They permit strategic voting, correlated types, common values, repeated elections and fiscal limits on every branch. They give no practical bound on the computation; they use only that real quantifier elimination is effective (Basu, Pollack and Roy 2006, the chapter on quantifier elimination, pp.~533--562). They also give no bound on how large the original protocol list should be. Enlarging the message language without a proof that it suffices changes the problem.

\subsection*{Computability: why an unrestricted algorithm cannot work}

\begin{theorem}[Why an unrestricted algorithm cannot work]\label{a:thm13.2}
If the inputs include arbitrary computably described countable public states and infinite successor chains, there is no single terminating algorithm deciding exact implementation in all such economies. No algorithm that takes an economy of this class as input can return its welfare loss within an absolute error strictly below $1/6$ for every input.
\end{theorem}

Theorem~\ref{a:thm13.2} is a worst-case statement over a whole class of economies: it says that no single algorithm is correct on every economy of the class, not that a particular economy is hard to analyse. The reduction below rests on an exact affordability threshold.

\begin{proof}
\textbf{Construction.} Take two private veto holders with independent costs 1 or 2, equally likely. The public benefit is 6. Require truthful claims at every profile and voluntary approval after any claim, with sincere approval at equality. There are no checks, escrow or outside payments. A successful vote gives immediate real gains and losses. Voters value their future receipts at discount factor $1/2$. They can receive only nonnegative transfers from a succession of short-lived governments at dates $t=1,2,\ldots$. Each bill is at most 2 in date-$t$ units. Bills may be divided between voters. Transfers cancel in social welfare.

For any given program and input, let the public state at date $t$ be the machine configuration after $t$ steps, with halting states absorbing. Each transition runs one instruction. Before halting a successor's political payoffs for honoring total bill $b_t$, defaulting, and reversing are $-b_t,-3,-4$. After halting replace the default payoff by 0. Thus all permitted bills are credible before halting, and no positive bill is credible afterward. The reform itself is retained in both cases. These are political incentives, with no extra social resource cost on the realized path.

\smallskip\noindent\textbf{If the program never halts.} Total credible capacity equals $\sum_{t\ge1}2^{-t}2=2$. Pay one unit to each voter at every date regardless of reports, conditional on approval. Each receives present value one. Approval occurs exactly when both losses are low, which is also the physical upper bound for this political budget. The benchmark gain is $6-3=3$. The political gain is $(6-2)/4=1$ and the loss fraction is $2/3$.

\smallskip\noindent\textbf{If it halts.} Capacity is strictly below 2, even for arbitrarily late halting. No successful offer covers both losses at any profile. The political gain is zero and the loss fraction is one. Thus deciding whether the all-low profile can pass, or separating the two loss fractions at $5/6$, decides halting. This is impossible, because the halting problem is undecidable (Turing 1937): given a purported decider, run a program on its own description that loops when predicted to halt and halts otherwise.
\end{proof}

\paragraph{Which assumption drives this obstruction?} Only the state description grows without a fixed bound. The discount rate, costs, voting rule and annual limits are fixed. The jump arises at an exact affordability threshold. A positive uniform margin around every decision can change computability. One might therefore expect a finite state space to restore decidability. Theorem~\ref{a:thm13.3} shows why that fails when the physical state is hidden and a successor can defer its decision.

\subsection*{Computability: why seven hidden states suffice for undecidability}

\begin{theorem}[Seven hidden states suffice for undecidability]\label{a:thm13.3}
With rational primitives, a fixed finite set of public phases, seven hidden states and a fixed finite set of successor actions, a terminating algorithm cannot always decide selected implementation. No algorithm can always approximate the normalized loss to absolute error strictly below $1/2$. Only a rational initial distribution varies.
\end{theorem}

Theorem~\ref{a:thm13.3} is again a worst-case statement over a whole class of economies: the class consists of the economies built below from one fixed automaton, which differ only in the initial distribution of the hidden state, and the theorem says that no single algorithm is correct on all of them. Its proof rests on an outside theorem, Theorem~1(b) of Rote (2025), which is quoted below and not reproduced here.

\begin{proof}
\textbf{External input.} Rote (2025, Theorem~1(b), p.~86:3) gives six fixed positive doubly stochastic $7\times7$ matrices $M_a$, one for each letter $a$, with a single accepting state, state one, and cutpoint $1/7$: given an initial row distribution $\nu$, it is undecidable whether some finite word $w$ gives $(\nu M_w)_1>1/7$. Here $M_w$ is the ordered product, $(\cdot)_1$ is the first coordinate and only the initial distribution varies. The matrices and the initial distributions are rational by Rote's construction (his Section~2). The question restricted to nonempty words is also undecidable: if $\nu_1>1/7$ the answer to the original question is yes, and otherwise the two questions coincide.

\smallskip\noindent\textbf{Political economy.} Two private veto holders independently lose 1 or 2 with equal probability. Public benefit is 6. Adoption requires unanimous voluntary approval. Reports and funded offers can be randomized. There is no escrow, verification or information about the independent hidden state. Only a settlement the next date can compensate losses. Bills are in half units. The successor has nine units and may honor any funded bill for political payoff zero. Or it may default irreversibly, paying nothing, and exercise the following political option. The designer cannot control this choice. Transfers cancel from welfare and office rents are excluded.

After default the same decision maker chooses one letter per date, beginning immediately. Each letter moves the unobserved state by $M_a$. From the next date onward it can instead stop for a political payoff $\one\{\text{state}=1\}-1/7$. No signals arrive before stopping. No other search rewards accrue. Never stopping pays zero. Discount all payoffs by $1/2$ per date.

\smallskip\noindent\textbf{Sequential incentives.} After any letter history with belief $v$ the value satisfies
\[
 \Psi(v)=\max\{v_1-1/7,\ \tfrac12\max_a \Psi(vM_a)\}.
\]
The operator contracts by $1/2$ on bounded functions. A maximizing policy attains its unique value by iteration with vanishing terminal error. The value of default is $\tfrac12\max_a \Psi(\nu M_a)$. It is positive exactly when some nonempty word wins. Without signals a randomized plan is a mixture over stopped words and never stopping. Each finite word's discounted return has the sign of its excess over the cutoff. The strict inequality matters: a word whose acceptance probability equals $1/7$ gives the same return as never stopping, so the value of default is positive exactly when some nonempty word passes the strict test of Rote's theorem.

If default is strictly better, even the lowest costs cannot be covered. Otherwise select honor at indifference, as in the tie rule of Section~\ref{a:sec2}, and promise $9/2$ each irrespective of claims. Each receives present value $9/4$, strictly above either loss. Truth and approval are optimal. Hence the normalized loss is one or zero against a benchmark of three. Any error strictly below $1/2$ distinguishes the cases.
\end{proof}

Theorem~\ref{a:thm13.2} used an unbounded public configuration. Here the public history may grow but every physical state space is finite. The obstacle is exact indifference at settlement. Either convention for voter indifference works. The discounted stopping construction follows the method of Madani, Hanks and Condon (2003), who show that policy existence under the infinite-horizon discounted criterion is undecidable in probabilistic planning (their Theorem~4.4).

\paragraph{A precise test and its limit.} Enumerate words in order of length, evaluating each return in rational arithmetic. A positive result is a finite certificate that no adoption can be credible. Untested returns after length $j$ are at most $2^{-(j+1)}$. A tiny positive option can still overturn every promise. If instead honoring gives a known bonus $\epsilon>0$, all lengths with $2^{-|w|}\le\epsilon$ can be dropped, giving a terminating test in this example.

\subsection*{General protocols: what remains possible without a finite horizon}

Theorem~\ref{a:thm13.3} separates the successor's computable payoff from a potentially undecidable choice. A sequence of finite tests can still characterize equilibrium exactly in discounted games with finite branching and unrestricted history dependence. The tests handle both equilibrium selection rules and preserve the full protocol, including communication. This matters because a switch to direct reports can change the worst equilibrium. For a principal with short-term commitment and one privately informed agent with at most countably many types, canonical mechanisms that take type reports as inputs and output posteriors replicate every perfect Bayesian equilibrium outcome (Doval and Skreta, 2022; Theorem~1 of their arXiv version~6); for sequential equilibrium in multistage games the revelation principle can fail (Sugaya and Wolitzky, 2021, Proposition~3).

\paragraph{Primitives.} Use finitely many players, perfect recall, dates $0,1,\ldots$ and finitely many nodes through each date. All nodes in an information set have the same date. Actions, including chance outcomes, are finite at every node. There is no uniform bound on the total number of physical states, private records or length of a successor chain. Draw any persistent hidden variables by finite branching, and allow arbitrary private observations, reports, votes, public coalitions, defaults and fiscal histories encoded by the tree. Simultaneous choices use information sets. Include a binding coalition as a player only where its information, powers and objectives actually are specified. Every player's and society's flows are bounded in absolute value by $\bar u$ per date. Use a common $0<\delta<1$.

\paragraph{Institutions.} First fix a tree and its information sets. At each finite depth, design variables lie in compact finite-dimensional sets with closed nested feasibility restrictions. Impose every legally required balance, including inherited obligations, on each finite prefix. Zero-probability strategic deviations must still have funded continuations. A legislated transfer is feasible only where the rules allow it, and a discretionary transfer is an action by a strategic player. On each prefix the terminal observations, actions and support of all chance laws are fixed, flows and chance probabilities depend continuously on its design parameters, and retained chance edges have positive probability. This defines a compact class of designs. A finite menu of trees can also be searched.

\paragraph{Equilibrium.} At a fixed design require a common sequence of completely mixed behavioral strategies converging to the strategies and inducing Bayesian beliefs converging at all information sets. Require no profitable continuation deviation at any such set. Perturb strategic behavior only. Chance and committed lotteries stay fixed. The designer optimizes either over one such assessment or against all of them. Additional closed restrictions such as a specified truthful strategy can be imposed on the selected assessment. In an adverse comparison separately require existence of a truthful assessment if that is part of admission.

\paragraph{Targets.} A continuous discounted objective can measure welfare, a discounted adoption count or a negative penalty for violating a sequence of required outcomes. Normalize by a strictly positive physical benchmark net of the same outside option. Use a zero payoff for the status quo when it can be implemented. If the status quo is available and the benchmark permits all political actions without the political restrictions, the optimal normalized gain lies between zero and one.

\subsection*{General protocols: finite tests for an infinite assessment}

For dates $0$ through $j-1$ write one behavioral simplex per information set and a belief simplex over its nodes. Define $C_j$ by the following two requirements.

\paragraph{1. Consistency.} For every $\epsilon>0$ there are strictly positive strategies at distance below $\epsilon$ from the given finite strategies with Bayesian beliefs at distance below $\epsilon$ from the given beliefs. Use the maximum norm and the same perturbed profile for all sets. Compute reach probabilities by path products and impose Bayes' rule by multiplying each belief by its information set probability.

\paragraph{2. Incentives.} Starting at every information set dated $t<j$, compute payoffs through date $j-1$ with its current beliefs. Check each pure continuation deviation, including future changes of reports, votes, tax choices, payments and successors' actions for the same player. The truncated gain in date-$t$ units must be at most
\[
 \eta_{jt}=2\bar u\delta^{j-t}/(1-\delta).
\]
An information set inside a date may use a larger $\bar u$ bounding the remaining flow at every node. Include all earlier tests $C_1,\ldots,C_{j-1}$. Denote this prefix test by $Q_j$. This bounds the infinite game from outside. Play continues beyond date $j$.

\begin{theorem}[Finite tests for an infinite assessment]\label{a:thm13.4}
At any fixed design $d$, the projections of genuine assessments satisfy every $Q_j(d)$. Conversely, a compatible infinite list passing all the tests is precisely a sequential equilibrium. For a closed target imposed through nested finite conditions, selected implementation in a compact design class is equivalent to feasibility at every depth with those conditions. The finite witnesses need not be given consistently in advance.
\end{theorem}

\begin{proof}
Consistency on each prefix is necessary. It is closed even as the design varies within the stated slice. Given converging designs and assessments, take successively smaller perturbations at those designs. Change chance probabilities to their limiting values while retaining the perturbations. Every finite path probability changes by a multiplicative factor tending uniformly to one, since all its chance factors have positive limits. The same holds after normalizing reaches within each information set. Thus the limiting beliefs pass the test at the limiting design.

Conversely, choose a witness with accuracy $1/j$ through each depth $j$ and extend its strategy arbitrarily with full mixing to later dates. This single sequence converges at each fixed information set to the required assessment. Later moves cannot affect earlier reach probabilities.

Any truncated gain differs from the corresponding full comparison by at most $\eta_{jt}$. Pure continuation plans suffice since randomization is an average over pure plans under perfect recall. A strictly profitable infinite deviation would therefore violate a sufficiently deep test. All tests are closed on finite compact coordinates. A diagonal subsequence through longer feasible witnesses delivers compatible limits at every date, with a single design. This proves both directions. Without extra restrictions the equilibrium set is nonempty. Each truncated finite game has a consistent sequential equilibrium (Kreps and Wilson, 1982), for example by taking limits of equilibria with positive lower bounds on all behavioral probabilities. Perfect recall permits a continuation change at any reached set. Let those bounds vanish, then take a diagonal limit as above.
\end{proof}

Theorem~\ref{a:thm13.4} is close to Fudenberg and Levine (1983), who obtain equilibria of infinite-horizon games as limits of approximate equilibria of finite-horizon truncations (their Theorem~3.3, for uniformly continuous payoffs) and prove existence of sequential equilibria in finite-action games with imperfect information that are continuous at infinity (their Section~6 and Theorem~6.1). The prefix tests here hold a design fixed in each consistency test and permit variation in positive chance probabilities across designs.

\subsection*{Selection: two bounds for equilibrium selection}

Let $W_j$ be expected discounted welfare through date $j-1$ and $a_j=\bar u\delta^j/(1-\delta)$. For a fixed design set
\[
 U_j(d)=\max_{Q_j(d)} W_j+a_j,\qquad
 L_j(d)=\min_{Q_j(d)} W_j-a_j .
\]
The upper sequence decreases and the lower one increases. Extending a prefix by one date changes the truncated objective by at most $a_j-a_{j+1}$. Compactness and a diagonal subsequence imply convergence to the best and worst equilibrium values at that design. In particular, for a compact design slice $\mathcal D$,
\[
 V_{\rm selected}=\lim_j\max_{d\in\mathcal D} U_j(d),\qquad
 V_{\rm adverse}=\sup_j\sup_{d\in\mathcal D} L_j(d).
\]
For the first formula use compactness jointly over designs and assessments. For the second, commute two suprema. A design passing a lower target at a finite depth truly guarantees it in every equilibrium. Taking designs approaching the right side gives an approximating sequence. Exact attainment at target $w$ requires one $d$ with $L_j(d)\ge w-1/k$ at some $j$ for every positive integer $k$. If admission requires a truthful witness, keep this same design in all its admission tests. Never count empty equilibrium sets as guarantees.

For pure-strategy subgame perfect equilibria of discounted stochastic games with finitely many states and perfect monitoring, the equilibrium payoff correspondence is the largest fixed point of a self-generation operator and is reached by iteration from a compact outer bound (Kitti, 2016; Propositions~2--4 of the 2013 discussion paper), building on the self-generation of Abreu, Pearce and Stacchetti (1990). The bounds $U_j$ and $L_j$ allow imperfect information and sequential equilibrium.

\paragraph{A sharp distinction.} Even a one-date compact design menu need not attain the adverse supremum. An executive can reject for zero or adopt for a political gain $x\in[0,1]$. Net social gain is $1-x$ on adoption because $x$ is a real administrative expense. Positive $x$ forces adoption, but at zero rejection is optimal too. The adverse supremum is one and its infimum required expense for guaranteed approval is zero. Neither is attained. Selected approval attains one at zero.

\subsection*{Scope: how to use the tests and where they stop}

\paragraph{Finite calculations.} With effectively given semialgebraic prefix data over real algebraic numbers, each test uses finite real quantifier elimination as in Theorem~\ref{a:thm13.1}. For selected equilibria in a compact slice, every strictly infeasible closed implementation target has a finite obstruction. For the adverse objective without extra admission restrictions, a value strictly above a proposed bound has a finite witness if legal design prefixes extend to infinite designs. Otherwise one must also establish extendability. The displayed design suprema always range over actual infinite designs. Equality can escape every finite computation. Discounting bounds truncation of payoffs, but the optimized political decision can switch at indifference. Theorem~\ref{a:thm13.3} shows why the bounds need not have a computable convergence rate.

\paragraph{Implementation costs and transitions.} For a continuous design cost depending on a finite prefix, minimize it subject to each selected target test. The increasing finite minima converge to the attained minimum if implementation is possible. If impossible, some finite test fails. For adverse selection use the single-design quantifiers of the two bounds above before taking the infimum of costs. Enlarging optional capacity preserves every old choice if neither the game nor the players' outside options change for old designs. A compulsory change can remove old choices. To test a permanent prohibition on visiting a state, require zero probability of hitting it by each finite date. A positive probability of ever reaching it is equivalent to positive probability by some finite date. Almost-sure reachability requires the same design and assessment to exceed $1-1/k$ by some date for every $k$. This last condition generally fails to be closed.

\paragraph{Beyond a compact slice.} One can take the union over feasible finite-branching tree shapes, supports and positive floor sequences. Every strictly positive edge probability dominates some positive reciprocal integer, chosen separately at each edge. Fixing those bounds makes the corresponding support constraints closed. Delete absent chance edges consistently with information sets. A specification with further open restrictions needs its own decomposition. Selected existence uses one common slice at every depth. Welfare uses the supremum over slices. No exchange of that supremum with a decreasing limit is asserted. This union can be uncountable and is no decision algorithm.

\paragraph{The seven-state obstruction under adverse selection.} Theorem~\ref{a:thm13.3} also rules out a uniform adverse approximation. Give the search option only to a successor that \emph{honors}, with default worth zero. Use sequential, observed veto ballots and fixed offers of $9/2$ each as before. If some word wins, honoring is strictly optimal and both voters strictly prefer adoption when pivotal. Backward voting then gives full passage even with adverse selection. Otherwise default is an optimal continuation at every bill. Selecting it and rejecting gives zero for every design. Thus every error below one half would again distinguish the two cases. The successor can choose to search only after the settlement decision. The argument needs unbounded time, even though the physical states, ballot sequence and action alphabets are fixed.

\section{What is proved and what remains open}\label{sec:open}

The results concern feasible reform, welfare losses, the financing of a reform in every state, equilibrium selection and coalitions, institutional choice, successive votes and computation. They hold for the stated mechanism classes and solution concepts: a selected truthful equilibrium with incentive constraints that hold for every profile of the other voters' types in Sections~\ref{a:sec2} to~\ref{a:sec4}, \ref{a:sec8} and~\ref{a:sec11}, Bayesian incentives in Sections~\ref{a:sec5} to~\ref{a:sec7} (under a known prior, except for the family of priors of Theorem~\ref{a:thm6.2}, and in Section~\ref{a:sec6} also against blocks of voters with binding agreements), the worst mixed Bayesian reporting equilibrium with sincere ballots in Section~\ref{a:sec9}, the coalition conventions of Section~\ref{a:sec10}, selected truth at every profile and every live public history in Section~\ref{a:sec12}, and sequential equilibria of the supplied game trees in Section~\ref{a:sec13}. The closed formulas need narrower environments: the recursion of Theorem~\ref{a:thm3.2} needs a common gap between high and low losses and a common test, and without the common gap the independent prior need not be worst (Remark~\ref{rem:gaps}); Theorem~\ref{a:thm4.3} needs checks of exponential form with known precisions; the equality of hard and average budgets is proved for uniform and common-exponent power costs conditioned on a ceiling for total losses. In Table~\ref{tab:open}, ``solved under the stated restrictions'' means a proof under these restrictions; ``partly solved'' signals a broader problem that the proofs leave open.

\begin{table}[!htbp]
\centering
\caption{What is proved and what remains open.}\label{tab:open}
\footnotesize
\begin{tabular}{p{0.17\linewidth}p{0.38\linewidth}p{0.37\linewidth}}
\toprule
\raggedright Question and status & \raggedright Strongest result and where it is proved & \raggedright Gap and next step \tabularnewline
\midrule
\raggedright Feasible reform\par\emph{solved under the stated restrictions} & \raggedright Section~\ref{a:sec2} gives necessary and sufficient inequalities, explicit offers, votes and successor actions, also for finite type sets of any dimension (Theorem~\ref{a:thm2.4}); Section~\ref{a:sec4} allows interval losses with checks (Theorem~\ref{a:thm4.1}). & \raggedright Implementation with finitely many extra messages in every equilibrium; dependent cost laws beyond those of Section~\ref{a:sec6}. \tabularnewline
\addlinespace
\raggedright Welfare losses\par\emph{solved under the stated restrictions} & \raggedright Sections~\ref{a:sec2} to~\ref{a:sec4} give sharp programs, three regions, matching priors, an explicit recursion for a common gap and a common test, a sharp threshold in one growing economy and the exact worst case for continuous losses with exponential checks. & \raggedright The class restricts conditional odds. Seek the worst prior for unequal gaps and closed formulas for other forms of checks. \tabularnewline
\addlinespace
\raggedright Financing in every state\par\emph{partly solved} & \raggedright Section~\ref{a:sec7}: a hard cap costs nothing relative to an average cap for uniform and common-exponent power costs (Theorems~\ref{a:thm7.2} and~\ref{a:thm7.6}), with a sufficient condition for curved boundaries (Proposition~\ref{a:prop7.10}); it costs welfare in one example (Proposition~\ref{a:prop7.9}). & \raggedright Which cost distributions permit equality is open. \tabularnewline
\addlinespace
\raggedright Equilibrium selection and coalitions\par\emph{partly solved} & \raggedright Section~\ref{a:sec9}: with sincere ballots, a known prior and power-law costs conditioned on a ceiling, the optimum in every mixed reporting equilibrium with a countable extra message (Theorem~\ref{a:thm9.7}); Section~\ref{a:sec10}: in the conditioned uniform economy, a grand-coalition threshold at twice the expected total loss (Theorem~\ref{a:thm10.3}), and optimal fixed offers under truth at every profile on symmetric downward closed supports (Theorem~\ref{a:thm10.7}). & \raggedright Finite message sets; unrestricted strategic ballots give zero welfare, so a ballot refinement remains essential. \tabularnewline
\addlinespace
\raggedright Institutional choice\par\emph{partly solved} & \raggedright Sections~\ref{a:sec8} and~\ref{a:sec11} give exact programs for quota votes with costly checks (Theorems~\ref{a:thm8.2} to~\ref{a:thm8.5}), existence and structure of the optimum with imperfect, nonlinear checks (Theorem~\ref{a:thm8.6}), and optimal finite constitutions and continuous escrow and verification choices with linear prices. & \raggedright The designer has a specified technology menu. Extend to endogenous signals, coalition bargaining and shared borrowing limits. \tabularnewline
\addlinespace
\raggedright Transitions and repeated votes\par\emph{partly solved} & \raggedright Section~\ref{a:sec12} gives an equilibrium test, a path criterion, exact welfare for renewal with debt, the reduction of repeated votes with permanent costs to one offer, and the value of history with persistent losses, with a certified bracket for one example. & \raggedright The optimal value with persistent losses is known only as a limit of finite programs; useful error bounds at finite depth are open. \tabularnewline
\addlinespace
\raggedright Computation\par\emph{solved under the stated restrictions} & \raggedright Section~\ref{a:sec13}: decidable for finite protocol lists with semialgebraic primitives (Theorem~\ref{a:thm13.1}); no algorithm decides every economy with countably many public states, or every economy of a fixed seven-hidden-state class (Theorems~\ref{a:thm13.2} and~\ref{a:thm13.3}). & \raggedright The decision procedure has no practical bound on its cost. \tabularnewline
\bottomrule
\end{tabular}
\end{table}

For binary losses the main results are the exact relationship between credible compensation, truthful reporting and the welfare guarantee in~\eqref{a:eq11}, together with the threshold in \eqref{a:eq15}--\eqref{a:eq16}; the change in the effect of compulsory evidence between vetoes and quotas gives a separate institutional implication. The new parts add the exact worst case with continuous losses (Theorem~\ref{a:thm4.3}), the equality of hard and average budgets and its limits (Theorems~\ref{a:thm7.2} and~\ref{a:thm7.6}, Proposition~\ref{a:prop7.9}), the attainment of the optimum in every mixed reporting equilibrium with sincere ballots for power-law costs (Theorem~\ref{a:thm9.7}), the grand-coalition threshold in the conditioned uniform economy (Theorem~\ref{a:thm10.3}) and the value of history with persistent losses (Theorem~\ref{a:thm12.9}). Unrestricted strategic ballots, unrestricted bargaining and persistent political identities prevent a claim of a general solution.

\paragraph{Open questions.} Can a fixed finite set of extra messages attain the same adverse reporting guarantee as the countable construction of Theorem~\ref{a:thm9.7}? Finite mechanisms with small transfers (Chen, Kunimoto, Sun and Xiong 2022) are the natural reference point; whether such mechanisms can respect a cap on every offer, nonnegative receipts and a veto after the offer is open. Which dependent cost distributions permit such an implementation, and which permit financing on every accepted draw at the cost of an average budget? For persistent private information, useful error bounds for finite calculations require restrictions that keep a small change in continuation payoffs from reversing a critical decision; Theorem~\ref{a:thm13.3} shows why discounting alone cannot give a universal answer.

\clearpage
\section*{Appendix A: Relation to earlier work}\phantomsection\label{sec:earlier}\addcontentsline{toc}{section}{Appendix A: Relation to earlier work}

\subsection*{The bargaining and public finance benchmarks}

Coase (1960) argues through examples that defined rights and costless transactions allow value-increasing rearrangements, and that search, negotiation and policing agreements can consume the gains. The institutions in \eqref{a:eq1}--\eqref{a:eq3} give particular reasons why offers cannot be executed or trusted. Coase's examples supply no voting equivalence.

Myerson and Satterthwaite (1983), Theorem~1, characterize feasible bilateral trade rules by interim monotonicity and an expected virtual-surplus inequality under independent values, Bayesian incentives and interim participation. Their Corollary~1 rules out efficient trade with overlapping interval interiors under the paper's density conditions, and their Theorem~3 and p.~279 give the minimum expected broker subsidy. Here a treasury can cover a deficit, but must meet each realized bill, and a deviator can change a subsequent ballot. Equation~\eqref{a:eq40} prices that different guarantee.

The Groves mechanisms characterized by Green and Laffont (1977) cannot in general balance the budget (Green and Laffont 1979; Walker 1980). The following standard illustration shows why. With binary project valuations $v_i$, Groves transfers and exact balance require
\[
\sum_i h_i(v_{-i})=-(n-1)\max\Bigl\{0,\sum_i v_i\Bigr\}.
\]
On $\{1,-n\}^n$ for $n\ge 2$, the alternating difference over every coordinate kills each left term. Only the all-ones corner contributes on the right. This contradiction uses a rich domain. In our model the treasury bears the cost and the design may forgo efficiency.

Fern\'andez and Rodrik (1991) show that uncertainty about who will gain can block a reform ex ante even when it would receive adequate political support once adopted; Ciccone (2004) comments on their result. Here voters already know their own losses at the vote. Strategic inflation of claims and the government's willingness to honor them are separately testable.

\subsection*{Verification of claims}

Our test of claims, in which a false claim passes with probability $a_i(c_i,r_i)$ and otherwise returns the voter to the outside option, is the reduced form of probabilistic verification of Ball and Kattwinkel (2025): their constraints bound the payoff of a truthful type below by the probability that a false report passes times the value of that report, with the option to walk away. Green and Laffont (1986) introduced partially verifiable information. What Theorem~\ref{thm:test} adds is the distinction between decisive and outvoted deviators, with a positive part only for decisive ones, under an arbitrary monotone voting rule and a credible budget that binds on every realized bill. In collective decisions without transfers, Erlanson and Kleiner (2020) study costly verification; Ben-Porath, Dekel and Lipman (2014) and Mylovanov and Zapechelnyuk (2017) study allocation with costly verification and with limited penalties. There verification is a tool the designer may use; we did not find an earlier statement of the result of Proposition~\ref{prop:checks}, that compulsory checks can close the feasible set under a quota. That a better ability of the state to identify individual outcomes can lower the support for an efficient reform was shown by Jain and Majumdar (2016, Proposition~2), through the incentive of the winners to invest; in Proposition~\ref{prop:checks} the channel is that a failed check lets a dissenter cancel the vote.

\subsection*{Private losses, compensation and the size of the electorate}

Rob (1989) studies settlements between a firm and residents with private damages. Mitchell and Moro (2006), in Proposition~1 and Appendix~A, Claim~1, of their manuscript of 1 March 2006, obtain a cutoff policy with a single transfer to privately informed losers; equal policy outcomes require equal transfers in that setting. Brusco and Hopenhayn (2007) study the elimination of an inefficient regulation that needs unanimous approval when firms' costs are private, through a mechanism of subsidies and exit dates; under full commitment some inefficient firms remain active and are subsidized. In their revision of December 2006, Proposition~1 under Assumption~1 gives a policy of a lump sum, a per-unit subsidy and an excise tax. Their commitment and time-consistency discussion is directly relevant. Dewatripont and Roland (1992) study a reform-minded government facing a privately informed group under unanimity or majority rule, and explain gradualism by adverse selection and time consistency; this is the closest precedent for the quota model of Section~\ref{a:sec8}. Jain and Mukand (2003) study a two-sector economy in which an incumbent from the losing sector decides on a reform and the next government is elected from the sector that holds the majority after the reform. A promise of compensation is credible only while the losers keep the majority, so that, under conditions on the parameters, reforms in an intermediate range, which move the majority to the winning sector, are blocked while smaller and much larger reforms are adopted (their Proposition~1). The successor test of Lemma~\ref{lem:deliver} takes up their point that a promise is worth what the government in office after the reform is willing to pay, and adds escrow, enforcement costs of default and costs of reversal. Jain and Majumdar (2016) take the promise as credible and limit instead the state's capacity to identify the winners: after the reform it tells winners from losers but taxes a fraction of the large winners as if they were small ones. A majority that does not yet know whether it will gain or lose then rejects an efficient reform unless its total gain exceeds the part of the large winners' gains that cannot be taxed (their Proposition~1), and when the winners must first invest at a privately known cost, more capacity can lower the support for reform (their Proposition~2). Jain and Majumdar (2026) let a special interest group whose members win or lose together be compensated first when it loses, and cap the tax rate the state can levy on the winners; their Proposition~1 shows that the interaction of the two, without commitment to the tax and transfer scheme, can deprive an efficiency-enhancing reform of majority support, and their Section~3.2 derives the priority of the special interest from probabilistic voting with lobbying. In the three papers no voter holds private information about its own loss when the decision is taken, and compensation is a redistribution of observed incomes (in Jain and Majumdar 2016 a reform passes as soon as the funds that can be collected cover the expected losses); in our model the authority commits to its rule, the limit on compensation is a credible budget that binds on every realized bill, and the obstacle studied is the voters' private information about their own losses, which can block a reform even when the budget covers every loss. Rubinchik-Pessach and Wang (2005) show that good reforms can be blocked by private information about transition costs when transfers are limited. Compensation of the losers from trade liberalization is studied by Feenstra and Lewis (1994) and Davidson and Matusz (2006). Joint consent, compensation and information constraints thus have substantial precedents; we did not find an earlier treatment that combines binary private losses, probabilistic checks and a credible budget that binds on every realized bill.

Haghpanah, Kuvalekar and Lipnowski (2024) show that, when owners share payments in fixed proportions, the optimal purchase from a group trades exactly when the buyer's value exceeds a weighted average of the sellers' virtual costs. Sarkar (2025) characterizes strategyproof, individually rational and budget-balanced mechanisms for assembly, and Kuzmics and Steg (2017) study dominant-strategy public good mechanisms with a balanced budget. The present lottery permits unequal conditional compensation. The quota model also allows unavoidable losses for nontrading dissenters.

Mailath and Postlewaite (1990) show that under unanimity and independent private values the probability of efficient provision tends to zero as the group grows, even in an example in which efficiency is commonly known; Hellwig (2003) studies public-good provision with many participants. Bierbrauer and Winkelmann (2020) instead grow the bundle of public projects: in their revision of 27 May 2019, Proposition~2 gives convergence of full provision to one, and their Theorem~1 gives second-best optimality under symmetry, log-concavity, full interval support and their Assumption~1. Brooks and Du (2023) study proportional cost sharing and guarantees that are robust to information structures with interdependent values. Here agents know private losses, the prior set limits conditional odds and the fiscal constraint applies to each proposed bill. The threshold of Theorem~\ref{thm:threshold} is shown for one growing economy.

Singer (2010), in Theorem~3.2 of the arXiv version, gives a factor of two for symmetric submodular valuations in budget-feasible procurement, in which the buyer can choose a subset of sellers. Robust mechanism design usually fixes the marginal distributions and lets the correlation vary (Carroll 2017), and worst cases there are typically correlated; we did not find the class~\eqref{a:eq4} of bounds on conditional odds, under which, with a common gap and a common test, the independent prior is worst, in that literature. The quantity in~\eqref{a:eq11} is the fraction of full-information social gains forgone on one collective decision. What this paper adds is the exact finite recursion with a matching correlated-prior class, the verification boundary and its local limiting law, and the quota reduction. The familiar qualitative failure of bargaining alone supplies none of these formulas.

\subsection*{Standard tools}

The change of variables in the proof of Theorem~\ref{thm:program} is the transformation of Charnes and Cooper (1962) for linear-fractional programs, and the two-point extreme distributions behind~\eqref{a:eq13} are a standard fact of moment problems. The existence part of Theorem~\ref{thm:dynamic} is the existence of stationary equilibria in finite discounted stochastic games (Fink 1964), combined with the one-shot deviation principle. The interval test~\eqref{a:eq17} is the monotonicity and envelope argument of Myerson (1981) and Mookherjee and Reichelstein (1992), with the budget imposed on every realized bill. Pricing a target by minimal payments, as in~\eqref{a:eq40}, is the idea of $k$-implementation: Monderer and Tennenholtz (2004), Theorem~1, price a singleton in a finite complete-information game through the sum of maximal unilateral gains. Their reliable outside payer may promise off-target rewards. Here every offer, including after a false claim, must be credible and affordable, and~\eqref{a:eq40} prices a whole set of type profiles.

\subsection*{Commitment, institutions and power}

Claussen (2002) studies the dynamic consistency of reform and compensation schemes, with compensation that decreases over time and rises sharply in the last period of the losers' influence. Section~\ref{a:sec12} supplies a different mechanism through changes in who bears a loss on retention.

Acemoglu (2003) relates the failure of a political Coase theorem to social conflict and the limits of commitment. Acemoglu, Golosov and Tsyvinski (2010), Theorems~1--3 under their Assumptions~1--3, give truthful revelation on the equilibrium path, a program for the best sustainable mechanism, and a separation result. Those results already combine private incentives with government credibility. Our successor test is simpler. It enables exact conditional bills and a quota-specific welfare calculation.

Aghion and Bolton (2003) show that majority rule can be preferred to unanimity when compensating transfers are costly. Caselli and Gennaioli (2008) show that, when a market for corporate control exists, financial reform compensates incumbents and meets less political opposition than deregulation, so that it can be used in the short run to open the way for later deregulation. Acemoglu, Egorov and Sonin (2012, 2015) study the dynamics and stability of constitutions, coalitions and clubs and political economy in a changing world. Section~\ref{a:sec12} instead inserts the local voting problem into a finite game with changing controllers. Its conclusion concerns computable stationary values, with no general convergence claim. Efficient policies can be rejected because they change future political power (Besley and Coate 1998; Acemoglu and Robinson 2000), and in Jain and Mukand (2003) because the change of power ends the compensation of the losers. Reforms can be sequenced to build constituencies (Dewatripont and Roland 1995), while Martinelli and Tommasi (1997) argue that when governments cannot precommit and interest groups hold vetoes, only far-reaching reforms can succeed. The example of Section~\ref{a:sec12}, in which every path to the efficient state passes through a step with negative current gains, shows these forces in the present setting.

Aghion, Alesina and Trebbi (2004) study endogenous political institutions. In our model the public chamber cost $C_0$ is the cost of buying a cheapest coalition with observable losses; the private quota problem adds incentives for report and ballot deviations when a dissenter can lose even after voting no.

\subsection*{Continuous losses, Bayesian incentives and financing}

Each section of the new material compares its results with earlier work where it states them; this subsection collects the comparisons. Ball and Kattwinkel (2025) derive the rent envelope under exponential verification for one agent, which Lemma~\ref{a:lem4.2} aggregates across veto holders against one budget. Grossman, Pincus, Shapiro and Yengin (2019) show that fixed exhaustive shares are welfare-dominant within a class of strategy-proof mechanisms for land assembly, and Ohseto (2000) characterizes strategy-proof mechanisms for excludable and nonexcludable public projects; Moulin (1994) studies serial cost sharing of excludable public goods. Andreyanov (2019) uses a power of the fiscal slack, and Ezra, Ganesh and Rubinstein (2026, Theorem~5.3) give an instance of multilateral trade with many independent and identically distributed agents in which no budget-balanced, individually rational and Bayesian incentive compatible mechanism obtains more than an exponentially small share of the optimal gains from trade. The private supply of a public good was studied by G\"uth and Hellwig (1986), and the approximation of efficient public good mechanisms by simple voting schemes by Ledyard and Palfrey (2002). The bound on an average budget in Section~\ref{a:sec5} is the virtual-cost inequality of Myerson (1981) and Myerson and Satterthwaite (1983); duality pricing of incentive constraints in Section~\ref{a:sec6} follows Cai, Devanur and Weinberg (2021), and Page (1992) proves existence of Bayesian incentive compatible mechanisms with uncountable type spaces. Budget balance in every state against balance on average was studied by d'Aspremont and G\'erard-Varet (1979), d'Aspremont, Cr\'emer and G\'erard-Varet (2004), Kosenok and Severinov (2008) and B\"orgers and Norman (2009), and full surplus extraction with correlated types by Cr\'emer and McLean (1988); in our model receipts are nonnegative and paid only on adoption, and each voter can veto after seeing its offer. Compte and Jehiel (2009) show that vetoes with privately known, possibly correlated outside options and no ex post subsidies make inefficiency unavoidable once information is dispersed. In the two-voter case of Theorem~\ref{a:thm7.4}, after a change of variables, the agreement region and prices of the low-cutoff branch are those of the linear equilibrium of the double auction of Chatterjee and Samuelson (1983) in the uniform example that Myerson and Satterthwaite (1983) show to be optimal.

\subsection*{Equilibrium selection, coalitions, repeated votes and computation}

Implementation in mixed Bayesian equilibria with integer messages is characterized by Serrano and Vohra (2010), and implementation with small probabilities and small transfers through finite mechanisms is the method of Abreu and Matsushima (1992), Matsushima (1993) and Chen, Kunimoto, Sun and Xiong (2022); Theorem~\ref{a:thm9.7} uses the integer device under a cap on every offer, nonnegative receipts and a veto after the offer. Collusion under asymmetric information was studied by Laffont and Martimort (1997, 2000) and Che and Kim (2006), and robustly coalition-proof mechanisms for public good provision by Bierbrauer and Hellwig (2016). Costly verification goes back to Townsend (1979) and random verification to Border and Sobel (1987); Erlanson and Kleiner (2020) study it in collective decisions without money. Self-generation is due to Abreu, Pearce and Stacchetti (1990), and iteration from a compact outer bound in discounted stochastic games to Kitti (2016); Fernandes and Phelan (2000) give a recursive formulation for repeated agency with history dependence, and long-term contracting with Markovian consumers and collusion with persistent cost shocks were studied by Battaglini (2005) and Athey and Bagwell (2008). Limits of truncated equilibria are due to Fudenberg and Levine (1983). The decision procedure of Section~\ref{a:sec13} uses quantifier elimination (Tarski 1951; Basu, Pollack and Roy 2006) and the sequential equilibria of Kreps and Wilson (1982); Hansen (2019) studies the real computational complexity of equilibrium refinements; the revelation principle with limited commitment and in multistage games is treated by Doval and Skreta (2022) and Sugaya and Wolitzky (2021); the undecidability result rests on Rote (2025) and on the method of Madani, Hanks and Condon (2003).

As of December 2026, we did not find an earlier statement of the exact worst-case shares with continuous costs and exponential checks, of the equality of hard and average budgets for uniform and common-exponent power costs with any number of voters (for two voters our comparison with Compte and Jehiel 2009 rests on their abstract only) and of its failure in an example, of the attainment of the optimum in every mixed reporting equilibrium under a hard cap and vetoes, of the quota results with imperfect checks, of the coalition threshold at twice the expected total loss, or of the exact welfare results with repeated votes, debt and persistent losses.

\section*{Appendix B: Programs and what they check}\phantomsection\label{a:appB}\addcontentsline{toc}{section}{Appendix B: Programs and what they check}

The programs in the folder \prog{code} of the repository check the claims of this text and print PASS or FAIL. Unless stated otherwise they use exact rational arithmetic. The counts below are those of the programs and their saved outputs.

\subsection*{Programs of the material of version 1.0}

These eighteen programs and their helper are unchanged from version 1.0. They print the statement and equation numbers of version 1.0; the README of the repository maps them to the numbers used here (for example, Theorem~2 of version 1.0 is Theorem~\ref{thm:test}, Theorem~5 is Theorem~\ref{thm:main}, and Appendix~B of version 1.0 is the start of Section~\ref{a:sec4}).

{\sloppy \paragraph{Implementation test and veto bounds.} \prog{implementation_test/linear_test_bruteforce.py} tests both halves of Theorem~\ref{thm:test} by brute force over reports and ballots for a 2-of-3 majority, unanimity of three and a 2-of-3 majority with a required public voter, at four pairs of capacity and test: 480 random mechanisms satisfy the necessity inequality and 12 mechanisms built from the linear program have no profitable report or ballot deviation. \prog{implementation_test/majority_positive_parts.py} shows that taking positive parts everywhere in~\eqref{a:eq3} gives a false test for majority rule (value $3/4$ instead of $27/8$ at $K=3$). \prog{veto_bounds/three_voter_example.py} recomputes every entry of Table~\ref{tab:cover} and the numbers $9/2$, $5/2$, $3/8$ and $13/8$ by solving the design program from first principles. \prog{veto_bounds/edge_rents_and_recursion.py} compares Theorem~\ref{thm:vetoes} with the direct program for 150 random targets and Theorem~\ref{thm:main} with it in 60 random economies, including uneven evidence, and checks~\eqref{a:eq13} and the paragraph on revealing the lottery. \prog{veto_bounds/worst_prior_and_contrasts.py} solves~\eqref{a:eq5} as one linear program, checks the minimax exchange, and gives the numbers of Remark~\ref{rem:gaps} and the value $25/8$ of Section~\ref{a:sec2}. \prog{veto_bounds/recursion_contract_certificate.py} builds, for 1{,}608 veto instances ($n=2,\dots,6$, grids of $b$, $a$ and $p$, unequal low losses, a public chamber), the recursion of Theorem~\ref{thm:main}, checks the contract of Section~\ref{a:sec3} profile by profile (budget and every report deviation), checks~\eqref{a:eq9}--\eqref{a:eq10} and the dual certificate above, and reproduces Table~\ref{tab:payments}. \prog{veto_bounds/full_program_veto_checks.py} solves the program of Theorem~\ref{thm:test}, with separate payments at every profile: it equals~\eqref{a:eq11} in 320 instances ($n=2,3$); for 3{,}240 fixed two-voter rules it agrees with Theorem~\ref{thm:vetoes} on feasibility (605 feasible); and in 84 cases its minimum budget equals~\eqref{a:eq40}. \prog{veto_bounds/escrow_and_growth_examples.py} checks the examples of Section~\ref{a:sec3} profile by profile and the bound~\eqref{a:eq14}.\par}

{\sloppy \paragraph{Large electorates.} \prog{large_electorates/threshold_limits.py} checks the identities used in the proof of Theorem~\ref{thm:threshold} symbolically and the limits~\eqref{a:eq15}--\eqref{a:eq16} numerically in floating point, up to $n=10^6$. \prog{large_electorates/figure1_values.py} computes the points of Figure~\ref{fig:growth} with high-precision floating point, the limit $0.9082$ and the closed form of~\eqref{a:eq16} obtained by completing the square, compared with numerical integration at seven values of $u$.\par}

{\sloppy \paragraph{Quota votes and targets.} \prog{full_program/full_program.py} is a floating-point implementation of the program of Theorem~\ref{thm:test} used by the next two programs. \prog{full_program/quota_against_full_program.py} shows that the reduced program~\eqref{a:eq34} equals the full program in 20 random instances and agrees with it on the feasibility of 120 symmetric targets, that random priors in~\eqref{a:eq4} never do worse than $Q$ (the \hyperref[lem:quotaprior]{lemma on the worst prior for quota votes}), that labels of sizes $q$ and $q+1$ suffice, and, in exact arithmetic, the equivalence of~\eqref{a:eq34} and~\eqref{a:eq35} and the running-maximum step on 3{,}000 random instances and the switch example. \prog{full_program/target_budget_and_instruments.py} matches~\eqref{a:eq40} with the least budget of the full program in 45 cases and checks the instrument thresholds of Section~\ref{a:sec11} (2{,}000 and 300 exact cases). \prog{quota_votes/quota_reduced_program.py} shows in exact arithmetic that~\eqref{a:eq34} equals the full program in 96 quota instances ($n=3,4$), that the closed forms of Section~\ref{a:sec8} equal the optimum of~\eqref{a:eq34} in 456 instances, reproduces the switch example (the six vertices of the feasible set of~\eqref{a:eq34}, the two optimal triples and the tie at $p=5/8$), and shows in three extra-support cases that labels of sizes $q$ and $q+1$ reach the fiscal upper bound while labels of size $q$ alone fall short. \prog{quota_votes/compulsory_checks.py} checks Proposition~\ref{prop:checks} in 123 cases.\par}

{\sloppy \paragraph{Institutions and robustness.} \prog{institutions/evidence_escrow_search.py} reproduces the example of Section~\ref{a:sec11} and compares the candidate search of Proposition~\ref{prop:design} with fine grids in 300 one-dimensional and 120 two-dimensional random instances. \prog{institutions/sequencing_examples.py} checks the examples of Section~\ref{a:sec12}, including the Bellman margins. \prog{robustness/interval_costs_examples.py} checks the test~\eqref{a:eq17} on random monotone step rules and the example ``Overpaying a high type'' of Section~\ref{a:sec4}. \prog{figures/retained_share_large_electorates.py} draws Figure~\ref{fig:growth} in floating point.\par}

\subsection*{Programs of the new material}

Each of these programs runs several parts in turn, prints \texttt{part PASS} after each, and passes only if every part passes. They use the statement numbers of this version.

{\sloppy \paragraph{Sections 2 and 4.} \prog{hull_test/hull_test_and_minimax.py} checks both directions of Theorem~\ref{a:thm2.4} by 7{,}200 and 7{,}200 exact deviation comparisons on random three-voter instances, and Theorem~\ref{a:thm2.5} by two linear programs in floating point. \prog{continuous_losses/worst_case_share.py} checks the example ``Overpaying a high type'', the benchmark $1/125$ and the solution of Theorem~\ref{a:thm4.3} for a common precision (sympy), the construction for eight precision vectors and finite-type grid programs approaching $1/z(K)$ (floating point), the threshold~\eqref{a:eq23} and the kinks of Figure~\ref{a:fig3}, and Theorem~\ref{a:thm4.4} (exactly without checks, in floating point with checks). \prog{continuous_losses/grid_bounds_and_fixed_offers.py} compares the grid bounds of Theorem~\ref{a:thm4.5} with Theorems~\ref{a:thm4.6} and~\ref{a:thm4.7} (exactly on small grids, in floating point on finer ones), checks the exact finite grid in 15 cases and the algebra of Theorems~\ref{a:thm4.6} and~\ref{a:thm4.7}.\par}

{\sloppy \paragraph{Sections 5 and 6.} \prog{large_electorates_bayesian/rates_and_groups.py} checks Corollary~\ref{a:cor4.9} and Theorems~\ref{a:thm5.1} to~\ref{a:thm5.3} with exact Irwin--Hall formulas (rates in floating point) and the example of a positive density whose virtual cost decreases somewhere. \prog{joint_laws/joint_laws.py} compares the priced formula~\eqref{a:eq29} with the primal program on 95 finite laws (floating point) and recomputes the values of Propositions~\ref{a:prop6tree} and~\ref{a:prop6singular} exactly.\par}

{\sloppy \paragraph{Section 7.} \prog{financing/cutoff_financing.py} checks Theorem~\ref{a:thm7.4} and the two-voter example (exact brackets of the cutoff, of the passage probability and of the retained share), the identities of its proof (sympy), the payment rule at five cutoffs, the values of Theorem~\ref{a:thm7.2} for $n=2$ to $128$ (exact), Corollary~\ref{a:cor7.5} up to $n=256$, and the construction of Lemma~\ref{a:lem7.3} for three voters at four cutoffs (a floating-point discretization). \prog{financing/power_laws_and_separation.py} checks the examples of Theorems~\ref{a:thm7.6} and~\ref{a:thm7.7} exactly, the slope bounds and a payment construction for two power laws in floating point, and the closed forms of Proposition~\ref{a:prop7.9} against an independent quadrature.\par}

{\sloppy \paragraph{Section 8.} \prog{quota_evidence/quota_evidence.py} compares the reduced program of Theorem~\ref{a:thm8.2} with the full program of Theorem~\ref{thm:test} (48 exact and 150 floating-point comparisons), checks the interval update of Corollary~\ref{a:cor8.3} against the exact projection on 20{,}000 random instances, computes the optima of the examples of Theorems~\ref{a:thm8.4} and~\ref{a:thm8.5} by column generation over corners and edges, each certified by the bound of Theorem~\ref{a:thm8.5}, and checks the contract and certificate of Theorem~\ref{a:thm8.7} with fractions at seven values of the fee parameter.\par}

{\sloppy \paragraph{Sections 9 and 10.} \prog{equilibrium_selection/reporting_equilibria.py} enumerates all mixed Bayesian reporting equilibria of two-voter games exactly and checks Theorems~\ref{a:thm9.1} to~\ref{a:thm9.5}, including the extra lottery of Theorem~\ref{a:thm9.5} for two, three and four voters. \prog{equilibrium_selection/exact_attainment.py} checks the share $95.43757\%$ exactly, the mechanism of Proposition~\ref{a:prop9.6} for two, three and four voters, and the finite steps of the proof of Theorem~\ref{a:thm9.7}; the strict room to vary prices in that proof is illustrated in floating point only. \prog{coalitions/coalitions.py} checks Theorems~\ref{a:thm10.1} to~\ref{a:thm10.5} and~\ref{a:thm10.7}: the grid mechanisms for 40 values of $d$ (exact), linear programs over all Bayesian-truthful rules (floating point), the sign of $J$ in Theorem~\ref{a:thm10.3}, the certificate of Theorem~\ref{a:thm10.4} and the value $2004/2461$ (exact), and linear programs over ex post rules with lotteries on grids for Theorems~\ref{a:thm10.5} and~\ref{a:thm10.7} (floating point).\par}

{\sloppy \paragraph{Sections 12 and 13.} \prog{successive_votes/renewal_and_persistence.py} checks Propositions~\ref{a:prop12.2} and~\ref{a:prop12.4}, Theorem~\ref{a:thm12.3} and Table~\ref{a:tab12.histories} exactly (the upper bound also by an iterated linear program in floating point), Theorems~\ref{a:thm12.7} to~\ref{a:thm12.9} on grids of parameters, and Theorem~\ref{a:thm12.10} against the known optima at $r=0$ and $r=1$ (floating point). \prog{successive_votes/history_bracket.py} computes its own exact certificates for the bracket after Theorem~\ref{a:thm12.10}: the lower bound is an exact rational feasible point, checked constraint by constraint, and the upper bound is exact weak duality with rational multipliers; linear programs in floating point serve only to find them. \prog{computation/protocols_and_undecidability.py} checks the finite arithmetic of Theorems~\ref{a:thm13.2} to~\ref{a:thm13.4}.\par}

{\sloppy \paragraph{Introduction, conclusion and figures.} \prog{veto_bounds/opening_example_and_switch.py} checks the fourth row of Table~\ref{tab:cover}, the overstatement $13/8$ and the quota switch example. \prog{figures/consent_regions.py}, \prog{figures/minimax_share.py}, \prog{figures/financing_frontier.py} and \prog{figures/history_thresholds.py} draw Figures~\ref{a:fig1}, \ref{a:fig3}, \ref{a:fig4} and~\ref{a:fig5} from the formulas of the text and check the values they draw.\par}

Finite checks are diagnostics; the proofs carry the general statements.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the results, their proofs and the first version of the text were obtained with Astra; separate checks, made with \mbox{Claude Fable~5.2}, went through the proofs, recomputed the examples and the numbers in exact arithmetic and compared the cited results with their sources, and led to corrections (the summary of the main closed-form result was restricted to the hypotheses its proof uses, with a counterexample for unequal gaps; the solution concept was stated as holding for every profile of the other voters' types; two statements were given their full setting and one theorem an explicit hypothesis on the successor's payoffs; two results proved in the running text became separate statements and several proofs were written out in full; the account of computational checks was replaced by the programs published with the paper; credits to earlier work were added and two references that could not be verified were removed). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the arguments in separate readings and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

{\sloppy \textbf{Version 2.0:} This version adds the material of the author's revised text: Sections~\ref{a:sec4} to~\ref{a:sec7}, \ref{a:sec9}, \ref{a:sec10} and~\ref{a:sec13}, the end of Section~\ref{a:sec2} and new parts of Sections~\ref{a:sec8} and~\ref{a:sec12}. It was checked in the same way as version 1.0: separate readings went through every new proof, recomputed the new examples and numbers, and compared the cited results with their sources. They led to corrections: hypotheses that the proofs need were added to the statements (among them nondecreasing virtual costs in Theorem~\ref{a:thm5.3}); several proofs were written out in full; four results proved in the running text became numbered statements (Propositions~\ref{a:prop6tree}, \ref{a:prop6singular}, \ref{a:prop7.9} and~\ref{a:prop7.10}); the account of computational checks was replaced by our programs; credits to earlier work were added, and sentences about cited works that could not be confirmed at the source were removed. The material of version 1.0 keeps its corrected text; its statements now carry the numbers of the revised text (the README of the repository gives the map).\par}

{\sloppy \textbf{Status of the results:} All numbered theorems, propositions, lemmas and corollaries are proved in the text, and each proof was re-derived in a separate reading; so are the two unnumbered statements of Sections~\ref{a:sec8} and~\ref{a:sec11} (Lemma~7 and Proposition~9 of version 1.0). Unless stated otherwise below, the printed numbers and examples were recomputed and the statements tested on examples by the programs of Appendix~B, in exact rational arithmetic. \emph{Version 1.0 material:} Theorems~\ref{thm:test}, \ref{thm:program}, \ref{thm:vetoes}, \ref{thm:main} and~\ref{thm:quota} and Propositions~\ref{prop:checks} and~\ref{prop:design} are proved and tested exactly (the two-dimensional comparison for Proposition~\ref{prop:design} in 40-digit floating point); the worst-prior lemma for quota votes is proved and compared with the full program in floating point; Theorem~\ref{thm:threshold} is proved, with its limits checked numerically in floating point only, and Figure~\ref{a:fig2} and Table~\ref{tab:growth} are floating-point computations; Theorem~\ref{thm:dynamic} is proved, with only the example of Section~\ref{a:sec12} checked by a program; Lemma~\ref{lem:deliver} is proved and not tested by a program. Remark~\ref{rem:gaps} is an exact computation, not a result proved by hand. \emph{New material:} Theorems~\ref{a:thm2.4}, \ref{a:thm7.2} and~\ref{a:thm7.4}, Corollary~\ref{a:cor4.9}, Propositions~\ref{a:prop6tree}, \ref{a:prop6singular}, \ref{a:prop7.9} and~\ref{a:prop9.6}, Theorems~\ref{a:thm8.2}, \ref{a:thm8.4}, \ref{a:thm8.5}, \ref{a:thm8.7}, \ref{a:thm9.1} to~\ref{a:thm9.5}, \ref{a:thm10.1} to~\ref{a:thm10.4}, \ref{a:thm12.3}, \ref{a:thm12.7} to~\ref{a:thm12.9}, and Propositions~\ref{a:prop12.2} and~\ref{a:prop12.4} are proved, with their numbers recomputed exactly (for Proposition~\ref{a:prop7.9} the closed forms are also compared with an independent quadrature). Proved, with tests on examples partly or wholly in floating point: Theorem~\ref{a:thm2.5}, Theorem~\ref{a:thm4.3} (symbolically and by grid programs in floating point), Theorem~\ref{a:thm4.4} (exact without checks; its necessity part by the derivation only), Theorems~\ref{a:thm4.5} to~\ref{a:thm4.7}, Theorems~\ref{a:thm5.1} to~\ref{a:thm5.3} (identities exact, rates in floating point), Theorem~\ref{a:thm6.1} (the priced formula against the primal program on finite laws), Theorem~\ref{a:thm7.1} (its condition~\eqref{a:eq30} for the two-voter payment rule, in 30-digit arithmetic), Lemma~\ref{a:lem7.3} (its construction for three voters in floating point only), Corollary~\ref{a:cor7.5}, Theorems~\ref{a:thm7.6} and~\ref{a:thm7.7}, Lemma~\ref{a:lem7.8}, Corollary~\ref{a:cor8.3}, Theorem~\ref{a:thm9.7} (the strict room to vary prices in its proof is illustrated in floating point only), Theorems~\ref{a:thm10.5} and~\ref{a:thm10.7} (the value $2004/2461$ exactly; the optimality of fixed offers only against linear programs over rules on grids, in floating point) and Theorem~\ref{a:thm12.10} (tested only on two cases with a known optimum). Proved and not tested by a program beyond the arithmetic of their examples: Lemma~\ref{a:lem4.2}, Theorems~\ref{a:thm4.1}, \ref{a:thm4.8}, \ref{a:thm6.2}, \ref{a:thm8.6}, \ref{a:thm10.6}, \ref{a:thm12.5} and~\ref{a:thm12.6}, Proposition~\ref{a:prop7.10}, Theorems~\ref{a:thm13.1} to~\ref{a:thm13.4}, and the unnumbered grand-coalition claim of Section~\ref{a:sec10} (its sign condition $J>0$ checked by quadrature for unequal power laws). Proved with a computer-assisted exact certificate: the bracket $0.651648<\rho^*<0.651655$ of Section~\ref{a:sec12}, a finite linear certificate for each bound checked in exact rational arithmetic and valid by Theorems~\ref{a:thm12.7}, \ref{a:thm12.8} and~\ref{a:thm12.10}; $\rho^*$ itself is not known in closed form. Computed, not proved: the curves of Figures~\ref{a:fig3} and~\ref{a:fig4} between their exact points (floating point). Argued briefly, at the level of the main argument only: the measure-theoretic steps of the proof of Theorem~\ref{a:thm8.6} and the convergence of its constructive upper bounds, the paragraph on different cost ranges in Section~\ref{a:sec7}, the remarks of Section~\ref{a:sec12} on finite-memory rules and on the reductions to Lemma~\ref{lem:deliver} and Theorem~\ref{a:thm4.1}, and the paragraph ``Several reforms'' of Section~\ref{a:sec2}. No numbered statement rests on an unproved hypothesis. Results quoted from earlier work as a step of a proof: standard facts (the minimax theorem, Carath\'eodory's theorem, Kakutani's fixed point theorem, the central limit theorem, the existence and one-shot deviation results for discounted stochastic games, the Tarski--Seidenberg theorem in its effective form and Pr\'ekopa's marginal theorem, Saumard and Wellner 2014, Theorem~3.3) and, for Theorem~\ref{a:thm13.3}, the theorem of Rote (2025, Theorem~1(b)), which is quoted and not reproduced; our program checks only the arithmetic of the reduction.\par}

{\sloppy \textbf{Earlier work:} That private information can block efficient collective decisions goes back to Myerson and Satterthwaite (1983) for two parties and, for many, to Mailath and Postlewaite (1990), who showed that agreement under unanimity can vanish as the group grows. Compensation of reform losers with privately known losses was studied by Mitchell and Moro (2006), who found a cutoff rule with a single transfer, and by Brusco and Hopenhayn (2007) for unanimous deregulation; Haghpanah, Kuvalekar and Lipnowski (2024) characterized optimal purchase from a group of privately informed owners. Dewatripont and Roland (1992) studied reform approved by unanimity or by a majority of a privately informed group, Fern\'andez and Rodrik (1991) the status-quo bias from individual uncertainty, and Claussen (2002) and Acemoglu (2003) the time consistency of compensation and the limits of political commitment. Jain and Mukand (2003) showed that a promise to compensate the losers from reform is credible only if the government that must pay it wants to: in their model a reform that moves the majority, and with it the next government, to the winning sector is blocked, while smaller and much larger reforms pass (their Proposition~1). Our successor test (Lemma~\ref{lem:deliver}) and the dynamic part (Theorem~\ref{thm:dynamic} and Section~\ref{a:sec12}) take up this idea of a promise whose value depends on who governs after the reform; in their model no voter knows its own loss privately, and compensation is a redistribution of observed incomes rather than a payment against a claim. Jain and Majumdar (2016) showed that even a credible promise can fail when the state cannot identify all large winners and so cannot tax enough to compensate the losers: an efficient reform is then rejected unless its total gain exceeds the untaxable part of the large winners' gains (their Proposition~1), and when winners must invest, more capacity can lower support (their Proposition~2); there the hidden information concerns the winners' gains and limits revenue, while in our model it concerns the losers' losses and costs information rents even when the budget covers every loss. Jain and Majumdar (2026) add a special interest group that is compensated first and a maximal tax rate, and show that the two together, without commitment to the tax and transfer scheme, can deprive an efficiency-enhancing reform of majority support (their Proposition~1); in our model the authority commits to its rule, the limit is a credible budget for each realized bill, and the loss comes from the voters' private information about their own losses. The probabilistic test in our mechanisms is the reduced form of Ball and Kattwinkel (2025), who also derived the rent envelope under exponential verification for one agent; Green and Laffont (1986) introduced partial verifiability. Existence of stationary equilibria in finite discounted stochastic games is due to Fink (1964); the dynamic political setting follows Acemoglu, Egorov and Sonin (2012). For the new material: fixed shares are welfare-dominant among strategy-proof mechanisms for land assembly (Grossman, Pincus, Shapiro and Yengin 2019); the average-budget bound is the virtual-cost inequality of Myerson (1981); budget balance in every state against balance on average was studied by d'Aspremont and G\'erard-Varet (1979), d'Aspremont, Cr\'emer and G\'erard-Varet (2004), Kosenok and Severinov (2008) and B\"orgers and Norman (2009); vetoes with correlated outside options make inefficiency unavoidable (Compte and Jehiel 2009); implementation in every mixed equilibrium with integer messages is due to Serrano and Vohra (2010), and with small transfers to Abreu and Matsushima (1992), Matsushima (1993) and Chen, Kunimoto, Sun and Xiong (2022); collusion was studied by Laffont and Martimort (1997, 2000) and Che and Kim (2006); self-generation and largest fixed points are due to Abreu, Pearce and Stacchetti (1990) and Kitti (2016); limits of truncated equilibria are due to Fudenberg and Levine (1983); the decision procedure uses quantifier elimination (Tarski 1951; Basu, Pollack and Roy 2006), and the undecidability result rests on Rote (2025) and the method of Madani, Hanks and Condon (2003). What this paper adds: a linear test for implementability under any monotone voting rule that separates decisive from outvoted deviators and uses a credible budget set by a successor government; the exact worst-case share of gains lost with binary losses that differ by a common amount, a common test and vetoes, with the independent prior as the worst case over priors that bound the conditional odds of a high loss; a sharp threshold for the pass rate of inflated claims in one growing economy; a linear-size program for quota votes; the result that compulsory checks can close the feasible set under a quota; and the new results listed at the end of Appendix~A. We did not find an earlier statement of these results. Read at the source: Myerson and Satterthwaite (1983, journal version), Mitchell and Moro (manuscript of 1 March 2006), Brusco and Hopenhayn (revision of December 2006), Bierbrauer and Winkelmann (revision of 27 May 2019), Brooks and Du (draft of 16 June 2023), Caselli and Gennaioli (2008, journal version), Acemoglu, Golosov and Tsyvinski (2010, journal version), Monderer and Tennenholtz (2004, arXiv copy), Singer (2010, arXiv version), Ball and Kattwinkel (2025, journal version), Jain and Mukand (2003, journal version), Jain and Majumdar (2016, journal version), Jain and Majumdar (2026, journal version), Rote (2025), Madani, Hanks and Condon (2003), Kitti (2016, discussion paper version of 2013), Doval and Skreta (2022, arXiv version 6), Fudenberg and Levine (1983), Saumard and Wellner (2014, arXiv version), Grossman, Pincus, Shapiro and Yengin (2019, version of 2018), Ezra, Ganesh and Rubinstein (2026, arXiv version 1), Andreyanov (2019), B\"orgers and Norman (2009, preprint of 2005), Cai, Devanur and Weinberg (2021, arXiv version), Serrano and Vohra (2010, version of 2009), Bierbrauer and Hellwig (2016, draft of 2015), Sugaya and Wolitzky (2021) and Erlanson and Kleiner (2020). Known to us only through abstracts, bibliographic records or other works: all other cited works, among them Rob (1989), Green and Laffont (1977, 1979, 1986), Fern\'andez and Rodrik (1991), Claussen (2002), Acemoglu (2003), Aghion and Bolton (2003), Aghion, Alesina and Trebbi (2004), Acemoglu, Egorov and Sonin (2012, 2015), Haghpanah, Kuvalekar and Lipnowski (2024), Sarkar (2025), Dewatripont and Roland (1992, 1995), Hellwig (2003), Besley and Coate (1998), Compte and Jehiel (2009, abstract only), Page (1992), Laffont and Martimort (1997, 2000), Fernandes and Phelan (2000), Che and Kim (2006), Chen, Kunimoto, Sun and Xiong (2022), Ohseto (2000), Moulin (1994), G\"uth and Hellwig (1986), Ledyard and Palfrey (2002), Hansen (2019), Kreps and Wilson (1982), Tarski (1951), Basu, Pollack and Roy (2006), Turing (1937), Townsend (1979), Border and Sobel (1987), Battaglini (2005) and Athey and Bagwell (2008).\par}

{\sloppy \textbf{Programs and saved outputs:} The programs are written in Python~3 and are public at \url{https://github.com/tatashbar/limits-of-economic-reform}. A program runs from the repository root with \texttt{python3 -I -B code/<folder>/<name>.py} and ends with the line \texttt{RESULT: PASS} or \texttt{RESULT: FAIL}; its saved output is in \prog{code/outputs} under the same base name. There are 37 programs and one helper module: the eighteen programs of version 1.0 and their helper \prog{full_program/full_program.py}, unchanged, and fifteen checking programs and four figure scripts for the new material. Appendix~B says what each checks, and \prog{code/README.md} gives its run time and the packages it needs (numpy, scipy, sympy, mpmath, z3-solver and matplotlib; several programs use only the standard library). Two programs run long: \prog{implementation_test/linear_test_bruteforce.py} (about 20 to 30 minutes) and \prog{successive_votes/history_bracket.py} (about 2.6 minutes). No stored data of the author are used: every number is recomputed by the programs themselves. The proofs establish the results; the programs check the computed statements and test the theorems on examples.\par}

{\sloppy \textbf{The series:} This text is Paper~I of the series ``The Limits of Economic Policy''. All eight papers are work in progress; the most recent version of each is in its repository. Paper~I: \emph{The Limits of Economic Reform: Political Implementability, Private Information, and Credible Compensation}, \url{https://github.com/tatashbar/limits-of-economic-reform}, DOI 10.5281/zenodo.25374272 (all versions). Paper~II: \emph{The Limits of Rational Expectations: Belief Misspecification, Equilibrium Robustness, Learning, and Welfare}, \url{https://github.com/tatashbar/limits-of-rational-expectations}, DOI 10.5281/zenodo.25374124 (all versions). Paper~III: \emph{The Limits of Policy Counterfactuals: Partial Identification, Strategic Interaction, and Optimal Experimentation}, \url{https://github.com/tatashbar/limits-of-policy-counterfactuals}, DOI 10.5281/zenodo.25372833 (all versions). Paper~IV: \emph{The Limits of Economic Aggregation: Heterogeneous Agents, Policy Switching, and Sharp Approximation Bounds}, \url{https://github.com/tatashbar/limits-of-economic-aggregation}, DOI 10.5281/zenodo.25400047 (all versions). Paper~V: \emph{The Predictive Limits of Nash Equilibrium: Learning, Information, and Equilibrium Selection}, \url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}, DOI 10.5281/zenodo.25400049 (all versions). Paper~VI: \emph{The Limits of Market Stability: General Equilibrium and Optimal Price Adjustment under Information Delays}, \url{https://github.com/tatashbar/limits-of-market-stability}, DOI 10.5281/zenodo.25400051 (all versions). Paper~VII: \emph{The Limits of Mechanism Design: Communication Constraints, Payment Caps, and Welfare in Multi-Item Auctions}, \url{https://github.com/tatashbar/limits-of-mechanism-design}, DOI 10.5281/zenodo.25400054 (all versions). Paper~VIII: \emph{The Limits of AI and the Value of Human Judgment in Economic Policy}, \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}, DOI 10.5281/zenodo.25435012 (all versions).\par}


\begin{thebibliography}{99}\small\raggedright
\bibitem{AbreuMatsushima1992} Abreu, D. and Matsushima, H. (1992). Virtual implementation in iteratively undominated strategies: complete information. \emph{Econometrica} 60(5), 993--1008. \href{https://doi.org/10.2307/2951536}{doi:10.2307/2951536}.
\bibitem{AbreuPearceStacchetti1990} Abreu, D., Pearce, D. and Stacchetti, E. (1990). Toward a theory of discounted repeated games with imperfect monitoring. \emph{Econometrica} 58(5), 1041--1063. \href{https://doi.org/10.2307/2938299}{doi:10.2307/2938299}.
\bibitem{Acemoglu2003} Acemoglu, D. (2003). Why not a political Coase theorem? Social conflict, commitment, and politics. \emph{Journal of Comparative Economics} 31(4), 620--652. \href{https://doi.org/10.1016/j.jce.2003.09.003}{doi:10.1016/j.jce.2003.09.003}.
\bibitem{AcemogluRobinson2000} Acemoglu, D. and Robinson, J. A. (2000). Political losers as a barrier to economic development. \emph{American Economic Review} 90(2), 126--130.
\bibitem{AcemogluEgorovSonin2012} Acemoglu, D., Egorov, G. and Sonin, K. (2012). Dynamics and stability of constitutions, coalitions, and clubs. \emph{American Economic Review} 102(4), 1446--1476. \href{https://doi.org/10.1257/aer.102.4.1446}{doi:10.1257/aer.102.4.1446}.
\bibitem{AcemogluEgorovSonin2015} Acemoglu, D., Egorov, G. and Sonin, K. (2015). Political economy in a changing world. \emph{Journal of Political Economy} 123(5), 1038--1086. \href{https://doi.org/10.1086/682679}{doi:10.1086/682679}.
\bibitem{AcemogluGolosovTsyvinski2010} Acemoglu, D., Golosov, M. and Tsyvinski, A. (2010). Dynamic Mirrlees taxation under political economy constraints. \emph{Review of Economic Studies} 77(3), 841--881. \href{https://doi.org/10.1111/j.1467-937X.2009.00587.x}{doi:10.1111/j.1467-937X.2009.00587.x}.
\bibitem{AghionBolton2003} Aghion, P. and Bolton, P. (2003). Incomplete social contracts. \emph{Journal of the European Economic Association} 1(1), 38--67. \href{https://doi.org/10.1162/154247603322256765}{doi:10.1162/154247603322256765}.
\bibitem{AghionAlesinaTrebbi2004} Aghion, P., Alesina, A. and Trebbi, F. (2004). Endogenous political institutions. \emph{Quarterly Journal of Economics} 119(2), 565--611. \href{https://doi.org/10.1162/0033553041382148}{doi:10.1162/0033553041382148}.
\bibitem{Andreyanov2019} Andreyanov, P. (2019). Essays on prior-free mechanism design. PhD dissertation, University of California, Los Angeles. Chapter~2 with J. Copic and B.-h. Jeong.
\bibitem{AtheyBagwell2008} Athey, S. and Bagwell, K. (2008). Collusion with persistent cost shocks. \emph{Econometrica} 76(3), 493--540. \href{https://doi.org/10.1111/j.1468-0262.2008.00845.x}{doi:10.1111/j.1468-0262.2008.00845.x}.
\bibitem{BallKattwinkel2025} Ball, I. and Kattwinkel, D. (2025). Probabilistic verification in mechanism design. \emph{Theoretical Economics} 20(4), 1247--1284. \href{https://doi.org/10.3982/TE6266}{doi:10.3982/TE6266}.
\bibitem{BasuPollackRoy2006} Basu, S., Pollack, R. and Roy, M.-F. (2006). \emph{Algorithms in Real Algebraic Geometry}. Algorithms and Computation in Mathematics, Springer. \href{https://doi.org/10.1007/3-540-33099-2}{doi:10.1007/3-540-33099-2}.
\bibitem{Battaglini2005} Battaglini, M. (2005). Long-term contracting with Markovian consumers. \emph{American Economic Review} 95(3), 637--658. \href{https://doi.org/10.1257/0002828054201369}{doi:10.1257/0002828054201369}.
\bibitem{BenPorathDekelLipman2014} Ben-Porath, E., Dekel, E. and Lipman, B. L. (2014). Optimal allocation with costly verification. \emph{American Economic Review} 104(12), 3779--3813. \href{https://doi.org/10.1257/aer.104.12.3779}{doi:10.1257/aer.104.12.3779}.
\bibitem{BesleyCoate1998} Besley, T. and Coate, S. (1998). Sources of inefficiency in a representative democracy: a dynamic analysis. \emph{American Economic Review} 88(1), 139--156.
\bibitem{BierbrauerWinkelmann2020} Bierbrauer, F. and Winkelmann, J. (2020). All or nothing: state capacity and optimal public goods provision. \emph{Journal of Economic Theory} 185, 104955. \href{https://doi.org/10.1016/j.jet.2019.104955}{doi:10.1016/j.jet.2019.104955}.
\bibitem{BierbrauerHellwig2016} Bierbrauer, F. J. and Hellwig, M. F. (2016). Robustly coalition-proof incentive mechanisms for public good provision are voting mechanisms and vice versa. \emph{Review of Economic Studies} 83(4), 1440--1464. \href{https://doi.org/10.1093/restud/rdw015}{doi:10.1093/restud/rdw015}.
\bibitem{BorderSobel1987} Border, K. C. and Sobel, J. (1987). Samurai accountant: a theory of auditing and plunder. \emph{Review of Economic Studies} 54(4), 525--540. \href{https://doi.org/10.2307/2297481}{doi:10.2307/2297481}.
\bibitem{BorgersNorman2009} B\"orgers, T. and Norman, P. (2009). A note on budget balance under interim participation constraints: the case of independent types. \emph{Economic Theory} 39(3), 477--489. \href{https://doi.org/10.1007/s00199-008-0347-7}{doi:10.1007/s00199-008-0347-7}.
\bibitem{BrooksDu2023} Brooks, B. and Du, S. (2023). Robust mechanisms for the financing of public goods. Draft of 16 June 2023.
\bibitem{BruscoHopenhayn2007} Brusco, S. and Hopenhayn, H. (2007). Deregulation with consensus. \emph{Economic Theory} 32(1), 223--250. \href{https://doi.org/10.1007/s00199-007-0221-z}{doi:10.1007/s00199-007-0221-z}.
\bibitem{CaiDevanurWeinberg2021} Cai, Y., Devanur, N. R. and Weinberg, S. M. (2021). A duality-based unified approach to Bayesian mechanism design. \emph{SIAM Journal on Computing} 50(3), STOC16-160--STOC16-200. \href{https://doi.org/10.1137/16M1100113}{doi:10.1137/16M1100113}.
\bibitem{Carroll2017} Carroll, G. (2017). Robustness and separation in multidimensional screening. \emph{Econometrica} 85(2), 453--488. \href{https://doi.org/10.3982/ECTA14165}{doi:10.3982/ECTA14165}.
\bibitem{CaselliGennaioli2008} Caselli, F. and Gennaioli, N. (2008). Economics and politics of alternative institutional reforms. \emph{Quarterly Journal of Economics} 123(3), 1197--1250. \href{https://doi.org/10.1162/qjec.2008.123.3.1197}{doi:10.1162/qjec.2008.123.3.1197}.
\bibitem{CharnesCooper1962} Charnes, A. and Cooper, W. W. (1962). Programming with linear fractional functionals. \emph{Naval Research Logistics Quarterly} 9(3--4), 181--186.
\bibitem{ChatterjeeSamuelson1983} Chatterjee, K. and Samuelson, W. (1983). Bargaining under incomplete information. \emph{Operations Research} 31(5), 835--851. \href{https://doi.org/10.1287/opre.31.5.835}{doi:10.1287/opre.31.5.835}.
\bibitem{CheKim2006} Che, Y.-K. and Kim, J. (2006). Robustly collusion-proof implementation. \emph{Econometrica} 74(4), 1063--1107. \href{https://doi.org/10.1111/j.1468-0262.2006.00694.x}{doi:10.1111/j.1468-0262.2006.00694.x}.
\bibitem{ChenKunimotoSunXiong2022} Chen, Y.-C., Kunimoto, T., Sun, Y. and Xiong, S. (2022). Maskin meets Abreu and Matsushima. \emph{Theoretical Economics} 17(4), 1683--1717. \href{https://doi.org/10.3982/TE4255}{doi:10.3982/TE4255}.
\bibitem{Ciccone2004} Ciccone, A. (2004). Resistance to reform: status quo bias in the presence of individual-specific uncertainty: comment. \emph{American Economic Review} 94(3), 785--795.
\bibitem{Claussen2002} Claussen, C. A. (2002). On the dynamic consistency of reform and compensation schemes. \emph{Journal of Policy Reform} 5(3), 133--144. \href{https://doi.org/10.1080/1384128021000066107}{doi:10.1080/1384128021000066107}.
\bibitem{Coase1960} Coase, R. H. (1960). The problem of social cost. \emph{Journal of Law and Economics} 3, 1--44. \href{https://doi.org/10.1086/466560}{doi:10.1086/466560}.
\bibitem{CompteJehiel2009} Compte, O. and Jehiel, P. (2009). Veto constraint in mechanism design: inefficiency with correlated types. \emph{American Economic Journal: Microeconomics} 1(1), 182--206. \href{https://doi.org/10.1257/mic.1.1.182}{doi:10.1257/mic.1.1.182}.
\bibitem{CremerMcLean1988} Cr\'emer, J. and McLean, R. P. (1988). Full extraction of the surplus in Bayesian and dominant strategy auctions. \emph{Econometrica} 56(6), 1247--1257. \href{https://doi.org/10.2307/1913096}{doi:10.2307/1913096}.
\bibitem{dAspremontGerardVaret1979} d'Aspremont, C. and G\'erard-Varet, L.-A. (1979). Incentives and incomplete information. \emph{Journal of Public Economics} 11(1), 25--45. \href{https://doi.org/10.1016/0047-2727(79)90043-4}{doi:10.1016/0047-2727(79)90043-4}.
\bibitem{dAspremontCremerGerardVaret2004} d'Aspremont, C., Cr\'emer, J. and G\'erard-Varet, L.-A. (2004). Balanced Bayesian mechanisms. \emph{Journal of Economic Theory} 115(2), 385--396. \href{https://doi.org/10.1016/j.jet.2003.07.001}{doi:10.1016/j.jet.2003.07.001}.
\bibitem{DavidsonMatusz2006} Davidson, C. and Matusz, S. J. (2006). Trade liberalization and compensation. \emph{International Economic Review} 47(3), 723--747.
\bibitem{DewatripontRoland1992} Dewatripont, M. and Roland, G. (1992). Economic reform and dynamic political constraints. \emph{Review of Economic Studies} 59(4), 703--730. \href{https://doi.org/10.2307/2297994}{doi:10.2307/2297994}.
\bibitem{DewatripontRoland1995} Dewatripont, M. and Roland, G. (1995). The design of reform packages under uncertainty. \emph{American Economic Review} 85(5), 1207--1223.
\bibitem{DovalSkreta2022} Doval, L. and Skreta, V. (2022). Mechanism design with limited commitment. \emph{Econometrica} 90(4), 1463--1500. \href{https://doi.org/10.3982/ECTA16846}{doi:10.3982/ECTA16846}. Theorem numbers as in arXiv version~6 (2021).
\bibitem{ErlansonKleiner2020} Erlanson, A. and Kleiner, A. (2020). Costly verification in collective decisions. \emph{Theoretical Economics} 15(3), 923--954. \href{https://doi.org/10.3982/TE3101}{doi:10.3982/TE3101}.
\bibitem{EzraGaneshRubinstein2026} Ezra, T., Ganesh, A. and Rubinstein, A. (2026). Welfare approximation in multilateral trade. arXiv:2608.11351.
\bibitem{FeenstraLewis1994} Feenstra, R. C. and Lewis, T. R. (1994). Trade adjustment assistance and Pareto gains from trade. \emph{Journal of International Economics} 36(3--4), 201--222.
\bibitem{FernandesPhelan2000} Fernandes, A. and Phelan, C. (2000). A recursive formulation for repeated agency with history dependence. \emph{Journal of Economic Theory} 91(2), 223--247. \href{https://doi.org/10.1006/jeth.1999.2619}{doi:10.1006/jeth.1999.2619}.
\bibitem{FernandezRodrik1991} Fern\'andez, R. and Rodrik, D. (1991). Resistance to reform: status quo bias in the presence of individual-specific uncertainty. \emph{American Economic Review} 81(5), 1146--1155.
\bibitem{Fink1964} Fink, A. M. (1964). Equilibrium in a stochastic $n$-person game. \emph{Journal of Science of the Hiroshima University, Series A-I} 28(1), 89--93. \href{https://doi.org/10.32917/hmj/1206139508}{doi:10.32917/hmj/1206139508}.
\bibitem{FudenbergLevine1983} Fudenberg, D. and Levine, D. (1983). Subgame-perfect equilibria of finite- and infinite-horizon games. \emph{Journal of Economic Theory} 31(2), 251--268.
\bibitem{GreenLaffont1977} Green, J. and Laffont, J.-J. (1977). Characterization of satisfactory mechanisms for the revelation of preferences for public goods. \emph{Econometrica} 45(2), 427--438. \href{https://doi.org/10.2307/1911219}{doi:10.2307/1911219}.
\bibitem{GreenLaffont1979} Green, J. and Laffont, J.-J. (1979). \emph{Incentives in Public Decision-Making}. North-Holland.
\bibitem{GreenLaffont1986} Green, J. R. and Laffont, J.-J. (1986). Partially verifiable information and mechanism design. \emph{Review of Economic Studies} 53(3), 447--456. \href{https://doi.org/10.2307/2297639}{doi:10.2307/2297639}.
\bibitem{GrossmanEtAl2019} Grossman, Z., Pincus, J., Shapiro, P. and Yengin, D. (2019). Second-best mechanisms for land assembly and hold-out problems. \emph{Journal of Public Economics} 175, 1--16. \href{https://doi.org/10.1016/j.jpubeco.2019.03.002}{doi:10.1016/j.jpubeco.2019.03.002}. Theorem numbers as in the University of Adelaide version 2018-14.
\bibitem{GuthHellwig1986} G\"uth, W. and Hellwig, M. (1986). The private supply of a public good. In \emph{Welfare Economics of the Second Best}, Springer, 121--159. \href{https://doi.org/10.1007/978-3-7091-6998-8_7}{doi:10.1007/978-3-7091-6998-8\_7}.
\bibitem{HaghpanahKuvalekarLipnowski2024} Haghpanah, N., Kuvalekar, A. and Lipnowski, E. (2024). Buying from a group. \emph{American Economic Review} 114(8), 2596--2632. \href{https://doi.org/10.1257/aer.20230914}{doi:10.1257/aer.20230914}.
\bibitem{Hansen2019} Hansen, K. A. (2019). The real computational complexity of minmax value and equilibrium refinements in multi-player games. \emph{Theory of Computing Systems} 63(7), 1554--1571. \href{https://doi.org/10.1007/s00224-018-9887-9}{doi:10.1007/s00224-018-9887-9}.
\bibitem{Hellwig2003} Hellwig, M. F. (2003). Public-good provision with many participants. \emph{Review of Economic Studies} 70(3), 589--614. \href{https://doi.org/10.1111/1467-937X.00257}{doi:10.1111/1467-937X.00257}.
\bibitem{JainMajumdar2016} Jain, S. and Majumdar, S. (2016). State capacity, redistributive compensation and the political economy of economic policy reform. \emph{International Review of Economics and Finance} 42, 462--473. \href{https://doi.org/10.1016/j.iref.2015.10.025}{doi:10.1016/j.iref.2015.10.025}.
\bibitem{JainMajumdar2026} Jain, S. and Majumdar, S. (2026). Redistributive promises, transfers to special interests, and the political economy of reform with limited state capacity. \emph{European Journal of Political Economy} 92, 102751. \href{https://doi.org/10.1016/j.ejpoleco.2025.102751}{doi:10.1016/j.ejpoleco.2025.102751}.
\bibitem{JainMukand2003} Jain, S. and Mukand, S. W. (2003). Redistributive promises and the adoption of economic reform. \emph{American Economic Review} 93(1), 256--264. \href{https://doi.org/10.1257/000282803321455269}{doi:10.1257/000282803321455269}.
\bibitem{Kitti2016} Kitti, M. (2016). Subgame perfect equilibria in discounted stochastic games. \emph{Journal of Mathematical Analysis and Applications} 435(1), 253--266. \href{https://doi.org/10.1016/j.jmaa.2015.10.037}{doi:10.1016/j.jmaa.2015.10.037}. Proposition numbers as in Aboa Centre for Economics Discussion Paper~87 (2013).
\bibitem{KosenokSeverinov2008} Kosenok, G. and Severinov, S. (2008). Individually rational, budget-balanced mechanisms and allocation of surplus. \emph{Journal of Economic Theory} 140(1), 126--161. \href{https://doi.org/10.1016/j.jet.2007.07.002}{doi:10.1016/j.jet.2007.07.002}.
\bibitem{KrepsWilson1982} Kreps, D. M. and Wilson, R. (1982). Sequential equilibria. \emph{Econometrica} 50(4), 863--894. \href{https://doi.org/10.2307/1912767}{doi:10.2307/1912767}.
\bibitem{KuzmicsSteg2017} Kuzmics, C. and Steg, J.-H. (2017). On public good provision mechanisms with dominant strategies and balanced budget. \emph{Journal of Economic Theory} 170, 56--69.
\bibitem{LaffontMartimort1997} Laffont, J.-J. and Martimort, D. (1997). Collusion under asymmetric information. \emph{Econometrica} 65(4), 875--912. \href{https://doi.org/10.2307/2171943}{doi:10.2307/2171943}.
\bibitem{LaffontMartimort2000} Laffont, J.-J. and Martimort, D. (2000). Mechanism design with collusion and correlation. \emph{Econometrica} 68(2), 309--342. \href{https://doi.org/10.1111/1468-0262.00111}{doi:10.1111/1468-0262.00111}.
\bibitem{LedyardPalfrey2002} Ledyard, J. O. and Palfrey, T. R. (2002). The approximation of efficient public good mechanisms by simple voting schemes. \emph{Journal of Public Economics} 83(2), 153--171. \href{https://doi.org/10.1016/S0047-2727(00)00161-4}{doi:10.1016/S0047-2727(00)00161-4}.
\bibitem{MadaniHanksCondon2003} Madani, O., Hanks, S. and Condon, A. (2003). On the undecidability of probabilistic planning and related stochastic optimization problems. \emph{Artificial Intelligence} 147(1--2), 5--34.
\bibitem{MailathPostlewaite1990} Mailath, G. J. and Postlewaite, A. (1990). Asymmetric information bargaining problems with many agents. \emph{Review of Economic Studies} 57(3), 351--367. \href{https://doi.org/10.2307/2298018}{doi:10.2307/2298018}.
\bibitem{MartinelliTommasi1997} Martinelli, C. and Tommasi, M. (1997). Sequencing of economic reforms in the presence of political constraints. \emph{Economics \& Politics} 9(2), 115--131.
\bibitem{Matsushima1993} Matsushima, H. (1993). Bayesian monotonicity with side payments. \emph{Journal of Economic Theory} 59(1), 107--121. \href{https://doi.org/10.1006/jeth.1993.1007}{doi:10.1006/jeth.1993.1007}.
\bibitem{MitchellMoro2006} Mitchell, M. F. and Moro, A. (2006). Persistent distortionary policies with asymmetric information. \emph{American Economic Review} 96(1), 387--393. \href{https://doi.org/10.1257/000282806776157605}{doi:10.1257/000282806776157605}.
\bibitem{MondererTennenholtz2004} Monderer, D. and Tennenholtz, M. (2004). K-implementation. \emph{Journal of Artificial Intelligence Research} 21, 37--62. \href{https://doi.org/10.1613/jair.1231}{doi:10.1613/jair.1231}.
\bibitem{MookherjeeReichelstein1992} Mookherjee, D. and Reichelstein, S. (1992). Dominant strategy implementation of Bayesian incentive compatible allocation rules. \emph{Journal of Economic Theory} 56(2), 378--399. \href{https://doi.org/10.1016/0022-0531(92)90088-Y}{doi:10.1016/0022-0531(92)90088-Y}.
\bibitem{Moulin1994} Moulin, H. (1994). Serial cost-sharing of excludable public goods. \emph{Review of Economic Studies} 61(2), 305--325. \href{https://doi.org/10.2307/2297983}{doi:10.2307/2297983}.
\bibitem{Myerson1981} Myerson, R. B. (1981). Optimal auction design. \emph{Mathematics of Operations Research} 6(1), 58--73. \href{https://doi.org/10.1287/moor.6.1.58}{doi:10.1287/moor.6.1.58}.
\bibitem{MyersonSatterthwaite1983} Myerson, R. B. and Satterthwaite, M. A. (1983). Efficient mechanisms for bilateral trading. \emph{Journal of Economic Theory} 29(2), 265--281. \href{https://doi.org/10.1016/0022-0531(83)90048-0}{doi:10.1016/0022-0531(83)90048-0}.
\bibitem{MylovanovZapechelnyuk2017} Mylovanov, T. and Zapechelnyuk, A. (2017). Optimal allocation with ex post verification and limited penalties. \emph{American Economic Review} 107(9), 2666--2694.
\bibitem{Ohseto2000} Ohseto, S. (2000). Characterizations of strategy-proof mechanisms for excludable versus nonexcludable public projects. \emph{Games and Economic Behavior} 32(1), 51--66. \href{https://doi.org/10.1006/game.1999.0755}{doi:10.1006/game.1999.0755}.
\bibitem{Page1992} Page, F. H., Jr. (1992). Bayesian incentive compatible mechanisms. \emph{Economic Theory} 2(4), 509--524. \href{https://doi.org/10.1007/BF01212474}{doi:10.1007/BF01212474}.
\bibitem{Rob1989} Rob, R. (1989). Pollution claim settlements under private information. \emph{Journal of Economic Theory} 47(2), 307--333. \href{https://doi.org/10.1016/0022-0531(89)90022-7}{doi:10.1016/0022-0531(89)90022-7}.
\bibitem{Rote2025} Rote, G. (2025). Probabilistic finite automaton emptiness is undecidable for a fixed automaton. In \emph{50th International Symposium on Mathematical Foundations of Computer Science (MFCS 2025)}, LIPIcs 345, 86:1--86:18. \href{https://doi.org/10.4230/LIPIcs.MFCS.2025.86}{doi:10.4230/LIPIcs.MFCS.2025.86}.
\bibitem{RubinchikPessachWang2005} Rubinchik-Pessach, A. and Wang, R. (2005). Does it take a tyrant to carry out a good reform? Department of Economics, University of Colorado at Boulder, paper 05-12.
\bibitem{Sarkar2025} Sarkar, S. (2025). Strategyproof and budget-balanced mechanisms for assembly. \emph{Operations Research Letters} 60, 107256. \href{https://doi.org/10.1016/j.orl.2025.107256}{doi:10.1016/j.orl.2025.107256}.
\bibitem{SaumardWellner2014} Saumard, A. and Wellner, J. A. (2014). Log-concavity and strong log-concavity: a review. \emph{Statistics Surveys} 8, 45--114. \href{https://doi.org/10.1214/14-SS107}{doi:10.1214/14-SS107}.
\bibitem{SerranoVohra2010} Serrano, R. and Vohra, R. (2010). Multiplicity of mixed equilibria in mechanisms: a unified approach to exact and approximate implementation. \emph{Journal of Mathematical Economics} 46(5), 775--785. \href{https://doi.org/10.1016/j.jmateco.2010.06.002}{doi:10.1016/j.jmateco.2010.06.002}.
\bibitem{Singer2010} Singer, Y. (2010). Budget feasible mechanisms. In \emph{Proceedings of the 51st Annual IEEE Symposium on Foundations of Computer Science}, 765--774. \href{https://doi.org/10.1109/FOCS.2010.78}{doi:10.1109/FOCS.2010.78}.
\bibitem{SugayaWolitzky2021} Sugaya, T. and Wolitzky, A. (2021). The revelation principle in multistage games. \emph{Review of Economic Studies} 88(3), 1503--1540. \href{https://doi.org/10.1093/restud/rdaa041}{doi:10.1093/restud/rdaa041}.
\bibitem{Tarski1951} Tarski, A. (1951). \emph{A Decision Method for Elementary Algebra and Geometry}, 2nd ed. University of California Press.
\bibitem{Townsend1979} Townsend, R. M. (1979). Optimal contracts and competitive markets with costly state verification. \emph{Journal of Economic Theory} 21(2), 265--293. \href{https://doi.org/10.1016/0022-0531(79)90031-0}{doi:10.1016/0022-0531(79)90031-0}.
\bibitem{Turing1937} Turing, A. M. (1937). On computable numbers, with an application to the Entscheidungsproblem. \emph{Proceedings of the London Mathematical Society} s2-42(1), 230--265. \href{https://doi.org/10.1112/plms/s2-42.1.230}{doi:10.1112/plms/s2-42.1.230}.
\bibitem{Walker1980} Walker, M. (1980). On the nonexistence of a dominant strategy mechanism for making optimal public decisions. \emph{Econometrica} 48(6), 1521--1540.
\end{thebibliography}
\end{document}